%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[letterpaper,margin=1.15in]{geometry}
\usepackage{amssymb,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
  urlcolor=blue!45!black]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{quoted}[theorem]{Quoted result}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\setlist[enumerate]{leftmargin=2.4em,topsep=3pt,itemsep=2pt}
\setlist[itemize]{leftmargin=2em,topsep=3pt,itemsep=2pt}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\Hhp}{\widehat{H}^{+}}
\newcommand{\gfun}{\mathsf{g}}
\newcommand{\cR}{R}                       
\newcommand{\Rbar}{\overline{R}}
\newcommand{\LL}{\mathbb{L}}              
\newcommand{\rel}{\mathfrak{r}}           
\newcommand{\vh}{\hat v}
\newcommand{\eps}{\varepsilon}
\newcommand{\vth}{\vartheta}
\newcommand{\tvth}{\tilde\vartheta}
\newcommand{\DD}{\mathfrak{D}}
\newcommand{\dd}{\mathfrak{d}}
\newcommand{\fa}{\mathfrak{a}}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\Hn}{H^{\natural}}            
\newcommand{\Hc}{H^{\circ}}               
\newcommand{\Hhat}{\widehat{H}}
\newcommand{\Shat}{\widehat{S}}
\newcommand{\Gam}{\widehat{\Gamma}_p}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\cone}{\operatorname{cone}}
\newcommand{\Kos}{\operatorname{Kos}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\Fitt}{\operatorname{Fitt}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\pt}{\mathrm{pt}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\hyp}[1]{\textup{(#1)}}

\newcommand{\Oq}{\mathcal{O}_q}
\newcommand{\Kq}{K_q}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\Fr}{\mathrm{Fr}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\Ban}{\mathcal{C}}            
\newcommand{\chp}{\mathsf{e}_p}           
\newcommand{\Ups}{\Upsilon}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Af}{\mathbb{A}}
\newcommand{\Ql}{\mathbb{Q}_\ell}
\newcommand{\Qlb}{\overline{\mathbb{Q}}_\ell}
\newcommand{\Eo}{\mathsf{E}}              
\newcommand{\relint}{\operatorname{relint}}
\newcommand{\res}{\operatorname{res}}

\title[Frobenius constants and zeta functions for toric families]{The Frobenius constant at the large complex\\ structure limit and zeta functions\\ for toric Calabi--Yau hypersurface families}
\author{Joshua Crisafi}
\thanks{The statements, proofs and computations in this paper were produced with Claude, an AI system made by Anthropic, and
  checked by Claude. A report on the paper by GPT-6.3 Astra, an AI model of OpenAI, found no error that breaks a theorem; its
  corrections were checked and applied by Claude. No human expert has verified the paper.}
\date{December 2026}

\hypersetup{pdftitle={The Frobenius constant at the large complex structure limit and zeta functions for toric Calabi-Yau hypersurface families}, pdfauthor={Joshua Crisafi}}

\begin{document}

\input{sec0-abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\input{sec1-intro}
\input{sec2-conventions}
\input{sec3-ring}
\input{sec4-dwork}
\input{sec5-constant}
\input{sec6-interior}
\input{sec7-threefolds}
\input{sec8-points}
\input{sec9-continuation}
\input{sec10-zeta}
\input{sec11-computed}
\input{sec12-open}

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}

%% file: sec0-abstract.tex
\begin{abstract}
Candelas, de la Ossa and van Straten conjectured that near a point of maximal degeneration the inverse Frobenius matrix of a family of Calabi--Yau threefolds has, in the basis given by the Frobenius method, the constant term $\Lambda\,(1+\chi\,\zeta_p(3)\,\mathrm{pt})$, where $\Lambda=\operatorname{diag}(1,p,p^2,p^3)$ and $\chi$ is the Euler number of the mirror. We prove the corresponding statement for the Dwork operator of the mirror families of anticanonical hypersurfaces in smooth projective toric varieties that resolve crepantly the Gorenstein toric Fano variety of
a reflexive polytope, in any dimension, for any number of parameters and for every odd prime $p$. The constant is $\Lambda\circ\prod_i\Gamma_p(n_i)^{-1}$, where the $n_i$ are the classes of the toric divisors together with the canonical class. The method is not new: it is the method of Bai, Pomerleano and Seidel for the mirrors of Fano toric varieties, in which Dwork's exponential module is rescaled along a fan so that it extends across the degeneration and the constant term is computed by a Mahler type series for $\Gamma_p$. What we add is the
transfer to the cone over a reflexive polytope, and the proof that the part of the module generated by the holomorphic form is a direct summand stable under Dwork's operator. On this part we divide Dwork's operator by $p$, and we show that in suitable local frames the matrix of the operator normalised in this way continues analytically to the Teichm\"uller points $\hat z$ of the non-degenerate fibres. In every dimension the ordered product of the values of this matrix over the Frobenius orbit of $\hat z$ has the same characteristic polynomial as the geometric Frobenius on the pure part of weight $n-1$ of the middle cohomology with compact supports of the affine fibre, where $n$ is the dimension of the polytope. For $n=4$ this gives the numerator of the zeta function of the smooth Calabi--Yau threefold, up to explicit factors that come from curves and are absent in many cases. The examples include families with more than one parameter, among them the two-parameter
mirror octic with $\chi=-168$. We do not prove that Dwork's operator is the Frobenius on the cohomology of the fibres as an $F$-isocrystal; the comparison is one of characteristic polynomials at each point.
\end{abstract}

%% file: sec1-intro.tex
\section{Introduction}\label{sec:intro}

\subsection{The question and the method}
Let $p$ be an odd prime. Near a point of maximal unipotent monodromy the Picard--Fuchs equations of a family of Calabi--Yau threefolds have a basis of solutions given by the Frobenius method, and the matrix of the inverse Frobenius on the third cohomology of the fibres has the form $U(z)=E(z^p)^{-1}\,U(0)\,E(z)$, where $E$ is built from these solutions and $U(0)$ is a constant matrix. Here ``inverse Frobenius'' is the operator that is denoted $\mathrm{Fr}^{-1}$ in \cite{CdOvS,CdOK}: its characteristic polynomial on $H^3$ of a smooth fibre is the numerator of the zeta function, so its eigenvalues are those of the geometric Frobenius on $\ell$-adic cohomology. In terms of a Frobenius structure $F$ in the direct normalisation, as in \cite{BLP}, it is $p^{n-1}F^{-1}$, where $n-1=3$ is the dimension of the fibres (Section~\ref{ss:dictionary}). Our theorems involve only its characteristic polynomial. Candelas, de la Ossa and van Straten \cite{CdOvS} conjectured, for families with one parameter, that $U(0)$ is $\Lambda=\operatorname{diag}(1,p,p^2,p^3)$ up to one further entry, a rational multiple of the $p$-adic zeta value
$\zeta_p(3)$ that is determined by the Euler number of the mirror threefold. Candelas, de la Ossa and Kuusela \cite{CdOK} stated the version with several parameters. In practice $U(z)$, continued analytically, is evaluated at Teichm\"uller points to find the zeta functions of the fibres. In this paper we compute the constant term of Dwork's operator for the families of Calabi--Yau hypersurfaces attached to a class of reflexive polytopes, in any dimension and for any number of parameters, and we prove a relation with the zeta functions of the fibres (Theorem~\ref{thm:C}). \emph{The method is not new. It is the method of Bai, Pomerleano and Seidel} \cite[Sections 5--8]{BPS}, who treat the mirrors of Fano toric varieties: they rescale Dwork's exponential module along
the fan so that it is defined at the degenerate point, where it becomes the face ring of the fan and its Koszul quotient is the cohomology of the toric variety; they extend Dwork's operator across this point; and they compute its constant term by a Mahler type series for Morita's $\Gamma_p$. What we do is to carry this method over to the cone over a reflexive polytope.

\subsection{Results}
Let $\Delta\subset\R^n$ be a reflexive polytope with lattice points $v_0=0,v_1,\dots,v_N$. We assume that $\Delta$ has a regular triangulation $\cT$ into unimodular simplices that all contain $0$ and whose vertices are all the lattice points of $\Delta$; this is Hypothesis~\hyp{U} of Section~\ref{sec:conv}. In other words, the Gorenstein toric Fano variety whose fan consists of the cones over the faces of $\Delta$ has a projective crepant toric resolution $\PP_\Sigma$. \emph{This is a real restriction when $n\ge4$}: it fails for the mirror family of $X_6\subset\PP(1,1,1,1,2)$. We do not treat triangulations that are only simplicial.

Let $\LL$ be the lattice of relations $\sum_i\ell_i=0$, $\sum_i\ell_iv_i=0$. For a suitable (\emph{admissible}) basis $\ell^{(1)},\dots,\ell^{(r)}$ of $\LL$, $r=N-n$, the monomials $z_k=a^{\ell^{(k)}}$ are coordinates on the parameter space of the family
\[
  f(x)=\sum_{i=0}^Na_ix^{v_i}=0,
\]
and $z=0$ is the large complex structure limit attached to $\cT$. Let $R$ be the cohomology ring of $\PP_\Sigma$, defined combinatorially in \eqref{eq:R}, with the classes $n_1,\dots,n_N$ of the toric divisors and
\[
  n_0:=-(n_1+\dots+n_N)=-[X],
\]
where $X\subset\PP_\Sigma$ is a smooth anticanonical hypersurface. Then $n_i=\sum_k\ell^{(k)}_iN_k$ with generators $N_1,\dots,N_r$ of $R$ in degree $1$. Put $\Rbar:=R/\Ann_R(n_0)$. It is a quotient of the image of $H^*(\PP_\Sigma)$ in $H^*(X)$ (Section~\ref{ss:R}). On $R$ and $\Rbar$ we have the operator $\Lambda$ that multiplies classes of degree $d$ by $p^d$, and the element
\begin{equation}\label{eq:intro-gamma}
  \Gam:=\prod_{i=0}^N\frac1{\Gamma_p(n_i)}=\exp\Bigl(\sum_{k\ge3\text{ odd}}\frac{\zeta_p(k)}k\sum_{i=0}^Nn_i^k\Bigr),
\end{equation}
where $\Gamma_p$ stands for its Taylor series at $0$ and $\zeta_p(k)$ is defined by these Taylor coefficients \eqref{eq:zetap}.

Let $\pi^{p-1}=-p$, $\cO=\Zp[\pi]$, $K=\Qp(\pi)$. In Section~\ref{sec:ring} we define the module $H$ over $\cO[[z]]\otimes K$. It is a form of Dwork's cohomology for the exponential $\exp(\pi x_0f(x))$ on the cone over $1\times\Delta$, and it is free of rank $V=n!\vol(\Delta)$, with a connection $\nabla$ with logarithmic poles at $z=0$. Let $\phi(z_k)=z_k^p$. Dwork's operator is a horizontal map $\alpha\colon H\to\phi^*H$. The class $\omega=[\pi e_0]$ of the interior point corresponds to the holomorphic $(n-1)$-form (this is motivation and is not used), and we put $H^+:=\cO[[z]]_K[\nabla_1,\dots,\nabla_r]\,\omega$.

\begin{maintheorem}[Theorem~\ref{thm:main}]\label{thm:A}
Let $\Delta$, $\cT$ satisfy \hyp{U}, let $\ell^{(1)},\dots,\ell^{(r)}$ be an admissible basis of $\LL$ and let $p$ be an odd prime.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $T$ be the frame of $H\otimes K[[z]]$ given by the Frobenius method, with $T(0)=1$ and $\nabla_kT=T(\vth_k+N_k)$, where $H/zH=R\otimes K$. Then $\alpha=(\phi^*T)\circ(\Lambda\circ\Gam)\circ T^{-1}$ over $K[[z]]$.
\item $H^+$ is a projective direct summand of $H$ of rank $r^+=\rank\Rbar$, and $\alpha(H^+)\subset\phi^*H^+$. In the frame that $T$ induces on $H^+\otimes K[[z]]$, where $\Rbar\otimes K$ is identified with $H^+/zH^+=n_0R\otimes K$ by $Q\mapsto Qn_0$, the operator $p^{-1}\alpha$ is the constant $\Lambda\circ\Gam$.
\end{enumerate}
\end{maintheorem}

For $n=4$ the only odd $k$ in \eqref{eq:intro-gamma} is $3$. The space $\Rbar_3\otimes\Q$ is one-dimensional, with the generator $\pt$ of degree $\int_X\pt=1$, where $\int_Xy:=\int_{\PP_\Sigma}(-n_0)y$ and $\int_{\PP_\Sigma}$ is the isomorphism $R_4\cong\Z$ of Lemma~\ref{lem:Rn}.

\begin{maincorollary}[Corollary~\ref{cor:threefold}]\label{thm:B}
Let $n=4$, and let $\Delta$, $\cT$, $\ell^{(1)},\dots,\ell^{(r)}$ and $p$ be as in Theorem~\ref{thm:A}. In the frame of the Frobenius method on $H^+$
\[
  p^{-1}\alpha\ \text{ is the constant matrix }\ U(0)=\Lambda\,\bigl(1+\chi\,\zeta_p(3)\,\pt\bigr),\qquad\chi:=\int_Xc_3,\quad c_3:=\tfrac13\sum_{i=0}^Nn_i^3 .
\]
\end{maincorollary}

The number $\chi$ is defined here by the ring $R$. That it is the Euler number of $X$ is a standard fact that we quote (Section~\ref{ss:chern}). The matrix $U(0)$ has the shape conjectured in \cite{CdOvS,CdOK} for the Frobenius on the cohomology of the fibres, with $u=1$, with no term linear or quadratic in the $N_k$, and with the term $\chi\,\zeta_p(3)\,\pt$, that is $\gamma=\chi\,\zeta_p(3)$ in \cite{CdOK} and $\gamma=\chi\,\zeta_p(3)/Y$ in the normalisation of \cite{CdOvS}; the comparison of conventions is in Section~\ref{ss:dictionary}. Examples are the quintic ($\chi=-200$), the two-parameter mirror octic ($-168$), and the mirrors of the hypersurfaces of bidegree $(3,3)$ in $\PP^2\times\PP^2$ ($-162$)
and $(2,4)$ in $\PP^1\times\PP^3$ ($-168$); see Table~\ref{tab:examples}.

For the zeta functions let $q=p^a$ and let $\bar z\in(\Fq^\times)^r$ be such that $f$ is non-degenerate for the coefficients $\bar a\in(\Fq^\times)^{N+1}$ with $\bar a^{\ell^{(k)}}=\bar z_k$. Let $\hat z$ be the Teichm\"uller lift of $\bar z$ and $Z=\{f=0\}\subset\Gm^n$. We extend $H^+$ and $\alpha$ to a ring of $p$-adic analytic functions that has homomorphisms both to $\cO[[z]]\otimes K$ and to the points $\hat z^{p^i}$ (Section~\ref{sec:continuation}). Let $s_1,\dots,s_{r^+}$ be elements of the extended module that are a basis near the points $\hat z^{p^i}$, for instance
suitable $\nabla^\beta\omega$. Let $U^+(z)$ be the matrix of $p^{-1}\alpha$ with respect to $(s_j)$, and let $\Eo(z)$ be the matrix of the coordinates of $(s_j)$ in the frame of Theorem~\ref{thm:A}(ii), that is, a Wronskian matrix of the solutions given by the Frobenius method with the logarithms removed.

\begin{maintheorem}[Theorem~\ref{thm:zeta}]\label{thm:C}
Let $\Delta$, $\cT$ satisfy \hyp{U}, let $\ell^{(1)},\dots,\ell^{(r)}$ be an admissible basis of $\LL$ and let $p$ be odd. The matrix $U^+(z)$ is the analytic continuation of $\Eo(z^p)^{-1}(\Lambda\circ\Gam)\,\Eo(z)$ in the following sense: its entries lie in a ring of analytic functions that is contained in the field of fractions of $K[[z]]$, where the two matrices are equal, and that has evaluation homomorphisms to the points $\hat z^{p^i}$. We write $U^+(\hat z^{p^i})$ for the images. The polynomial
\[
  P^+_{\bar z}(t):=\det\bigl(1-t\;U^+(\hat z^{p^{a-1}})\cdots U^+(\hat z^p)\,U^+(\hat z)\bigr)
\]
has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item It has degree $r^+$ and is equal to $P^W_{\bar z}(t):=\det\bigl(1-t\Fr\,|\,\gr^W_{n-1}H^{n-1}_c(Z_{\overline{\mathbb F}_q},\Ql)\bigr)$, the characteristic polynomial of the geometric Frobenius $\Fr$ on the part of weight $n-1$ of the $\ell$-adic cohomology with compact supports, $\ell\neq p$. In particular it has integral coefficients, and its reciprocal roots have weight $n-1$.
\item Let $n=4$, so that $\Lambda\circ\Gam=\Lambda(1+\chi\,\zeta_p(3)\,\pt)$, and let $\hat X_{\bar z}$ be the smooth Calabi--Yau threefold that is the closure of $Z$ in the toric variety of a maximal projective crepant subdivision of the normal fan of $\Delta$ (Proposition~\ref{prop:mpcp}). Then
\[
  \det\bigl(1-t\Fr\,|\,H^3(\hat X_{\bar z})\bigr)=P^+_{\bar z}(t)\cdot\prod_\Theta P_1(\bar C_\Theta,qt)^{l^*(\Theta^*)} .
\]
Here $\Theta$ runs over the $2$-faces of $\Delta$, $P_1(\bar C_\Theta,t)$ is the numerator of the zeta function of the smooth projective curve $\bar C_\Theta$ of genus $l^*(\Theta)$ with the equation $f_\Theta=0$, and $l^*$ denotes the number of interior lattice points of $\Theta$ and of the dual edge $\Theta^*$.
\end{enumerate}
\end{maintheorem}

The product over $\Theta$ is $1$ for the quintic and the octic, and more generally if $l^*(\Theta)\,l^*(\Theta^*)=0$ for all $\Theta$. In other cases it is not $1$, and $U^+$ gives only the factor of degree $r^+$; an example is in Section~\ref{ss:zeta-examples}(iv). Theorem~\ref{thm:C} is proved by point counts and weights. It does not say that $U^+$ is the matrix of Frobenius on the cohomology of the fibres, see Section~\ref{ss:not-proved}. Besides Dwork's trace formula the proof uses Deligne's theory of weights and a theorem of Denef
and Loeser \cite{DenefLoeser} on exponential sums. The equality in (i) uses Hodge theory at a complex point of the parameter space, and only the dimension of a cohomology group is transported from there. Over $\C$, the description of $W_{n-1}H^{n-1}(Z)$ by interior lattice points goes back to Batyrev \cite{Batyrev93}; this is the part of lowest weight of the cohomology without supports, and it is dual to the part of highest weight $n-1$ of $H^{n-1}_c(Z)$. For $n=4$ we give another proof with Batyrev's formula for $h^{2,1}$ \cite{Batyrev}. All external results are listed in Table~\ref{tab:external}.

\subsection{What is taken over and what is added}
The following three constructions are due to Bai, Pomerleano and Seidel \cite{BPS}, in the Fano case: the rescaled module and its structure at the degenerate point (Section~\ref{sec:ring} here, Sections 5 and 6 there), the extension of Dwork's operator across that point (Section~\ref{sec:dwork} here, Section 7 there), and the computation of the constant term with the series $\Gamma_p(-p\nabla)$ (Section~\ref{sec:constant} here, Section 8 there, with the result $\Gamma_p(T\PP_\Sigma)^{-1}$ in their Theorem 8.7). The ring degeneration itself is standard algebra; for the
appearance of the same ring in the solutions of hypergeometric systems see Stienstra \cite{Stienstra97}. The new points are the following.
\begin{enumerate}
\item We work with the cone over $1\times\Delta$ and with $x_0f$ in place of a Laurent polynomial on the torus. The degree function is linear there, the parameters are only the $z_k$, and there is one more class, $n_0=-[X]$, for the interior point. It makes $\sum_in_i=0$, so the term with $\Gamma_p'(0)$ disappears, and it turns $\Gamma_p(T\PP_\Sigma)^{-1}$ into $\Gamma_p(T_X)^{-1}$.
\item $H$ is larger than the cohomology of the Calabi--Yau family. We show that the submodule $H^+$ generated by $\omega$ is a direct summand of rank $r^+$ stable under $\alpha$, for every odd $p$. The point is that no hypothesis on $p$ is needed (Theorem~\ref{thm:summand}, Remark~\ref{rem:P}).
\item We connect the constant with zeta functions of the smooth fibres. For this $H^+$ has to be continued from $z=0$ to the Teichm\"uller points. We do this over rings of $p$-adic analytic functions in $z$ and $1/h(z)$, by a lemma on ideals that are stable under the derivations $z_k\partial/\partial z_k$ (Proposition~\ref{prop:key}). The remaining steps are Dwork's trace formula and an argument with weights (Theorems~\ref{thm:duality}, \ref{thm:purity}, \ref{thm:fourfold}, \ref{thm:alln}).
\item As a result we get, for the normalised operator $p^{-1}\alpha$ on $H^+$, the constant of the conjectured shape for families with any number of parameters, and we prove that this operator computes the factor $P^+_{\bar z}$ of the zeta function. Whether it is the Frobenius on rigid cohomology is not proved, see Section~\ref{ss:not-proved}(a).
\end{enumerate}
We also give complete proofs of the parts that follow \cite{BPS}, since the setting is different.

\subsection{Known cases}\label{ss:known}
Shapiro \cite{Shapiro09,Shapiro12} proved the formula for the quintic. Beukers and Vlasenko \cite{BV4} computed the constants for the simplicial family in every dimension for $p>n+1$, and for the hyperoctahedral family for $p>n$ if its differential operator is irreducible. For the fourteen hypergeometric families of threefolds the constant should follow from the formula of Asakura and Hagihara \cite[Theorem 4.9]{AsakuraHagihara}; we have not written out this derivation. See also Kedlaya \cite{Kedlaya}, who treats the quintic as an example. Proofs for further families with one parameter have been announced recently: by Blanco G\'omez \cite{BlancoGomez} for four differential operators attached to cellular integrals, and by Kumbham \cite{Kumbham} for the equal-mass banana family in every dimension. We have not checked them. Before that Yaw \cite{Yaw} computed the constants of the equal-mass banana family with four, six, eight and ten loops for small primes; according to the abstract, the only part that we have seen, they are verified in these ranges and not proved. On the side of the quantum connection, Bai, Lee and Pomerleano \cite{BLP} constructed a Frobenius structure
with this constant for every Calabi--Yau threefold. They note \cite[Remark 3.10]{BLP} that integrality alone does not determine the constant, and they state the relation with the mirror family as a conjecture \cite[Conjecture 1.8]{BLP}. We know of no earlier proof of a formula for this constant for a Frobenius structure that is defined on the mirror family itself, when the family has more than one parameter; the structure of \cite{BLP} is defined on the quantum connection. What we prove is the formula for $p^{-1}\alpha$ on $H^+$, where $\alpha$ is Dwork's operator (Theorem~\ref{thm:A}), and its relation with zeta functions (Theorem~\ref{thm:C}); see Section~\ref{ss:not-proved}(a), (b). For the use of the formula in computations see also \cite{KLMS}.

Frobenius structures on the hypergeometric systems of Gelfand, Kapranov and Zelevinsky were constructed by Fu, Li, Wan and Zhang \cite{FLWZ} and by Liu and Zhang \cite{LiuZhang}. They have rank $n!\vol(\Delta)$ and live over the locus where $f$ is non-degenerate; these papers do not consider the point $z=0$. For the unit root part near $z=0$ see Huang, Lian, Yau and Yu \cite{HLYY}, and for further results on Frobenius and hypergeometric series Adolphson and Sperber \cite{AdolphsonSperber}.

\subsection{What is not proved}\label{ss:not-proved}
We list the limits of the results, since some of them are easy to overlook.
\begin{enumerate}[label=\textup{(\alph*)}]
\item We do not prove that $(H^+,p^{-1}\alpha)$ is the part of weight $n-1$ of the relative rigid (or crystalline) cohomology of the family, with the inverse Frobenius in the sense above, as an $F$-isocrystal. In Theorem~\ref{thm:C} only characteristic polynomials are compared, one point $\bar z$ at a time, by counting points. So we do not prove that $U^+$ is ``the'' matrix of Frobenius on $H^{n-1}$, and the comparison of conventions in Section~\ref{ss:dictionary} is a comparison of formulas.
\item We do not prove that the Frobenius structure on the Picard--Fuchs system is unique up to a scalar. So we do not claim that a Frobenius matrix $U(0)$ defined in another way, for instance by crystalline cohomology, is the matrix of Corollary~\ref{thm:B}. The argument of Proposition~\ref{prop:rigid}, applied with the frame $T^+$, shows that a horizontal map $H^+\to\phi^*H^+$ is determined by its value at $z=0$, an endomorphism $\alpha_0'$ of $\Rbar\otimes K$ with $\alpha_0'N_k=pN_k\alpha_0'$; we do not determine which $\alpha_0'$ come from Frobenius structures. Over $\cO[[z]]\otimes K$ uniqueness up to a scalar fails in general, and the constant term is not determined by horizontality and boundedness: see the example in the second question of Section~\ref{sec:open}. This example has $n=2$ and changes the term linear in $N$. We do not know whether the analogous modification by $T^+(\pt)$ is defined over $\cO[[z]]\otimes K$ for $n=4$; if it is, the coefficient of $\pt$ is not determined over this ring either. We also do not know whether uniqueness holds over the smaller rings of Section~\ref{sec:continuation}. So Theorem~\ref{thm:A} is a computation for Dwork's operator, and its relation with arithmetic is Theorem~\ref{thm:C}.
\item The prime $2$ is excluded.
\item Polytopes without \hyp{U} are excluded, in particular all cases in which $\PP_\Sigma$ has orbifold points.
\item Complete intersections, and families that do not come from a polytope, are not treated.
\item We prove no bounds for the denominators of $U^+$, for the power of $h$ that occurs modulo a given power of $p$, or for the degrees of numerators, and we do not prove that $U^+$ has integral entries or that one can take $g=1$ in general in Theorem~\ref{thm:Uplus}. The numerical method of \cite{CdOK,CdOvS} truncates the series for $U$ and needs such bounds. Our results prove the exact formula on which the method is based, for the factor $P^+_{\bar z}$, in the coordinates $z_k$ and in a frame that is a basis at the points in question; they do not justify the truncation. The number $r$ of these coordinates need not be $h^{2,1}$ of the smooth fibre when $n=4$: see Example (iv) of Section~\ref{ss:examples} and Example (iv) of Section~\ref{ss:zeta-examples}.
\item Let $\mathcal U$ be the open set of Section~\ref{sec:points} over which $H$ is defined and has rank $V$; for non-zero coordinates it is the locus where $f$ is non-degenerate. For $\bar z\in\mathcal U(\Fq)$ with some coordinates $0$ the polynomial $P^+_{\bar z}$ is defined and given by the same formula, but it need not be pure (it is not for $\bar z=0$), and we give it no geometric meaning. For points at which $f$ is degenerate, such as conifold points, nothing is proved.
\item The factors $P_1(\bar C_\Theta,qt)$ in Theorem~\ref{thm:C}(ii) are not obtained from $U^+$, and the action of Frobenius on $H^2$ and $H^4$ of $\hat X_{\bar z}$ is not computed.
\item For $n\ne2,4$ we do not express the characteristic polynomial of Frobenius on $H^{n-1}$ of a compactification of $Z$ in terms of $P^+_{\bar z}$. We only know that $P^+_{\bar z}=P^W_{\bar z}$ divides it, for every proper variety that contains $Z$ as a dense open subscheme (Theorems~\ref{thm:alln} and~\ref{thm:purity}(c)). For $n\ge5$ the closure of $Z$ in the toric variety of a maximal projective crepant subdivision need not be smooth.
\item $H^+$ is only the part generated by $\omega$, of rank $r^+=\rank\Rbar$. For $n=4$ we have $r^+<\dim H^3(\hat X_{\bar z})$ if and only if $\sum_\Theta l^*(\Theta)\,l^*(\Theta^*)>0$ (Theorem~\ref{thm:fourfold}(b)). By Batyrev's formula for $h^{1,1}$ \cite{Batyrev} this is the case in which $X$ has divisor classes that do not come from $\PP_\Sigma$.
\item The absence of terms linear in the $N_k$ holds for the coordinates $z_k=a^{\ell^{(k)}}$ up to signs (Remarks~\ref{rem:per-basis} and~\ref{rem:lift}).
\item That $\chi$ is an Euler number, and all comparisons with \cite{CdOK,CdOvS,BLP,BV4}, rest on statements that we quote.
\end{enumerate}

\subsection{Organisation}
Section~\ref{sec:conv} fixes conventions and lists the results that are quoted. Section~\ref{sec:ring} is about the rescaled ring and the module $H$ over a general base. Section~\ref{sec:dwork} contains the Banach spaces and Dwork's operator, Section~\ref{sec:constant} the constant term, and Section~\ref{sec:interior} the Frobenius method, the interior part and the proof of Theorem~\ref{thm:A}. Section~\ref{sec:threefolds} specialises to threefolds. Section~\ref{sec:points} contains the trace formulas at Teichm\"uller points, Section~\ref{sec:continuation} the continuation of the interior part, and Section~\ref{sec:zeta} the weights, the case of threefolds, the equality in all dimensions, the proof of Theorem~\ref{thm:C} and the list of external results. Section~\ref{sec:computed} describes numerical checks, and Section~\ref{sec:open} lists open questions.

\subsection{How this paper was produced}\label{ss:ai}
As stated on the first page, the statements, proofs and computations of this paper were produced with Claude, an AI system made by Anthropic, and checked by Claude. After that a report on the paper was obtained from GPT-6.3 Astra, an AI model of OpenAI, which was asked to look for errors in Sections~\ref{sec:dwork}, \ref{sec:constant}, \ref{sec:interior}, \ref{sec:points}, \ref{sec:continuation} and~\ref{sec:zeta}, in the octic example, in the abstract and in Section~\ref{ss:not-proved}. It found no error that breaks a theorem. It asked for corrections of single sentences, which were checked and applied by Claude, and it contains the independent computation for the octic family with $p=3$ that is described in Section~\ref{sec:computed}. No human expert has verified the paper. The results quoted from the literature are stated in Sections~\ref{sec:conv}, \ref{sec:threefolds}, \ref{sec:points}, \ref{sec:continuation} and~\ref{sec:zeta} in the form in which they are used. Where a reference works over $\C$ and another field is needed, this is said. Numerical computations are marked as such where they occur; they are evidence and are not used in proofs.

%% file: sec2-conventions.tex
\section{Conventions and quoted facts}\label{sec:conv}

\subsection{\texorpdfstring{$p$}{p}-adic conventions}\label{ss:padic}
Throughout $p$ is an odd prime and $\ord$ is the valuation on an algebraic closure of $\Qp$ with $\ord(p)=1$. We
fix a root $\pi$ of $\pi^{p-1}=-p$ and put
\[
  \cO:=\Zp[\pi],\qquad K:=\Qp(\pi),\qquad \ord(\pi)=\tfrac1{p-1}.
\]
For an $\cO$-algebra $B$ we write $B_K:=B\otimes_{\cO}K$, and $\ord(c):=\sup\{j/(p-1): c\in\pi^jB\}$ for $c\in B_K$.
Dwork's splitting function is
\[
  \theta(y):=\exp\bigl(\pi(y-y^p)\bigr)=\sum_{k\ge0}\lambda_ky^k .
\]

\begin{lemma}[Dwork]\label{lem:dwork-bound}
$\lambda_k\in\cO$ and $\ord(\lambda_k)\ge k\,\dfrac{p-1}{p^2}$ for all $k\ge0$.
\end{lemma}
\begin{proof}
This is due to Dwork \cite{Dwork60,Dwork62}; see also \cite[Ch.~I, \S3]{Koblitz}. Here is the argument.
Since $\pi^p/p=-\pi$ we have $\theta(y)=\exp(\pi y+(\pi y)^p/p)=E(\pi y)\prod_{i\ge2}\exp(-(\pi y)^{p^i}/p^i)$, where
$E(x)=\exp(\sum_{i\ge0}x^{p^i}/p^i)$ is the Artin--Hasse series, which has coefficients in $\Zp$. The coefficient of
$y^m$ in $E(\pi y)$ has $\ord\ge m/(p-1)$. The $i$-th factor has only terms of degree $np^i$, and since
$\ord(n!)\le(n-1)/(p-1)$ for $n\ge1$, the coefficient of $y^{np^i}$ has
\[
  \ord\ \ge\ n\Bigl(\frac{p^i-1}{p-1}-i\Bigr).
\]
Divided by the degree $np^i$ this is $(p-1)/p^2$ for $i=2$. It is at least that for $i\ge3$, because
$\bigl(\frac{p^{i+1}-1}{p-1}-(i+1)\bigr)-p\bigl(\frac{p^i-1}{p-1}-i\bigr)=(p-1)i\ge0$, so that the quotient by $p^i$ does
not decrease with $i$. Finally $1/(p-1)>(p-1)/p^2$. The $i$-th factor is $1$ plus terms of degree at least $p^i$, so each coefficient of $\theta$ is a finite sum of finite products of coefficients of the factors. If the coefficients of two power series satisfy a bound $\ord\ge ck$ in degree $k$, so do those of the product. So the bound holds for $\theta$. An element of $K$ with $\ord\ge0$ is in $\cO$, because $x^{p-1}+p$ is an Eisenstein polynomial.
\end{proof}

We put
\begin{equation}\label{eq:kappa}
  \kappa:=1-\frac1p-\frac1{p-1},\qquad\text{so }\kappa>0\text{ for every }p\ge3 .
\end{equation}
This is where $p=2$ is excluded.

\begin{quoted}[{\cite[Ch.~7, \S1]{Robert}, \cite[\S\S35--39]{Schikhof}}]\label{q:gamma}
Morita's function $\Gamma_p\colon\Zp\to\Zp^\times$ is the unique continuous function with $\Gamma_p(0)=1$,
$\Gamma_p(x+1)=-x\,\Gamma_p(x)$ for $x\in\Zp^\times$ and $\Gamma_p(x+1)=-\Gamma_p(x)$ for $x\in p\Zp$. For odd $p$ one has
$\Gamma_p(x)\Gamma_p(1-x)=(-1)^{b}$, where $b\in\{1,\dots,p\}$ and $b\equiv x$ modulo $p$.
\end{quoted}

For $x\in p\Zp$ this gives $\Gamma_p(x)\Gamma_p(-x)=1$. By Proposition~\ref{prop:G-gamma}(a)--(c) below, whose proof does not use the numbers $\zeta_p(k)$, there is a unique power series over $\Qp$ that converges on a disc containing $p\Zp$ and represents $\Gamma_p$ there. It has the constant term $1$, and $\Gamma_p(x)\Gamma_p(-x)=1$ holds for it as a power series, so its logarithm is an odd power series. We \emph{define} $\zeta_p(k)\in\Qp$ for odd $k\ge3$ by the identity of power series
\begin{equation}\label{eq:zetap}
  \log\Gamma_p(x)=\Gamma_p'(0)\,x-\sum_{k\ge3\ \mathrm{odd}}\frac{\zeta_p(k)}k\,x^k .
\end{equation}
One has $\zeta_p(k)=L_p(k,\omega^{1-k})$, a value of the Kubota--Leopoldt $p$-adic $L$-function, by \cite{Diamond}; this
identification is not used in the proofs.

\subsection{The polytope and its triangulation}\label{ss:polytope}
Let $n\ge2$ and let $\Delta\subset\R^n$ be a reflexive lattice polytope: a lattice polytope with $0$ in its interior whose
polar polytope is a lattice polytope. Put
\[
  \Delta\cap\Z^n=\{v_0=0,v_1,\dots,v_N\},\qquad \vh_i:=(1;v_i)\in\Z^{n+1},
\]
with coordinates $(m_0;m_1,\dots,m_n)$ on $\Z^{n+1}$, and write $\vh_{i,j}$ for the coordinates of $\vh_i$. Let $C$ be the cone
generated by $\vh_0,\dots,\vh_N$, that is, the cone over $1\times\Delta$, and
\[
  M:=C\cap\Z^{n+1},\qquad \deg(m):=m_0 .
\]
The Laurent polynomials with these exponents are
\begin{equation}\label{eq:f}
  f(x)=\sum_{i=0}^Na_i\,x^{v_i}.
\end{equation}

\begin{hypothesis}[\hyp{U}]\label{hyp:U}
$\cT$ is a triangulation of $\Delta$, that is, a finite set of $n$-dimensional simplices with vertices in $\Delta\cap\Z^n$ and union $\Delta$, any two of which meet in a common face, possibly empty, such that
\begin{enumerate}[label=\textup{(U\arabic*)}]
\item its set of vertices is $\Delta\cap\Z^n$, and every maximal simplex has $v_0=0$ as a vertex;
\item every maximal simplex is unimodular: if $s\subset\{0,\dots,N\}$ is the set of indices of its vertices, then
  $\{\vh_i:i\in s\}$ is a $\Z$-basis of $\Z^{n+1}$;
\item $\cT$ is regular: there is a vector $w\in\R^{N+1}$ such that the simplices of $\cT$ are the projections of the lower
  faces of $\conv\{(v_i,w_i)\}\subset\R^{n+1}$.
\end{enumerate}
\end{hypothesis}

By (U2) a maximal simplex contains no lattice points other than its vertices, so the first half of (U1) follows from (U2). That $\Delta$ is reflexive follows from the other conditions as well, see the remark after Lemma~\ref{lem:boundary}.

We assume \hyp{U} from now on, for a fixed $\cT$. A maximal simplex is identified with its set of indices $s$; so $|s|=n+1$ and
$0\in s$. We put $\sigma_s:=\cone(\vh_i:i\in s)$. A subset of $\{0,\dots,N\}$ is a \emph{face} if it is contained in some
maximal $s$. Let
\[
  V:=\text{number of maximal simplices}=n!\vol(\Delta);
\]
the equality holds because a unimodular simplex has volume $1/n!$.

In geometric terms the cones over the simplices of $\cT$ contained in $\partial\Delta$ form a complete unimodular fan $\Sigma$ in $\R^n$ with
rays through $v_1,\dots,v_N$. The toric variety $\PP_\Sigma$ is smooth and projective, and its anticanonical class is nef.
Hypothesis \hyp{U} says that the Gorenstein toric Fano variety whose fan consists of the cones over the faces of $\Delta$ has a projective
crepant toric resolution, namely $\PP_\Sigma$. We write $X\subset\PP_\Sigma$ for a smooth anticanonical hypersurface. The family
of hypersurfaces $f=0$ is Batyrev's mirror family of $X$ \cite{Batyrev}. Apart from quoted statements in Section~\ref{sec:threefolds} and from the proof of Lemma~\ref{lem:Rbar1}(c), which is used for Theorem~\ref{thm:fourfold}(b),
these geometric facts serve only as motivation.

\begin{remark}\label{rem:U-restrictive}
Hypothesis \hyp{U} holds for every reflexive polytope of dimension $2$ or $3$: lattice segments and lattice triangles without further lattice points are unimodular in the lattice of their affine span, and the facets lie in hyperplanes $\eta=1$ with integral $\eta$. So every simplex $\conv(0,F)$, where $F$ is a simplex of dimension $n-1$ in a facet without further lattice points, is unimodular. The existence part of the proof of Proposition~\ref{prop:mpcp} uses only that the polytope is reflexive, and applies to $\Delta$ in any dimension; it gives a regular triangulation in which every lattice point is a vertex and every maximal simplex contains $0$. In dimension $4$ it is a real restriction. It fails, for
example, for the mirror family of the sextic $X_6\subset\PP(1,1,1,1,2)$. There $\Delta$ is the convex hull of $u_1,\dots,u_5$ with $u_1+u_2+u_3+u_4+2u_5=0$, and the lattice is generated by $u_1,\dots,u_4$ and $\frac12(u_1+u_2+u_3+u_4)$. The simplex with the vertices $0,u_1,\dots,u_4$ has normalised volume $2$ and contains no other lattice point, so it occurs in every triangulation of the kind required, and it is not unimodular. The simplicial (orbifold) case would involve twisted sectors and values of $\Gamma_p$ at rational
arguments; it is not treated in this paper.
\end{remark}

\subsection{Relations and admissible bases}\label{ss:relations}
Let $\eps_0,\dots,\eps_N$ be the standard basis of $\Z^{N+1}$. For $I\subset\{0,\dots,N\}$ put $1_I:=\sum_{i\in I}\eps_i$, and
$|u|:=\sum u_i$ for $u\in\Z^{N+1}$. Let
\[
  \rho\colon\Z^{N+1}\to\Z^{n+1},\quad\rho(u)=\sum_iu_i\vh_i,\qquad\qquad \LL:=\ker\rho .
\]
This is the lattice of linear relations among the $\vh_i$. It has rank $r:=N-n\ge1$, and $|\ell|=0$ for $\ell\in\LL$. Every $m\in M$ has a unique
$\psi(m)\in\N^{N+1}$ with $\rho(\psi(m))=m$ whose support is a face (Lemma~\ref{lem:psi}). For $u\in\N^{N+1}$ put
\begin{equation}\label{eq:rel}
  \rel(u):=u-\psi(\rho(u))\in\LL .
\end{equation}

\begin{definition}\label{def:admissible}
A $\Z$-basis $\ell^{(1)},\dots,\ell^{(r)}$ of $\LL$ is \emph{admissible} if $\rel(u)\in\N\ell^{(1)}+\dots+\N\ell^{(r)}$ for all
$u\in\N^{N+1}$.
\end{definition}

Admissible bases exist, and whether a given basis is admissible can be read off from finitely many relations
(Theorem~\ref{thm:T1}). If the cone generated by the finitely many $\rel_{s,i}$ of \eqref{eq:rsi}, which is the Mori cone of $\PP_\Sigma$ \cite[Ch.~6]{CLS}, is generated by a $\Z$-basis of $\LL$, then this basis is admissible, because the $\rel_{s,i}$ are lattice points of the cone. We fix an
admissible basis and write
\begin{equation}\label{eq:nu}
  \rel(u)=\sum_{k=1}^r\nu_k(u)\,\ell^{(k)},\qquad\nu(u)\in\N^r,\qquad\qquad
  \ell_i:=(\ell^{(1)}_i,\dots,\ell^{(r)}_i)\in\Z^r .
\end{equation}
Thus $\sum_i\ell_i=0$ and $\sum_iv_{i,j}\ell_i=0$ for every $j$. The coordinates on the base of the family \eqref{eq:f} attached to the basis are
\begin{equation}\label{eq:z}
  z_k:=a^{\ell^{(k)}}=\prod_{i=0}^Na_i^{\ell^{(k)}_i},\qquad k=1,\dots,r.
\end{equation}
The point $z=0$ is the large complex structure limit attached to $\cT$. We write $z^d=\prod z_k^{d_k}$, and $x\cdot y=\sum_kx_ky_k$ for
vectors indexed by $k=1,\dots,r$.

\subsection{The ring \texorpdfstring{$\cR$}{R}}\label{ss:R}
Let $\Theta_j:=\sum_i\vh_{i,j}X_i$ for $j=0,\dots,n$, and
\begin{equation}\label{eq:R}
  \cR:=\Z[X_0,\dots,X_N]\Big/\Bigl(\textstyle\prod_{i\in I}X_i\ (I\text{ a minimal non-face}),\ \Theta_0,\dots,\Theta_n\Bigr),
\end{equation}
graded by $\deg X_i=1$. A \emph{minimal non-face} is a subset of $\{0,\dots,N\}$ that is not a face and all of whose proper subsets are faces. Let $n_i\in R_1$ be the class of $X_i$. Choose $c_k\in\Z^{N+1}$ $(k=1,\dots,r)$ with $c_k\cdot\ell^{(k')}=\delta_{kk'}$ and put
$N_k:=\sum_ic_{k,i}n_i$. Then (Lemma~\ref{lem:R1})
\begin{equation}\label{eq:niNk}
  n_i=\ell_i\cdot N=\sum_{k=1}^r\ell^{(k)}_iN_k,\qquad \sum_{i=0}^Nn_i=0 ,
\end{equation}
the $N_k$ do not depend on the choice of $c_k$, and they generate $R$. By Theorem~\ref{thm:T2a} below $R$ is a free $\Z$-module of rank $V$ and $R_d=0$ for
$d>n$. In geometric terms $R=H^{2*}(\PP_\Sigma,\Z)$, the class $n_i$ is that of the toric divisor $D_i$ for $i\ge1$, and
\[
  n_0=-\sum_{i\ge1}n_i=-[X]
\]
is the canonical class (Danilov, Jurkiewicz; see \cite{Danilov,Fulton}). The classes $n_1,\dots,n_N$ are those used by Bai, Pomerleano and Seidel for a Fano toric
variety. The class $n_0$ comes from the interior point of $\Delta$, and it makes the sum of all classes vanish. The ring
\[
  \Rbar:=R/\Ann_R(n_0)
\]
is isomorphic to the ideal $n_0R$ as a graded $R$-module, up to a shift of degree, by $x\mapsto n_0x$. In geometric terms let $\iota\colon X\to\PP_\Sigma$ be the inclusion. As $\iota_*\iota^*y=-n_0y$, the kernel of $\iota^*$ is contained in $\Ann(n_0)$, so $\Rbar$ is a quotient of the image of $H^{2*}(\PP_\Sigma,\Z)$ in $H^{2*}(X,\Z)$. We put
$r^+:=\rank_\Z(n_0R)=\rank_\Z\Rbar$.

\subsection{Algebraic conventions and quoted results}\label{ss:quoted}
Rings are commutative with $1$. A sequence $x_1,\dots,x_q$ of commuting endomorphisms of a module $P$ is \emph{regular} if $x_i$ is injective on
$P/(x_1P+\dots+x_{i-1}P)$ for every $i$ (no condition on the last quotient). The Koszul complex $\Kos_\bullet(x;P)$ has
$\Kos_a=P\otimes\bigwedge^a\Z^q$ with
\[
  \partial(\xi\,\eps_{j_1}\wedge\dots\wedge\eps_{j_a})=\sum_b(-1)^{b-1}x_{j_b}\xi\,\eps_{j_1}\wedge\dots\widehat{\eps_{j_b}}\dots\wedge\eps_{j_a},
\]
so that $H_0=P/\sum_jx_jP$. We use the following results without proof.

\begin{quoted}[Reisner \cite{Reisner}, Munkres \cite{Munkres}; see also \cite{StanleyCCA,BrunsHerzog}]\label{q:CM}
Let $\Gamma$ be a finite simplicial complex whose geometric realisation is homeomorphic to a ball or a sphere. Then the Stanley--Reisner ring
$k[\Gamma]$ is Cohen--Macaulay for every field $k$.
\end{quoted}

\begin{quoted}[see {\cite{StanleyCCA,BrunsHerzog}}]\label{q:hsop}
Let $A$ be a finitely generated $\N$-graded algebra over a field $A_0=k$. If $A$ is Cohen--Macaulay, every homogeneous system of parameters of $A$ is an
$A$-regular sequence.
\end{quoted}

\begin{quoted}[see {\cite{Eisenbud}}]\label{q:fitting}
Let $P$ be a finitely presented module over a ring $A$, with Fitting ideals $\Fitt_i(P)$. Their formation commutes with base change; and $P$ is projective of constant rank $q$ if and only if
$\Fitt_{q-1}(P)=0$ and $\Fitt_q(P)=A$.
\end{quoted}

We also use without comment that a bounded exact complex of projective modules splits, that a surjection between finitely generated projective modules of the same constant rank is an isomorphism, and that a finitely generated abelian group whose localisations are all free of the same rank is free. ``Rank'' of a projective module always means constant rank. Apart from these we use the basic properties of $\Gamma_p$ in Quoted result~\ref{q:gamma}, Krull's intersection theorem, Nakayama's lemma, and the fact that
$\cO[[z_1,\dots,z_r]]$ is a noetherian complete local ring. In particular $\cO[[z]]$ is flat over $\cO$, and it is $\pi$-adically separated and complete.

%% file: sec3-ring.tex
\section{The rescaled ring}\label{sec:ring}

This section concerns the exponential module of $x_0f$, where $x_0$ is the extra variable of the cone over $\Delta$, rescaled along the triangulation so
that it is defined at $z=0$. The construction is that of Bai, Pomerleano and Seidel \cite[\S\S5, 6]{BPS} for the potential of a Fano toric variety: there, too, the monomials are
rescaled by a piecewise linear function on the fan, the fibre at the limit point is the face ring of the fan, and a Koszul quotient of the limit is
the cohomology ring of the toric variety. The ring at $z=0$ was used by Stienstra \cite{Stienstra97} as coefficient ring for hypergeometric series. Here the fan is replaced by the cone over
$\Delta$, and we work integrally. The ring $S_B$ and the module $\Hn_B$ below are defined over an arbitrary ring $B$. The prime $p$ enters only where $\cO$ and $\pi$ occur, that is in Theorem~\ref{thm:T3}(f), Corollary~\ref{cor:B0}, Lemma~\ref{lem:conn}(d) and Theorem~\ref{thm:T4}(b)--(d).

\subsection{Combinatorics of relations}

\begin{lemma}\label{lem:rho}
$\rho$ is surjective, $\LL$ is a direct summand of $\Z^{N+1}$ of rank $r=N-n\ge1$, and $\Z^{N+1}=\LL\oplus\Z^s$ for every maximal $s$. The vectors
$c\in\Z^{N+1}$ with $c\cdot\ell=0$ for all $\ell\in\LL$ are exactly the integral combinations of the rows
$(\vh_{0,j},\dots,\vh_{N,j})$, $j=0,\dots,n$, of $\rho$, and every homomorphism $\LL\to\Z$ is the restriction of some $c\in\Z^{N+1}$.
\end{lemma}
\begin{proof}
By (U2), $\rho$ maps $\Z^s$ isomorphically onto $\Z^{n+1}$. Hence $\rho$ is onto and $\Z^{N+1}=\LL\oplus\Z^s$. The exact sequence
$0\to\LL\to\Z^{N+1}\to\Z^{n+1}\to0$ splits, so its dual is exact, which gives the last two statements. A polytope with $0$ in its interior has at least $n+1$
vertices, all non-zero, so $N\ge n+1$.
\end{proof}

\begin{lemma}\label{lem:psi}
The cones over the faces form a fan with support $C$. Every $m\in M$ has a unique $\psi(m)\in\N^{N+1}$ with $\rho(\psi(m))=m$ and support a face. Moreover
$\deg(m)=|\psi(m)|$, $\psi(pm)=p\,\psi(m)$, $\psi(\vh_i)=\eps_i$, $M=\rho(\N^{N+1})$, and $\{m\in M:\deg(m)=d\}$ is finite for every $d$. For
$m,m'\in M$ one has $\psi(m)+\psi(m')=\psi(m+m')$ if and only if $m$ and $m'$ lie in a common cone $\sigma_s$.
\end{lemma}
\begin{proof}
We have $C=\R_{\ge0}(1\times\Delta)$, and $\Delta$ is the union of the $\conv(v_i:i\in s)$, so $C=\bigcup_s\sigma_s$. Two maximal simplices meet in the simplex
spanned by their common vertices, and hence $\sigma_s\cap\sigma_t=\cone(\vh_i:i\in s\cap t)$. For faces $F\subset s$, $F'\subset t$ a point of the intersection of their cones lies in this cone, and its coordinates vanish outside $F$ and outside $F'$. So the intersection is the cone over $F\cap F'$, and the cones over the faces form a fan.

\emph{Existence.} If $m\in\sigma_s$ then $m=\sum_{j\in s}c_j\vh_j$ with $c_j\ge0$, and $c_j\in\Z$ by (U2). \emph{Uniqueness.} Let $u,u'\in\N^{N+1}$ have supports in
maximal $s$ and $t$, with $\rho(u)=\rho(u')=m$. If $m=0$, then $|u|=m_0=0$ and $u=0=u'$. Let $m\ne0$. The point $(m_1,\dots,m_n)/m_0$ lies in $\conv(v_i:i\in s\cap t)$. Its barycentric coordinates with respect to $s$ and
with respect to $t$ are those with respect to $s\cap t$, and $u$, $u'$ are $m_0$ times these.

The next statements follow from uniqueness and $\vh_{i,0}=1$ (note that $\{i\}$ is a face by (U1)). If $m,m'\in\sigma_s$, then $\psi(m)+\psi(m')$ has support in $s$, so it is
$\psi(m+m')$ by uniqueness. Conversely, if $\psi(m)+\psi(m')=\psi(m+m')$ has support in $s$, then so have $\psi(m)$ and $\psi(m')$, that is, $m,m'\in\sigma_s$.
\end{proof}

Let $s$ be a maximal simplex and $i\notin s$. By (U2) there are unique integers $c_j$ with $\vh_i=\sum_{j\in s}c_j\vh_j$. Put
\begin{equation}\label{eq:rsi}
  \rel_{s,i}:=\eps_i-\sum_{j\in s}c_j\eps_j\in\LL .
\end{equation}
This is the unique element of $\LL$ with support in $s\cup\{i\}$ and $i$-th coordinate $1$. For $w\in\R^{N+1}$ let $h_w\colon\LL\to\R$ be $h_w(\ell)=\sum_iw_i\ell_i$, where here $\ell_i$ is the $i$-th coordinate of
$\ell$.

\begin{lemma}\label{lem:U3}
Condition \textup{(U3)} implies: there is $w\in\R^{N+1}$ with $h_w(\rel_{s,i})>0$ for all maximal $s$ and all $i\notin s$.
\end{lemma}
\begin{proof}
Take $w$ as in (U3) and a maximal $s$, and let $\phi_s$ be the linear form on $\R^{n+1}$ with $\phi_s(\vh_j)=w_j$ for $j\in s$. Then $w_i-\phi_s(\vh_i)=h_w(\rel_{s,i})$.
The lifted simplex over $s$ is a lower face, so all points $(v_i,w_i)$ lie on or above the graph of $\phi_s(1;\cdot)$, and those on it lie in the lifted simplex. For $i\notin s$ the
point $v_i$ is a vertex of $\cT$ and not a vertex of the simplex $s$, so it does not lie in $\conv(v_j:j\in s)$. Hence $w_i-\phi_s(\vh_i)>0$.
\end{proof}

Only this consequence of (U3) is used. Let
\[
  \cK:=\{h\in\Hom(\LL,\R):h(\rel_{s,i})>0\text{ for all maximal }s\text{ and all }i\notin s\}.
\]
It is an open convex cone, defined by finitely many rational inequalities and not empty.

\begin{lemma}\label{lem:rel}
Let $u\in\N^{N+1}$ and let $s$ be a maximal simplex with $\rho(u)\in\sigma_s$. Then $\rel(u)=\sum_{i\notin s}u_i\,\rel_{s,i}$. Conversely every $\rel_{s,i}$ is of the
form $\rel(u)$. Hence the submonoid of $\LL$ generated by all $\rel(u)$ is generated by the finitely many $\rel_{s,i}$.
\end{lemma}
\begin{proof}
The vector $u-\sum_{i\notin s}u_i\rel_{s,i}$ has support in $s$ and image $\rho(u)\in\sigma_s$, so it is $\psi(\rho(u))$. For the converse take $u=\eps_i+t\,1_s$ with
$t\ge\max_j|c_j|$: then $\rho(u)=\sum_{j\in s}(t+c_j)\vh_j\in\sigma_s$ and $\rel(u)=\rel_{s,i}$.
\end{proof}

\begin{lemma}\label{lem:boundary}
Let $s$ be a maximal simplex, $s':=s\smallsetminus\{0\}$, and let $\eta_s$ be the linear form on $\R^n$ with $\eta_s(v_j)=1$ for $j\in s'$. Then $\eta_s$ is integral,
$\eta_s\le1$ on $\Delta$, the simplex $\conv(v_j:j\in s')$ lies in $\partial\Delta$, and for $i\notin s$ the $0$-th coordinate of $\rel_{s,i}$ is
$(\rel_{s,i})_0=\eta_s(v_i)-1\le0$.
\end{lemma}
\begin{proof}
Since $\vh_0=(1;0)$, (U2) shows that $(v_j)_{j\in s'}$ is a $\Z$-basis of $\Z^n$; so $\eta_s$ is integral. Let $y$ be a point in the relative interior of $\conv(v_j:j\in s')$, say
$y=\sum_{s'}y_jv_j$ with $y_j>0$ and $\sum y_j=1$.

\emph{$y\in\partial\Delta$.} Otherwise $(1+\epsilon)y\in\Delta$ for some $\epsilon>0$, so $(1+\epsilon)y\in\conv(v_i:i\in t)$ for a maximal $t$. As $0\in\conv(v_i:i\in t)$, also
$y$ lies in this simplex, hence in $\conv(v_i:i\in s\cap t)$. The barycentric coordinates of $y$ with respect to $s$ are positive exactly on $s'$, so $s'\subset t$ and $t=s$. But the points of
$\conv(v_i:i\in s)$ are the $\sum_{s'}b_jv_j$ with $b_j\ge0$ and $\sum b_j\le1$, and $\sum(1+\epsilon)y_j>1$. This is a contradiction.

\emph{Supporting hyperplane.} Take a non-zero linear form $\eta$ with $\eta\le\eta(y)$ on $\Delta$. Since $0$ is an interior point, $\eta(y)>0$, and we normalise $\eta(y)=1$. Then $\eta\le1$ on
$\conv(v_j:j\in s')$ with equality at a relative interior point, so $\eta=1$ on this simplex, and $\eta=\eta_s$.

\emph{Formula.} From $\vh_i=\sum_{j\in s}c_j\vh_j$ we get $v_i=\sum_{s'}c_jv_j$ and $1=c_0+\sum_{s'}c_j$. Hence $(\rel_{s,i})_0=-c_0=\eta_s(v_i)-1$.
\end{proof}

\begin{remark}
Lemma~\ref{lem:boundary} uses only that $\Delta$ is a lattice polytope with $0$ in its interior. Under this assumption and with
$\{v_0,\dots,v_N\}=\Delta\cap\Z^n$, conditions (U1) and (U2) imply that $\Delta$ is reflexive. Indeed a non-zero point of $\conv(v_i:i\in s)$ with positive barycentric coordinate at
$v_0$ lies strictly between $0$ and a point of $\Delta$, so it is an interior point; hence $\partial\Delta$ is the union of the simplices $\conv(v_j:j\in s')$. A facet of $\Delta$ is covered by
finitely many of them, so one of them spans its hyperplane, which is $\{\eta_s=1\}$ with $\eta_s$ integral.
\end{remark}

\begin{lemma}\label{lem:open-cone}
Every non-empty open cone in $\R^r$ contains a $\Z$-basis of $\Z^r$.
\end{lemma}
\begin{proof}
The cone contains a rational point, hence a primitive $b_1\in\Z^r$. Extend it to a $\Z$-basis $b_1,\dots,b_r$. For $t\in\N$ the vectors $b_1,b_2+tb_1,\dots,b_r+tb_1$ are a $\Z$-basis, and
$t^{-1}(b_j+tb_1)\to b_1$ as $t\to\infty$. So they all lie in the cone when $t$ is large.
\end{proof}

\begin{theorem}\label{thm:T1}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $h\in\cK$ and every $u\in\N^{N+1}$ we have $h(\rel(u))\ge0$, with equality if and only if $\supp u$ is a face, if and only if $\rel(u)=0$.
\item $\LL$ has an admissible basis.
\item A $\Z$-basis of $\LL$ is admissible if and only if every $\rel_{s,i}$ lies in its $\N$-span. For an admissible basis, $\nu(u)=0$ if and only if $\supp u$ is a face.
\item $\rel(u)_0\le0$, that is $\ell_0\cdot\nu(u)\le0$, for every $u\in\N^{N+1}$. More precisely, for $m\in M$ the number $m_0-\psi(m)_0$ is the gauge of $\Delta$ at $(m_1,\dots,m_n)$, the
least $c\ge0$ with $(m_1,\dots,m_n)\in c\Delta$.
\item There is $w^0\in\Z^{N+1}$ with $h_{w^0}\in\cK$. Then $h_{w^0}(\rel(u))\in\N$ for all $u\in\N^{N+1}$, and it is $0$ if and only if $\supp u$ is a face.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Choose $s$ with $\rho(u)\in\sigma_s$. By Lemma~\ref{lem:rel}, $h(\rel(u))=\sum_{i\notin s}u_ih(\rel_{s,i})\ge0$, with equality if and only if $u_i=0$ for all $i\notin s$. In that case $\supp u\subset s$
is a face and $\rel(u)=0$. If $\supp u$ is a face, then $u=\psi(\rho(u))$ by uniqueness.

(b) By Lemma~\ref{lem:open-cone}, $\cK$ contains a $\Z$-basis $h_1,\dots,h_r$ of $\Hom(\LL,\Z)$. Let $\ell^{(1)},\dots,\ell^{(r)}$ be the dual basis of $\LL$. Then
$\rel(u)=\sum_kh_k(\rel(u))\,\ell^{(k)}$ with $h_k(\rel(u))\in\Z$, and these numbers are $\ge0$ by (a).

(c) The first statement is Lemma~\ref{lem:rel}. Next, $\nu(u)=0$ if and only if $\rel(u)=0$, and we use (a).

(d) By Lemmas~\ref{lem:rel} and~\ref{lem:boundary}, $\rel(u)_0=\sum_{i\notin s}u_i(\eta_s(v_i)-1)\le0$. For $m\in\sigma_s$ we have
$m_0-\psi(m)_0=\sum_{j\in s'}\psi(m)_j=\eta_s(m_1,\dots,m_n)=:c$. If $c>0$, then $(m_1,\dots,m_n)/c$ lies in $\conv(v_j:j\in s')\subset\partial\Delta$, so the gauge is $c$; and if $c=0$ then
$(m_1,\dots,m_n)=0$.

(e) The open cone $\cK$ contains an integral form, which is the restriction of some $w^0\in\Z^{N+1}$ by Lemma~\ref{lem:rho}. Use (a).
\end{proof}

Condition (U3) is needed only for the existence of an admissible basis, and given (U1) and (U2) it is equivalent to it. Indeed, let $h_1,\dots,h_r$ be the basis dual to an admissible basis and $h:=h_1+\dots+h_r$. Then $h(\rel(u))=|\nu(u)|$ is $0$ only if $\supp u$ is a face, so $h\in\cK$, and a form in $\cK$ defines a strictly convex piecewise linear function on $\cT$.

\begin{remark}\label{rem:skew}
The numbers $\ell^{(k)}_0$ of an admissible basis need not be $\le0$; only the combinations $\ell_0\cdot\nu(u)$ are. For the octic of Section~\ref{sec:threefolds}, with
$\ell^{(1)}=(-4;0,0,1,1,1,1)$ and $\ell^{(2)}=(0;1,1,0,0,0,-2)$, the basis $\ell^{(1)},\,\ell^{(2)}-\ell^{(1)}$ is admissible as well, and $(\ell^{(2)}-\ell^{(1)})_0=4$.
\end{remark}

\begin{lemma}\label{lem:cocycle}
$\nu(u+u')=\nu(u)+\nu(\psi(\rho(u))+u')$ for $u,u'\in\N^{N+1}$.
\end{lemma}
\begin{proof}
$u+u'-\psi(\rho(u+u'))=\bigl[u-\psi(\rho(u))\bigr]+\bigl[\psi(\rho(u))+u'-\psi(\rho(u)+\rho(u'))\bigr]$, and the $\ell^{(k)}$ are linearly independent.
\end{proof}

\subsection{The ring \texorpdfstring{$S_B$}{S\_B}}

\begin{definition}\label{def:SB}
Let $B$ be a ring with elements $z_1,\dots,z_r$. $S_B$ is the free $B$-module on symbols $e_m$ $(m\in M)$ with the multiplication
\[
  e_m\,e_{m'}=z^{\nu(\psi(m)+\psi(m'))}\,e_{m+m'},
\]
graded by $\deg e_m=\deg m$. Here $z^0:=1$, also if some $z_k$ is $0$. The unit is the element $e_m$ with $m=(0;0,\dots,0)$, and it is written $1$. We write $e_i:=e_{\vh_i}$ for $i=0,\dots,N$, and $e^u:=\prod_ie_i^{u_i}$ for $u\in\N^{N+1}$. If the elements $z$ have to be shown we write $S_{(B,z)}$.
\end{definition}

So $e_0=e_{\vh_0}$ always has degree $1$ and is not the unit element.

\begin{theorem}\label{thm:SB}
Let $B$ be any ring with elements $z_1,\dots,z_r$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\nu(\psi(m)+\psi(m'))=0$ if and only if $m$, $m'$ lie in a common cone $\sigma_s$.
\item $S_B$ is a commutative associative graded $B$-algebra with unit $1$, and its graded pieces are free $B$-modules of finite rank.
\item $e^u=z^{\nu(u)}e_{\rho(u)}$ for all $u\in\N^{N+1}$; in particular $e^{\psi(m)}=e_m$.
\item Let $B[e_0,\dots,e_N]$ be the polynomial ring in variables that we also denote by $e_i$. The map $B[e_0,\dots,e_N]\to S_B$ is surjective. Its kernel is generated by the binomials
\[
  b_I:=e^{1_I}-z^{\nu(1_I)}\,e^{\psi(\rho(1_I))},\qquad I\text{ a minimal non-face},
\]
and the monomials $e^u$ with $\supp u$ a face are a $B$-basis of the quotient.
\item If $z=0$, then $S_B$ is the Stanley--Reisner ring $B[\cT]$, the quotient of $B[e_0,\dots,e_N]$ by the monomials $e^{1_I}$ for the minimal non-faces $I$.
\item If $a_0,\dots,a_N\in B^\times$ and $z_k=a^{\ell^{(k)}}$, then $e_m\mapsto a^{\psi(m)}x^m$ is an isomorphism of $S_B$ with the monoid algebra $B[x^M]$. Here
$x^m=x_0^{m_0}x_1^{m_1}\cdots x_n^{m_n}$, and $\sum_ie_i$ is mapped to $x_0f(x)$. Such $a_i$ exist if and only if all $z_k$ are units; one can take $a_i=\prod_kz_k^{c_{k,i}}$ with the $c_k$ of Section~\ref{ss:R}.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) By Theorem~\ref{thm:T1}(c) the exponent vanishes if and only if the support of $\psi(m)+\psi(m')$ is a face, that is, contained in some $s$; equivalently $m,m'\in\sigma_s$.

(b) By Lemma~\ref{lem:cocycle} with $u=\psi(m)+\psi(m')$ and $u'=\psi(m'')$,
\[
  \nu(\psi(m)+\psi(m'))+\nu(\psi(m+m')+\psi(m''))=\nu(\psi(m)+\psi(m')+\psi(m'')),
\]
which is symmetric in $m,m',m''$. This is associativity. The rest is clear from Lemma~\ref{lem:psi}.

(c) By induction on $|u|$ and Lemma~\ref{lem:cocycle},
$e^{u+\eps_i}=z^{\nu(u)}e_{\rho(u)}e_{\vh_i}=z^{\nu(u)+\nu(\psi(\rho(u))+\eps_i)}e_{\rho(u+\eps_i)}=z^{\nu(u+\eps_i)}e_{\rho(u+\eps_i)}$.

(d) The map is onto and kills $b_I$ by (c). Let $J$ be the ideal generated by the $b_I$. If $\supp u$ is not a face, it contains a minimal non-face $I$, and
\[
  e^u\equiv z^{\nu(1_I)}\,e^{u_1}\pmod J,\qquad u_1:=u-\rel(1_I)\in\N^{N+1},\quad\rho(u_1)=\rho(u).
\]
Let $w^0$ be as in Theorem~\ref{thm:T1}(e). Then $w^0\cdot u_1=w^0\cdot u-h_{w^0}(\rel(1_I))<w^0\cdot u$. On the vectors $u'\in\N^{N+1}$ with $\rho(u')=\rho(u)$ the integer
$w^0\cdot u'=w^0\cdot\psi(\rho(u))+h_{w^0}(\rel(u'))$ is bounded below. So the rewriting stops, and it can stop only at $\psi(\rho(u))$. Hence the monomials with face support span
$B[e]/J$. They are mapped bijectively to the basis $(e_m)$ of $S_B$, so $B[e]/J\to S_B$ is an isomorphism.

(e) For a non-face $I$ we have $\nu(1_I)\ne0$, so $z^{\nu(1_I)}=0$.

(f) $a^{\psi(m)}a^{\psi(m')}=a^{\psi(m+m')}a^{\sum_k\nu_k\ell^{(k)}}=z^{\nu}a^{\psi(m+m')}$ with $\nu=\nu(\psi(m)+\psi(m'))$. The map is bijective because the $a^{\psi(m)}$ are units, and it sends $e_i$ to $a_ix^{\vh_i}$.
\end{proof}

\subsection{Operators}\label{ss:operators}
On $S_B$ let $\delta_j$ $(j=0,\dots,n)$ be the $B$-linear map $\delta_j(e_m)=m_je_m$. It is a derivation, since $e_me_{m'}\in B\,e_{m+m'}$. Put
\[
  W:=\sum_{i=0}^Ne_i,\qquad W_j:=\delta_j(W)=\sum_{i=0}^N\vh_{i,j}e_i\quad(j=0,\dots,n),\qquad W_0=W .
\]
For $\varpi\in B$ let $D_j^\varpi:=\delta_j+\varpi W_j$. These operators commute, because $[D^\varpi_i,D^\varpi_j]=\varpi(\delta_i\delta_jW-\delta_j\delta_iW)=0$. Two cases are used:
\[
  D_j^\natural:=\delta_j+W_j\ \text{ on }S_B,\qquad\qquad D_j:=\delta_j+\pi W_j\ \text{ on }S_{B_K}\text{ for an }\cO\text{-algebra }B .
\]
Under the isomorphism of Theorem~\ref{thm:SB}(f), $D_j=e^{-\pi x_0f}\circ x_j\partial_{x_j}\circ e^{\pi x_0f}$.

\begin{definition}\label{def:H}
$\Hn_B:=S_B/\sum_{j=0}^nD_j^\natural S_B$. For an $\cO$-algebra $B$ we put
\[
  H_B:=S_{B_K}\Big/\sum_{j=0}^nD_jS_{B_K},
\]
a $B_K$-module, and we let $\Hc_B\subset H_B$ be the $B$-submodule generated by the classes
$\pi^{\deg m}[e_m]$, $m\in M$. We write $H_{(B,z)}$ when the elements $z$ have to be shown.
\end{definition}

\subsection{The ring at \texorpdfstring{$z=0$}{z=0}}

\begin{lemma}\label{lem:R1}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The forms $\Theta_0,\dots,\Theta_n$ are part of a $\Z$-basis of the linear forms in $X_0,\dots,X_N$; together with $\sum_ic_{k,i}X_i$ $(k=1,\dots,r)$ they form a $\Z$-basis, and
$X_i\equiv\sum_k\ell^{(k)}_i\sum_{i'}c_{k,i'}X_{i'}$ modulo $(\Theta_0,\dots,\Theta_n)$.
\item $R_1=\Hom(\LL,\Z)$, with $n_i$ the $i$-th coordinate function on $\LL$ and $N_1,\dots,N_r$ the basis dual to $\ell^{(1)},\dots,\ell^{(r)}$. The formulas \eqref{eq:niNk} hold, the $N_k$ do not depend on the choice of the $c_k$, and
\[
  R=\Z[N_1,\dots,N_r]\big/\bigl(\textstyle\prod_{i\in I}(\ell_i\cdot N):I\text{ a minimal non-face}\bigr).
\]
\item For every ring $B$ with elements $z_1,\dots,z_r$,
\[
  S_B/(W_0,\dots,W_n)\cong B[N_1,\dots,N_r]\Big/\Bigl(\textstyle\prod_{i\in I}(\ell_i\cdot N)-z^{\nu(1_I)}\prod_i(\ell_i\cdot N)^{\psi(\rho(1_I))_i}\Bigr)_{I},\qquad e_i\mapsto\ell_i\cdot N,
\]
where $I$ runs over the minimal non-faces.
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:rho} the rows of $\rho$ span a direct summand of $(\Z^{N+1})^*$ with quotient $\Hom(\LL,\Z)$, and the $c_k$ are mapped to the basis dual to $(\ell^{(k)})$. This is (a), since the $i$-th coordinate function restricts to
$\sum_k\ell^{(k)}_i(\text{dual basis})_k$ on $\LL$. Two choices of $c_k$ differ by a combination of rows. Minimal non-faces have at least two elements, so the ideal of the Stanley--Reisner ring contains no linear form; hence $R_1=\Hom(\LL,\Z)$. The
sum $\sum_in_i$ is the class of $\Theta_0$. Now (b) and (c) follow from $\Z[X]=\Z[N][\Theta]$ and Theorem~\ref{thm:SB}(d).
\end{proof}

\begin{lemma}\label{lem:koszul}
Let $P$ be a module and $x_1,\dots,x_q$ commuting endomorphisms of $P$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $x$ is $P$-regular, then $H_a(\Kos(x;P))=0$ for $a\ge1$.
\item Suppose $P=\bigoplus_{d\ge0}P_d$ and $x_j(P_d)\subset P_{d+1}$. If $H_1(\Kos(x;P))=0$, then $x$ is $P$-regular.
\end{enumerate}
\end{lemma}
\begin{proof}
With $x'=(x_1,\dots,x_{q-1})$ there is an exact sequence
\[
  H_a(x')\xrightarrow{\pm x_q}H_a(x')\to H_a(x)\to H_{a-1}(x')\xrightarrow{\pm x_q}H_{a-1}(x').
\]
(i) Induct on $q$, using that $x_q$ is injective on $H_0(x')=P/\sum_{j<q}x_jP$.
(ii) Grade $\Kos_a$ by $\deg(\xi\,\eps_J)=\deg\xi+|J|$. Then $\partial$ is homogeneous and the homology is graded in degrees $\ge0$. As $H_1(x)=0$, the map $x_q$ is surjective on $H_1(x')$; it raises degrees by $1$, so the lowest non-zero graded piece of
$H_1(x')$ could not be hit. Hence $H_1(x')=0$, and $x'$ is regular by induction (for $q=1$, $H_1=\ker x_1$). The sequence $0=H_1(x)\to H_0(x')\to H_0(x')$ shows that $x_q$ is injective on $H_0(x')$.
\end{proof}

\begin{lemma}\label{lem:lift}
Let $B$ be a ring, $\fa\subset\Jac(B)$ an ideal, and $C\colon0\to C_q\to\dots\to C_0\to0$ a complex of finitely generated projective $B$-modules. Suppose that $H_a(C/\fa C)=0$ for $a\ge1$ and that $\xi_1,\dots,\xi_V\in C_0$ are mapped to a
$B/\fa$-basis of $H_0(C/\fa C)$. Then $H_a(C)=0$ for $a\ge1$, and $H_0(C)$ is free with basis $[\xi_1],\dots,[\xi_V]$.
\end{lemma}
\begin{proof}
\emph{Step 1.} Let $P\colon0\to P_q\to\dots\to P_0\to0$ be a complex of finitely generated projective modules with $P/\fa P$ exact. Then $P$ is exact. Indeed $P_1\to P_0$ is onto modulo $\fa$, hence onto by Nakayama's lemma. It splits, so $Z_1:=\ker(P_1\to P_0)$ is finitely generated
projective and $Z_1/\fa Z_1=\ker(P_1/\fa\to P_0/\fa)$. Replace $P$ by $0\to P_q\to\dots\to P_2\to Z_1\to0$ and induct; at the end $P_q/\fa P_q=0$ gives $P_q=0$.

\emph{Step 2.} Let $E=B^V$, let $g\colon E\to C_0$ send the $a$-th basis vector to $\xi_a$, and let $\tilde C$ be the complex $C$ with $C_1$ replaced by $C_1\oplus E$ and with $(\partial_1,g)\colon C_1\oplus E\to C_0$. Modulo $\fa$ it is exact: at $C_0$ because the $\xi_a$ generate $H_0$; at $C_1\oplus E$ because
$\partial_1c+g(e)\equiv0$ forces $e\equiv0$ (basis) and then $c\in\im\partial_2$ (as $H_1=0$); elsewhere as for $C$. By Step~1 $\tilde C$ is exact. Hence $H_a(C)=0$ for $a\ge1$, the map $E\to H_0(C)$ is onto, and $g(e)\in\im\partial_1$ implies $e=0$.
\end{proof}

\begin{theorem}\label{thm:T2a}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every field $k$ the sequence $\Theta_0,\dots,\Theta_n$ is regular on the Stanley--Reisner ring $k[\cT]$, and $k[\cT]/(\Theta)=R\otimes k$ has Hilbert series
\[
  h(t)=\sum_{F\text{ face}}t^{|F|}(1-t)^{n+1-|F|}=\sum_{d=0}^nh_dt^d,\qquad h(1)=V .
\]
\item $R$ is a free $\Z$-module of rank $V$, $R_d$ has rank $h_d$, and $R_d=0$ for $d>n$.
\item For every ring $B'$ the complex $\Kos(\Theta;B'[\cT])$ is acyclic in positive degrees, $\Theta$ is $B'[\cT]$-regular, and $B'[\cT]/(\Theta)=R\otimes B'$ is free of rank $V$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) The simplicial complex of faces has geometric realisation $\Delta$, an $n$-ball. By Quoted result~\ref{q:CM}, $k[\cT]$ is Cohen--Macaulay of dimension $n+1$.

For a maximal $s$ let $\operatorname{res}_s\colon k[\cT]\to k[X_j:j\in s]$ kill the $X_i$ with $i\notin s$. By (U2) the forms $\operatorname{res}_s(\Theta_0),\dots,\operatorname{res}_s(\Theta_n)$ are a basis of the linear forms, so $k[X_j:j\in s]$ is a cyclic module over the polynomial ring $k[\Theta_0,\dots,\Theta_n]$. The map
$(\operatorname{res}_s)_s\colon k[\cT]\to\bigoplus_sk[X_j:j\in s]$ is injective and $k[\Theta]$-linear. So $k[\cT]$ is a submodule of a finite module over a noetherian ring, hence finite over $k[\Theta]$, and $k[\cT]/(\Theta)$ is finite-dimensional. As $\dim k[\cT]=n+1$, the sequence $\Theta$ is a homogeneous system of parameters, and it is regular by Quoted result~\ref{q:hsop}.

The monomials with support exactly the face $F$ contribute $(t/(1-t))^{|F|}$ to the Hilbert series of $k[\cT]$. So this series is $h(t)/(1-t)^{n+1}$, and dividing by a regular sequence of $n+1$ linear forms gives $h(t)$. The number $h(1)$ counts the faces with $n+1$ elements, that is $V$. The coefficient of $t^{n+1}$ in $h$ is
$\sum_F(-1)^{n+1-|F|}$. It vanishes because, by (U1), $F$ is a face if and only if $F\cup\{0\}$ is a face, so that adding or removing $0$ is an involution without fixed points on the set of faces that changes $|F|$ by one.

(b) $\Z[\cT]$ is $\Z$-free on the monomials with face support. The part $C_d$ of degree $d$ of $\Kos(\Theta;\Z[\cT])$ is a bounded complex of finitely generated free $\Z$-modules with $H_0(C_d)=R_d$. For a prime $\ell$, $C_d\otimes\mathbb F_\ell$ is the part of degree $d$ of $\Kos(\Theta;\mathbb F_\ell[\cT])$, which is acyclic in positive degrees with $H_0$ of dimension $h_d$, by (a) and
Lemma~\ref{lem:koszul}(i). Lemma~\ref{lem:lift} over $\Z_{(\ell)}$ with $\fa=(\ell)$ shows that $H_a(C_d)\otimes\Z_{(\ell)}=0$ for $a\ge1$ and that $R_d\otimes\Z_{(\ell)}$ is free of rank $h_d$. This holds for all $\ell$, so $H_a(C_d)=0$ for $a\ge1$ and $R_d$ is free of rank $h_d$.

(c) By (b), $C_d\to R_d\to0$ is a bounded exact complex of free $\Z$-modules. It splits, so it stays exact after $\otimes B'$. Regularity is Lemma~\ref{lem:koszul}(ii).
\end{proof}

\subsection{Bases near \texorpdfstring{$z=0$}{z=0}, and integral cohomology}

\begin{theorem}\label{thm:T2b}
Let $B$ be a ring with $z_1,\dots,z_r\in\Jac(B)$. Then $W_0,\dots,W_n$ is a regular sequence on $S_B$, and $A_B:=S_B/(W_0,\dots,W_n)$ is a free $B$-module of rank $V$; its part of degree $d$ is free of rank $h_d=\rank R_d$, and zero for $d>n$. Let $\fa=(z_1,\dots,z_r)$. If $\xi_1,\dots,\xi_V\in B[e_0,\dots,e_N]$ are
homogeneous and their images under $e_i\mapsto n_i$ form a $B/\fa$-basis of $R\otimes B/\fa$, then their classes are a $B$-basis of $A_B$. This applies when $\xi_a\in\Z[e]$ give a $\Z$-basis of $R$, and when $B$ is a $\Z_{(p)}$-algebra and $\xi_a\in\Z_{(p)}[e]$ give a $\Z_{(p)}$-basis of $R\otimes\Z_{(p)}$.
\end{theorem}
\begin{proof}
The part $C_d$ of degree $d$ of $\Kos(W;S_B)$ is a bounded complex of finitely generated free $B$-modules. By Theorem~\ref{thm:SB}(e), $C_d/\fa C_d$ is the part of degree $d$ of $\Kos(\Theta;(B/\fa)[\cT])$, which by Theorem~\ref{thm:T2a}(c) is acyclic in positive degrees with $H_0=R_d\otimes B/\fa$ free of rank $h_d$. Lemma~\ref{lem:lift} gives acyclicity and the statement on bases,
and Lemma~\ref{lem:koszul}(ii) gives regularity.
\end{proof}

The rest of this section and Section~\ref{sec:dwork} apply to all bases for which $W_0,\dots,W_n$ is $S_B$-regular and $A_B$ is projective, whether or not $z$ is in the Jacobson radical. This is needed for points away from $z=0$ in Sections~\ref{sec:points}--\ref{sec:zeta}.

\begin{definition}\label{def:bases}
A \emph{regular base} is an $\cO$-algebra $B$, flat over $\cO$ and $\pi$-adically separated and complete, with elements $z_1,\dots,z_r$, such that $W_0,\dots,W_n$ is a regular sequence on $S_B$ and $A_B=S_B/(W_0,\dots,W_n)$ is a finitely generated projective $B$-module. A \emph{Frobenius base} has in addition an endomorphism $\phi$ of the
$\cO$-algebra $B$ with $\phi(z_k)=z_k^p$. A \emph{differential base} is a Frobenius base with commuting $\cO$-linear derivations $\vth_1,\dots,\vth_r$ of $B$ such that $\vth_kz_l=\delta_{kl}z_l$ and $\vth_k\circ\phi=p\,\phi\circ\vth_k$.
\end{definition}

\begin{corollary}\label{cor:B0}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $B_0:=\cO[[z_1,\dots,z_r]]$ with $\phi(z_k)=z_k^p$ and $\vth_k=z_k\,\partial/\partial z_k$ is a differential base. So is $\cO$ with $z=0$, $\phi=\id$, $\vth_k=0$.
\item $(B_0,z^p)$, the ring $B_0$ with $z_k$ replaced by $z_k^p$, is a regular base, and with the same $\phi$ it is a Frobenius base.
\end{enumerate}
\end{corollary}
\begin{proof}
$B_0$ is flat over $\cO$, and it is $\pi$-adically separated and complete because this holds coefficientwise. The elements $z_k$ and $z_k^p$ lie in $\Jac(B_0)$, so Theorem~\ref{thm:T2b} applies. The operators $\phi$ and $\vth_k$ act termwise on power series, and $\vth_k\phi=p\phi\vth_k$ holds on monomials: both sides send $z^d$ to $pd_kz^{pd}$.
\end{proof}

\begin{remark}
$(B_0,z^p)$ is not a differential base: a derivation $\vth'_k$ of $B_0$ with $\vth'_k(z_k^p)=z_k^p$ would satisfy $\vth'_k(z_k)=z_k/p\notin B_0$. Also, $z_k$ is not in the Jacobson radical of $B_0\otimes K$, since $1-z_k/\pi$ is not a unit there. Statements over $B_0\otimes K$ are therefore always obtained from $B_0$ by base change.
\end{remark}

\begin{theorem}\label{thm:T3}
Let $B$ be a ring with elements $z_1,\dots,z_r$ such that $W_0,\dots,W_n$ is $S_B$-regular and $A_B$ is a projective $B$-module. Put $F_dS:=\bigoplus_{e\le d}(S_B)_e$, and let $F_d\Hn_B$ be the image of $F_dS$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Each $(A_B)_d$ is finitely generated projective of rank $h_d$, and $(A_B)_d=0$ for $d>n$; so $A_B$ has rank $V$. For every ring map $B\to B'$ the same hypotheses hold for $B'$ and the images of the $z_k$, and $A_{B'}=A_B\otimes_BB'$.
\item $H_a(\Kos(D^\natural;S_B))=0$ for $a\ge1$.
\item $F_dS\cap\sum_jD_j^\natural S_B=\sum_jD_j^\natural F_{d-1}S$ for all $d$.
\item $\gr_d\Hn_B\cong(A_B)_d$, and $\Hn_B=F_n\Hn_B$ is finitely generated projective of rank $V$. If homogeneous $\xi_1,\dots,\xi_V\in S_B$ give a $B$-basis of $A_B$, then $[\xi_1],\dots,[\xi_V]$ is a $B$-basis of $\Hn_B$.
\item $\Hn_{B'}=\Hn_B\otimes_BB'$ for every ring map $B\to B'$.
\item Let $B$ be an $\cO$-algebra. The map $\varsigma(e_m):=\pi^{\deg m}e_m$ is an automorphism of the $B_K$-algebra $S_{B_K}$ with $\varsigma D_j^\natural=D_j\varsigma$. Hence $\Kos(D;S_{B_K})$ is acyclic in positive degrees and $\varsigma$ induces an isomorphism $\Hn_B\otimes_BB_K\cong H_B$, compatible with base change; $H_B$ is projective of rank $V$. If $B$ has no
$\pi$-torsion, then $\Hn_B\to H_B$ is injective with image $\Hc_B$. In particular $\Hc_B$ is finitely generated projective of rank $V$ over $B$ and $\Hc_B\otimes_{\cO}K=H_B$; with $\xi_a$ as in \textup{(d)}, the $\pi^{\deg\xi_a}[\xi_a]$ are a $B$-basis of $\Hc_B$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) By Lemma~\ref{lem:koszul}(i) the part of degree $d$ of $\Kos(W;S_B)\to A_B\to0$ is a bounded exact complex of projective modules. It splits, so it stays exact after $\otimes_BB'$. Hence $\Kos(W;S_{B'})$ is acyclic in positive degrees, $W$ is $S_{B'}$-regular by Lemma~\ref{lem:koszul}(ii), and $A_{B'}=A_B\otimes B'$. If $B'$ is a residue field, the Hilbert series of $S_{B'}$ is
$h(t)/(1-t)^{n+1}$ (basis of monomials with face support). Dividing by a regular sequence of $n+1$ elements of degree $1$ multiplies the Hilbert series by $(1-t)^{n+1}$, by the exact sequences $0\to P_{d-1}\xrightarrow{x}P_d\to(P/xP)_d\to0$. So $\dim(A_{B'})_d=h_d$. The module $(A_B)_d$ is finitely generated and projective, and its rank is $h_d$ everywhere.

(b) Put $\Phi_t\Kos_a:=F_{t-a}S\otimes\bigwedge^a$. Since $D_j^\natural=\delta_j+W_j$ with $\delta_j$ of degree $0$ and $W_j$ of degree $1$, these are subcomplexes. They exhaust the complex, $\Phi_{-1}=0$, and $\gr_t$ is the part of degree $t$ of $\Kos(W;S_B)$, which is exact in positive degrees. Let $x\in\Phi_t\Kos_a$ be a cycle with $a\ge1$. Its image in $\gr_t$ is a boundary, say of $y\in S_{t-a-1}\otimes\bigwedge^{a+1}$, and then $x-\partial y$ is a cycle in
$\Phi_{t-1}$. After finitely many steps $x$ is seen to be a boundary.

(c) Only ``$\subset$'' needs proof. Let $x=\sum_jD_j^\natural y_j\in F_dS$ with all $y_j\in F_eS$ and $e\ge-1$ minimal, and suppose $e\ge d$. Let $\bar y_j$ be the component of degree $e$ of $y_j$. The component of degree $e+1$ of $x$ is $\sum_jW_j\bar y_j=0$. Since $H_1(\Kos(W;S_B))=0$, there are $\xi_{ij}\in(S_B)_{e-1}$ for $i<j$ with
\[
  \bar y_j=\sum_{i<j}W_i\xi_{ij}-\sum_{i>j}W_i\xi_{ji}.
\]
Put $y'_j:=y_j-\sum_{i<j}D_i^\natural\xi_{ij}+\sum_{i>j}D_i^\natural\xi_{ji}$. As the $D_j^\natural$ commute, $\sum_jD_j^\natural y'_j=x$; and $y'_j=(y_j-\bar y_j)-\sum_{i<j}\delta_i\xi_{ij}+\sum_{i>j}\delta_i\xi_{ji}\in F_{e-1}S$. This contradicts the minimality of $e$.

(d) By (c), $\gr_d\Hn_B=F_dS/(F_{d-1}S+\sum_jD_j^\natural F_{d-1}S)$. For $y\in F_{d-1}S$ with component $\bar y$ of degree $d-1$ we have $D_j^\natural y\equiv W_j\bar y$ modulo $F_{d-1}S$. So the denominator is $F_{d-1}S+\sum_jW_j(S_B)_{d-1}$, and $\gr_d\Hn_B=(A_B)_d$. By (a) the filtration is constant for $d\ge n$. A module with a finite filtration whose graded pieces are finitely generated projective of ranks $h_d$ is finitely generated projective of rank
$\sum h_d=V$; if the graded pieces are free on the images of the $\xi_a$, the module is free on the $[\xi_a]$.

(e) $S_{B'}=S_B\otimes_BB'$, compatibly with the $D_j^\natural$, and cokernels commute with tensor products.

(f) $\varsigma$ is multiplicative because $\deg$ is additive, and bijective because $\pi$ is a unit in $B_K$. It commutes with $\delta_j$, and $\varsigma(W_j\xi)=\pi W_j\varsigma(\xi)$. So $\varsigma$ gives an isomorphism of Koszul complexes, and we apply (b), (d), (e) to $B_K$, which satisfies the hypotheses by (a). If $B$ has no $\pi$-torsion, then $B\subset B_K$, and
$\Hn_B\to\Hn_B\otimes_BB_K$ is injective because $\Hn_B$ is projective. Its image is spanned by the classes of $\varsigma(e_m)=\pi^{\deg m}e_m$.
\end{proof}

\begin{remark}\label{rem:shifted}
Let $B$ be as in Theorem~\ref{thm:T3}, let $c\in\Z^{n+1}$, and put $D_j^{\natural,c}:=D_j^\natural+c_j$ and $H_B^{\natural,c}:=S_B/\sum_jD_j^{\natural,c}S_B$, filtered by the images of the $F_dS$. Parts (b), (c) and (d) of the theorem hold with $D_j^{\natural,c}$ and $H_B^{\natural,c}$ in place of $D_j^\natural$ and $\Hn_B$. In particular, if homogeneous $\xi_a$ give a $B$-basis of $A_B$, then their classes are a $B$-basis of $H_B^{\natural,c}$. The proofs use only that the operators commute and that $D_j^\natural-W_j$ is $B$-linear and maps each $(S_B)_d$ to itself. The second property is used in (b) to see that $\Phi_t$ is a subcomplex with the graded pieces of $\Kos(W;S_B)$, in (c) to see that $y'_j\in F_{e-1}S$, and in (d) for
the congruence between $D_j^\natural y$ and the product of $W_j$ with the leading part of $y$. Both properties hold for $D_j^{\natural,c}$. If $B$ is an $\cO$-algebra, then $\varsigma(D_j^\natural+c_j)=(D_j+c_j)\varsigma$. So $\Kos(D+c;S_{B_K})$ is acyclic in positive degrees, and if homogeneous $\xi_a$ give a $B$-basis of $A_B$, their classes are a $B_K$-basis of $S_{B_K}/\sum_j(D_j+c_j)S_{B_K}$.
\end{remark}

\subsection{The connection}\label{ss:connection}
Let $B$ be a ring with elements $z_1,\dots,z_r$ and commuting derivations $\vth_1,\dots,\vth_r$ with $\vth_kz_l=\delta_{kl}z_l$, and let $\varpi\in B$ with $\vth_k\varpi=0$ for all $k$. For $i=0,\dots,N$ put $\ell_i\cdot\vth:=\sum_k\ell^{(k)}_i\vth_k$ and define additive maps on $S_B$ by
\begin{equation}\label{eq:DD}
  \tvth_i(c\,e_m):=\bigl((\ell_i\cdot\vth)c+\psi(m)_i\,c\bigr)e_m,\qquad\qquad\DD_i^\varpi:=\tvth_i+\varpi e_i .
\end{equation}
We use this for $\varpi=1$, writing $\DD_i^\natural$, and for $\varpi=\pi$ on $S_{B_K}$ when $B$ is an $\cO$-algebra with $\cO$-linear $\vth_k$, writing $\DD_i$. The case $z=0$, $\vth_k=0$ is allowed; then $\DD_i^\varpi(e_m)=\psi(m)_ie_m+\varpi e_ie_m$. In the coordinates $a_i$ of \eqref{eq:f}, $\DD_i$ is the operator
$a_i\partial_{a_i}+\pi a_ix_0x^{v_i}$.

\begin{lemma}\label{lem:conn}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\tvth_i$ is a derivation of the ring $S_B$, the $\tvth_i$ commute, $\tvth_i(e_{i'})=\delta_{ii'}e_{i'}$, and $\sum_i\vh_{i,j}\tvth_i=\delta_j$.
\item The $\DD_i^\varpi$ commute with each other, and $\sum_i\vh_{i,j}\DD_i^\varpi=D_j^\varpi$. Hence they commute with the $D_j^\varpi$ and act on $S_B/\sum_jD_j^\varpi S_B$.
\item On $S_B/\sum_jD_j^\varpi S_B$ put $\nabla_k:=\sum_ic_{k,i}\DD_i^\varpi$. This does not depend on the choice of $c_k$; the $\nabla_k$ commute; $\DD_i^\varpi=\ell_i\cdot\nabla=\sum_k\ell^{(k)}_i\nabla_k$; and $\nabla_k(c\xi)=(\vth_kc)\xi+c\,\nabla_k\xi$ for $c\in B$.
\item $\varsigma\,\DD_i^\natural=\DD_i\,\varsigma$ on $S_{B_K}$, so $\varsigma\colon\Hn_{B_K}\to H_B$ is compatible with the $\nabla_k$. The submodule $\Hc_B$ is stable under all $\DD_i$ and $\nabla_k$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $\nu=\nu(\psi(m)+\psi(m'))$. Then $(\ell_i\cdot\vth)(z^\nu)=(\ell_i\cdot\nu)z^\nu$ with $\ell_i\cdot\nu=\rel(\psi(m)+\psi(m'))_i=\psi(m)_i+\psi(m')_i-\psi(m+m')_i$. Hence
\[
  \tvth_i(c\,e_m\cdot c'e_{m'})=\bigl[(\ell_i\cdot\vth c)c'+c\,(\ell_i\cdot\vth c')+(\ell_i\cdot\nu+\psi(m+m')_i)\,cc'\bigr]z^\nu e_{m+m'},
\]
which is the Leibniz rule. The other statements follow from the definition; for the last one, $\sum_i\vh_{i,j}\ell_i=0$ and $\sum_i\vh_{i,j}\psi(m)_i=m_j$.

(b) $[\DD_i^\varpi,\DD_{i'}^\varpi]=\varpi\bigl(\tvth_i(e_{i'})-\tvth_{i'}(e_i)\bigr)=0$. The sum formula follows from (a).

(c) If $c'\in\Z^{N+1}$ is orthogonal to $\LL$, then $c'_i=\sum_jy_j\vh_{i,j}$ with $y\in\Z^{n+1}$ by Lemma~\ref{lem:rho}, and $\sum_ic'_i\DD_i^\varpi=\sum_jy_jD_j^\varpi$ is $0$ on the quotient. This applies to the difference of two choices of $c_k$, and to $c'=\eps_i-\sum_k\ell^{(k)}_ic_k$, which gives the formula for $\DD_i^\varpi$. The Leibniz rule follows from
$\DD_i^\varpi(c\xi)=(\ell_i\cdot\vth c)\xi+c\,\DD_i^\varpi\xi$ and $\sum_ic_{k,i}\ell^{(k')}_i=\delta_{kk'}$.

(d) $\varsigma$ commutes with $\tvth_i$ because $\vth_k\pi=0$, and $\varsigma(e_i\xi)=\pi e_i\varsigma(\xi)$. The last statement follows from
\[
  \DD_i(c\,\pi^{\deg m}e_m)=\bigl((\ell_i\cdot\vth)c+\psi(m)_ic\bigr)\pi^{\deg m}e_m+c\,z^{\nu(\eps_i+\psi(m))}\,\pi^{\deg m+1}e_{m+\vh_i}. \qedhere
\]
\end{proof}

Write $(X)_a:=X(X-1)\cdots(X-a+1)$.

\begin{lemma}\label{lem:falling}
For every $u\in\N^{N+1}$ we have $\prod_i(\DD_i^\varpi)_{u_i}\cdot1=\varpi^{|u|}e^u$ in $S_B$. Hence, with $u':=\psi(\rho(u))$,
\begin{equation}\label{eq:box}
  \prod_{i=0}^N(\ell_i\cdot\nabla)_{u_i}[1]=z^{\nu(u)}\prod_{i=0}^N(\ell_i\cdot\nabla)_{u'_i}[1]\qquad\text{in }S_B\big/\textstyle\sum_jD_j^\varpi S_B .
\end{equation}
\end{lemma}
\begin{proof}
$\tvth_i(e^u)=u_ie^u$, because $\tvth_i$ is a derivation with $\tvth_i(e_{i'})=\delta_{ii'}e_{i'}$. Hence $(\DD_i^\varpi-u_i)(\varpi^{|u|}e^u)=\varpi^{|u|+1}e^{u+\eps_i}$, and we induct on $|u|$ using $(X)_{a+1}=(X-a)(X)_a$. For the second formula use $e^u=z^{\nu(u)}e^{u'}$ and $|u|=|u'|$.
\end{proof}

Equations \eqref{eq:box} are the equations of the hypergeometric system of Gelfand, Kapranov and Zelevinsky attached to $\{\vh_i\}$, in the coordinates $z$.

\subsection{The structure at \texorpdfstring{$z=0$}{z=0}}

\begin{theorem}\label{thm:T4}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $B$ be any ring, with $z=0$ and $\vth_k=0$. The map $P\mapsto P(\DD_0^\natural,\dots,\DD_N^\natural)[1]$ induces an isomorphism $R\otimes B\to\Hn_{(B,0)}$ under which multiplication by $n_i$ corresponds to $\DD_i^\natural$.
\item Let $H_0:=H_{(\cO,0)}$, a $K$-vector space. The map $P\mapsto P(\DD_0,\dots,\DD_N)[1]$ induces an isomorphism $R\otimes K\to H_0$. So $H_0$ is a free $R\otimes K$-module of rank one on $[1]$, with $\DD_i$ acting as $n_i$ and $\nabla_k$ as $N_k$; these operators are nilpotent. For all $u\in\N^{N+1}$
\begin{equation}\label{eq:eu}
  \pi^{|u|}[e^u]=\prod_{i=0}^N(n_i)_{u_i}\cdot[1] ,
\end{equation}
which is $0$ if $\supp u$ is not a face. Moreover $\Hc_{(\cO,0)}=(R\otimes\cO)[1]$.
\item Let $H:=H_{B_0}$ and $\Hc:=\Hc_{B_0}$, with $B_0=\cO[[z]]$. Then $H/(z)H=H_0$, and $\nabla_k$ induces $N_k$ on $H_0$. The $B_0$-module $\Hc$ is free of rank $V$ and stable under the $\nabla_k$, and $\Hc\cap(z)H=(z)\Hc$; the image of $\Hc$ in $H_0$ is $(R\otimes\cO)[1]$.
\item There are finite sets $\cB\subset\N^r$ such that the monomials $N^\beta$ $(\beta\in\cB)$ are a $\Zp$-basis of $R\otimes\Zp$. For every such $\cB$ the elements $\nabla^\beta[1]$ $(\beta\in\cB)$ are a $B_0$-basis of $\Hc$, hence a $B_0\otimes K$-basis of $H$. In this basis the matrices of the $\nabla_k$ have entries in $\cO[[z]]$, and their values at $z=0$ are the matrices of
multiplication by $N_k$ in the basis $N^\beta$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) The $\DD_i^\natural$ commute, so $B[X_0,\dots,X_N]$ acts on $\Hn_{(B,0)}$ with $X_i$ acting as $\DD_i^\natural$, and $\Theta_j$ acts as $D_j^\natural=0$. For a minimal non-face $I$, Lemma~\ref{lem:falling} gives $\prod_{i\in I}\DD_i^\natural[1]=[e^{1_I}]=0$. So the map factors through $R\otimes B$. It is onto, because $\Hn_{(B,0)}$ is spanned by the
classes $[e^u]=\prod_i(\DD_i^\natural)_{u_i}[1]$. Both sides are finitely generated projective of rank $V$ (Theorems~\ref{thm:T2a}, \ref{thm:T2b} and~\ref{thm:T3}, as $z=0\in\Jac(B)$), and a surjection between such modules is an isomorphism.

(b) Apply (a) to $B=K$ and transport by $\varsigma$ (Lemma~\ref{lem:conn}(d) and $\varsigma(1)=1$). Nilpotency follows from $R_d=0$ for $d>n$, and \eqref{eq:eu} is Lemma~\ref{lem:falling}. Finally $\Hc_{(\cO,0)}$ is the image under $\varsigma$ of $\Hn_{(\cO,0)}$, by Theorem~\ref{thm:T3}(f), and we use (a) for $B=\cO$.

(c) $S_{B_0\otimes K}/(z)=S_{(K,0)}$ compatibly with the $D_j$, and tensor products are right exact; this is the first statement. By the Leibniz rule $\nabla_k$ preserves $(z)H$. Modulo $(z)$, $\DD_i(ce_m)\equiv\psi(m)_ice_m+\pi c\,e_ie_m$ since $\vth_kc\in z_kB_0\otimes K$; so $\nabla_k$ induces $\sum_ic_{k,i}n_i=N_k$. The module $\Hc\cong\Hn_{B_0}$ is
free of rank $V$ by Theorems~\ref{thm:T2b} and~\ref{thm:T3}, and it is stable by Lemma~\ref{lem:conn}(d). By Theorem~\ref{thm:T3}(e), $\Hn_{B_0}\otimes_{B_0}\cO=\Hn_{(\cO,0)}$. The maps $\varsigma$ are defined on the basis $(e_m)$ and commute with this base change. So $\Hc/(z)\Hc\to H/(z)H$ is identified with $\varsigma\colon\Hn_{(\cO,0)}\to H_0$, which is injective with image $\Hc_{(\cO,0)}=(R\otimes\cO)[1]$ by Theorem~\ref{thm:T3}(f) and (b). The injectivity is the statement $\Hc\cap(z)H=(z)\Hc$.

(d) $R\otimes\Fp$ is generated by the $N_k$ as an algebra, so each graded piece has a basis of monomials; by Nakayama's lemma for the free modules $R_d\otimes\Zp$ it lifts to a $\Zp$-basis of $R\otimes\Zp$. The elements $\nabla^\beta[1]$ lie in $\Hc$, and their images in $\Hc/(z)\Hc=(R\otimes\cO)[1]$ are the $N^\beta[1]$, which are an $\cO$-basis. Hence the determinant that expresses them in a $B_0$-basis of $\Hc$ is a unit modulo $(z)$, so it is a unit
of $B_0$. The matrices have entries in $B_0$ because $\Hc$ is stable, and their values at $z=0$ are given by (c).
\end{proof}

\subsection{Examples}\label{ss:ring-examples}
(i) \emph{Quintic.} $\Delta=\conv(\eps_1,\dots,\eps_4,-(\eps_1+\dots+\eps_4))\subset\R^4$, $N=5$, $r=1$, $\ell=(-5;1,1,1,1,1)$. The only minimal non-face is $\{1,\dots,5\}$, and
\[
  S_B=B[e_0,\dots,e_5]/(e_1e_2e_3e_4e_5-z\,e_0^5),\qquad R=\Z[\mathsf H]/(\mathsf H^5),\quad n_0=-5\mathsf H,\ n_i=\mathsf H .
\]
Here $V=5$ and $A_B=B[\mathsf H]/((1+5^5z)\mathsf H^5)$.

(ii) \emph{Octic.} $\Delta=\conv(v_1,\dots,v_5)\subset\R^4$ with $v_1=(-1,-2,-2,-2)$, $v_2=\eps_1$, $v_3=\eps_2$, $v_4=\eps_3$, $v_5=\eps_4$ and $v_6=\frac12(v_1+v_2)$, so $N=6$ and $r=2$. With $\ell^{(1)}=(-4;0,0,1,1,1,1)$, $\ell^{(2)}=(0;1,1,0,0,0,-2)$,
\[
  S_B=B[e_0,\dots,e_6]/(e_1e_2-z_2e_6^2,\ e_3e_4e_5e_6-z_1e_0^4),\qquad R=\Z[N_1,N_2]/\bigl(N_2^2,\,N_1^3(N_1-2N_2)\bigr),
\]
and $V=8$, $h(t)=1+2t+2t^2+2t^3+t^4$. The relations $\rel_{s,i}$ are $\ell^{(1)}$, $\ell^{(2)}$ and $2\ell^{(1)}+\ell^{(2)}$, so the basis is admissible.

(iii) \emph{Cubic curves.} $\Delta=\conv(\eps_1,\eps_2,-\eps_1-\eps_2)$, $\ell=(-3;1,1,1)$, $S_B=B[e_0,\dots,e_3]/(e_1e_2e_3-ze_0^3)$, $R=\Z[\mathsf H]/(\mathsf H^3)$ and $V=3$.

%% file: sec4-dwork.tex
\section{The Dwork operator across \texorpdfstring{$z=0$}{z=0}}\label{sec:dwork}

Dwork's operator on the exponential module is $\Psi\circ\prod_i\theta(e_i)$, where $\Psi$ keeps the exponents divisible by $p$ and divides them by $p$. After the rescaling of Section~\ref{sec:ring} it is defined
over $\cO[[z]]$, including $z=0$. That the operator extends across the boundary in this way is due to Bai, Pomerleano and Seidel \cite[\S7]{BPS} in the case of a Fano toric variety. We carry this out for the cone over $\Delta$, for all regular bases at once, with the
estimates that are needed to pass from series to the module $H_B$. Dwork's spaces of series and the reduction argument below go back to \cite{Dwork62,Dwork64}.

\subsection{Series}
Let $(B,z)$ be a regular base (Definition~\ref{def:bases}). The element $\pi$ is not a zero divisor in $B$ and lies in $\Jac(B)$; $\ord$ takes values in $\frac1{p-1}\Z\cup\{\infty\}$ on $B_K$, with $\ord(c)=\infty$ only for $c=0$; and every $\cO$-linear map $B\to B'$, extended to $B_K\to B'_K$, does not decrease $\ord$. For a finite sum $\xi=\sum c_me_m$ of
fixed degree put $\ord(\xi):=\min\ord(c_m)$. A $B$-linear map between graded pieces of $S_B$, extended to $B_K$, does not decrease $\ord$.

Let $\Shat_B:=\prod_{m\in M}Be_m$, and similarly over $B_K$. Since $\deg$ is additive and there are finitely many $m$ of each degree, the product of $S_B$ extends to $\Shat_B$. The operators $\delta_j$, multiplication by a series, $D_j$, and (for given derivations $\vth_k$ of $B$ with $\vth_kz_l=\delta_{kl}z_l$) $\tvth_i$ and $\DD_i$ extend to $\Shat_{B_K}$; each coefficient of the result
depends on finitely many coefficients. So the identities of Section~\ref{sec:ring} among them hold on $\Shat_{B_K}$.

For $b>0$ and $c\in\R$ let
\begin{equation}\label{eq:Lbc}
  L_B(b,c):=\Bigl\{\sum_mc_me_m\in\Shat_{B_K}:\ \ord(c_m)\ge b\deg(m)+c\ \text{ for all }m\Bigr\},\qquad L_B(b):=\bigcup_cL_B(b,c).
\end{equation}
$L_B(b,c)$ is a product over the degrees $d$ of modules $\pi^{j(d)}(S_B)_d$, so it is complete for the corresponding norm. A series $\sum_a\xi^{(a)}$ with $\xi^{(a)}\in L_B(b,c+c_a)$ and $c_a\to\infty$ converges in $L_B(b,c+\min c_a)$.

\subsection{The twisted base}\label{ss:twist}
Let $S^\phi_B:=S_{(B,z^p)}$. It has a basis $e_m^\phi$ with
\[
  e^\phi_m\,e^\phi_{m'}=z^{p\,\nu(\psi(m)+\psi(m'))}\,e^\phi_{m+m'}.
\]
The objects attached to $(B,z^p)$ are written $W_j^\phi$, $D_j^\phi=\delta_j+\pi W_j^\phi$ and $L^\phi_B(b,c)$, and we put $H^\phi_B:=H_{(B,z^p)}$ and $H_B^{\phi,\circ}:=\Hc_{(B,z^p)}$.

\begin{lemma}\label{lem:twist}
If $(B,z)$ is a regular base, so is $(B,z^p)$.
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:T3}(a) the ring $B/\pi B$ with the images $\bar z_k$ satisfies the hypotheses of that theorem. It is an $\Fp$-algebra. Since $p=-\pi^{p-1}$, it has the Frobenius endomorphism $x\mapsto x^p$, which maps $\bar z$ to $\bar z^p$. The structure constants of $S$ are monomials in $z$ with coefficient $1$, and the $W_j$ have coefficients in the image of $\Z$. By Theorem~\ref{thm:T3}(a) again, now for this endomorphism,
$(B/\pi B,\bar z^p)$ satisfies the hypotheses. Let $C_d$ be the part of degree $d$ of $\Kos(W^\phi;S_B^\phi)$, a complex of finitely generated free $B$-modules. Then $C_d/\pi C_d$ is acyclic in positive degrees, and its $H_0$ is projective over $B/\pi B$ of rank $h_d$. Let $\fm$ be a maximal ideal of $B$. It contains $\pi$, because $\pi\in\Jac(B)$. Over the local ring $(B/\pi B)_\fm$ the projective module $H_0(C_d/\pi C_d)_\fm$ is free of rank $h_d$. Lift a basis of it to $(C_d)_\fm$. By
Lemma~\ref{lem:lift}, applied to $(C_d)_\fm$ over the local ring $B_\fm$ with $\fa=\pi B_\fm$ and with $h_d$ in place of $V$, the complex $(C_d)_\fm$ is acyclic in positive degrees, and $H_0(C_d)_\fm$ is free of rank $h_d$. This holds for all $\fm$; so $C_d$ is acyclic in positive degrees, and the finitely presented module $H_0(C_d)$ is projective of rank $h_d$, in particular zero for $d>n$. Regularity follows from Lemma~\ref{lem:koszul}(ii).
\end{proof}

If $B$ is a Frobenius base, $e_m\otimes1\mapsto e_m^\phi$ identifies $S_B\otimes_{B,\phi}B$ with $S_B^\phi$, compatibly with $D_j\otimes1$ and $D_j^\phi$. Hence
\begin{equation}\label{eq:phi-pull}
  \phi^*H_B:=H_B\otimes_{B_K,\phi}B_K=H_B^\phi,\qquad\phi^*\Hc_B:=\Hc_B\otimes_{B,\phi}B=H_B^{\phi,\circ}.
\end{equation}
The first equality is the right exactness of the tensor product. For the second one, Theorem~\ref{thm:T3}(e),(f) gives $\Hc_B\otimes_{B,\phi}B\cong\Hn_B\otimes_{B,\phi}B=\Hn_{(B,z^p)}$, and $\Hn_{(B,z^p)}\to H_{(B,z^p)}$ is injective with image $\Hc_{(B,z^p)}$, because $B$ has no $\pi$-torsion and $(B,z^p)$ satisfies the hypotheses of Theorem~\ref{thm:T3}. Under these maps
$\pi^{\deg m}[e_m]\otimes1$ corresponds to $\pi^{\deg m}[e_m^\phi]$.

If derivations $\vth_k$ of $B$ with $\vth_kz_l=\delta_{kl}z_l$ are given, define on $\Shat{}^\phi_{B_K}$
\[
  \tvth_i^\phi(c\,e_m^\phi):=\bigl((\ell_i\cdot\vth)c+p\,\psi(m)_i\,c\bigr)e_m^\phi,\qquad\DD_i^\phi:=\tvth_i^\phi+p\pi e_i^\phi .
\]
As in Lemma~\ref{lem:conn}, $\tvth_i^\phi$ is a derivation, because $(\ell_i\cdot\vth)z^{p\nu}=p(\ell_i\cdot\nu)z^{p\nu}$. It commutes with $\delta_j$, and $\tvth_i^\phi(e^\phi_{i'})=p\,\delta_{ii'}e^\phi_{i'}$. Hence
\begin{equation}\label{eq:DDphi-comm}
  [\DD_i^\phi,D_j^\phi]=\pi\,\tvth_i^\phi(W_j^\phi)-p\pi\,\delta_j(e_i^\phi)=0 .
\end{equation}
In the same way $[\DD^\phi_i,\DD^\phi_{i'}]=0$, and $\sum_i\vh_{i,j}\DD_i^\phi=p\,D_j^\phi$. So on $H_B^\phi$ the operators $\sum_ic_{k,i}\DD_i^\phi$ commute and do not depend on the choice of the $c_k$.
For a differential base and $\xi=ae_m\in S_{B_K}$, $c\in B_K$, one finds
\begin{equation}\label{eq:pullback-conn}
  \DD_i^\phi(\xi\otimes c)=\xi\otimes(\ell_i\cdot\vth)c+p\,\DD_i(\xi)\otimes c .
\end{equation}
Indeed both sides are $\bigl[\phi(a)(\ell_i\cdot\vth c)+p\,\phi(\ell_i\cdot\vth a)c+p\,\psi(m)_i\phi(a)c\bigr]e_m^\phi+p\pi\,\phi(a)c\,e_i^\phi e_m^\phi$. So $\sum_ic_{k,i}\DD_i^\phi$ induces on $\phi^*H_B$ the pull-back connection
$(\phi^*\nabla)_k=p\nabla_k\otimes1+1\otimes\vth_k$ for $z\mapsto z^p$.

\subsection{The operator on series}
Put
\begin{equation}\label{eq:F}
  \cF:=\prod_{i=0}^N\theta(e_i)=\sum_{u\in\N^{N+1}}\lambda_u\,e^u,\qquad\lambda_u:=\prod_i\lambda_{u_i},
\end{equation}
and let $\Psi\colon\Shat_{B_K}\to\Shat{}^\phi_{B_K}$ be the $B_K$-linear map whose value on $\sum_mc_me_m$ has coefficient $c_{pm'}$ at $e^\phi_{m'}$. The \emph{Dwork operator} is $\alpha:=\Psi\circ\cF$.

\begin{proposition}\label{prop:estimates}
Let $b,b'>0$ and $c,c'\in\R$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $L_B(b,c)\cdot L_B(b',c')\subset L_B(\min(b,b'),c+c')$.
\item $\delta_j$ and, if $\vth_k$ are given, $\tvth_i$ map $L_B(b,c)$ into itself. Multiplication by an element of $(S_B)_d$ maps $L_B(b,c)$ into $L_B(b,c-bd)$. $D_j$ and $\DD_i$ map $L_B(b,c)$ into $L_B\bigl(b,c-\max(0,b-\frac1{p-1})\bigr)$, and $\DD_i^\phi$ maps $L_B^\phi(b,c)$ into
$L_B^\phi\bigl(b,c-\max(0,b-1-\frac1{p-1})\bigr)$.
\item $\cF\in\Shat_B\cap L_B\bigl(\frac{p-1}{p^2},0\bigr)$, and $\Psi(L_B(b,c))\subset L_B^\phi(pb,c)$. Hence $\alpha$ maps $\Shat_B$ into $\Shat{}^\phi_B$, and
\begin{equation}\label{eq:alpha-est}
  \alpha(L_B(b,c))\subset L_B^\phi\bigl(\min(pb,\tfrac{p-1}p),c\bigr).
\end{equation}
\item For $m\in M$,
\begin{equation}\label{eq:alpha-em}
  \alpha(e_m)=\sum_{\substack{u\in\N^{N+1}\\ m+\rho(u)\in pM}}\lambda_u\,z^{\nu(\psi(m)+u)}\,e^\phi_{(m+\rho(u))/p} .
\end{equation}
\end{enumerate}
Each of these maps sends $L_B(b,c)$ into some $L_B(b'',c+c_0)$ or $L^\phi_B(b'',c+c_0)$ with $b''$ and $c_0$ independent of $c$. So it is continuous for the norms $\|\sum c_me_m\|_b:=\sup_mp^{\,b\deg m-\ord(c_m)}$, for which $L_B(b,c)$ is the closed ball of radius $p^{-c}$.
\end{proposition}
\begin{proof}
(a) If $\deg m=d$ and $\deg m'=d'$, then $\ord(c_mc'_{m'}z^\nu)\ge bd+c+b'd'+c'\ge\min(b,b')(d+d')+c+c'$. (b) The integers $m_j$, $\psi(m)_i$ and the derivations do not decrease $\ord$. The other statements follow from degree counting; note that $\pi e_i$ shifts $c$ by $-b+\frac1{p-1}$, and $p\pi e_i^\phi$ by $-b+1+\frac1{p-1}$.
(c) By (U1) each $\{i\}$ is a face, so $e_i^k=e_{k\vh_i}$ has degree $k$; with Lemma~\ref{lem:dwork-bound}, $\theta(e_i)\in\Shat_B\cap L_B(\frac{p-1}{p^2},0)$. Apply (a). The statement on $\Psi$ is clear, and \eqref{eq:alpha-est} follows. (d) $\cF e_m=\sum_u\lambda_ue^{u+\psi(m)}=\sum_u\lambda_uz^{\nu(u+\psi(m))}e_{m+\rho(u)}$ by
Theorem~\ref{thm:SB}(c). For given $m'$ there are finitely many $u$ with $m+\rho(u)=pm'$, since $|u|=p\deg m'-\deg m$. Note that $pM=M\cap p\Z^{n+1}$ because $M=C\cap\Z^{n+1}$.
\end{proof}

\begin{proposition}\label{prop:commute}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\alpha\circ D_j=p\,D_j^\phi\circ\alpha$ on $\Shat_{B_K}$.
\item If derivations $\vth_k$ of $B$ with $\vth_kz_l=\delta_{kl}z_l$ are given, then $\alpha\circ\DD_i=\DD_i^\phi\circ\alpha$ on $\Shat_{B_K}$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Step 1.} $\Psi\delta_j=p\,\delta_j\Psi$ and $\Psi\tvth_i=\tvth_i^\phi\Psi$. Both sides vanish on $ce_m$ if $m\notin pM$. On $ce_{pm'}$ the first says $pm'_j=p\cdot m'_j$, and the second follows from $\psi(pm')=p\,\psi(m')$.

\emph{Step 2.} $\Psi(e_i^p\,\xi)=e_i^\phi\,\Psi(\xi)$. Indeed $e_i^p=e_{p\vh_i}$, and $p\vh_i+m\in pM$ if and only if $m\in pM$. For $m=pm'$ the structure constant is $z^{\nu(\psi(p\vh_i)+\psi(pm'))}=z^{p\nu(\psi(\vh_i)+\psi(m'))}$, because $\rel(pu)=p\,\rel(u)$. This is the structure constant of $S^\phi_B$.

\emph{Step 3.} From $y\,\theta'(y)=\pi(y-py^p)\theta(y)$ and $\delta_j(e_i^k)=k\vh_{i,j}e_i^k$, $\tvth_{i'}(e_i^k)=k\delta_{ii'}e_i^k$ we get
\[
  \delta_j\cF=\pi\sum_i\vh_{i,j}(e_i-pe_i^p)\,\cF,\qquad\tvth_i\cF=\pi(e_i-pe_i^p)\,\cF .
\]
(a) By the Leibniz rule $\cF D_j\xi=\delta_j(\cF\xi)-(\delta_j\cF)\xi+\pi W_j\cF\xi=\delta_j(\cF\xi)+p\pi\sum_i\vh_{i,j}e_i^p\cF\xi$. Apply $\Psi$ and Steps 1 and 2. (b) $\cF\DD_i\xi=\tvth_i(\cF\xi)-\pi(e_i-pe_i^p)\cF\xi+\pi e_i\cF\xi=\tvth_i(\cF\xi)+p\pi e_i^p\cF\xi$; apply $\Psi$.
\end{proof}

\begin{remark}\label{rem:points-noconn}
Part (b) needs derivations with $\vth_kz_l=\delta_{kl}z_l$. Let the regular base $(B,z)$ be a point, that is, $B$ is $\cO$ or the ring of integers of an unramified extension of $K$, and put $\vth_k=0$. If $z\neq0$, then $\tvth_i$ is not a derivation, and (b) fails in general. For cubic curves (Example (iii) of Section~\ref{ss:ring-examples}) the coefficients of $e^\phi_{\vh_0}$ in $\DD_0^\phi\alpha(1)$ and $\alpha(\DD_01)$ are $p\sum_k\lambda_{p-3k}\lambda_k^3z^k+p\pi$ and $\pi\sum_k\lambda_{p-1-3k}\lambda_k^3z^k$.
By the recursion for the $\lambda_k$ the difference is $3\sum_{k\ge1}k\,\lambda_{p-3k}\lambda_k^3z^k$, a non-zero polynomial in $z$, so (b) fails for all but finitely many $z$. All statements that do not involve $\DD_i$ or $\nabla_k$ hold at points.
\end{remark}

\subsection{Comparison of series and polynomials}\label{ss:comparison}
In this subsection neither $\phi$ nor derivations are needed.

\begin{lemma}\label{lem:splitting}
There are $B$-submodules $Y_d\subset(S_B)_d$, zero for $d>n$, with $Y:=\bigoplus_dY_d$ finitely generated projective of rank $V$, and $B$-linear maps $\mathrm{pr}\colon S_B\to Y$ of degree $0$ and $\tau_j\colon S_B\to S_B$ of degree $-1$ $(j=0,\dots,n)$ such that for all $\xi\in S_B$
\begin{equation}\label{eq:splitting}
  \xi=\mathrm{pr}(\xi)+\sum_{j=0}^nW_j\,\tau_j(\xi),
\end{equation}
$\mathrm{pr}|_Y=\id$, $\tau_j|_Y=0$ and $\mathrm{pr}\bigl(\sum_jW_jS_B\bigr)=0$. If homogeneous $\xi_1,\dots,\xi_V$ give a $B$-basis of $A_B$, one may take $Y=\bigoplus_aB\,\xi_a$.
\end{lemma}
\begin{proof}
Let $I_d:=\sum_jW_j(S_B)_{d-1}$. By Theorem~\ref{thm:T3}(a), $(S_B)_d/I_d=(A_B)_d$ is finitely generated projective of rank $h_d$, zero for $d>n$. Let $Y_d$ be the image of a section of $(S_B)_d\to(A_B)_d$, and $\mathrm{pr}$ the projection along $I_d$. $I_d$ is a direct summand of the free module $(S_B)_d$, so the surjection $(S_B)_{d-1}^{n+1}\to I_d$ has a section
$(\tau'_j)$. Put $\tau_j:=\tau'_j\circ(1-\mathrm{pr})$.
\end{proof}

Fix such data and extend $\mathrm{pr}$ and $\tau_j$ to $\Shat_{B_K}$ degree by degree. Put $\mathcal V:=-\pi^{-1}\sum_j\delta_j\tau_j$, an operator of degree $-1$, and
$Y(b,c):=Y_K\cap L_B(b,c)$, where $Y_K:=Y\otimes K$. Since $\pi W_j=D_j-\delta_j$, \eqref{eq:splitting} becomes
\begin{equation}\label{eq:reduce}
  \xi=\mathrm{pr}(\xi)+\sum_jD_j\bigl(\pi^{-1}\tau_j\xi\bigr)+\mathcal V\xi\qquad(\xi\in\Shat_{B_K}).
\end{equation}
Let $b>\frac1{p-1}$ and $\epsilon:=b-\frac1{p-1}>0$. The component of degree $d-1$ of $\tau_j\xi$ depends only on that of degree $d$ of $\xi$. Hence
\begin{equation}\label{eq:gain}
  \mathrm{pr}(L_B(b,c))\subset Y(b,c),\qquad\pi^{-1}\tau_j(L_B(b,c))\subset L_B(b,c+\epsilon),\qquad\mathcal V(L_B(b,c))\subset L_B(b,c+\epsilon).
\end{equation}

\begin{lemma}\label{lem:koszul-est}
Let $s_0,\dots,s_n\in(S_{B_K})_d$ with $\sum_jW_js_j=0$ and $\ord(s_j)\ge\varrho$ for a real number $\varrho$. Then there are $\zeta_{jk}\in(S_{B_K})_{d-1}$ with $\zeta_{jj}=0$, $\zeta_{kj}=-\zeta_{jk}$, $\ord(\zeta_{jk})\ge\varrho$ and $s_j=\sum_kW_k\zeta_{jk}$.
\end{lemma}
\begin{proof}
Let $a=\lceil(p-1)\varrho\rceil$. The elements $\pi^{-a}s_j$ lie in $(S_B)_d$ and satisfy the same relation. Since $H_1(\Kos(W;S_B))=0$ by Lemma~\ref{lem:koszul}(i), there are such $\zeta'_{jk}\in S_B$ for $\pi^{-a}s_j$, and we may take their components of degree $d-1$. Put $\zeta_{jk}:=\pi^a\zeta'_{jk}$.
\end{proof}

\begin{theorem}\label{thm:T5}
Let $(B,z)$ be a regular base, $b>\frac1{p-1}$ and $\epsilon=b-\frac1{p-1}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The series $\Pi:=\sum_{a\ge0}\mathrm{pr}\,\mathcal V^a$ and $Q_j:=\pi^{-1}\tau_j\sum_{a\ge0}\mathcal V^a$ converge on $L_B(b)$, and for all $c$
\[
  \Pi(L_B(b,c))\subset Y(b,c),\qquad Q_j(L_B(b,c))\subset L_B(b,c+\epsilon),\qquad\xi=\Pi\xi+\sum_jD_jQ_j\xi .
\]
On $S_{B_K}$ the sums are finite, and $\Pi$, $Q_j$ map $S_{B_K}$ into $Y_K$ and $S_{B_K}$.
\item $Y_K\cap\sum_jD_jL_B(b)=0$.
\item $\Pi$ is a continuous projector of $L_B(b)$ onto $Y_K$ with kernel $\sum_jD_jL_B(b)$, and $S_{B_K}=Y_K\oplus\sum_jD_jS_{B_K}$. The inclusion $S_{B_K}\subset L_B(b)$ induces isomorphisms
\begin{equation}\label{eq:H-as-L}
  H_B\ \cong\ L_B(b)\Big/\sum_jD_jL_B(b)\ \cong\ Y_K .
\end{equation}
\item Let $S_B^\pi:=\bigoplus_mB\,\pi^{\deg m}e_m$ and $Y^\pi:=\bigoplus_d\pi^dY_d$. Then $S^\pi_B=Y^\pi\oplus\sum_jD_jS_B^\pi$, and $\Hc_B$ is the isomorphic image of $Y^\pi$. The image of $L_B(b,0)$ in $H_B$ is contained in the image of $\bigoplus_d\pi^{\lceil(p-1)bd\rceil}Y_d$, hence in $\Hc_B$.
\item The same statements hold for the base $(B,z^p)$, that is for $L_B^\phi(b)$, $D_j^\phi$, $H_B^\phi$ and $H_B^{\phi,\circ}$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Let $\xi\in L_B(b,c)$. By \eqref{eq:gain} $\mathcal V^a\xi\in L_B(b,c+a\epsilon)$, so $\Xi:=\sum_a\mathcal V^a\xi$ converges in $L_B(b,c)$. Apply \eqref{eq:reduce} to $\mathcal V^a\xi$ and sum over $a<A$:
\[
  \xi-\mathcal V^A\xi=\mathrm{pr}\Bigl(\sum_{a<A}\mathcal V^a\xi\Bigr)+\sum_jD_j\Bigl(\pi^{-1}\tau_j\sum_{a<A}\mathcal V^a\xi\Bigr).
\]
Put $\Xi_A:=\sum_{a<A}\mathcal V^a\xi$, so $\Xi-\Xi_A\in L_B(b,c+A\epsilon)$. By \eqref{eq:gain} and Proposition~\ref{prop:estimates}(b), $\mathrm{pr}(\Xi-\Xi_A)$, $D_j\pi^{-1}\tau_j(\Xi-\Xi_A)$ and $\mathcal V^A\xi$ all lie in $L_B(b,c+A\epsilon)$. Since $\bigcap_AL_B(b,c+A\epsilon)=0$, the formula for $\xi$ follows. On $S_{B_K}$ the operator $\mathcal V$ lowers the degree by one.

(ii) \emph{Claim: if $v\in Y_K$ and $v=\sum_jD_jy_j$ with all $y_j\in L_B(b,c)$, then $v=\sum_jD_jy'_j$ with all $y'_j\in L_B(b,c+\epsilon)$.} Write $y_{j,d}$ for the component of degree $d$ of $y_j$, and $v_d$ for that of $v$. Then
\[
  v_d=\sum_j\delta_jy_{j,d}+\pi\sum_jW_jy_{j,d-1}\qquad(y_{j,-1}:=0).
\]
Applying $\mathrm{pr}$ gives $v_d=\mathrm{pr}(\sum_j\delta_jy_{j,d})$, so $\ord(v_d)\ge bd+c$. For $d\ge1$ put $\xi_d:=\sum_jW_jy_{j,d-1}=\pi^{-1}(v_d-\sum_j\delta_jy_{j,d})$. Then $\ord(\xi_d)\ge b(d-1)+c+\epsilon$. As $\mathrm{pr}(\xi_d)=0$, \eqref{eq:splitting} gives $\xi_d=\sum_jW_j\tau_j(\xi_d)$. Put
$s_j:=y_{j,d-1}-\tau_j(\xi_d)$. Then $\sum_jW_js_j=0$ and $\ord(s_j)\ge b(d-1)+c$. Lemma~\ref{lem:koszul-est} gives alternating $\zeta_{jk}^{(d)}$ of degree $d-2$ (zero for $d=1$) with
\[
  y_{j,d-1}=\tau_j(\xi_d)+\sum_kW_k\zeta_{jk}^{(d)},\qquad\ord(\zeta_{jk}^{(d)})\ge b(d-1)+c=b(d-2)+(c+b).
\]
Let $\zeta_{jk}:=\sum_{d\ge2}\zeta_{jk}^{(d)}\in L_B(b,c+b)$, which has one term in each degree, and $y'_j:=y_j-\pi^{-1}\sum_kD_k\zeta_{jk}$. The $D_j$ commute and $\zeta$ is alternating, so $\sum_jD_jy'_j=v$. The component of degree $d-1$ of $y'_j$ is
\[
  y_{j,d-1}-\sum_kW_k\zeta_{jk}^{(d)}-\pi^{-1}\sum_k\delta_k\zeta_{jk}^{(d+1)}=\tau_j(\xi_d)-\pi^{-1}\sum_k\delta_k\zeta_{jk}^{(d+1)},
\]
and both terms have $\ord\ge b(d-1)+c+\epsilon$. This proves the claim.

Now let $v\in Y_K\cap\sum_jD_jL_B(b)$, say $v=\sum_jD_jy_j$ with all $y_j\in L_B(b,c)$. Iterating the claim, $v\in\sum_jD_jL_B(b,c+a\epsilon)\subset L_B(b,c+(a-1)\epsilon)$ for all $a$. So all coefficients of $v$ have $\ord=\infty$, and $v=0$.

(iii) By (i) and (ii), $L_B(b)=Y_K\oplus\sum_jD_jL_B(b)$. For $y\in L_B(b)$ the element $\Pi(D_jy)=D_jy-\sum_kD_kQ_kD_jy$ lies in $Y_K\cap\sum_kD_kL_B(b)=0$. For $y\in Y_K$ we have $\mathcal Vy=0$, so $\Pi y=y$. Hence $\Pi$ is the projector. The finite form of (i) gives $S_{B_K}=Y_K+\sum_jD_jS_{B_K}$, and the sum is direct by (ii). This implies \eqref{eq:H-as-L}.

(iv) The maps $\mathrm{pr}$, $\pi^{-1}\tau_j$, $\mathcal V$ and $D_j$ preserve $S_B^\pi$. So the finite form of (i) gives $S_B^\pi=Y^\pi+\sum_jD_jS_B^\pi$, direct by (ii). If $x\in S_B^\pi\cap\sum_jD_jS_{B_K}$, then $\Pi x=0$ and $x=\sum_jD_jQ_jx\in\sum_jD_jS_B^\pi$. Hence $Y^\pi\cong S_B^\pi/\sum_jD_jS_B^\pi$ embeds into $H_B$, with image $\Hc_B$. If $\xi\in L_B(b,0)$, its class is that of $\Pi\xi=\sum_dy_d$ with $\ord(y_d)\ge bd$. As
$Y_d$ is a direct summand of $(S_B)_d$, $y_d\in\pi^{\lceil(p-1)bd\rceil}Y_d$, and $(p-1)b>1$.

(v) $(B,z^p)$ is a regular base by Lemma~\ref{lem:twist}.
\end{proof}

\subsection{The Dwork operator on cohomology}

\begin{theorem}\label{thm:T6}
Let $p$ be odd, $(B,z)$ a regular base and $b>\frac1{p-1}$. Put $b^*:=\frac{p-1}p$, so that $b^*=\frac1{p-1}+\kappa>\frac1{p-1}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\alpha$ maps $L_B(b)$ into $L_B^\phi(b^*)$ and $\sum_jD_jL_B(b)$ into $\sum_jD_j^\phi L_B^\phi(b^*)$. Via \eqref{eq:H-as-L} it induces a $B_K$-linear map
\[
  \alpha=\alpha_{(B,z)}\colon H_{(B,z)}\longrightarrow H_{(B,z^p)},
\]
which does not depend on $b$.
\item Let $\mathrm{aug}\colon\Shat_{B_K}\to B_K$ and $\mathrm{aug}^\phi\colon\Shat{}^\phi_{B_K}\to B_K$ take the coefficient at $m=0$. They vanish on $\sum_jD_j\Shat_{B_K}$ and $\sum_jD_j^\phi\Shat{}^\phi_{B_K}$, so they are defined on $H_{(B,z)}$ and $H_{(B,z^p)}$. One has $\mathrm{aug}[1]=1$ and $\mathrm{aug}^\phi\circ\alpha=\mathrm{aug}$.
\item $\alpha(\Hc_B)\subset H_B^{\phi,\circ}$.
\item Let $g\colon B\to B'$ be a homomorphism of $\cO$-algebras between regular bases with $g(z_k)=z'_k$. Then $H_{(B',z')}=H_{(B,z)}\otimes_BB'$, $H_{(B',z'^p)}=H_{(B,z^p)}\otimes_BB'$, and $\alpha_{(B',z')}=\alpha_{(B,z)}\otimes_BB'$.
\item If $B$ is a Frobenius base, $\alpha$ is a map $H_B\to\phi^*H_B$, and it maps $\Hc_B$ into $\phi^*\Hc_B$.
\item If $B$ is a differential base, $\alpha\circ\nabla_k=(\phi^*\nabla)_k\circ\alpha$ for $k=1,\dots,r$, where $(\phi^*\nabla)_k=p\nabla_k\otimes1+1\otimes\vth_k$.
\item For $(\cO,z=0)$ the operator $\Psi\circ\prod_i\theta(e_i)$ is defined on the formal completion $\prod_mKe_m$ of the Stanley--Reisner ring $K[\cT]$. Its restriction to $L_\cO(b)$ induces $\alpha_0:=\alpha_{(\cO,0)}$ on $H_0$ through the isomorphism \eqref{eq:H-as-L}; the quotient of the whole completion by the images of the $D_j$ is not $H_0$. One has $\alpha_0N_k=p\,N_k\alpha_0$. For $B_0=\cO[[z]]$, the reduction of $\alpha_{B_0}$ modulo $(z)$ is $\alpha_0$, where $\phi^*H/(z)\phi^*H=H\otimes_{B_K,\phi}K$ is identified with $H_0$ by $x\otimes1\mapsto x\bmod(z)$.
\end{enumerate}
\end{theorem}
\begin{proof}
We have $b^*-\frac1{p-1}=\kappa>0$ by \eqref{eq:kappa}. By \eqref{eq:alpha-est}, $\alpha(L_B(b,c))\subset L_B^\phi(b^*,c)$, since $pb\ge b^*$.

(a) By Proposition~\ref{prop:commute}(a), $\alpha(D_jy)=D_j^\phi(p\,\alpha(y))$ with $\alpha(y)\in L_B^\phi(b^*)$. So $\alpha$ induces a map between the quotients, which are $H_B$ and $H_B^\phi$ by Theorem~\ref{thm:T5}(iii),(v). For $b_1\le b_2$ we have $L_B(b_2)\subset L_B(b_1)$, and all identifications are induced by the inclusion of $S_{B_K}$; so the map does not depend on $b$.

(b) $\delta_jy$ and $W_jy$ have coefficient $0$ at $m=0$. The coefficient of $\Psi(\cF\xi)$ at $m=0$ is that of $\cF\xi$, which is $\lambda_0^{N+1}=1$ times that of $\xi$.

(c) Let $x\in\Hc_B$ be the class of $\xi\in S_B^\pi\subset L_B(\frac1{p-1},0)$. By \eqref{eq:alpha-est} with $b=\frac1{p-1}$, $\alpha(\xi)\in L_B^\phi(b^*,0)$, because $\frac p{p-1}>b^*$. By Theorem~\ref{thm:T5}(iv) for $(B,z^p)$ and the exponent $b^*$, its class lies in $H_B^{\phi,\circ}$.

(d) The coefficientwise map $g_*\colon\Shat_{B_K}\to\Shat_{B'_K}$ is a ring map that commutes with $\delta_j$, multiplication by $e_i$, and $\Psi$; it maps $\cF$ to $\cF$ and $L_B(b,c)$ into $L_{B'}(b,c)$. So $g_*\alpha=\alpha g_*$ and $g_*D_j=D_jg_*$. The identifications of the modules are right exactness of the tensor product. For $\xi\in S_{B_K}$ let $y:=\Pi^\phi(\alpha(\xi))\in S_{B_K}^\phi$, so
$\alpha(\xi)-y=\sum_jD_j^\phi y_j$ with $y_j\in L_B^\phi(b^*)$. Then $\alpha(g_*\xi)=g_*y+\sum_jD_j^\phi(g_*y_j)$, and by Theorem~\ref{thm:T5}(iii) for $(B',z'^p)$ its class is that of $g_*y$.

(e) This is \eqref{eq:phi-pull} and (c).

(f) $\DD_i$ preserves $L_B(b)$ and commutes with the $D_j$, so it acts on the quotient $H_B$, where $\nabla_k=\sum_ic_{k,i}\DD_i$. Similarly $\DD_i^\phi$ preserves $L_B^\phi(b^*)$ (as $b^*<1+\frac1{p-1}$) and commutes with the $D_j^\phi$ by \eqref{eq:DDphi-comm}, and $\sum_ic_{k,i}\DD_i^\phi$ induces $(\phi^*\nabla)_k$ by \eqref{eq:pullback-conn}. Now use Proposition~\ref{prop:commute}(b).

(g) At $z=0$ we have $S^\phi=S$ and $D_j^\phi=D_j$, and with $\vth_k=0$ also $\DD_i^\phi=p\,\DD_i$. The base $(\cO,0,\phi=\id,\vth=0)$ is a differential base, so (f) reads $\alpha_0N_k=pN_k\alpha_0$; recall that $\nabla_k$ acts on $H_0$ as $N_k$ (Theorem~\ref{thm:T4}(b)). The last statement is (d) for $B_0\to\cO$, $z\mapsto0$.
\end{proof}

At $z=0$ formula \eqref{eq:alpha-em} reads
\begin{equation}\label{eq:alpha0-em}
  \alpha_0(e_m)=\sum_u\lambda_u\,e_{(m+\rho(u))/p},\qquad u\in\N^{N+1},\ \supp(\psi(m)+u)\text{ a face},\ m+\rho(u)\in pM .
\end{equation}

\subsection{\texorpdfstring{$\alpha$}{alpha} is an isomorphism over \texorpdfstring{$\cO[[z]]\otimes K$}{O[[z]] tensor K}}
Let $\Lambda$ be the $K$-linear map on $R\otimes K$, and on $H_0=(R\otimes K)[1]$, that multiplies the part of degree $d$ by $p^d$. So $\Lambda(Q(N)[1])=Q(pN)[1]$. Put $s(\Delta):=\sum_dd\,h_d=\sum_dd\,\rank R_d$.

\begin{proposition}\label{prop:alpha0-tri}
There is $g\in R\otimes K$ with $g\equiv1$ modulo $R_{>0}\otimes K$ and $\alpha_0(Q(N)[1])=Q(pN)\,g\cdot[1]$ for all $Q\in K[N_1,\dots,N_r]$. So $\alpha_0$ is $\Lambda$ followed by multiplication by $g$; it is bijective, and $\det\alpha_0=p^{s(\Delta)}$.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:T4}(b) we may write $\alpha_0[1]=g[1]$, and $\alpha_0N_k=pN_k\alpha_0$ gives the formula. For the base $(\cO,0)$ we have $\mathrm{aug}(\DD_i\xi)=0$, because $\psi(0)_i=0$ and $e_i\xi$ has no term at $m=0$. So $\mathrm{aug}$ kills $(R_{>0}\otimes K)[1]$, and $\mathrm{aug}(Q(N)[1])=Q(0)$. By Theorem~\ref{thm:T6}(b) the constant term of $g$ is $1$. Multiplication by $g$ is unipotent, and
$\Lambda$ is diagonal in a homogeneous basis.
\end{proof}

\begin{lemma}\label{lem:ode-unit}
Let $x\in\cO[[z_1,\dots,z_r]]$ with $x(0)\neq0$ and $\vth_kx=\gamma_kx$ with $\gamma_k\in\cO[[z]]$ for $k=1,\dots,r$, where $\vth_k=z_k\partial/\partial z_k$. Then $x=x(0)\,y$ with $y\in1+(z)\cO[[z]]$.
\end{lemma}
\begin{proof}
\emph{One variable.} More generally let $x\in\cO[[t]]\otimes K$ with $x(0)=1$ and $tx'=\gamma x$, $\gamma\in\cO[[t]]$. We show $x\in\cO[[t]]$. Write $x=\pi^{-j}y$ with $y\in\cO[[t]]\smallsetminus\pi\cO[[t]]$ and suppose $j>0$. Then $y(0)=\pi^j$ is a non-zero element of $\pi\cO$. By the Weierstrass preparation theorem \cite[Ch.~IV, \S9]{Lang} $y=Ev$ with $v\in\cO[[t]]^\times$ and
$E=t^q+c_{q-1}t^{q-1}+\dots+c_0$, $c_i\in\pi\cO$, $q\ge1$ and $c_0\ne0$. From $ty'=\gamma y$ we get $tE'=\gamma_1E$ with $\gamma_1:=\gamma-tv'/v\in\cO[[t]]$. The polynomial $tE'-qE$ has degree $<q$ and equals $(\gamma_1-q)E$. If $xE=G$ with $x\in\cO[[t]]$ and $G$ a polynomial of degree $<q$, then modulo $\pi$ the series $\bar x\,t^q=\bar G$ has degree $<q$, so $\bar x=0=\bar G$; dividing by $\pi$ and repeating, $x=0$. Hence $tE'=qE$, that is $(i-q)c_i=0$ for $i<q$, and $c_0=0$, a contradiction.

\emph{Several variables.} Put $y:=x/x(0)$ and write $y=\pi^{-j}y_1$ with $y_1\in\cO[[z]]\smallsetminus\pi\cO[[z]]$. Suppose $j>0$, and let $\bar y_1\neq0$ be the reduction of $y_1$ in $\Fp[[z]]$. We choose positive integers $w_1,\dots,w_r$ with $\bar y_1(t^{w_1},\dots,t^{w_r})\ne0$. Let $d_0$ be the least total degree of a monomial occurring in $\bar y_1$, and let $b>d_0$ be an integer. The numbers
$\sum_kb^{k-1}\beta_k$ are pairwise different for the finitely many exponents $\beta$ of total degree $d_0$ occurring in $\bar y_1$. Let $\beta^*$ be the exponent with the least such number $s^*$, choose an integer $C>s^*$, and put $w_k:=C+b^{k-1}$. For $\beta\ne\beta^*$ of total degree $d_0$ we have $\sum w_k\beta_k>Cd_0+s^*=\sum w_k\beta^*_k$, and for $\beta$ of total degree at least $d_0+1$ we have
$\sum w_k\beta_k\ge C(d_0+1)>\sum w_k\beta_k^*$. So the coefficient of $t^{\sum w_k\beta^*_k}$ in $\bar y_1(t^w)$ is that of $z^{\beta^*}$ in $\bar y_1$. Now $x_1(t):=y(t^{w_1},\dots,t^{w_r})$ satisfies $x_1(0)=1$ and $tx_1'=\bigl(\sum_kw_k\gamma_k(t^w)\bigr)x_1$. By the first part $x_1\in\cO[[t]]$. But $x_1=\pi^{-j}y_1(t^w)$ with $y_1(t^w)\notin\pi\cO[[t]]$ and $j>0$, a contradiction.
\end{proof}

\begin{theorem}\label{thm:det}
Let $B_0=\cO[[z_1,\dots,z_r]]$ and let $A$ be the matrix of $\alpha\colon H\to\phi^*H$ in a $B_0$-basis of $\Hc$ and its pull-back. Then $A$ has entries in $B_0$, and $\det A=p^{s(\Delta)}\,y$ with $y\in1+(z)B_0$. In particular $\alpha\colon H\to\phi^*H$ is an isomorphism of $B_0\otimes K$-modules.
\end{theorem}
\begin{proof}
Let $\mathbf x$ be the basis (a row vector); it exists by Theorem~\ref{thm:T4}(c). $A$ has entries in $B_0$ by Theorem~\ref{thm:T6}(e), and $\nabla_k\mathbf x=\mathbf xG_k$ with $G_k$ over $B_0$. Theorem~\ref{thm:T6}(f) gives $AG_k=\vth_kA+p\,\phi(G_k)A$. By Jacobi's formula
\[
  \vth_k\det A=\Tr(\operatorname{adj}(A)\,\vth_kA)=\bigl(\Tr G_k-p\,\phi(\Tr G_k)\bigr)\det A .
\]
Modulo $(z)$ the bases $\mathbf x$ and $\phi^*\mathbf x$ give the same basis of $H_0$, so $\det A(0)=\det\alpha_0=p^{s(\Delta)}$ by Theorem~\ref{thm:T6}(g) and Proposition~\ref{prop:alpha0-tri}. Apply Lemma~\ref{lem:ode-unit}.
\end{proof}

%% file: sec5-constant.tex
\section{The constant term}\label{sec:constant}

In this section we compute $\alpha_0$, the value of the Dwork operator at $z=0$. By Proposition~\ref{prop:alpha0-tri} it is determined by $\alpha_0[1]$. The idea of the computation is not ours. Bai, Pomerleano and Seidel \cite[\S8]{BPS} insert the connection into
the Mahler-type series of $\Gamma_p(p\,\cdot)^{-1}$ and evaluate it on the classes of the toric divisors, which gives $\Gamma_p(T\PP_\Sigma)^{-1}$ in the Fano case. The link between $\Gamma_p$ and Dwork cohomology is older, see Dwork \cite{Dwork83} and Boyarsky \cite{Boyarsky}. For the cone over $\Delta$ there is one more class,
$n_0=-\sum_{i\ge1}n_i$, and its effect is that the terms linear in the $n_i$ cancel.

We use the base $(\cO,z=0)$, so $S:=S_{(K,0)}=K[\cT]$ is the Stanley--Reisner ring with basis $e^u$, $u\in\Phi:=\{u\in\N^{N+1}:\supp u\text{ is a face}\}$, and $e^u=0$ for $u\notin\Phi$. Then $\DD_i(e^u)=u_ie^u+\pi e_ie^u$ and $H_0=S/\sum_jD_jS=(R\otimes K)[1]$ with $\DD_i$ acting as $n_i$ (Theorem~\ref{thm:T4}(b)).

\subsection{The series \texorpdfstring{$G$}{G}}
Let $s(j,q)\in\Z$ be the Stirling numbers defined by $(X)_j=\sum_qs(j,q)X^q$, and put
\begin{equation}\label{eq:G}
  \mu_j:=\lambda_{pj}\,\pi^{-j},\qquad g_q:=\sum_{j\ge q}\mu_j\,s(j,q),\qquad G(X):=\sum_{q\ge0}g_q\,X^q .
\end{equation}
The next lemma shows that the $g_q$ are defined, and that $G$ is a rearrangement of $\sum_j\mu_j(X)_j$.

\begin{lemma}\label{lem:G}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\mu_j=\displaystyle\sum_{a=0}^j\frac{(-p)^a(-1)^{j-a}}{(pa)!\,(j-a)!}\in\Q$, and $\ord(\mu_j)\ge j\kappa$.
\item The series $g_q$ converge in $\Qp$, $\ord(g_q)\ge q\kappa$, and $g_0=1$. So $G\in\Qp[[X]]$ converges for $x\in\C_p$ with $\ord(x)>-\kappa$, and for such $x$ also $G(x)=\sum_j\mu_j\,(x)_j$.
\item If $A$ is a commutative $\Qp$-algebra and $y\in A$ satisfies $y^{e}=0$, put $G(y):=\sum_{q<e}g_qy^q$. The partial sums of $\sum_j\mu_j(Y)_j$ converge in $\Qp[Y]/(Y^e)$, coefficient by coefficient, to $\sum_{q<e}g_qY^q$, whose value at $y$ is $G(y)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $\lambda_{pj}=\sum\pi^{a'+b'}(-1)^{b'}/(a'!\,b'!)$ over $a'+pb'=pj$. Here $a'=pa$, $a+b'=j$, and $\pi^{pa+b'}=\pi^{(p-1)a}\pi^j=(-p)^a\pi^j$. By Lemma~\ref{lem:dwork-bound}, $\ord(\mu_j)\ge pj\frac{p-1}{p^2}-\frac j{p-1}=j\kappa$.
(b) As $\kappa>0$ and $s(j,q)\in\Z$, the first statements are clear; $s(j,0)=0$ for $j\ge1$ and $\mu_0=1$. The family $\mu_js(j,q)x^q$ $(q\le j)$ has $\ord\ge j\min(\kappa,\kappa+\ord x)\to\infty$, so it can be summed in either order.
(c) $(Y)_j\equiv\sum_{q<e}s(j,q)Y^q$ modulo $Y^e$.
\end{proof}

\begin{proposition}\label{prop:G-gamma}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $G(a)=\dfrac{(-p)^a\,a!}{(pa)!}=\dfrac1{\Gamma_p(pa)}$ for integers $a\ge0$, and $G(x)=\dfrac1{\Gamma_p(px)}$ for all $x\in\Zp$.
\item $G(X)\,G(-X)=1$ in $\Qp[[X]]$.
\item The power series $G(-X/p)$ converges for $\ord(x)>\frac1p+\frac1{p-1}$, a disc that contains $p\Zp$, and it equals $\Gamma_p(x)$ for $x\in p\Zp$. It is the only power series with a positive radius of convergence that agrees with $\Gamma_p$ on $p^a\Zp$ for some $a$.
\item $\log G(X)=-p\,\Gamma_p'(0)\,X+\displaystyle\sum_{k\ge3\ \mathrm{odd}}\frac{p^k\zeta_p(k)}k\,X^k$ in $\Qp[[X]]$, with $\zeta_p(k)$ defined by \eqref{eq:zetap}. Here $\log\Gamma_p(x)=\sum_{a\ge1}\frac{(-1)^{a-1}}a(\Gamma_p(x)-1)^a$, which converges for $x\in p\Zp$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) By Lemma~\ref{lem:G}(b), $G(a)=\sum_{j\le a}\mu_j\,a!/(a-j)!$. In $K[[x]]$ we have $\exp(\pi x)=\theta(x)\exp(\pi x^p)$. The coefficient of $x^{pa}$ gives $\pi^{pa}/(pa)!=\sum_{j=0}^a\lambda_{pj}\pi^{a-j}/(a-j)!$. Multiply by $a!\,\pi^{-a}$ to get $G(a)=\pi^{(p-1)a}a!/(pa)!=(-p)^aa!/(pa)!$. From $\Gamma_p(0)=1$ and
the functional equations, $\Gamma_p(m)=(-1)^m\prod_{0<k<m,\,p\nmid k}k$ for $m\ge1$. For $m=pa$ the product is $(pa)!/(p^aa!)$, and $(-1)^{pa}=(-1)^a$ since $p$ is odd. On $\Zp$ both $G$ and $x\mapsto1/\Gamma_p(px)$ are continuous, and they agree on the dense subset $\N$.

(b) Put $P(X):=G(X)G(-X)-1=\sum P_qX^q$; then $\ord(P_q)\ge q\kappa\ge0$. For $x\in\Zp$ we have $P(x)=1/(\Gamma_p(px)\Gamma_p(-px))-1=0$ by the remark after Quoted result~\ref{q:gamma}. If $P\neq0$, let $q$ be minimal with $P_q\ne0$. From $0=P(p^a)=p^{aq}\bigl(P_q+\sum_{q'>q}P_{q'}p^{a(q'-q)}\bigr)$ we get $\ord(P_q)\ge a$ for all $a\in\N$, a contradiction.

(c) $\ord(x/p)>-\kappa$ means $\ord(x)>1-\kappa=\frac1p+\frac1{p-1}$, and $1-\kappa<1$. For $x\in p\Zp$, $\Gamma_p(x)=1/G(x/p)=G(-x/p)$ by (a) and (b). For uniqueness let $f=\sum f_qx^q$ converge for $\ord(x)\ge a_0$ and vanish at $p^a$ for all large $a$. There is $C$ with $\ord(f_q)\ge-C-qa_0$. If $f\ne0$, let $q$ be minimal with
$f_q\ne0$. For $a>a_0$ the sum $\sum_{q'>q}f_{q'}p^{a(q'-q)}$ has $\ord\ge(a-a_0)-C-qa_0$, which tends to $\infty$ with $a$; so $\ord(f_q)=\infty$, a contradiction.

(d) Let $\ell(X)=\sum_{q\ge1}\ell_qX^q:=\log G(X)$, a formal power series. By (b), $\ell(X)+\ell(-X)=0$, so $\ell_q=0$ for even $q$. Since $\ord(g_q)\ge q\kappa$, one has $\ord(\ell_q)\ge q\kappa-\log_pq$, the series $\ell$ converges for $\ord(x)>-\kappa$, and there $\ell(x)=\log G(x)$; the exchange of summations is allowed because the double family
$(-1)^{a-1}\frac1ag_{q_1}\cdots g_{q_a}x^{q_1+\dots+q_a}$ tends to $0$. For $\ord(y)>-\kappa$ we have $\ord(G(y)-1)\ge\min(\kappa,\kappa+\ord y)>0$, so by (c) $\log\Gamma_p$ is defined on $p\Zp$, and $\log\Gamma_p(x)=\ell(-x/p)=-\sum_{q\text{ odd}}\ell_qp^{-q}x^q$ near $0$, and the coefficients of such an expansion are unique by the argument in (c). Comparison with \eqref{eq:zetap} gives $\ell_1=-p\,\Gamma_p'(0)$ and $\ell_k=p^k\zeta_p(k)/k$ for odd $k\ge3$.
\end{proof}

In particular the expansion \eqref{eq:zetap} exists, it holds on $p\Zp$, and $\zeta_p(k)\in\Qp$.

\subsection{The value \texorpdfstring{$\alpha_0[1]$}{alpha0[1]}}

By \eqref{eq:alpha0-em} for $m=0$ (or directly, since $\Psi(e^u)=e^{u/p}$ for $u\in p\,\Phi$ and $\Psi(e^u)=0$ for the other $u\in\Phi$),
\begin{equation}\label{eq:alpha01}
  \alpha_0(1)=\sum_{j\in\N^{N+1}}\lambda_{pj}\,e^j=\prod_{i=0}^N\Bigl(\sum_{j\ge0}\lambda_{pj}\,e_i^j\Bigr),
\end{equation}
where $\lambda_{pj}=\prod_i\lambda_{pj_i}$ and the terms with $j\notin\Phi$ vanish.

\begin{proposition}\label{prop:alpha01}
$\alpha_0[1]=\prod_{i=0}^NG(n_i)\cdot[1]$ in $H_0=(R\otimes K)[1]$.
\end{proposition}
\begin{proof}
Put $\mu_j:=\prod_i\mu_{j_i}$ for $j\in\N^{N+1}$. By Lemma~\ref{lem:falling},
\begin{equation}\label{eq:tj}
  t_j:=\lambda_{pj}e^j=\mu_j\,\pi^{|j|}e^j=\mu_j\prod_{i=0}^N(\DD_i)_{j_i}\cdot1 .
\end{equation}
Fix $b$ with $\frac1{p-1}<b<\frac{p-1}p$, which is possible as $\kappa>0$, and let $L(b,c)$, $L(b)$ be the spaces \eqref{eq:Lbc} for $(\cO,0)$. Then $t_j\in L\bigl(b,|j|(\frac{p-1}p-b)\bigr)$. So the partial sums $\sum_{|j|\le J}t_j$ converge to $\alpha_0(1)$ in the norm of $L(b)$.

\emph{Continuity.} Let $\mathrm{q}\colon L(b)\to L(b)/\sum_jD_jL(b)=H_0$ be the quotient map \eqref{eq:H-as-L}. In Theorem~\ref{thm:T6}(a), $\alpha_0[1]$ is the class of $\alpha_0(1)\in L(b^*)\subset L(b)$ in $L(b^*)/\sum_jD_jL(b^*)$, $b^*=\frac{p-1}p$. The identifications \eqref{eq:H-as-L} for $b$ and $b^*$ are both induced by the inclusion of $S$, and $\Pi$ is given by the same series on both spaces; so $\alpha_0[1]=\mathrm q(\alpha_0(1))$. We claim that there is a constant $C$ such that for $\xi\in L(b,c)$ all coordinates of $\mathrm q(\xi)$ in a fixed $K$-basis of $H_0$ have $\ord\ge c-C$. By Theorem~\ref{thm:T5}, $\mathrm q(\xi)$ is the class of $\Pi\xi\in Y(b,c)$. The module $Y$ is free over the discrete
valuation ring $\cO$, say with basis $y_1,\dots,y_V$, and the $[y_a]$ are a basis of $H_0$. The $y_a$ are linearly independent finite combinations of monomials, so there are $u^{(1)},\dots,u^{(V)}\in\Phi$ such that the $V\times V$ matrix of the coefficients of $e^{u^{(b')}}$ in $y_a$ is invertible. The coefficients of $\Pi\xi$ at these monomials have $\ord\ge c$. So the claim holds with $-C$ the least $\ord$ of an entry of the
inverse matrix.

\emph{Computation.} By Proposition~\ref{prop:estimates}(b) $\DD_i$ maps $L(b)$ into itself, and it commutes with the $D_j$. So it induces an endomorphism of $L(b)/\sum_jD_jL(b)$. The map from $S$ to this quotient is onto, and on classes of elements of $S$ the endomorphism is $n_i$. Hence $\mathrm q\circ\DD_i=n_i\circ\mathrm q$ on $L(b)$. By the continuity of $\mathrm q$ and \eqref{eq:tj}
\[
  \alpha_0[1]=\mathrm q(\alpha_0(1))=\lim_{J\to\infty}\sum_{|j|\le J}\mu_j\prod_i(n_i)_{j_i}\cdot[1].
\]
Since $n_i^{n+1}=0$ (Theorem~\ref{thm:T2a}), each summand equals $\sum_{q}\bigl(\prod_i\mu_{j_i}s(j_i,q_i)\bigr)\prod_in_i^{q_i}$ with $q$ running over the finite set $\{0,\dots,n\}^{N+1}$. For fixed $q$ the family $\bigl(\prod_i\mu_{j_i}s(j_i,q_i)\bigr)_j$ has $\ord\ge|j|\kappa$ and its sum is $\prod_ig_{q_i}$. So the limit is $\sum_q\prod_ig_{q_i}n_i^{q_i}=\prod_iG(n_i)$.
\end{proof}

The index $i=0$ is treated like the others: $\cF$ contains the factor $\theta(e_0)$, and $0$ is a vertex of every maximal simplex. What is special about $n_0$ is its value.

\subsection{The \texorpdfstring{$p$}{p}-adic Gamma class}

\begin{definition}\label{def:Gam}
$P_k:=\sum_{i=0}^Nn_i^k\in R_k$, and
\[
  \Gam:=\exp\Bigl(\sum_{\substack{k\text{ odd}\\3\le k\le n}}\frac{\zeta_p(k)}k\,P_k\Bigr)\in R\otimes\Qp .
\]
\end{definition}

\begin{theorem}\label{thm:T7}
For every odd $p$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Gam=\prod_{i=0}^N\dfrac1{\Gamma_p(n_i)}$, where $\Gamma_p$ stands for its Taylor series $G(-X/p)$ at $0$, evaluated at the nilpotent elements $n_i$; and $\prod_{i=0}^NG(n_i)=\prod_{i=0}^N\dfrac1{\Gamma_p(p\,n_i)}=\Lambda(\Gam)$.
\item On $H_0=(R\otimes K)[1]$ we have $\alpha_0=\Lambda\circ\Gam$, that is
\[
  \alpha_0\bigl(Q\,[1]\bigr)=\Lambda(\Gam\,Q)\,[1]\qquad(Q\in R\otimes K).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Evaluation at nilpotent elements is a ring homomorphism on power series, so by Proposition~\ref{prop:G-gamma}(d), with $\ell_q$ the coefficients of $\log G$,
\[
  \prod_iG(n_i)=\exp\Bigl(\sum_{q=1}^n\ell_qP_q\Bigr).
\]
Here $\ell_q=0$ for even $q$. Next, $P_1=\sum_in_i=0$ by \eqref{eq:niNk}, which removes the term with $\Gamma_p'(0)$. Finally $\ell_k=p^k\zeta_p(k)/k$ for odd $k\ge3$, and $P_k=0$ for $k>n$. As $\Lambda$ is a ring automorphism of $R\otimes K$ that multiplies $P_k$ by $p^k$, the result is $\Lambda(\Gam)$. The formula for $\Gam$ follows in the same way from \eqref{eq:zetap}.

(b) By Theorem~\ref{thm:T6}(g), $\alpha_0(Q(N)[1])=Q(pN)\,\alpha_0[1]=\Lambda(Q)\Lambda(\Gam)[1]$, by Proposition~\ref{prop:alpha01} and (a).
\end{proof}

No hypothesis on $p$ other than $p\ne2$ enters; for example $p\le n$ is allowed. The first cases are
\[
\begin{array}{@{}ll@{}}
n=2: & \Gam=1;\\[2pt]
n=3,4: & \Gam=1+\zeta_p(3)\,c_3,\qquad c_3:=\tfrac13P_3=\tfrac13\sum_{i=0}^Nn_i^3;\\[2pt]
n=5: & \Gam=1+\zeta_p(3)\,c_3+\zeta_p(5)\,\tfrac15P_5;\\[2pt]
n=6: & \Gam=1+\zeta_p(3)\,c_3+\zeta_p(5)\,\tfrac15P_5+\tfrac12\zeta_p(3)^2\,c_3^2 .
\end{array}
\]
Since $P_1=0$, Newton's identities give $\frac13P_3=\mathsf e_3$ and $\frac15P_5=\mathsf e_5-\mathsf e_2\mathsf e_3$, where $\mathsf e_k$ is the $k$-th elementary symmetric function of $n_0,\dots,n_N$. In particular $c_3\in R$.

\begin{remark}\label{rem:conventions-gamma}
For odd $k$ we have $n_0^k=-(\sum_{i\ge1}n_i)^k$, so $P_k=\sum_{i\ge1}n_i^k-\bigl(\sum_{i\ge1}n_i\bigr)^k$. If $\iota\colon X\to\PP_\Sigma$ is a smooth anticanonical hypersurface, then $\iota^*P_k=k!\,\ch_k(T_X)$ for odd $k$, as we recall in Section~\ref{ss:chern}. So $\iota^*\Gam$ is
\[
  \exp\Bigl(\sum_{k\ge3\text{ odd}}(k-1)!\,\zeta_p(k)\,\ch_k(T_X)\Bigr).
\]
This is a $p$-adic analogue of the Gamma class of $X$ without the terms that involve Euler's constant and the even zeta values. With $\Gamma(1+x)=\exp(-\gamma x+\sum_{k\ge2}(-1)^k\frac{\zeta(k)}kx^k)$ the Gamma class of the tangent bundle contains
$-\zeta(3)c_3$, and that of the cotangent bundle $+\zeta(3)c_3$; so $\Gam$ corresponds to the cotangent bundle, or to the inverse of a class of the tangent bundle. For the terms with odd $k$ these two readings agree. In the notation of Bai, Pomerleano and Seidel, $\Gam$ is the restriction of $\Gamma_p(T\PP_\Sigma)^{-1}$ times
the factor of $n_0$, that is, $\Gamma_p(T_X)^{-1}$.
\end{remark}

%% file: sec6-interior.tex
\section{The frame, the interior part and the main theorem}\label{sec:interior}

Throughout this section $B_0=\cO[[z_1,\dots,z_r]]$ with $\phi(z_k)=z_k^p$ and $\vth_k=z_k\partial/\partial z_k$, and we write
\[
  \cA:=\cO[[z]]\otimes_{\cO}K,\qquad H=H_{B_0},\qquad\Hhat:=H\otimes_{\cA}K[[z]],\qquad R_K:=R\otimes K .
\]
$\cA$ is the ring of power series over $K$ with bounded coefficients. It is a noetherian domain contained in $K[[z]]$. Since $\cA/(z)^j=K[z]/(z)^j$ for all $j$, the ring $K[[z]]$ is the $(z)$-adic completion of $\cA$, so it is flat over $\cA$.

The derivations $\vth_k$ extend to $K[[z]]$, and $\nabla_k$ extends to $\Hhat$ by $\nabla_k(x\otimes c)=\nabla_kx\otimes c+x\otimes\vth_kc$. We put $\phi^*\Hhat:=\phi^*H\otimes_\cA K[[z]]$, with $(\phi^*\nabla)_k$ extended in the same way. The map $\phi\colon\cA\to\cA$ is finite and free, with the basis $z^\beta$, $0\le\beta_k<p$, so $\phi^*$ is exact. As $\phi(z_k)=z_k^p$, we have $\phi^*H/(z)\phi^*H=H/(z)H=H_0$. The \emph{reduction modulo $(z)$} of a map $H\to\phi^*H$ is the
induced endomorphism of $H_0$.

Fix $\cB$ as in Theorem~\ref{thm:T4}(d). The elements $\nabla^\beta[1]$ $(\beta\in\cB)$ are an $\cA$-basis of $H$ and a $K[[z]]$-basis of $\Hhat$. We identify $H_0=H/(z)H$ with $R_K$ by $Q\,[1]\leftrightarrow Q$; the residue of $\nabla_k$ is multiplication by the nilpotent element $N_k$. Matrices act on columns, so the columns of a matrix are the images of
the basis vectors. Let $A_k$ be the matrix of $\nabla_k$ in the basis $\nabla^\beta[1]$; it has entries in $B_0$, and $A_k(0)$ is the matrix of $N_k$ in the basis $N^\beta$. For $d\in\Z^r$ put $|d|=\sum d_k$ and
\[
  \ell(d):=\sum_kd_k\ell^{(k)}\in\LL,\qquad\text{so}\quad\ell(d)_i=\ell_i\cdot d .
\]

\subsection{The Frobenius method}

\begin{proposition}\label{prop:frame}
There is a unique $K[[z]]$-linear map $T\colon R_K[[z]]\to\Hhat$ with $T\equiv\id$ modulo $(z)$ and
\begin{equation}\label{eq:T}
  \nabla_k\circ T=T\circ(\vth_k+N_k)\qquad(k=1,\dots,r).
\end{equation}
It is an isomorphism.
\end{proposition}
\begin{proof}
In the bases $N^\beta$ and $\nabla^\beta[1]$, \eqref{eq:T} reads $E_k(T):=\vth_kT+A_kT-TN_k=0$. Write $T=\sum_dz^dT_d$ and $A_k=\sum_dz^dA_{k,d}$ with $A_{k,0}=N_k$. The coefficient of $z^d$ in $E_k(T)$ is
\[
  (d_k+\operatorname{ad}N_k)\,T_d+C_{k,d},\qquad C_{k,d}:=\sum_{0\ne d'\le d}A_{k,d'}T_{d-d'} .
\]
Here $\operatorname{ad}N_k$ is a difference of two commuting nilpotent operators, so it is nilpotent, and $d_k+\operatorname{ad}N_k$ is invertible if $d_k\ne0$.

\emph{Uniqueness.} $T_0=1$. For $d\ne0$ choose $k$ with $d_k\neq0$; then $T_d$ is determined by the $T_{d'}$ with $|d'|<|d|$.

\emph{Existence.} For a matrix $Y$ over $K[[z]]$ put $\nabla'_kY:=\vth_kY+A_kY-YN_k$. The $\nabla_k$ commute, that is $\vth_jA_k-\vth_kA_j+[A_j,A_k]=0$, and the $N_k$ commute; hence the $\nabla'_k$ commute. Start with $T_0=1$, for which the coefficient of $z^0$ in every $E_k$ is $0$. Suppose that $T_{d'}$ is constructed for $|d'|<a$ such that all $E_k$ vanish in degrees $<a$. For each $d$ with
$|d|=a$ choose $k=k(d)$ with $d_k\ne0$ and let $T_d$ be the solution of $(d_k+\operatorname{ad}N_k)T_d+C_{k,d}=0$. Let $Y:=\sum_{|d'|\le a}z^{d'}T_{d'}$ and $E_{k'}:=\nabla'_{k'}Y$. The coefficients of $E_{k'}$ vanish in degrees $<a$, so from $\nabla'_kE_{k'}=\nabla'_{k'}E_k$ we get
\[
  (d_k+\operatorname{ad}N_k)E_{k',d}=(d_{k'}+\operatorname{ad}N_{k'})E_{k,d}=0,\qquad k=k(d),
\]
and $E_{k',d}=0$ for all $k'$. Finally $T\equiv1$ modulo $(z)$ is invertible.
\end{proof}

For $x$ nilpotent in a $\Q$-algebra and $a\in\Z$ let
\[
  \gfun(x;a):=\prod_{j=1}^a(x+j)^{-1}\ (a\ge0),\qquad\gfun(x;a):=\prod_{j=a+1}^0(x+j)\ (a<0).
\]
Then $(x+a)\gfun(x;a)=\gfun(x;a-1)$ for all $a\in\Z$, so $(x+a)_j\,\gfun(x;a)=\gfun(x;a-j)$ for $j\ge0$. For $a<0$, $\gfun(x;a)$ is divisible by $x$; for $a\ge0$ it is a unit.

\begin{proposition}\label{prop:I}
For $d\in\Z^r$ put $I_d:=\prod_{i=0}^N\gfun(n_i;\ell_i\cdot d)\in R\otimes\Q$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\{i:\ell_i\cdot d<0\}$ is not a face, then $I_d=0$. If it is a face, then $d\in\N^r$ and $\ell_0\cdot d\le0$.
\item $T^{-1}[1]=I(z):=\sum_{d\in\N^r}I_d\,z^d$, and $T^{-1}\bigl(P(\nabla)[1]\bigr)=P(\vth+N)\,I$ for every polynomial $P$ in $r$ variables with coefficients in $K[[z]]$, written on the left.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) $I_d$ is divisible by $\prod_{i:\ell_i\cdot d<0}n_i$, which vanishes in $R$ if the index set is not a face. Suppose it is a face. Write $\ell(d)=\ell^+-\ell^-$ with $\ell^\pm\in\N^{N+1}$ of disjoint supports. Then $\rho(\ell^+)=\rho(\ell^-)$ and $\supp\ell^-$ is a face, so $\ell^-=\psi(\rho(\ell^+))$ and $\ell(d)=\rel(\ell^+)$. As the basis is admissible, $d=\nu(\ell^+)\in\N^r$, and $\ell_0\cdot d\le0$ by
Theorem~\ref{thm:T1}(d).

(b) By Lemma~\ref{lem:falling} for $\varpi=\pi$ the equations \eqref{eq:box} hold in $H$, and by \eqref{eq:T}, $T^{-1}\circ(\ell_i\cdot\nabla)=\ell_i\cdot(\vth+N)\circ T^{-1}$. Applying the $K[[z]]$-linear map $T^{-1}$ to \eqref{eq:box} we see that $J:=T^{-1}[1]=\sum_dJ_dz^d$, $d\in\N^r$, satisfies $J_0=1$ and, for all $u\in\N^{N+1}$ with $u':=\psi(\rho(u))$,
\begin{equation}\label{eq:box-J}
  \prod_i\bigl(\ell_i\cdot(\vth+N)\bigr)_{u_i}J=z^{\nu(u)}\prod_i\bigl(\ell_i\cdot(\vth+N)\bigr)_{u'_i}J .
\end{equation}
As $\ell_i\cdot(\vth+N)$ acts on $z^dx$, $x\in R_K$, as $n_i+\ell_i\cdot d$, this means
\begin{equation}\label{eq:rec}
  \prod_i(n_i+\ell_i\cdot d)_{u_i}J_d=\prod_i\bigl(n_i+\ell_i\cdot(d-\nu(u))\bigr)_{u'_i}J_{d-\nu(u)}\qquad(J_{d'}:=0\text{ for }d'\notin\N^r).
\end{equation}
The elements $I_d$ satisfy \eqref{eq:rec}: with $\ell=\ell(d)$, both sides equal $\prod_i\gfun(n_i;\ell_i-u_i)$, because $\ell(d-\nu(u))=\ell-u+u'$; and $I_{d'}=0$ for $d'\notin\N^r$ by (a).

The system \eqref{eq:rec} with $J_0=1$ has only one solution. Let $0\ne d\in\N^r$, write $\ell(d)=\ell^+-\ell^-$ as above, and take $u=\ell^+$. The factor on the left is $\prod_{i:\ell_i>0}\prod_{j=1}^{\ell_i}(n_i+j)$, a unit of $R_K$. The support of $\ell^+$ is not a face: otherwise $\ell^+=\psi(\rho(\ell^-))$ and $\rel(\ell^-)=-\ell(d)$, so $-d\in\N^r$ and $d=0$. Hence $0\neq\nu(u)\in\N^r$ by Theorem~\ref{thm:T1}(c), and
$J_d$ is determined by $J_{d-\nu(u)}$. Induct on $|d|$. So $J=I$. The last formula follows from \eqref{eq:T}.
\end{proof}

Let $\cL:=K[[z]][\log z_1,\dots,\log z_r]$, a polynomial ring in $r$ symbols with $\vth_k\log z_j=\delta_{kj}$, and
$z^N:=\exp(\sum_kN_k\log z_k)$, a finite sum. For $\lambda\in\Hom_K(R_K,K)$, extended $\cL$-linearly, put
\begin{equation}\label{eq:y}
  y_\lambda(x):=\lambda\bigl(z^N\,T^{-1}x\bigr)\in\cL\qquad(x\in H).
\end{equation}
In particular $y_\lambda([1])=\lambda\bigl(\sum_dI_dz^{d+N}\bigr)$, the solutions of the hypergeometric system \eqref{eq:box} given by the Frobenius method; for such series with values in the ring $R$ see Stienstra \cite{Stienstra97}.

\begin{proposition}\label{prop:solutions}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $y_\lambda$ is $\cA$-linear and $y_\lambda(\nabla_kx)=\vth_k\,y_\lambda(x)$.
\item If $\lambda$ runs through a basis of $\Hom_K(R_K,K)$, the $V$ functions $y_\lambda([1])$ are linearly independent over $K$.
\item Every $\cA$-linear map $y\colon H\to\cL$ with $y\circ\nabla_k=\vth_k\circ y$ for all $k$ is $y_\lambda$ for a unique $\lambda$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) $\vth_k(z^Nx)=z^N(\vth_k+N_k)x$, so $z^NT^{-1}\nabla_kx=\vth_k(z^NT^{-1}x)$. (b) If $y_\lambda([1])=0$, then $y_\lambda(\nabla^\beta[1])=\vth^\beta y_\lambda([1])=0$, so $y_\lambda=0$ on $\Hhat$ and $\lambda(z^Nx)=0$ for all $x\in R_K$. The term without logarithms gives $\lambda=0$. (c) Extend $y$ to a $K[[z]]$-linear map on $\Hhat$ and then to an $\cL$-linear map on $\Hhat\otimes_{K[[z]]}\cL$. With $\nabla_k$ extended by $\vth_k$ on $\cL$, the relation $y\circ\nabla_k=\vth_k\circ y$ still holds, by the Leibniz rule, and \eqref{eq:T} holds for the $\cL$-linear extension of $T$. For $x\in R_K$ we have $\nabla_k(Tz^{-N}x)=T(\vth_k+N_k)(z^{-N}x)=0$, so
$c(x):=y(Tz^{-N}x)$ is killed by all $\vth_k$. The kernel of $\vth_1,\dots,\vth_r$ on $\cL$ is $K$: if $f=\sum_af_a(\log z)^a$ is in the kernel and $a$ is of maximal total degree with $f_a\ne0$, then $f_a\in K$; if some $a_k>0$, the coefficient of $(\log z)^{a-\eps_k}$ gives $\vth_kf_{a-\eps_k}+a_kf_a=0$, which is impossible because $\vth_k$ of a power series has no
constant term. So $c\in\Hom_K(R_K,K)$. For $x\in H$ write $z^NT^{-1}x=\sum_\beta f_\beta N^\beta$ with $f_\beta\in\cL$. Then $x=\sum_\beta f_\beta\,Tz^{-N}N^\beta$ and $y(x)=\sum_\beta f_\beta\,c(N^\beta)=y_c(x)$. Uniqueness follows as in (b).
\end{proof}

\begin{proposition}\label{prop:rigid}
Let $\phi^*T\colon R_K[[z]]\to\phi^*\Hhat$ be the map with matrix $T(z^p)$ in the bases $N^\beta$ and $\nabla^\beta[1]\otimes1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $(\phi^*\nabla)_k\circ\phi^*T=\phi^*T\circ(\vth_k+pN_k)$.
\item Every $\cA$-linear map $\alpha'\colon H\to\phi^*H$ with $\alpha'\circ\nabla_k=(\phi^*\nabla)_k\circ\alpha'$ for all $k$ is $(\phi^*T)\circ\alpha'_0\circ T^{-1}$, where $\alpha'_0$ is its reduction modulo $(z)$, and $\alpha'_0N_k=pN_k\alpha'_0$.
\item With $\phi(\log z_k):=p\log z_k$ on $\cL$ and $y_\lambda(z^p)\colon\phi^*H\to\cL$, $x\otimes c\mapsto c\,\phi(y_\lambda(x))$, one has $y_\lambda(z^p)\circ\alpha'=y_{\lambda\circ\alpha'_0}$ for such $\alpha'$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) The matrix of $(\phi^*\nabla)_k$ is $pA_k(z^p)$, and $\vth_k(T(z^p))=p(\vth_kT)(z^p)=p(TN_k-A_kT)(z^p)$.
(b) $\Xi:=(\phi^*T)^{-1}\alpha'T$ satisfies $\vth_k\Xi+pN_k\Xi-\Xi N_k=0$. So its coefficients satisfy $d_k\Xi_d=-(pN_k\Xi_d-\Xi_dN_k)$. The operator $X\mapsto pN_kX-XN_k$ is nilpotent, hence $\Xi_d=0$ if some $d_k\ne0$. Thus $\Xi=\Xi_0=\alpha'_0$, and $d=0$ gives the last formula.
(c) We have $y_\lambda(z^p)(x')=\lambda(z^{pN}(\phi^*T)^{-1}x')$ and $\alpha'_0z^N=z^{pN}\alpha'_0$. So $y_\lambda(z^p)(\alpha'x)=\lambda(z^{pN}\alpha'_0T^{-1}x)=(\lambda\circ\alpha'_0)(z^NT^{-1}x)$.
\end{proof}

$B_0$ is a differential base (Corollary~\ref{cor:B0}(a)), so by Theorem~\ref{thm:T6}(e),(f) $\alpha\colon H\to\phi^*H$ is horizontal. Its reduction modulo $(z)$ is $\alpha_0$ by Theorem~\ref{thm:T6}(g), and $\alpha_0=\Lambda\circ\Gam$ by Theorem~\ref{thm:T7}(b). Hence over $K[[z]]$
\begin{equation}\label{eq:alpha-frame}
  \alpha=(\phi^*T)\circ\alpha_0\circ T^{-1},\qquad\alpha_0=\Lambda\circ\Gam .
\end{equation}

\subsection{The interior part}\label{ss:interior}
The monomials $e_m$ with $\psi(m)_0\ge1$ are those for which $m$ lies in the interior of $C$, and they span the ideal $e_0S_{\cA}$ of $S_{\cA}$. Let
\begin{equation}\label{eq:Hplus}
  H^+:=\text{image of }e_0S_{\cA}\text{ in }H,\qquad\omega:=[\pi e_0]=\DD_0[1]=(\ell_0\cdot\nabla)[1]\in H^+ .
\end{equation}
Up to a constant $\omega$ is the class of the form whose residue is the holomorphic $(n-1)$-form of the family $f=0$.

\begin{proposition}\label{prop:Hplus-gen}
$H^+$ is stable under the $\nabla_k$, and $H^+=\sum_{\beta\in\N^r}\cA\,\nabla^\beta\omega$. It is a finitely generated $\cA$-module.
\end{proposition}
\begin{proof}
$\tvth_i$ is a derivation with $\tvth_i(e_0)=\delta_{i0}e_0$, so $\DD_i(e_0x)=e_0(\DD_i+\delta_{i0})x$. Hence $e_0S_\cA$ is stable under the $\DD_i$, and $H^+$ is stable under the $\nabla_k$. Next, $e_0S_\cA$ is spanned by the elements $e_0e_m=e^{\psi(m)+\eps_0}$, because $0$ lies in every maximal simplex. Lemma~\ref{lem:falling} for $u+\eps_0$ gives, with $(X)_{u_0+1}=(X-1)\cdots(X-u_0)\cdot X$,
\[
  \pi^{|u|+1}e_0e^u=\prod_{i\ge1}(\DD_i)_{u_i}\prod_{j=1}^{u_0}(\DD_0-j)\,(\pi e_0).
\]
So $[e_0e^u]\in K[\nabla_1,\dots,\nabla_r]\,\omega$. The ring $\cA$ is noetherian and $H$ is finitely generated.
\end{proof}

\begin{proposition}\label{prop:Tinv-omega}
$T^{-1}\omega=\sum_{d\in\N^r}(n_0+\ell_0\cdot d)\,I_d\,z^d$. If $\ell_0\cdot d\le0$, then
\begin{equation}\label{eq:Iplus-coeff}
  (n_0+\ell_0\cdot d)\,I_d=n_0\prod_{j=1}^{-\ell_0\cdot d}(n_0-j)\prod_{i=1}^N\gfun(n_i;\ell_i\cdot d),
\end{equation}
and if $\ell_0\cdot d>0$, then $\prod_{i=1}^N\gfun(n_i;\ell_i\cdot d)=0$ and $I_d=0$. Hence $T^{-1}\omega\in(n_0R_K)[[z]]$.
\end{proposition}
\begin{proof}
The first formula is Proposition~\ref{prop:I}(b) for $P=\ell_0\cdot\nabla$. Let $a:=-\ell_0\cdot d\ge0$. For $a=0$, $\gfun(n_0;0)=1$. For $a>0$, $\gfun(n_0;-a)=n_0\prod_{j=1}^{a-1}(n_0-j)$, and multiplying by $n_0-a$ gives \eqref{eq:Iplus-coeff}. If $\ell_0\cdot d>0$, then $I_d=0$ by Proposition~\ref{prop:I}(a), and $\gfun(n_0;\ell_0\cdot d)$ is a unit.
\end{proof}

Let $r^+=\dim_K n_0R_K=\rank\Rbar$ and
\[
  \Hhp:=T\bigl((n_0R_K)[[z]]\bigr)\subset\Hhat .
\]
This is a direct summand of $\Hhat$ of rank $r^+$, because $n_0R_K$ is a direct summand of $R_K$.

\begin{proposition}\label{prop:Hhp}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Hhp$ is the $K[[z]]$-span of the elements $\nabla^\beta\omega$, that is, the image of $H^+\otimes_\cA K[[z]]$. If $\cB'$ is a finite set such that the $n_0N^\beta$ $(\beta\in\cB')$ are a $K$-basis of $n_0R_K$, then the $\nabla^\beta\omega$ $(\beta\in\cB')$ are a $K[[z]]$-basis of $\Hhp$.
\item $\phi^*\Hhp:=(\phi^*T)\bigl((n_0R_K)[[z]]\bigr)$ is the $K[[z]]$-span of the $\nabla^\beta\omega\otimes1$, and $\alpha(\Hhp)\subset\phi^*\Hhp$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) $(n_0R_K)[[z]]$ is stable under the $\vth_k+N_k$, so $T^{-1}(\nabla^\beta\omega)=(\vth+N)^\beta T^{-1}\omega$ lies in it. Modulo $(z)$ these elements are $N^\beta n_0$. As the $N^\beta$ span $R_K$, sets $\cB'$ exist, and by Nakayama's lemma over the local ring $K[[z]]$ the elements for $\beta\in\cB'$ are a basis of $(n_0R_K)[[z]]$.
(b) $(\phi^*T)^{-1}(x\otimes1)=(T^{-1}x)(z^p)$, so the first statement follows in the same way. By Theorem~\ref{thm:T6}(g), $\alpha_0(n_0x)=p\,n_0\,\alpha_0(x)$, so $\alpha_0$ preserves $n_0R_K$; use \eqref{eq:alpha-frame}.
\end{proof}

We now show that $H^+$ itself is a direct summand of $H$ over $\cA$. This needs an argument, because $z$ is not in the radical of $\cA$ and Nakayama's lemma is not available there.

\begin{lemma}\label{lem:fitting-diff}
Let $A$ be a noetherian ring with derivations $\vth_k$, and $P$ a finitely generated $A$-module with additive maps $\nabla_k$ such that $\nabla_k(cx)=(\vth_kc)x+c\nabla_kx$. Then every Fitting ideal of $P$ is stable under the $\vth_k$.
\end{lemma}
\begin{proof}
Let $s_1,\dots,s_b$ generate $P$, let $\nabla_ks_j=\sum_l\Gamma_{jl}s_l$, and let the rows of a matrix $Q$ generate the relations between the $s_j$. For a relation $q$ we get $0=\nabla_k(q\cdot s)=(\vth_kq+q\Gamma)\cdot s$. So $\vth_kQ=\Theta Q-Q\Gamma$ for some matrix $\Theta$. Let $Q_{I,J}$ be a $t\times t$ submatrix. Then $\vth_k\det Q_{I,J}=\sum_{i\in I}\det(Q_{I,J}\text{ with row }i\text{ replaced by }(\vth_kQ)_{i,J})$. The part
coming from $\Theta Q$ is a combination of $t\times t$ minors of $Q$. The part coming from $Q\Gamma$ is, up to sign, the derivative at $\epsilon=0$ of $\det\bigl(Q_{I,\bullet}(E_J+\epsilon\Gamma_{\bullet,J})\bigr)$, where $E_J$ consists of the columns $J$ of the unit matrix; by the Cauchy--Binet formula this is a polynomial in $\epsilon$ with coefficients in the ideal of $t\times t$ minors.
\end{proof}

\begin{lemma}\label{lem:diff-ideal}
Let $J\subset\cA$ be an ideal that is stable under $\vth_1,\dots,\vth_r$ and contains some $f$ with $f(0)\neq0$. Then $J=\cA$.
\end{lemma}
\begin{proof}
Let $f=\sum_dc_dz^d$ with $c_d\in\pi^{-a}\cO$ and $c_0\ne0$, and let $E:=\vth_1+\dots+\vth_r$, so $Ez^d=|d|z^d$. For $q\ge1$ the operator $\prod_{j=1}^q(1-E/j)$ maps the $K$-space $J$ to itself, and
\[
  \prod_{j=1}^q\Bigl(1-\frac Ej\Bigr)f=c_0+\sum_{|d|>q}(-1)^q\binom{|d|-1}q\,c_d\,z^d .
\]
Let $J':=J\cap\pi^{-a}B_0$ and let $\fm=(\pi,z_1,\dots,z_r)$ be the maximal ideal of $B_0$. Then $c_0\in J'+\fm^{q+1}\pi^{-a}B_0$ for all $q$. By Krull's intersection theorem for the finitely generated $B_0$-module $\pi^{-a}B_0/J'$ we get $c_0\in J'$.
\end{proof}

The hypothesis on derivations is needed: $\pi-z_1$ has a non-zero constant term, but it is not a unit of $\cA$.

\begin{theorem}\label{thm:summand}
For every odd $p$ the $\cA$-module $H^+$ is finitely generated projective of rank $r^+$ and a direct summand of $H$. Moreover $H^+=H\cap\Hhp$ in $\Hhat$, $H^+/(z)H^+=n_0R_K$, and $\alpha(H^+)\subset\phi^*H^+:=H^+\otimes_{\cA,\phi}\cA$. If $r=1$, $H^+$ is free.
\end{theorem}
\begin{proof}
The module $P:=H/H^+$ is finitely generated over the noetherian ring $\cA$, and it inherits the $\nabla_k$ by Proposition~\ref{prop:Hplus-gen}. By right exactness and Proposition~\ref{prop:Hhp}(a), $P\otimes_\cA K[[z]]=\Hhat/\Hhp$, which is free of rank $s:=V-r^+$. The formation of Fitting ideals commutes with base change. Hence $\Fitt_j(P)K[[z]]=0$ for $j<s$, so $\Fitt_j(P)=0$ since $\cA\subset K[[z]]$; and
$\Fitt_s(P)K[[z]]=K[[z]]$, so $\Fitt_s(P)$ contains an element with non-zero constant term. By Lemmas~\ref{lem:fitting-diff} and~\ref{lem:diff-ideal}, $\Fitt_s(P)=\cA$. By Quoted result~\ref{q:fitting}, $P$ is projective of rank $s$. So $H=H^+\oplus P'$ with $P'\cong P$, and $H^+$ is projective of rank $r^+$.

As $P$ is projective and $\cA\subset K[[z]]$, the map $P\to P\otimes_\cA K[[z]]=\Hhat/\Hhp$ is injective, which means $H\cap\Hhp=H^+$. The reduction of $H^+$ modulo $(z)$ is its image in $H_0$, the span of the $N^\beta n_0$. Finally $\phi^*H=\phi^*H^+\oplus\phi^*P'$, the $K[[z]]$-span of $\phi^*H^+$ is $\phi^*\Hhp$ by Proposition~\ref{prop:Hhp}(b), and $\phi^*P'$ embeds into $\phi^*P'\otimes_\cA K[[z]]$; so
$\phi^*H\cap\phi^*\Hhp=\phi^*H^+$, and this contains $\alpha(H^+)$. For $r=1$ the ring $\cO[[z]]$ is a regular local ring of dimension two, hence factorial, and by the Weierstrass preparation theorem its prime ideals of height one are $(\pi)$ and those generated by irreducible distinguished polynomials. So $\cA=\cO[[z]][1/\pi]$ is a principal ideal domain, and projective $\cA$-modules of finite rank are free.
\end{proof}

For $r\ge2$ we prove only that $H^+$ is projective. Under the hypothesis of the following remark it is free.

\begin{remark}\label{rem:P}
An integral version holds under a hypothesis on $p$. Suppose $n_0=c\,\tilde n_0$ with $0\ne c\in\Zp$ and $\tilde n_0\in R_1\otimes\Zp$ such that $(R\otimes\Zp)/(\tilde n_0)$ is torsion-free, and let $\cB^+$ be such that the $\tilde n_0N^\beta$ $(\beta\in\cB^+)$ are a $\Zp$-basis of $\tilde n_0R\otimes\Zp$. Then $\tilde\omega:=\omega/c$ lies in $\Hc$, the elements $\nabla^\beta\tilde\omega$ $(\beta\in\cB^+)$ are part of a $B_0$-basis of $\Hc$, and they are an
$\cA$-basis of $H^+$. Indeed $\tilde n_0=\sum a_kN_k$ with $a_k\in\Zp$ and $\tilde\omega=\sum_ka_k\nabla_k[1]\in\Hc$. By Theorem~\ref{thm:T4}, $\Hc/(\pi,z)\Hc=R\otimes\Fp$, and $\nabla^\beta\tilde\omega$ is mapped to $\tilde n_0N^\beta$. By the assumption $\tilde n_0R\otimes\Zp$ is a direct summand of $R\otimes\Zp$, so these images are linearly independent, and by Nakayama's lemma over $B_0$ the $\nabla^\beta\tilde\omega$ extend to a basis $x_1,\dots,x_V$ of
$\Hc$. By Proposition~\ref{prop:Hhp}(a) the first $r^+$ of these are a $K[[z]]$-basis of $\Hhp$, so an element of $H\cap\Hhp=H^+$ is a combination of them with coefficients in $\cA$.

The hypothesis can fail. For $\PP^2\times\PP^1$, that is $\Delta=\conv(\eps_1,\eps_2,-\eps_1-\eps_2,\eps_3,-\eps_3)$, we have $R=\Z[\mathsf H,\mathsf F]/(\mathsf H^3,\mathsf F^2)$ and $n_0=-3\mathsf H-2\mathsf F$. Then $\mathsf Fn_0=-3\mathsf{HF}$, but $\mathsf{HF}\notin n_0R\otimes\Z_3$. So the hypothesis fails for $p=3$, while Theorem~\ref{thm:summand} applies. The same happens for $\PP^2\times\PP^1\times\PP^1$ and $p=3$, one of the threefolds in Table~\ref{tab:examples}.
\end{remark}

\subsection{The main theorem}\label{ss:main}
Multiplication by $n_0$ is an isomorphism $\Rbar\otimes K\to n_0R_K$. Define
\begin{equation}\label{eq:Tplus}
  T^+\colon(\Rbar\otimes K)[[z]]\to\Hhp,\qquad T^+(Q):=T(Q\,n_0),
\end{equation}
and $\phi^*T^+(Q):=(\phi^*T)(Qn_0)$. Then $T^+$ is an isomorphism, $\nabla_kT^+=T^+(\vth_k+N_k)$, and $T^+$ is the identity modulo $(z)$ if $H^+/(z)H^+=n_0R_K$ is identified with $\Rbar\otimes K$ by means of $n_0$. By Proposition~\ref{prop:Tinv-omega}
\begin{equation}\label{eq:Iplus}
  (T^+)^{-1}\omega=I^+(z):=\sum_{\substack{d\in\N^r\\\ell_0\cdot d\le0}}z^d\prod_{j=1}^{-\ell_0\cdot d}(n_0-j)\prod_{i=1}^N\gfun(n_i;\ell_i\cdot d)\ \in(\Rbar\otimes\Q)[[z]].
\end{equation}
As $n_0\ne0$ (Lemma~\ref{lem:Rn} below), $\Rbar_0\otimes\Q=\Q$, and the component of $I^+$ of degree $0$ is
\begin{equation}\label{eq:period}
  \varpi_0(z)=\sum_d(-1)^{\ell_0\cdot d}\,\frac{(-\ell_0\cdot d)!}{\prod_{i=1}^N(\ell_i\cdot d)!}\,z^d,\qquad d\in\Z^r\text{ with }\ell_i\cdot d\ge0\text{ for all }i\ge1 ;
\end{equation}
such $d$ lie in $\N^r$ by Proposition~\ref{prop:I}(a). This is the fundamental period of the family.

\begin{theorem}\label{thm:main}
Let $\Delta$, $\cT$ satisfy \hyp{U}, let $\ell^{(1)},\dots,\ell^{(r)}$ be an admissible basis of $\LL$, and let $p$ be an odd prime.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The Dwork operator $\alpha\colon H\to\phi^*H$ over $\cA=\cO[[z]]\otimes K$ is horizontal, and over $K[[z]]$
\[
  \alpha=(\phi^*T)\circ(\Lambda\circ\Gam)\circ T^{-1},\qquad\Gam=\prod_{i=0}^N\frac1{\Gamma_p(n_i)}=\exp\Bigl(\sum_{k\ge3\text{ odd}}\frac{\zeta_p(k)}k\sum_{i=0}^Nn_i^k\Bigr).
\]
For the solutions \eqref{eq:y}: $y_\lambda(z^p)\circ\alpha=y_{\lambda\circ\Lambda\circ\Gam}$.
\item $H^+=\cA[\nabla_1,\dots,\nabla_r]\,\omega$ is a projective direct summand of $H$ of rank $r^+=\rank\Rbar$, and $\alpha(H^+)\subset\phi^*H^+$. Over $K[[z]]$
\begin{equation}\label{eq:main}
  (\phi^*T^+)^{-1}\circ p^{-1}\alpha\circ T^+=\Lambda\circ\Gam\qquad\text{on }(\Rbar\otimes K)[[z]],
\end{equation}
where $\Lambda$ multiplies $\Rbar_d$ by $p^d$ and $\Gam$ acts through its image in $\Rbar\otimes\Qp$.
\item For $\lambda\in\Hom_K(\Rbar\otimes K,K)$ let $y_\lambda^+(x):=\lambda(z^N(T^+)^{-1}x)$ for $x\in H^+$, so that $y_\lambda^+(\omega)=\lambda(z^NI^+(z))$. Then $y_\lambda^+(z^p)\circ p^{-1}\alpha=y^+_{\lambda\circ\Lambda\circ\Gam}$, where $y^+_\lambda(z^p)(x\otimes c):=c\,\phi(y^+_\lambda(x))$ on $\phi^*H^+$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) is \eqref{eq:alpha-frame}, with Theorem~\ref{thm:T7} and Proposition~\ref{prop:rigid}(c).

(ii) The structure of $H^+$ is Proposition~\ref{prop:Hplus-gen} and Theorem~\ref{thm:summand}. The map $\phi^*T^+$ is an isomorphism onto $\phi^*\Hhp$, and $\alpha(\Hhp)\subset\phi^*\Hhp$ by Proposition~\ref{prop:Hhp}(b). $\Lambda$ is a ring endomorphism of $R_K$ with $\Lambda(n_0)=p\,n_0$. So for $Q\in\Rbar\otimes K$
\[
  \alpha_0(Qn_0)=\Lambda(\Gam\,Q\,n_0)=p\,n_0\,\Lambda(\Gam\,Q),
\]
and $\alpha(T^+Q)=(\phi^*T)\alpha_0(Qn_0)=p\,\phi^*T^+(\Lambda(\Gam Q))$.

(iii) Let $\Lambda':=\Lambda\circ\Gam$ on $\Rbar\otimes K$. Then $\Lambda'N_k=pN_k\Lambda'$, so $z^{pN}\Lambda'=\Lambda'z^N$. As in Proposition~\ref{prop:rigid}(c), $y_\lambda^+(z^p)(p^{-1}\alpha x)=\lambda(z^{pN}\Lambda'(T^+)^{-1}x)=(\lambda\circ\Lambda')(z^N(T^+)^{-1}x)$.
\end{proof}

The $y^+_\lambda$ are the restrictions to $H^+$ of the solutions $y_\mu$ of $H$: for $x\in H^+$ we have $T^{-1}x=n_0\cdot(T^+)^{-1}x$, so $y_\mu|_{H^+}=y^+_\lambda$ with $\lambda(Q)=\mu(Qn_0)$; and every $\lambda$ arises, since $n_0R_K$ is a direct summand of $R_K$.

\begin{remark}\label{rem:per-basis}
Theorem~\ref{thm:main} is one theorem for each admissible basis: different bases give different rings $\cO[[z]]$ and different coordinates $z_k$. The operator $\Lambda\circ\Gam$ on $R$ does not depend on the basis. The coordinates matter. The lift $z_k\mapsto z_k^p$ is compatible with monomial changes of coordinates, but not with $z_k\mapsto cz_k$ unless $c^{p-1}=1$; for the lift $z'_k\mapsto z'^p_k$ in coordinates $z'_k=cz_k$ terms with $\log_p(c)$ appear, see Remark~\ref{rem:lift}. If $c=\pm1$ there is no change, because $(-z)^p=-z^p$. So the statement
that no term linear in the $N_k$ occurs refers to the coordinates $z_k=a^{\ell^{(k)}}$ up to signs. See Section~\ref{ss:dictionary}.
\end{remark}

\subsection{The top degree of \texorpdfstring{$R$}{R}}

\begin{lemma}\label{lem:Rn}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $R_n=\Z\,\pt_\PP$, where $\pt_\PP:=\prod_{i\in s\smallsetminus\{0\}}n_i$ is the same element for every maximal simplex $s$, and it is not zero.
\item $n_0R_{n-1}\ne0$. Hence $\Rbar_{n-1}\otimes\Q$ is one-dimensional, and $\Rbar_d=0$ for $d\ge n$.
\end{enumerate}
\end{lemma}
\begin{proof}
We use the relations $\sum_{i\ge1}\eta(v_i)n_i=0$ for integral linear forms $\eta$ on $\Z^n$, and $n_0=-\sum_{i\ge1}n_i$. By Lemma~\ref{lem:boundary} and the remark after it, the faces $F$ of $\cT$ with $0\notin F$ form a simplicial complex whose realisation is $\partial\Delta$, a sphere of dimension $n-1$, and the cones $\cone(F):=\cone(v_i:i\in F)$ form a complete simplicial fan $\Sigma$. Its maximal cones belong to the sets $s\smallsetminus\{0\}$.

\emph{Step 1: $R_n\cong\Z$.} Group the faces $F$ of Theorem~\ref{thm:T2a} in pairs $F$, $F\cup\{0\}$ with $0\notin F$. This gives $h(t)=\sum_{F\not\ni0}t^{|F|}(1-t)^{n-|F|}$. The coefficient of $t^n$ is $(-1)^n\sum_{F\not\ni0}(-1)^{|F|}=(-1)^n\cdot\bigl(-\tilde\chi(S^{n-1})\bigr)=1$, where $\tilde\chi(S^{n-1})=(-1)^{n-1}$ is the reduced Euler characteristic of the sphere.

\emph{Step 2: the products $\prod_{i\in s\smallsetminus\{0\}}n_i$ span $R_n$.} $R_n$ is spanned by the monomials of degree $n$ in $n_1,\dots,n_N$ whose support $F$ is a face. Suppose some exponent is at least $2$, say that of $n_i$, and let $F\subset s\smallsetminus\{0\}$. Let $\eta$ be the integral form with $\eta(v_i)=1$ and $\eta(v_j)=0$ for the other $j\in s\smallsetminus\{0\}$; it exists by (U2). Then
$n_i=-\sum_{k\notin s}\eta(v_k)n_k$. Substituting this for one factor $n_i$ gives monomials that vanish or have larger support. Induct on $n-|F|$.

\emph{Step 3.} \emph{Claim A. Let $\tau\cup\{a\}$ span a maximal cone, $|\tau|=n-1$, and let $\eta$ be the integral form that vanishes on the $v_i$, $i\in\tau$, with $\eta(v_a)=1$. There is exactly one $b\ne a$ such that $\tau\cup\{b\}$ spans a maximal cone, and $\eta(v_b)=-1$.} Let $y:=\sum_{i\in\tau}v_i$. The points $y-\delta v_a$, $\delta>0$, lie in maximal cones, and since there are finitely many of these, one of them, $\cone(t')$, contains such points for a sequence $\delta\to0$, and so it contains $y$. The intersection
of $\cone(t')$ and $\cone(\tau\cup\{a\})$ is spanned by the common $v_i$, and $y$ has positive coordinates exactly for $i\in\tau$; so $\tau\subset t'$. As $\eta(y-\delta v_a)<0$, we have $t'=\tau\cup\{b\}$ with $\eta(v_b)<0$, and $\eta(v_b)=\pm1$ by (U2). Conversely let $\tau\cup\{k\}$ span a maximal cone. Again $\eta(v_k)=\pm1$, and $v_k-\eta(v_k)v_a$ is a combination of the $v_i$, $i\in\tau$. So for small $\delta>0$ the point $y+\delta\eta(v_k)v_a$ lies in the interior of $\cone(\tau\cup\{k\})$, and, by the same
argument, in the interior of $\cone(\tau\cup\{a\})$ or of $\cone(\tau\cup\{b\})$. Hence $k\in\{a,b\}$.

\emph{Claim B. Any two maximal cones are joined by a chain of maximal cones in which consecutive ones share $n-1$ generators.} Let $x$ be an interior point of the first cone. The linear spans of $x$ and the cones of dimension at most $n-2$ are finitely many proper subspaces, so the second cone has an interior point $x'$ outside all of them, and the segment from $x$ to $x'$ does not meet a cone of dimension at most $n-2$. It is covered by the finitely many closed intervals in which it meets the maximal cones. Whenever it passes from one
maximal cone to another, the point where this happens lies in a common face, which must have dimension $n-1$.

Let $\tau\cup\{a\}$, $\tau\cup\{b\}$ and $\eta$ be as in Claim A. If we multiply the relation $\sum_{i\ge1}\eta(v_i)n_i=0$ by $n_\tau:=\prod_{i\in\tau}n_i$, only the terms with $i=a,b$ survive, and $n_an_\tau-n_bn_\tau=0$. So the two products are equal. With Claim B and Steps 1 and 2 this proves (a).

\emph{Step 4.} Let $\tau\cup\{a\}=s\smallsetminus\{0\}$ and $\tau\cup\{b\}$ be as in Step 3. With the form $\eta_s$ of Lemma~\ref{lem:boundary}, $-n_0=\sum_{i\ge1}n_i-\sum_{i\ge1}\eta_s(v_i)n_i=\sum_{i\notin s}(1-\eta_s(v_i))n_i$. Hence $-n_0n_\tau=(1-\eta_s(v_b))\,\pt_\PP$ with $1-\eta_s(v_b)\ge0$. If this number were $0$ for all adjacent pairs, then $\eta_s$ would be the same form $\eta$ for all $s$, and all $v_i$ with $i\ge1$ would lie on the hyperplane $\eta=1$, which is impossible. So $n_0R_{n-1}\ne0$. Finally
$\Rbar_d\cong n_0R_d\subset R_{d+1}$.
\end{proof}

In geometric terms $\pt_\PP$ is the class of a point of $\PP_\Sigma$.

\subsection{Convergence}
The following is not used in any proof of this paper.

\begin{proposition}\label{prop:convergence}
The entries of $T$ and $T^{-1}$ in the bases $N^\beta$, $\nabla^\beta[1]$ converge on the open unit polydisc over $\C_p$, and $\det T^{-1}$ is a unit of $\cO[[z]]$. More precisely, the coefficients of $T^{-1}$ grow at most like a power of $|d|$.
\end{proposition}
\begin{proof}
Let $\ord$ on $R_K$ be the minimum over the coordinates in the $\Zp$-basis $N^\beta$ of $R\otimes\Zp$, and $C_1:=\max_i\sum_k|\ell^{(k)}_i|$. We show
\begin{equation}\label{eq:growth}
  \ord(I_d)\ge-(2N+1+n)\log_p\bigl((N+1)C_1|d|\bigr)\qquad(0\ne d\in\N^r).
\end{equation}
Let $\ell=\ell(d)$, so $|\ell_i|\le C_1|d|$. Then $I_d=s\cdot\bigl(\prod_{\ell_i<0}n_i\bigr)\cdot x$ with $s=\pm\prod_{\ell_i<0}(-\ell_i-1)!/\prod_{\ell_i>0}\ell_i!$ and $x$ a product of factors $(1\pm n_i/j)^{\mp1}$ with $1\le j\le C_1|d|$. Since $R_{d'}=0$ for $d'>n$, $x$ is an integral combination of products of at most $n$ numbers $1/j$ with monomials in the $n_i$, so $\ord(x)\ge-n\log_p(C_1|d|)$. Put $D:=\sum_{\ell_i>0}\ell_i=\sum_{\ell_i<0}(-\ell_i)$. By Legendre's formula
\[
  \ord\Bigl(\frac{\prod_{\ell_i<0}(-\ell_i)!}{\prod_{\ell_i>0}\ell_i!}\Bigr)=\sum_{e\ge1,\,p^e\le D}\Bigl(\sum_{\ell_i<0}\Bigl\lfloor\frac{-\ell_i}{p^e}\Bigr\rfloor-\sum_{\ell_i>0}\Bigl\lfloor\frac{\ell_i}{p^e}\Bigr\rfloor\Bigr)\ge-N\log_pD ,
\]
because each bracket is at least $-N$. Dividing by the at most $N+1$ numbers $-\ell_i\le C_1|d|$ gives $\ord(s)\ge-N\log_pD-(N+1)\log_p(C_1|d|)$, and \eqref{eq:growth} follows. The column $\beta$ of $T^{-1}$ is $\sum_dz^d(d+N)^\beta I_d$ by Proposition~\ref{prop:I}(b). So $T^{-1}$ converges on the open unit polydisc.

From $\vth_k(T^{-1})=T^{-1}A_k-N_kT^{-1}$ we get $\vth_kw=w\Tr A_k$ for $w:=\det T^{-1}$, with $\Tr A_k\in B_0$ and $\Tr A_k(0)=0$. Let $x\neq0$ be a point of the open unit polydisc and $w_1(t):=w(tx)$, which converges for $|t|<1/\max|x_k|$, a disc of radius greater than $1$. Then $w_1'/w_1=t^{-1}\sum_k\Tr A_k(tx)$ is analytic on this disc. At a zero of $w_1$ it would have a pole; so $w_1$ has no zeros there, and its Newton polygon together with $w_1(0)=1$ gives $|w_1(1)|=1$. Thus $|w(x)|=1$ for all $x$ in the
open polydisc. Comparing with the Gauss norms on polydiscs of radius $\varrho\to1$, the coefficients of $w$ have absolute value at most $1$, so $w\in\cO[[z]]$ with $w(0)=1$. Then $T=w^{-1}\operatorname{adj}(T^{-1})$ converges as well.
\end{proof}

%% file: sec7-threefolds.tex
\section{Calabi--Yau threefolds}\label{sec:threefolds}

\subsection{The geometric meaning of \texorpdfstring{$\Gam$}{the constant}}\label{ss:chern}
In this subsection we quote standard facts on toric varieties. They serve to interpret the numbers in Theorem~\ref{thm:main}; the proof of that theorem does not use them. Let $\Sigma$ and $\PP_\Sigma$ be as in Section~\ref{ss:polytope}.

\begin{quoted}\label{q:toric}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $R\cong H^{2*}(\PP_\Sigma,\Z)$ with $n_i\mapsto[D_i]$ for $i\ge1$, the odd cohomology of $\PP_\Sigma$ vanishes, and $\pt_\PP$ is the class of a point. This is the theorem of Jurkiewicz and Danilov on smooth complete toric varieties \cite{Danilov}, \cite[\S5.2]{Fulton}, \cite[Ch.~12]{CLS}.
\item There is an exact sequence $0\to\cO^{N-n}\to\bigoplus_{i\ge1}\cO(D_i)\to T_{\PP_\Sigma}\to0$, and the canonical class of $\PP_\Sigma$ is $-\sum_{i\ge1}[D_i]=n_0$. This is the Euler sequence \cite[Ch.~8]{CLS}.
\item $-n_0$ is nef, and on a complete toric variety a nef line bundle is generated by global sections \cite[Ch.~6]{CLS}. So by Bertini's theorem a general member $X$ of $|{-K}|$ is smooth. With $\iota\colon X\to\PP_\Sigma$ there is an exact sequence $0\to T_X\to\iota^*T_{\PP_\Sigma}\to\iota^*\cO(-K)\to0$.
\item $\int_X\iota^*y=\int_{\PP_\Sigma}(-n_0)\,y$ for $y\in R_{n-1}$, and $\int_Xc_{n-1}(T_X)$ is the topological Euler number of $X$, by the projection formula and the Gauss--Bonnet theorem.
\end{enumerate}
\end{quoted}

\begin{proposition}\label{prop:chern}
Let $X\subset\PP_\Sigma$ be a smooth anticanonical hypersurface. Then $c_1(T_X)=0$, and for odd $k$
\[
  k!\,\ch_k(T_X)=\iota^*\Bigl(\sum_{i=0}^Nn_i^k\Bigr).
\]
Hence $\iota^*\Gam=\exp\bigl(\sum_{k\ge3\textup{ odd}}(k-1)!\,\zeta_p(k)\ch_k(T_X)\bigr)$ and $\iota^*c_3=c_3(T_X)$, where $c_3=\frac13\sum_in_i^3$ as in Section~\ref{sec:constant}.
\end{proposition}
\begin{proof}
By (b) and (c), $\ch(T_X)=\iota^*\bigl(\sum_{i\ge1}e^{n_i}-e^{-n_0}\bigr)-(N-n)$. So $k!\,\ch_k(T_X)=\iota^*\bigl(\sum_{i\ge1}n_i^k-(-n_0)^k\bigr)$ for $k\ge1$, which is $\iota^*\sum_{i\ge0}n_i^k$ for odd $k$. For $k=1$ this is $0$. The second formula follows from the definition of $\Gam$. Finally $3!\,\ch_3$ is the third power sum of the Chern roots, and this is $3c_3$ when $c_1=0$.
\end{proof}

For even $k$ the formula for $\ch_k$ is false, because the sign of $n_0^k$ is wrong; only odd $k$ occur in $\Gam$.

\subsection{The case \texorpdfstring{$n=4$}{n=4}}
Let $n=4$. By Lemma~\ref{lem:Rn} we have $R_4=\Z\,\pt_\PP$, and we write $\int_\PP\colon R_4\to\Z$ for the isomorphism with $\pt_\PP\mapsto1$. The map
\[
  \int_X\colon\Rbar_3\otimes\Q\to\Q,\qquad\int_Xy:=\int_\PP(-n_0)\,y
\]
is well defined, because $\Rbar=R/\Ann(n_0)$, and by the same lemma it is an isomorphism. Let $\pt\in\Rbar_3\otimes\Q$ be the element with $\int_X\pt=1$, and define
\begin{equation}\label{eq:chi}
  \chi:=\int_Xc_3=\int_\PP(-n_0)\,c_3,\qquad c_3=\tfrac13\sum_{i=0}^Nn_i^3\in R_3 .
\end{equation}
So the image of $c_3$ in $\Rbar\otimes\Q$ is $\chi\cdot\pt$. By Proposition~\ref{prop:chern} and Quoted result~\ref{q:toric}, $\chi$ is the Euler number of the threefold $X$, whose mirror family is \eqref{eq:f}.

\begin{corollary}\label{cor:threefold}
Let $n=4$, let $\Delta$ and $\cT$ satisfy \hyp{U}, let $\ell^{(1)},\dots,\ell^{(r)}$ be an admissible basis of $\LL$, $z_k=a^{\ell^{(k)}}$, and let $p$ be an odd prime. On $(\Rbar\otimes K)[[z]]$, where $\Rbar\otimes K$ has the degrees $0,1,2,3$,
\begin{equation}\label{eq:U0}
  (\phi^*T^+)^{-1}\circ p^{-1}\alpha\circ T^+=U(0):=\Lambda\,\bigl(1+\chi\,\zeta_p(3)\,\pt\bigr),\qquad\Lambda=p^d\text{ on }\Rbar_d .
\end{equation}
In a homogeneous basis $1,\dots,\pt$ of $\Rbar\otimes\Q$ the matrix of $U(0)$ has the diagonal entries $p^d$, the entry $p^3\chi\,\zeta_p(3)$ in the row of $\pt$ and the column of $1$, and zeros elsewhere. Put
\[
  E(z):=z^N(T^+)^{-1}\colon\Hhp\otimes\cL\to\Rbar\otimes\cL,\qquad E(z^p):=z^{pN}(\phi^*T^+)^{-1}\colon\phi^*\Hhp\otimes\cL\to\Rbar\otimes\cL,
\]
with the tensor products over $K[[z]]$ and $\Z$ respectively, so that $E(z)\,\omega=z^NI^+(z)$ is the vector of periods given by the Frobenius method. Then
\begin{equation}\label{eq:Uz}
  p^{-1}\alpha=E(z^p)^{-1}\circ U(0)\circ E(z)\qquad\text{on }\Hhp\otimes\cL .
\end{equation}
\end{corollary}
\begin{proof}
For $n=4$ we have $\Gam=1+\zeta_p(3)c_3$ (Section~\ref{sec:constant}), so \eqref{eq:U0} is Theorem~\ref{thm:main}(ii). In \eqref{eq:Uz} the logarithms cancel: $U(0)N_k=pN_kU(0)$ gives $z^{-pN}U(0)z^N=U(0)$, and $\phi^*T^+\circ U(0)\circ(T^+)^{-1}$ is $p^{-1}\alpha$ by \eqref{eq:main}.
\end{proof}

By Proposition~\ref{prop:Hhp} the elements $\nabla^\beta\omega$, $N^\beta$ running over a basis of $\Rbar\otimes\Q$, are a $K[[z]]$-basis of $\Hhp$. With this basis and its pullback \eqref{eq:Uz} is an identity of matrices $U(z)=E(z^p)^{-1}U(0)E(z)$ over $K[[z]]$. If $r\ge2$ we do not claim that $H^+$ itself has a basis over $\cA$, see the remark after Theorem~\ref{thm:summand}.

For a solution, let $\lambda^0\in\Hom(\Rbar\otimes K,K)$ be the coefficient of $\pt$ and $\lambda_0$ the coefficient of $1$, and let $y^0$, $y_0$ be the corresponding solutions $y^+_\lambda$ of Theorem~\ref{thm:main}(iii). Then $y^0(z^p)\circ p^{-1}\alpha=p^3\bigl(y^0+\chi\,\zeta_p(3)\,y_0\bigr)$, and for $\lambda$ supported in degree $d\le2$ one has $y^+_\lambda(z^p)\circ p^{-1}\alpha=p^dy^+_\lambda$.

\subsection{Comparison with the conjecture}\label{ss:dictionary}
We compare Corollary~\ref{cor:threefold} with the formulas in the literature, with their equation numbers. What is compared here is the shape of the constant matrix and its normalisation. The matrices in \cite{CdOvS,CdOK} describe the inverse Frobenius on the third cohomology of the fibres, in the sense explained in the Introduction; that in \cite{BLP} describes a Frobenius structure in the direct normalisation. The relation of $(H^+,\alpha)$ with that cohomology is a separate question; see Section~\ref{ss:not-proved}.

\emph{Several parameters.} Candelas, de la Ossa and Kuusela \cite{CdOK} write $U_p(\varphi)=E^{-1}(\varphi^p)\,U_p(0)\,E(\varphi)$ for the matrix of the inverse of the Frobenius \cite[(2.4), (3.11)]{CdOK}, with
\[
  U_p(0)=u\,\Lambda\,e^{\alpha_i\epsilon_i}\,(I+\gamma\,\eta)\qquad\text{\cite[(3.15)]{CdOK}},
\]
where $\epsilon_i$ and $\eta$ act on the period vector as the cup products with the generators of $H^2(X)$ and with the class of a point, $\Lambda=\operatorname{diag}(1,p,p^2,p^3)$ in blocks, and $E(\varphi)$ is $\varphi^{\epsilon}$ up to terms that vanish at $\varphi=0$. Their conjecture is $u=1$, $\alpha_i=0$ and $\gamma=\chi(X)\zeta_p(3)$ \cite[(3.16)]{CdOK}. With $\epsilon_k=N_k$ and $\eta=\pt$ the right-hand side is the constant of \eqref{eq:U0}, which we prove for Dwork's operator, and the shape of $U_p$ is that of \eqref{eq:Uz}, with no transposition, no power of $2\pi i$ and no change of sign. They also write the
constant as $U_p(0)=u\,\Lambda\,e^{\alpha_i\epsilon_i}\,\Gam^{-1}$ with $\Gam$ there equal to $\prod\Gamma_p$ of the Chern roots of $X$ \cite[(3.17), (3.18)]{CdOK}; this is the inverse of what we denote by $\Gam$.

\emph{One parameter.} For one-parameter families Candelas, de la Ossa and van Straten \cite[\S4.4]{CdOvS} write $U(0)=u\Lambda(1+\alpha\epsilon+\beta\epsilon^2+\gamma\epsilon^3)$ and conjecture $u=1$, $\alpha=\beta=0$ and $\gamma=\chi(X)\zeta_p(3)/Y$, where $Y$ is the triple intersection number of the generator of $H^2(X)$. As $\epsilon^3=Y\,\pt$, this is again \eqref{eq:U0}. For the quintic $\gamma=-40\,\zeta_p(3)$.

\emph{The $A$-side.} Bai, Lee and Pomerleano \cite{BLP} construct an integral Frobenius structure $\Phi$ on the quantum connection of a Calabi--Yau threefold $X$, with constant term
\[
  \Phi_0(u^kx)=p^{3+k}u^k\,\bigl(\Gamma_p(T_X)\smile x\bigr),\qquad\Gamma_p(T_X)=1-u^{-3}\zeta_p(3)\,c_3(T_X)\qquad\text{\cite[(1.10), (1.11)]{BLP}}.
\]
In the basis $u^{-d}x$ $(x\in H^{2d})$ this is $\Phi_0=p^3\,U(0)^{-1}$. So the constant of $p^{-1}\alpha$ is $p^3$ times the inverse of theirs; this explains the opposite sign of $\zeta_p(3)$. The coordinates there are the $A$-side variables, which are related to the $z_k$ by the mirror map. They point out \cite[Remark 3.10]{BLP} that the integrality of the Frobenius structure does not determine the constant, and that the value above ``appears to be the correct one from the
point of view of mirror symmetry''. The present paper is about the other side of mirror symmetry.

\begin{remark}\label{rem:lift}
The vanishing of the $\alpha_i$ depends on the coordinates, as noted in Remark~\ref{rem:per-basis}. Let $b_k\in\Zp^\times$ and $\hat z_k=b_kz_k$, and let the Frobenius for the lift $\hat z_k\mapsto\hat z_k^p$ be defined from \eqref{eq:Uz} by parallel transport,
\[
  \widehat U:=E(\hat\phi(z))^{-1}E(z^p)\,U(z)=E(\hat\phi(z))^{-1}U(0)E(z),\qquad\hat\phi(z_k)=b_k^{p-1}z_k^p .
\]
Here $\log_p$ is the Iwasawa logarithm, $\hat\phi(\log z_k):=p\log z_k+(p-1)\log_pb_k$ and $\log\hat z_k:=\log z_k+\log_pb_k$. This is the usual change of the lift by the Taylor series $\sum_m\prod_k\binom{\nabla_k}{m_k}(b_k^{p-1}-1)^{m_k}$, which converges because $\ord(b_k^{p-1}-1)\ge1>\frac1{p-1}$ and the $\nabla_k$ preserve a lattice.
In the coordinates $\hat z$ the frame is $\widehat E(\hat z)=\hat z^N(T^+)^{-1}=b^NE(z)$ with $b^N:=\exp(\sum_kN_k\log_pb_k)$, and $\widehat E(\hat z^p)=b^NE(\hat\phi(z))$. So the new constant is
\[
  \widehat U(0)=b^N\,U(0)\,b^{-N}=U(0)\exp\Bigl(-\bigl(1-\tfrac1p\bigr)\sum_kN_k\log_pb_k\Bigr),
\]
since $N_kU(0)=p^{-1}U(0)N_k$. This gives $u=1$, the same $\gamma$, and $\hat\alpha_k=-(1-\frac1p)\log_pb_k$. In \cite[\S4.1]{CdOK} the octic of Example (ii) below is studied in the coordinates $\hat\varphi_1=2^2\varphi_1$, $\hat\varphi_2=-2^{11}\varphi_2$, where $(\varphi_1,\varphi_2)=(z_2,z_1)$ in our notation; the values $\alpha_1=-2\frac{p-1}p\log_p2$ and $\alpha_2=-11\frac{p-1}p\log_p2$ found there \cite[(4.4)]{CdOK} are the ones
given by this formula, because $\log_p(-1)=0$.
\end{remark}

\subsection{Examples}\label{ss:examples}
If every facet of $\Delta$ is a unimodular simplex, then the only lattice points of $\Delta$ are $0$ and the vertices, and the simplices spanned by $0$ and the facets form a triangulation with \hyp{U}: it is regular with $w_0=0$ and $w_i=1$ for $i\ge1$, because the lifted function is the gauge function of $\Delta$. These are the cases in which $\PP_\Sigma$ is a smooth Fano variety.

(i) \emph{Products of projective spaces.} Let $n=n_1'+\dots+n_r'$ with $n_j'\ge1$, and let $\Delta$ be the convex hull of the vertices of standard reflexive simplices of dimensions $n'_j$ in complementary coordinate subspaces, so $\PP_\Sigma=\prod_j\PP^{n_j'}$ and $X$ has multidegree $(n_1'+1,\dots,n_r'+1)$. Let $G_j$ be the set of indices of the vertices of the $j$-th simplex. Then
\[
  \ell^{(j)}=-(n_j'+1)\,\eps_0+1_{G_j},\qquad\nu_j(u)=\min_{i\in G_j}u_i,\qquad R=\Z[N_1,\dots,N_r]/\bigl(N_j^{\,n_j'+1}\bigr),
\]
so this basis is admissible, $n_i=N_j$ for $i\in G_j$ and $n_0=-\sum_j(n_j'+1)N_j$. Hence for every odd $p$
\[
  \Gam=\frac{\Gamma_p\bigl(\sum_j(n_j'+1)N_j\bigr)}{\prod_j\Gamma_p(N_j)^{n_j'+1}},
\]
where we used $\Gamma_p(x)\Gamma_p(-x)=1$. The fundamental period is
\[
  \varpi_0(z)=\sum_{d\in\N^r}\frac{\bigl(\sum_j(n'_j+1)d_j\bigr)!}{\prod_j(d_j!)^{n'_j+1}}\prod_j\bigl((-1)^{n'_j+1}z_j\bigr)^{d_j}.
\]
For $n=4$ this gives Table~\ref{tab:examples}.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lllccc@{}}
\toprule
$\PP_\Sigma$ & degree of $X$ & $c_3$ & $V$ & ranks of $\Rbar_d$ & $\chi$\\
\midrule
$\PP^4$ & $5$ & $-40N_1^3$ & $5$ & $1,1,1,1$ & $-200$\\
$\PP^1\times\PP^3$ & $(2,4)$ & $-32N_1N_2^2-20N_2^3$ & $8$ & $1,2,2,1$ & $-168$\\
$\PP^2\times\PP^2$ & $(3,3)$ & $-27(N_1^2N_2+N_1N_2^2)$ & $9$ & $1,2,2,1$ & $-162$\\
$\PP^2\times\PP^1\times\PP^1$ & $(3,2,2)$ & $-18N_1^2(N_2+N_3)-24N_1N_2N_3$ & $12$ & $1,3,3,1$ & $-144$\\
$(\PP^1)^4$ & $(2,2,2,2)$ & $-16\sum_{i<j<k}N_iN_jN_k$ & $16$ & $1,4,4,1$ & $-128$\\
\midrule
octic, Example (ii) & & $-20N_1^3-2N_1^2N_2$ & $8$ & $1,2,2,1$ & $-168$\\
\bottomrule
\end{tabular}
\medskip
\caption{Threefold families with constant $U(0)=\Lambda(1+\chi\,\zeta_p(3)\,\pt)$ for every odd $p$. $V$ is the rank of $H$ and the sum of the ranks of $\Rbar_d$ is the rank $r^+$ of $H^+$.}\label{tab:examples}
\end{table}

\emph{Comparison with the known one-parameter cases.} For $r=1$, the family of the simplex, $\Gam=\Gamma_p((n+1)N_1)/\Gamma_p(N_1)^{n+1}$. With $x=(n+1)N_1$, which corresponds to a parameter $t$ with $z=\pm t^{n+1}$, this is the generating function $\Gamma_p(x)/\Gamma_p(\frac x{n+1})^{n+1}$ of the constants that Beukers and Vlasenko find for the simplicial family for $p>n+1$ \cite[Theorem 1.4]{BV4}. The quintic is the case that Shapiro treated first \cite{Shapiro09,Shapiro12}. For $n'_1=\dots=n'_r=1$
the restriction of the family to the diagonal $z_1=\dots=z_r=t^2$ is the hyperoctahedral family of \cite[Theorem 1.5]{BV4}. The pair $(\cO[[t]],(t^2,\dots,t^2))$ is a regular base with the Frobenius lift $t\mapsto t^p$ (Theorem~\ref{thm:T2b}), so by Theorem~\ref{thm:T6}(d) $\alpha$ commutes with the base change $z_j\mapsto t^2$. The derivation $t\,d/dt$ acts there as $2\sum_k\nabla_k$, with the residue $2h$, $h=N_1+\dots+N_r$. The invariants of the symmetric group in $\Rbar\otimes\Q$ are $\Q[h]/(h^n)$. As $I^+(t^2,\dots,t^2)$ is invariant and is $1$ at $t=0$,
the submodule generated by $\omega$ and its derivatives with respect to $t\,d/dt$ corresponds over $K[[t]]$ to $(K[h]/(h^n))[[t]]$, which $\Lambda\circ\Gam$ preserves. Since $N_j^2=0$, the constant is $\Gam=\Gamma_p(2h)\prod_j\Gamma_p(N_j)^{-2}=\exp\bigl(-\sum_{k\ge3\text{ odd}}\frac{\zeta_p(k)}kx^k\bigr)$ with $x=2h$. The constants in \cite[Theorem 1.5]{BV4} are the coefficients of $x^j$ in
$\frac1{j!}\sum_{m=0}^j(-1)^{j-m}\binom jm\Gamma_p(mx)/\Gamma_p(x)^m$. By \eqref{eq:zetap} the coefficient of $x^j$ in $\Gamma_p(mx)/\Gamma_p(x)^m=\exp\bigl(-\sum_k\frac{\zeta_p(k)}k(m^k-m)x^k\bigr)$ is a polynomial in $m$ of degree at most $j$, and the $j$-th difference picks out the coefficient of $m^j$, which is that of $x^j$ in $\exp\bigl(-\sum_k\frac{\zeta_p(k)}kx^k\bigr)$. So the constants agree. This is a comparison of formulas: we do not prove that the Frobenius structure of \cite{BV4} is $(H^+,p^{-1}\alpha)$ restricted to these families.

(ii) \emph{The mirror octic.} Let $\Delta$, $\ell^{(1)}$, $\ell^{(2)}$ be as in Example (ii) of Section~\ref{ss:ring-examples}. Here
\[
  z_1=\frac{a_3a_4a_5a_6}{a_0^4},\quad z_2=\frac{a_1a_2}{a_6^2},\qquad\varpi_0(z)=\sum_{0\le2d_2\le d_1}\frac{(4d_1)!}{(d_1!)^3\,(d_2!)^2\,(d_1-2d_2)!}\,z_1^{d_1}z_2^{d_2}.
\]
$X$ is the resolution of the octic hypersurfaces in $\PP(1,1,2,2,2)$ that is induced by one blow-up of the ambient space. We have $n_0=-4N_1$ and $(n_1,\dots,n_6)=(N_2,N_2,N_1,N_1,N_1,N_1-2N_2)$, hence
\[
  \Rbar=\Z[N_1,N_2]/\bigl(N_2^2,\,N_1^2(N_1-2N_2)\bigr),\quad\int_XN_1^3=8,\quad\int_XN_1^2N_2=4,\quad\chi=-160-8=-168 .
\]
$H$ has rank $8$ and $H^+$ has rank $6$. At $z=0$ the quotient $H/H^+$ is $K[N_2]/(N_2^2)$, on which $\alpha_0$ has the eigenvalues $1$ and $p$.

(iii) \emph{Non-simplicial Mori cones.} The definition of an admissible basis does not require that the Mori cone is simplicial. For the hexagon, $n=2$, with the vertices
\[
  v_1,\dots,v_6\ =\ (1,0),\ (1,1),\ (0,1),\ (-1,0),\ (-1,-1),\ (0,-1),
\]
the relations $\rel_{s,i}$ are $C_a=\eps_{a-1}+\eps_{a+1}-\eps_a-\eps_0$ and $O_a=\eps_a+\eps_{a+3}-2\eps_0$ with indices modulo $6$. They generate a cone in $\R^4$ with the six extremal rays $C_a$. The elements $C_1$, $C_3$, $C_5$, $C_6-C_3$ are a $\Z$-basis of $\LL$: the projection of $\LL$ to the coordinates $3,4,5,6$ is an isomorphism, since $\{0,1,2\}$ is a maximal simplex, and it maps them to $(0,0,0,1)$, $(-1,1,0,0)$, $(0,1,-1,1)$, $(1,-1,1,-1)$, with determinant $1$. This basis is
admissible, since $C_4-C_1=C_2-C_5=C_6-C_3$ and $O_{a-1}=C_a+C_{a+1}$. Here $V=6$, $r^+=2$ and $\Gam=1$.

(iv) \emph{A lattice point inside a facet.} Let $u_1,\dots,u_5$ be primitive generators of the fan of $\PP(1,1,1,1,4)$, so $u_1+u_2+u_3+u_4+4u_5=0$, and let $\Delta$ be their convex hull. The only other lattice points of $\Delta$ are $0$ and $u_6=-u_5=\frac14(u_1+u_2+u_3+u_4)$, which is an interior point of a facet. The triangulation given by the blow-up of $\PP(1,1,1,1,4)$ at its singular point satisfies \hyp{U}, with $V=8$. The basis $\ell^{(1)}=(0;1,1,1,1,0,-4)$, $\ell^{(2)}=(-2;0,0,0,0,1,1)$ is admissible, because the $\rel_{s,i}$ are $\ell^{(1)}$, $\ell^{(2)}$ and $\ell^{(1)}+4\ell^{(2)}$. One finds
\[
  R=\Z[N_1,N_2]/\bigl(N_1^4,\,N_2(N_2-4N_1)\bigr),\qquad n_0=-2N_2,\qquad\Rbar=\Z[N_1]/(N_1^4),
\]
where $N_2=4N_1$ in $\Rbar$. So $H^+$ has rank $4$, $\int_XN_1^3=2$, $c_3=-148N_1^3$ in $\Rbar$ and $\chi=-296$, the Euler number of the octic hypersurface $X_8\subset\PP(1,1,1,1,4)$, which does not pass through the singular point. We prove a statement about the family with two parameters $z_1$, $z_2$. We do not claim the corresponding statement for the hypergeometric family with one parameter that is usually attached to $X_8$, because its parameter is $t=z_1z_2^4/(1-4z_2)^4$, which is not a monomial in $z_1$, $z_2$, and the locus $a_6=0$ is not in the chart of $z$. To see this write the equation in homogeneous coordinates as $a_5x_5^2+a_0x_5\mu+a_6\mu^2+\sum_{i\le4}a_ix_i^8=0$ with $\mu=x_1x_2x_3x_4$. The substitution $x_5\mapsto x_5+c\mu$ with $a_5c^2+a_0c+a_6=0$ removes $\mu^2$ and replaces $a_0$ by $\pm a_0(1-4z_2)^{1/2}$, since $z_2=a_5a_6/a_0^2$; and $z_1z_2^4=a_1a_2a_3a_4a_5^4/a_0^8$. In this example $H^+$ is much smaller than $H$, and the constant is $U(0)=\Lambda\bigl(1-148\,\zeta_p(3)N_1^3\bigr)$.

%% file: sec8-points.tex
\section{Points over finite fields and trace formulas}\label{sec:points}

This section and the next two link the operator $\alpha$ with zeta functions. The tools are standard: Dwork's trace formula \cite{Dwork60,Dwork62}, Serre's theory of completely continuous operators \cite{Serre62}, and in Section~\ref{sec:zeta} \'etale cohomology. We
keep \hyp{U}, an admissible basis and an odd prime $p$ fixed.

Let $q=p^a$. We put $\Oq:=W(\Fq)[\pi]$ and $\Kq:=\Oq[1/p]$. Since $K/\Qp$ is totally ramified, $\Kq=K\otimes_{\Qp}W(\Fq)[1/p]$, and the Frobenius of $W(\Fq)$ extends to an automorphism $\sigma$ of $\Kq$ over $K$; its fixed field is $K$. For $\bar z\in\Fq^r$ let $\hat z\in\Oq^r$ be the vector of the Teichm\"uller representatives, and
\[
  y_i:=\hat z^{p^i}=(\hat z_1^{p^i},\dots,\hat z_r^{p^i}),\qquad i\in\Z/a ;
\]
this is well defined because $\hat z^q=\hat z$, and $\sigma(y_i)=y_{i+1}$. To keep them apart from the faces of $\cT$, we use the letter $G$ for the \emph{faces of the polytope} $\Delta$. Unless the empty face is mentioned, faces $G$ are non-empty; $\Delta$ itself is a face. We put $d_G:=\dim G$, and $d_\emptyset:=-1$.

\subsection{The non-degenerate locus}
Let $Q_d$ be the part of degree $d$ of $S_{\Z[z]}/(W_0,\dots,W_n)$, where $\Z[z]=\Z[z_1,\dots,z_r]$. It is a finitely generated $\Z[z]$-module. Put
\[
  \dd:=\sum_{d\ge0}\Fitt_0(Q_d)\subset\Z[z].
\]

\begin{quoted}[see {\cite[\S15.8]{Eisenbud}, \cite{HerzogHibi}}]\label{q:initial}
Let $\mathsf k$ be a field, $I\subset\mathsf k[X_0,\dots,X_N]$ a homogeneous ideal and $\operatorname{in}(I)$ its initial ideal for a monomial order, that is, a total order of the monomials that is compatible with multiplication and has $1$ as its least element. The monomials outside $\operatorname{in}(I)$ are a basis of $\mathsf k[X]/I$, and if $\mathsf k[X]/\operatorname{in}(I)$ is Cohen--Macaulay, so is $\mathsf k[X]/I$.
\end{quoted}

\begin{proposition}\label{prop:dd}
Let $B$ be a ring with elements $z_1,\dots,z_r$ and $A_B=S_B/(W_0,\dots,W_n)$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A_B$ is a finitely generated $B$-module.
\item $W_0,\dots,W_n$ is a regular sequence on $S_B$ and $A_B$ is a finitely generated projective $B$-module.
\item $\dd B=B$.
\end{enumerate}
Moreover $\dd+(z_1,\dots,z_r)=\Z[z]$.
\end{proposition}
\begin{proof}
(ii)$\Rightarrow$(i) is Theorem~\ref{thm:T3}(a).

(i)$\Leftrightarrow$(iii). We have $(A_B)_d=Q_d\otimes_{\Z[z]}B$, and $A_B$ is generated in degree $1$. So $A_B$ is finitely generated if and only if $(A_B)_d=0$ for some $d$. Since $\Fitt_0(Q_d)B=\Fitt_0(Q_d\otimes B)$ annihilates $Q_d\otimes B$ and is $B$ if this module is zero, $(A_B)_d=0$ is equivalent to $\Fitt_0(Q_d)B=B$. This gives (i)$\Rightarrow$(iii). Conversely suppose
$\dd B=B$; then $\sum_{d\le D}\Fitt_0(Q_d)B=B$ for some $D$. For every prime ideal of $B$ with residue field $\mathsf k$ there is $d\le D$ with $Q_d\otimes\mathsf k=0$. As $Q_{d+1}$ is a quotient of $Q_d^{N+1}$, also $Q_D\otimes\mathsf k=0$. This holds for all primes, and $Q_D\otimes B$ is finitely generated, so $Q_D\otimes B=0$.

(i)$\Rightarrow$(ii). Let $\mathsf k$ be the residue field of a prime ideal $\mathfrak p$ of $B$. Order the monomials of $\mathsf k[e_0,\dots,e_N]$ first by degree, then by the weight $w^0$ of Theorem~\ref{thm:T1}(e), and then lexicographically. The initial monomial of $b_I=e^{1_I}-z^{\nu(1_I)}e^{\psi(\rho(1_I))}$ is $e^{1_I}$, because both monomials have the same degree and $w^0\cdot1_I>w^0\cdot\psi(\rho(1_I))$. So the initial ideal of the ideal
of relations of $S_\mathsf k$ contains the ideal of the Stanley--Reisner ring $\mathsf k[\cT]$; it is equal to it, since the monomials with face support are a basis of $S_\mathsf k$ (Theorem~\ref{thm:SB}(d)). By Quoted results~\ref{q:CM} and~\ref{q:initial}, $S_\mathsf k$ is Cohen--Macaulay, and it has the Hilbert series of $\mathsf k[\cT]$, in particular dimension $n+1$. By (i), $S_\mathsf k/(W)=A_B\otimes\mathsf k$ has finite dimension. So $W$ is a homogeneous system of parameters, and it is $S_\mathsf k$-regular by Quoted result~\ref{q:hsop}. Hence
$\Kos(W;S_\mathsf k)$ is acyclic in positive degrees, and $\dim(A_\mathsf k)_d=h_d$. Lemma~\ref{lem:lift} for the local ring $B_{\mathfrak p}$ and its maximal ideal, applied to the part of degree $d$ of $\Kos(W;S_{B_{\mathfrak p}})$, shows that this complex is acyclic in positive degrees with $H_0=(A_B)_d\otimes B_{\mathfrak p}$ free of rank $h_d$. This holds for all $\mathfrak p$. So $\Kos(W;S_B)$ is acyclic in positive degrees, the finitely presented modules $(A_B)_d$ are projective of rank $h_d$, and $W$ is
regular by Lemma~\ref{lem:koszul}(ii).

For $B=\Z$ and $z=0$ the module $A_B=R$ is finitely generated. By (i)$\Rightarrow$(iii), $\dd$ is mapped onto $\Z$ under $z\mapsto0$, which is the last statement.
\end{proof}

For a field $k$ let $\mathcal U(k)$ be the set of $\bar z\in k^r$ with $\dd k=k$, where $\Z[z]$ is mapped to $k$ by $z\mapsto\bar z$. These are the $k$-points of an open subscheme $\mathcal U$ of affine space. By the proposition, $\bar z\in\mathcal U(k)$ if and only if $S_{(k,\bar z)}/(W_0,\dots,W_n)$ has finite dimension, and $0\in\mathcal U(k)$.

\subsection{Non-degenerate Laurent polynomials}
\begin{definition}\label{def:nondeg}
Let $P\subset\R^d$ be a lattice polytope of dimension $d$, $k$ a field and $f=\sum_{m\in P\cap\Z^d}a_mx^m$ a Laurent polynomial over $k$ with $a_m\ne0$ for the vertices $m$ of $P$. For a non-empty face $G$ of $P$ put $f_G:=\sum_{m\in G}a_mx^m$. We call $f$ \emph{non-degenerate} (with respect to $P$) if for every non-empty face $G$ of $P$, including $P$ itself, the $d+1$ equations
\[
  f_G=x_1\,\partial f_G/\partial x_1=\dots=x_d\,\partial f_G/\partial x_d=0
\]
have no common solution in $(\bar k^\times)^d$.
\end{definition}

\begin{lemma}\label{lem:abar}
Let $k$ be a field and $\bar z\in(k^\times)^r$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is $\bar a\in(k^\times)^{N+1}$ with $\bar a^{\ell^{(k)}}=\bar z_k$ for all $k$. Two such vectors differ by $a_i\mapsto c\,t^{v_i}a_i$ with $c\in k^\times$, $t\in(k^\times)^n$. This replaces $f(x)$ by $c\,f(tx)$.
\item Let $f=f_{\bar a}=\sum_i\bar a_ix^{v_i}$. The isomorphism $S_{(k,\bar z)}\cong k[x^M]$, $e_m\mapsto\bar a^{\psi(m)}x^m$, of Theorem~\ref{thm:SB}\textup{(f)} maps $W_0$ to $x_0f$ and $W_j$ to $x_0\cdot x_j\,\partial f/\partial x_j$ for $j=1,\dots,n$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Put $\bar a_i:=\prod_k\bar z_k^{c_{k,i}}$ with the $c_k$ of Section~\ref{ss:R}. If $b$ is the quotient of two solutions, then $b^\ell=1$ for all $\ell\in\LL$. So $u\mapsto b^u$ factors through $\rho\colon\Z^{N+1}\to\Z^{n+1}$, which is onto, and $b_i=\beta^{\vh_i}$ for some $\beta=(c;t)\in(k^\times)^{n+1}$. (b) $\delta_j$ corresponds to $x_j\partial/\partial x_j$.
\end{proof}

For a face $G$ let $C_G\subset C$ be the cone over $1\times G$, and $C_\emptyset:=\{0\}$. These are the faces of the cone $C$.

\begin{lemma}\label{lem:orbits}
Let $k$ be algebraically closed. The $k$-points of $\Spec k[x^M]$ are the maps $\chi\colon M\to k$ with $\chi(0)=1$ and $\chi(m+m')=\chi(m)\chi(m')$. Such a map is either the vertex, $\chi(m)=0$ for all $m\ne0$, or there are a face $G$ and $\xi\in(k^\times)^{n+1}$ with $\chi(m)=\xi^m$ for $m\in M\cap C_G$ and $\chi(m)=0$ for the other $m$.
\end{lemma}
\begin{proof}
Let $\mathcal S:=\{m:\chi(m)\ne0\}$. Then $m+m'\in\mathcal S$ if and only if $m,m'\in\mathcal S$. Let $\tau$ be the smallest face of $C$ that contains $\mathcal S$. For each proper face $\tau'$ of $\tau$ choose an element of $\mathcal S\smallsetminus\tau'$, and let $m_1\in\mathcal S$ be the sum of these elements (and $m_1=0$ if $\tau=0$). If $m_1$ were in a proper face $\tau'$ of $\tau$, all summands would be in $\tau'$; so $m_1$ lies in the relative interior of $\tau$.
For $m\in M\cap\tau$ and large $L\in\N$ we have $Lm_1-m\in\tau\cap\Z^{n+1}\subset M$, and $Lm_1=m+(Lm_1-m)\in\mathcal S$ gives $m\in\mathcal S$. So $\mathcal S=M\cap\tau$. If $\tau=C_G$, then $M\cap C_G$ generates the group $\widehat\Lambda_G:=\Z^{n+1}\cap\operatorname{span}(C_G)$, since $u=(u+Lm_1)-Lm_1$. So $\chi$ extends to a homomorphism $\widehat\Lambda_G\to k^\times$, and from there to $\Z^{n+1}$, because $\widehat\Lambda_G$ is a direct summand.
\end{proof}

\begin{proposition}\label{prop:nondeg}
Let $k$ be a field, $\bar z\in(k^\times)^r$, and $\bar a$ as in Lemma~\ref{lem:abar}. Then $\bar z\in\mathcal U(k)$ if and only if $f_{\bar a}$ is non-degenerate with respect to $\Delta$.
\end{proposition}
\begin{proof}
We may assume that $k$ is algebraically closed: $\dd k=k$ is equivalent to $\dd\bar k=\bar k$, and Definition~\ref{def:nondeg} refers to points over $\bar k$. Let $A:=S_{(k,\bar z)}/(W_0,\dots,W_n)$, a graded $k$-algebra with $A_0=k$ that is generated in degree $1$. If $\dim A<\infty$, the $e_i$ are nilpotent in $A$, and the only point of $\Spec A$ is the vertex. If the vertex is the only point, the $e_i$ are nilpotent by the Nullstellensatz, and $\dim A<\infty$. So $\bar z\in\mathcal U(k)$ if and only if the vertex is the only common zero of the $W_j$. By Lemma~\ref{lem:abar} we may compute in $k[x^M]$, where $W_j=\sum_i\vh_{i,j}\bar a_ix^{\vh_i}$. At a point
of the second kind in Lemma~\ref{lem:orbits}, with face $G$ and $\xi=(x_0,x)$, only the $i$ with $v_i\in G$ contribute, and
\[
  W_0=x_0\,f_G(x),\qquad W_j=x_0\cdot(x_j\,\partial f_G/\partial x_j)(x)\quad(j\ge1).
\]
So there is a common zero other than the vertex if and only if $f_{\bar a}$ is degenerate.
\end{proof}

\begin{remark}
For a proper face $G$ of the reflexive polytope $\Delta$ the equation $f_G=0$ follows from the other $n$ equations, in every characteristic: there is $u\in\Z^n$ with $\langle u,v\rangle=-1$ for $v\in G$, and $\sum_ju_jx_j\partial f_G/\partial x_j=-f_G$. For $G=\Delta$ the equation $f=0$ has to be kept, since the constant term $a_0$ does not occur in the other equations.
\end{remark}

Let $P$, $f$ be as in Definition~\ref{def:nondeg} and let $G$ be a face of $P$ with $d_G\ge1$. Choose a vertex $v$ of $G$ and put
\[
  \Lambda_G:=\Z^d\cap\operatorname{lin}(G-v),\quad T_G:=\Spec k[\Lambda_G],\quad g_G:=x^{-v}f_G\in k[\Lambda_G],\quad Z_G:=\{g_G=0\}\subset T_G .
\]
$\Lambda_G$ is a direct summand of $\Z^d$ of rank $d_G$. For a vertex $G$ put $Z_G:=\emptyset$.

\begin{lemma}\label{lem:faces-smooth}
Let $f$ be non-degenerate with respect to $P$ and $d_G\ge1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $g_G$ is non-degenerate with respect to the polytope $G-v$ in $\Lambda_G\otimes\R$, for any choice of a basis of $\Lambda_G$.
\item $g_G$ and its differential have no common zero on $T_G$. So $Z_G$ is smooth over $k$ of pure dimension $d_G-1$, or empty.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $G'$ be a face of $G$ and $g_{G'}:=x^{-v}f_{G'}$. For $u'\in\Hom(\Lambda_G,\Z)$ let $\partial_{u'}$ be the derivation $x^\lambda\mapsto u'(\lambda)x^\lambda$. Suppose $y\in T_G(\bar k)$ is a common zero of $g_{G'}$ and all $\partial_{u'}g_{G'}$. As $\Lambda_G$ is a direct summand, $y$ is the restriction of some $x\in(\bar k^\times)^d$, and every $u'$ is the restriction of some $u\in\Hom(\Z^d,\Z)$. From
\[
  \partial_uf_{G'}=u(v)\,f_{G'}+x^v\,\partial_{u'}g_{G'}
\]
we see that $f_{G'}$ and all $\partial_uf_{G'}$ vanish at $x$, in particular those for the coordinate forms $u$. This contradicts the non-degeneracy of $f$, and (a) follows. For $G'=G$ use that the derivations $\partial_{u'}$ span the tangent space of $T_G$ at every point, and the Jacobian criterion.
\end{proof}

\subsection{A ring that connects \texorpdfstring{$z=0$}{z=0} with the points}
Let $h\in\Z[z]$ with $h\notin p\Z[z]$, and let $B_h$ be the $\pi$-adic completion of $\cO[z_1,\dots,z_r,1/h]$.

\begin{proposition}\label{prop:Bh}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $B_h$ is an integral domain, flat over $\cO$, $\pi$-adically separated and complete. There are a unique continuous $\cO$-algebra endomorphism $\phi$ of $B_h$ with $\phi(z_k)=z_k^p$ and unique continuous $\cO$-linear derivations $\vth_k$ that extend $z_k\partial/\partial z_k$. If $h\in\dd$, then $B_h$ is a differential base.
\item Let $h\in\dd$, and let $\bar z\in\Fq^r$ with $h(\bar z)\ne0$. For every $i$ the ring $\Oq$ with the elements $y_i$ is a regular base, and there is an $\cO$-algebra homomorphism $\ev_i\colon B_h\to\Oq$ with $\ev_i(z)=y_i$. One has $\ev_i\circ\phi=\ev_{i+1}$ and $\ev_i=\sigma^i\circ\ev_0$. The operators of Theorem~\ref{thm:T6} satisfy
\[
  \alpha_i:=\alpha_{(\Oq,y_i)}=\alpha_{(B_h,z)}\otimes_{\ev_i}\Oq .
\]
\item If $p\nmid h(0)$, then $B_h\to\cO[[z]]$ is injective and commutes with $\phi$ and the $\vth_k$.
\item For every $\bar z\in\mathcal U(\Fq)$ there is $h\in\dd$ with $p\nmid h(0)$ and $h(\bar z)\neq0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) $A_0:=\cO[z,1/h]$ is a noetherian domain that is flat over $\cO$, so its completion $B_h$ is flat, separated and complete, with $B_h/\pi^mB_h=A_0/\pi^mA_0$. The ring $B_h/\pi B_h=\Fp[z,1/\bar h]$ is a domain, and it is not zero because $\bar h\ne0$. If $xy=0$ with $x,y\neq0$ in $B_h$, write $x=\pi^bx'$, $y=\pi^cy'$ with $x',y'\notin\pi B_h$; then $x'y'=0$ contradicts the last statement. Since $h$ has integral coefficients, $h(z^p)=h(z)^p+p\,g(z)$ with $g\in\Z[z]$, so $h(z^p)=h^p(1+p\,g\,h^{-p})$ is a
unit of $B_h$, and $z\mapsto z^p$ extends to $A_0\to B_h$ and then to $B_h$. The derivations $z_k\partial/\partial z_k$ of $A_0$ preserve $\pi^mA_0$ and extend by continuity. They commute, and $\vth_kz_l=\delta_{kl}z_l$. Both $\vth_k\circ\phi$ and $p\,\phi\circ\vth_k$ are continuous $\cO$-linear maps $D$ with $D(xy)=\phi(x)D(y)+\phi(y)D(x)$; they agree on the $z_l$, hence on $\cO[z]$, on $A_0$ and on $B_h$. If $h\in\dd$, then $\dd B_h=B_h$, and $B_h$ is a regular base by Proposition~\ref{prop:dd}.

(b) $h$ has integral coefficients, so the reduction of $h(y_i)$ is $h(\bar z)^{p^i}\ne0$, and $h(y_i)\in\Oq^\times$. Hence $\dd\Oq=\Oq$ for the point $y_i$, and $(\Oq,y_i)$ is a regular base by Proposition~\ref{prop:dd}. The map $\ev_i$ exists on $A_0$ and extends by completeness. The maps $\ev_i\circ\phi$ and $\ev_{i+1}$, and also $\ev_i$ and $\sigma^i\circ\ev_0$, are continuous $\cO$-algebra homomorphisms that agree on the $z_k$. The last statement is Theorem~\ref{thm:T6}(d) for $\ev_i$; note that $(\Oq,y_i^p)=(\Oq,y_{i+1})$.

(c) $h(0)\in\Zp^\times$, so $h$ is a unit of the complete ring $\cO[[z]]$. This gives the map, and it commutes with $\phi$ and $\vth_k$ because it does so on $A_0$. Modulo $\pi$ it is $\Fp[z,1/\bar h]\to\Fp[[z]]$, which is injective. If $0\ne x\in B_h$ is mapped to $0$, write $x=\pi^bx'$ with $x'\notin\pi B_h$; then $x'$ is mapped to $0$ and so $x'\in\pi B_h$, a contradiction.

(d) $\fm_0:=(p,z_1,\dots,z_r)$ and $\fm_{\bar z}:=\ker(\Z[z]\to\Fq,\,z\mapsto\bar z)$ are prime ideals of $\Z[z]$. Neither contains $\dd$: for $\fm_0$ use $\dd+(z)=\Z[z]$, and for $\fm_{\bar z}$ use $\bar z\in\mathcal U(\Fq)$. Choose $h_1\in\dd\smallsetminus\fm_0$ and $h_2\in\dd\smallsetminus\fm_{\bar z}$. One of $h_1$, $h_2$, $h_1+h_2$ lies in neither ideal. This is the required $h$.
\end{proof}

For $\bar z\in\mathcal U(\Fq)$ we write $H_{y_i}:=H_{(\Oq,y_i)}$, a vector space over $\Kq$ of dimension $V$. The operators $\alpha_i\colon H_{y_i}\to H_{y_{i+1}}$ are $\Kq$-linear and do not depend on the choice of $h$. As $y_a=y_0=\hat z$, the composite
\begin{equation}\label{eq:alpha-a}
  \alpha^{(a)}:=\alpha_{a-1}\circ\dots\circ\alpha_1\circ\alpha_0\colon\ H_{\hat z}\longrightarrow H_{\hat z}
\end{equation}
is an endomorphism.

\subsection{The Dwork operator on a Banach space}\label{ss:banach}
Let $\bar z\in\mathcal U(\Fq)$; coordinates $\bar z_k=0$ are allowed. Let $y$ be one of the points $y_i$ and $S:=S_{(\Oq,y)}$. Put $\tilde e_m:=\pi^{\deg m}e_m$ and
\[
  \Ban_y:=\Bigl\{\sum_{m\in M}c_m\tilde e_m:\ c_m\in\Kq,\ c_m\to0\Bigr\},\qquad\Bigl|\sum c_m\tilde e_m\Bigr|:=\max_m|c_m| .
\]
This is a Banach space with the orthonormal basis $(\tilde e_m)$. Let $\Ban_y^\circ$ be its unit ball. For $b>\frac1{p-1}$ we have, with the notation \eqref{eq:Lbc} for $B=\Oq$,
\begin{equation}\label{eq:inclusions}
  S_{\Kq}\subset L(b)\subset\Ban_y,\qquad\Ban^\circ_y\subset L\bigl(\tfrac1{p-1},0\bigr).
\end{equation}
Since $D_j\tilde e_m=m_j\tilde e_m+\sum_i\vh_{i,j}\,y^{\nu(\eps_i+\psi(m))}\,\tilde e_{m+\vh_i}$, the operators $D_j$ preserve $\Ban_y^\circ$. Under the isomorphism $\Ban^\circ_y/\pi\Ban_y^\circ\cong S_{(\Fq,\bar y)}$, $\tilde e_m\mapsto e_m$, they reduce to $D_j^\natural=\delta_j+W_j$.

\begin{lemma}\label{lem:banach}
Let $\bar z\in\mathcal U(\Fq)$ and let $y$ be one of the $y_i$. Let $c_0,\dots,c_n\in\Z$ and $D_j^c:=D_j+c_j$. Let $b_1,\dots,b_V\in S$ be homogeneous elements whose images are a basis of $S_{(\Fq,\bar y)}/(W_0,\dots,W_n)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The Koszul complexes of $(D_j^c)$ on $S_{\Kq}$ and on $\Ban_y$ are acyclic in positive degrees.
\item $S_{\Kq}=\bigoplus_l\Kq b_l\oplus\sum_jD_j^cS_{\Kq}$ and $\Ban_y=\bigoplus_l\Kq b_l\oplus\sum_jD_j^c\Ban_y$. The subspace $\sum_jD_j^c\Ban_y$ is closed.
\item The inclusion induces an isomorphism $S_{\Kq}/\sum_jD_j^cS_{\Kq}\to\Ban_y/\sum_jD_j^c\Ban_y$ of spaces of dimension $V$. For $c=0$ and $b>\frac1{p-1}$ also $H_y\cong L(b)/\sum_jD_jL(b)\cong\Ban_y/\sum_jD_j\Ban_y$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Step 1: polynomials.} We use Theorem~\ref{thm:T3} for the shifted operators, see Remark~\ref{rem:shifted}. Since $(\Oq,y)$ is a regular base (Proposition~\ref{prop:Bh}(b),(d)), the remark applies over $\Oq$ and, by Theorem~\ref{thm:T3}(a), over $\Fq$. By Nakayama's lemma the $b_l$ also give a basis of $A_{\Oq}$. Over $\Oq$ the remark gives the statements on $S_{\Kq}$. Over
$\Fq$, with $\bar S:=S_{(\Fq,\bar y)}$ and $\bar D_j:=D_j^\natural+c_j$ on $\bar S$, we obtain:
\begin{enumerate}[label=\textup{(\Alph*)}]
\item $\Kos(\bar D;\bar S)$ is acyclic in positive degrees;
\item $\bar S=\bigoplus_l\Fq\bar b_l\oplus\sum_j\bar D_j\bar S$.
\end{enumerate}

\emph{Step 2: lifting to $\Ban_y^\circ$.} Let $\mathcal K_i:=\Kos_i(D^c;\Ban_y^\circ)$. These modules are $\pi$-torsion-free, $\pi$-adically separated and complete, and $\mathcal K_\bullet/\pi\mathcal K_\bullet=\Kos(\bar D;\bar S)$. Put $b'_l:=\pi^{\deg b_l}b_l$; this is the element of $\Ban_y^\circ$ with the same coefficients with respect to the $\tilde e_m$ as $b_l$ has with respect to the $e_m$, so it reduces to $\bar b_l$.

Let $x\in\mathcal K_i$, $i>0$, be a cycle. By (A), $x=\partial u_0+\pi x_1$, and $x_1$ is again a cycle. By iteration $x=\partial(\sum_\nu\pi^\nu u_\nu)$. In the same way (B) gives $\Ban_y^\circ=\sum_l\Oq b'_l+\sum_jD_j^c\Ban_y^\circ$. Now suppose that $\sum_lc_lb'_l=\partial s$ with $c_l\in\Oq$ not all in $\pi\Oq$ and $s\in\pi^{-t}\mathcal K_1$, where $t\ge0$ is minimal among all such $s$ for the given $c_l$. If $t=0$, reduction modulo $\pi$ contradicts (B). If $t>0$, then $\pi^ts$ reduces to a cycle, so
$\pi^ts=\partial u+\pi s'$ with $u\in\mathcal K_2$ and $s'\in\mathcal K_1$ by (A). Then $s-\pi^{-t}\partial u=\pi^{1-t}s'$ has the same boundary as $s$, which contradicts the minimality of $t$. After inverting $\pi$ we get the statements on $\Ban_y$ in (a) and the decomposition in (b). By this decomposition and the one of $\Ban_y^\circ$, the projection of $\Ban_y$ onto $\bigoplus_l\Kq b_l$ along $\sum_jD^c_j\Ban_y$ maps $\Ban_y^\circ$ into $\bigoplus_l\Oq b'_l$. So it is continuous, and its kernel $\sum_jD_j^c\Ban_y$ is closed.

\emph{Step 3.} (c) follows from (b), and for $L(b)$ from Theorem~\ref{thm:T5}(iii).
\end{proof}

\begin{quoted}[Serre \cite{Serre62}]\label{q:serre}
Let $E$ be a Banach space over $\Kq$ with an orthonormal basis $(\eta_j)_{j\in J}$, that is, $E$ is isomorphic to the space of families $(c_j)_{j\in J}$ that tend to $0$. A continuous endomorphism of $E$ is \emph{completely continuous} if it is a limit, in the operator norm, of continuous endomorphisms of finite rank. These endomorphisms form a two-sided ideal in the ring of continuous endomorphisms.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Corollary of Prop.\ 4)} A continuous $u$ with $u(\eta_j)=\sum_iu_{ij}\eta_i$ is completely continuous if and only if $\sup_j|u_{ij}|\to0$ when $i$ tends to infinity in $J$.
\item \textup{(Prop.\ 7, Cor.\ 3)} A completely continuous $u$ has a determinant $\det(1-tu)$, an entire power series in $t$, and a trace $\Tr(u)=\sum_iu_{ii}$. They do not depend on the basis, and $\det(1-tu)=\exp\bigl(-\sum_{s\ge1}\Tr(u^s)\,t^s/s\bigr)$.
\item \textup{(Prop.\ 9)} Let $0\to E_0\to E_1\to\dots\to E_m\to0$ be a sequence of such spaces and continuous linear maps that is exact as a sequence of vector spaces, and let $u_i$ be completely continuous endomorphisms of the $E_i$ that commute with these maps. Then $\prod_i\det(1-tu_i)^{(-1)^i}=1$.
\end{enumerate}
\end{quoted}

Let $\Ban'_y\subset\Ban_y$ be the closed span of the $\tilde e_m$ with $m$ in the interior of $C$.

\begin{lemma}\label{lem:alpha-banach}
Let $\bar z\in\mathcal U(\Fq)$ and $i\in\Z/a$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\alpha=\Psi\circ\cF$ maps $\Ban^\circ_{y_i}$ into $\Ban^\circ_{y_{i+1}}$. If $(A_{uv})$ is its matrix in the bases $(\tilde e_m)$, $u$ being the index of the image, then $\ord(A_{uv})\ge\kappa\deg(u)$, with $\kappa>0$ as in \eqref{eq:kappa}. All composites of these operators are completely continuous.
\item $\alpha\circ D_j=p\,D_j\circ\alpha$, and the map that $\alpha$ induces from $H_{y_i}=\Ban_{y_i}/\sum_jD_j\Ban_{y_i}$ to $H_{y_{i+1}}$ is $\alpha_i$.
\item $\alpha(\Ban'_{y_i})\subset\Ban'_{y_{i+1}}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By \eqref{eq:inclusions} and \eqref{eq:alpha-est}, $\alpha$ maps $\Ban^\circ_{y_i}$ into $L^\phi(\frac{p-1}p,0)$, which is the space $L(\frac{p-1}p,0)$ for the point $y_i^p=y_{i+1}$. For $\sum c_ue_u$ in this space, $\ord(c_u\pi^{-\deg u})\ge(\frac{p-1}p-\frac1{p-1})\deg u=\kappa\deg u$. For $\xi=\sum_vc_v\tilde e_v\in\Ban_{y_i}$ the coefficient of $\tilde e_u$ in $\alpha(\xi)$ is the finite sum of the $A_{uv}c_v$ with $\deg v\le p\deg u$, by \eqref{eq:alpha-em}. So $\alpha$ is the continuous operator of norm $\le1$ with the matrix $(A_{uv})$. All $\Ban_{y_i}$ are, by their bases, the same space of families $(c_m)_{m\in M}$ that tend to $0$. There are finitely many $u$ of each degree, so $\sup_v|A_{uv}|\le p^{-\kappa\deg u}$ tends to $0$, and $\alpha$ and the composites are completely
continuous by Quoted result~\ref{q:serre}.

(b) The formula is Proposition~\ref{prop:commute}(a). Theorem~\ref{thm:T6} defines $\alpha_i$ by the same operator on $L(b)$, and we use Lemma~\ref{lem:banach}(c).

(c) By \eqref{eq:alpha-em}, $\alpha(e_m)$ is a series in
the $e_{m'}$ with $m'=(m+\rho(u))/p$. If $m$ is in the interior of $C$, so is $m+\rho(u)$, because $\rho(u)\in C$.
\end{proof}

We write $\alpha^{(a)}$ also for the composite \eqref{eq:alpha-a} on $\Ban_{\hat z}$.

\subsection{The trace formula}
In this subsection, and in Lemma~\ref{lem:face-traces} and Theorem~\ref{thm:trace-interior}, all coordinates of $\bar z\in\mathcal U(\Fq)$ are non-zero. We fix $\bar a\in(\Fq^\times)^{N+1}$ with $\bar a^{\ell^{(k)}}=\bar z_k$, and put $f:=f_{\bar a}$ and $Z:=Z_\Delta=\{f=0\}\subset\Gm^n$. For a face $G$ of $\Delta$ and $s\ge1$ let
\[
  N_G(s):=\#Z_G(\mathbb F_{q^s}),
\]
so $N_G(s)=0$ if $G$ is a vertex. Let $\hat a$ be the Teichm\"uller lift of $\bar a$; then $\hat a^{\ell^{(k)}}=\hat z_k$.

\begin{quoted}[Dwork; see {\cite[\S4a]{Dwork62}, \cite[Ch.~III, \S5]{Koblitz}}]\label{q:splitting}
$\theta(1)$ is a primitive $p$-th root of unity. If $c\in W(\mathbb F_{p^m})$ satisfies $c^{p^m}=c$, then $\prod_{l=0}^{m-1}\theta(c^{p^l})=\theta(1)^{c+c^p+\dots+c^{p^{m-1}}}$, where the exponent is an element of $\Zp$.
\end{quoted}

Let $\chp\colon\Fp\to\cO^\times$ be the character $\chp(c)=\theta(1)^c$. The exponent above is the trace of $c$ from $W(\mathbb F_{p^m})$ to $\Zp$, so the product is $\chp(\Tr_{\mathbb F_{p^m}/\Fp}\bar c)$. For a finite field $\mathbb F\supset\Fp$ and $c\in\mathbb F$
\begin{equation}\label{eq:char-sum}
  \sum_{x_0\in\mathbb F^\times}\chp\bigl(\Tr_{\mathbb F/\Fp}(x_0c)\bigr)=\begin{cases}|\mathbb F|-1&\text{if }c=0,\\-1&\text{if }c\ne0,\end{cases}
\end{equation}
because $x_0\mapsto\chp(\Tr(x_0c))$ is a non-trivial character of $\mathbb F$ for $c\neq0$.

\begin{lemma}\label{lem:monomial-model}
Let $\bar z\in\mathcal U(\Fq)$ have non-zero coordinates, and let $\hat a$ be as above. Let $s\ge1$, $Q:=q^s$, and
\[
  \mathcal G_s(x):=\prod_{l=0}^{as-1}\prod_{j=0}^N\theta\bigl(\hat a_j^{p^l}x^{p^l\vh_j}\bigr)=\sum_{u\in M}g_u\,x^u .
\]
The diagonal entry of $(\alpha^{(a)})^s$ at $\tilde e_m$ is $g_{(Q-1)m}$. Moreover $\ord(g_u)\ge\frac{p-1}{p^{as+1}}\deg u$.
\end{lemma}
\begin{proof}
Let $\mathfrak F:=\prod_{m\in M}\Kq x^m$, a ring of formal series, and let $\Psi$ act on it by $x^{pm}\mapsto x^m$ and $x^m\mapsto0$ for $m\notin pM$. Put $a^{(i)}:=\hat a^{p^i}$, so $(a^{(i)})^{\ell^{(k)}}=y_{i,k}$. The map $\iota_i\colon e_m\mapsto(a^{(i)})^{\psi(m)}x^m$ is a ring isomorphism $\Shat_{(\Kq,y_i)}\to\mathfrak F$ (Theorem~\ref{thm:SB}(f), degree by degree). It maps $\cF$ to $F_i(x):=\prod_j\theta(a^{(i)}_jx^{\vh_j})$, and $\iota_{i+1}\Psi=\Psi\iota_i$ because $(a^{(i)})^{p\psi(m)}=(a^{(i+1)})^{\psi(m)}$. So
$\iota_{i+1}\circ\alpha\circ\iota_i^{-1}=\Psi\circ F_i$. We have $\Psi\circ G(x^p)=G(x)\circ\Psi$ for $G\in\mathfrak F$, and $\iota_a=\iota_0$. Moving all $\Psi$ to the left we get
\[
  \iota_0\,(\alpha^{(a)})^s\,\iota_0^{-1}=\Psi^{as}\circ\prod_{l=0}^{as-1}F_l(x^{p^l})=\Psi^{as}\circ\mathcal G_s .
\]
The coefficient of $x^m$ in $\Psi^{as}(\mathcal G_sx^m)$ is that of $x^{Qm}$ in $\mathcal G_sx^m$. Conjugation by the diagonal maps $\iota_0$ and $e_m\mapsto\tilde e_m$ does not change diagonal entries. All composites may be computed coefficientwise, since for each $u$ only finitely many $v$ contribute to the coefficient of $e_u$. Finally the term of degree $kp^l$ of a factor of $\mathcal G_s$ has $\ord\ge k\frac{p-1}{p^2}\ge kp^l\cdot\frac{p-1}{p^{as+1}}$.
\end{proof}

\begin{proposition}\label{prop:trace}
Let $\bar z\in\mathcal U(\Fq)$ have non-zero coordinates, and let $\bar a$ and $f$ be as above. For $s\ge1$ and $Q=q^s$
\[
  (Q-1)^{n+1}\,\Tr\bigl((\alpha^{(a)})^s\,|\,\Ban_{\hat z}\bigr)=\Ups_s:=\sum_{(x_0,x)\in(\mathbb F_Q^\times)^{n+1}}\chp\bigl(\Tr_{\mathbb F_Q/\Fp}(x_0f(x))\bigr)=Q\,N_\Delta(s)-(Q-1)^n .
\]
\end{proposition}
\begin{proof}
By Quoted result~\ref{q:serre}(b) and Lemma~\ref{lem:monomial-model} the trace is $\sum_{m\in M}g_{(Q-1)m}$. Let $\xi=(\xi_0,\dots,\xi_n)$ run through the $(Q-1)$-th roots of unity in $W(\mathbb F_Q)$. Let $K_Q:=K\otimes_{\Qp}W(\mathbb F_Q)[1/p]$. Each factor of $\mathcal G_s$ lies in the Banach algebra of all $\sum_{u\in M}c_ux^u$ with $c_u\in K_Q$, $c_u\to0$; this is an algebra because $\deg$ is additive and there are finitely many $u$ of each degree. Evaluation at $\xi$ is a continuous ring homomorphism from it to $K_Q$. With $c_j:=\hat a_j\xi^{\vh_j}$, $c_j^Q=c_j$, Quoted result~\ref{q:splitting} gives
\[
  \mathcal G_s(\xi)=\prod_j\prod_{l=0}^{as-1}\theta(c_j^{p^l})=\chp\Bigl(\Tr\bigl(\textstyle\sum_j\bar a_j\bar\xi^{\vh_j}\bigr)\Bigr)=\chp\bigl(\Tr(x_0f(x))\bigr),\qquad\bar\xi=(x_0,x).
\]
The sum $\sum_\xi\xi^u$ is $(Q-1)^{n+1}$ if $u\in(Q-1)\Z^{n+1}$, and $0$ otherwise; and $M\cap(Q-1)\Z^{n+1}=(Q-1)M$ because $M=C\cap\Z^{n+1}$. So $\sum_\xi\mathcal G_s(\xi)=(Q-1)^{n+1}\sum_mg_{(Q-1)m}$, which is the first equality. By \eqref{eq:char-sum} the sum over $x_0$ is $Q-1$ if $f(x)=0$ and $-1$ otherwise. So $\Ups_s=(Q-1)N_\Delta(s)-\bigl((Q-1)^n-N_\Delta(s)\bigr)$.
\end{proof}

\begin{theorem}\label{thm:trace}
Let $\bar z\in\mathcal U(\Fq)$ have non-zero coordinates. Then
\[
  \det\bigl(1-t\,\alpha^{(a)}\,|\,H_{\hat z}\bigr)=\exp\Bigl(\sum_{s\ge1}\Ups_s\frac{t^s}s\Bigr)^{(-1)^n}=\Bigl[\zeta(Z,qt)\prod_{j=0}^n(1-q^jt)^{(-1)^{n-j}\binom nj}\Bigr]^{(-1)^n},
\]
where $\zeta(Z,t)=\exp(\sum_sN_\Delta(s)t^s/s)$ is the zeta function of $Z$ over $\Fq$. This is a polynomial with coefficients in $\Z$.
\end{theorem}
\begin{proof}
Let $\Kos_l$ be the terms of the Koszul complex of $(D_j)$ on $\Ban_{\hat z}$. Since $\alpha D_j=pD_j\alpha$, the maps $p^l\alpha$ on $\Kos_l$ form a morphism of complexes from the point $y_i$ to the point $y_{i+1}$. So $u_l:=q^l\alpha^{(a)}$ is an endomorphism of the complex, and all $u_l$ are completely continuous. By Lemma~\ref{lem:banach} the sequence
\[
  0\to\Kos_{n+1}\to\dots\to\Kos_1\to\Kos_0\to H_{\hat z}\to0
\]
is exact, with continuous maps, and $u_0$ induces $\alpha^{(a)}$ on $H_{\hat z}$ (Lemma~\ref{lem:alpha-banach}(b)). By Quoted result~\ref{q:serre}(b),(c),
\begin{align*}
  \log\det(1-t\alpha^{(a)}|H_{\hat z})&=-\sum_s\frac{t^s}s\Tr\bigl((\alpha^{(a)})^s|\Ban_{\hat z}\bigr)\sum_{l=0}^{n+1}(-1)^l\binom{n+1}lq^{ls}\\
  &=-\sum_s\frac{t^s}s\,(1-q^s)^{n+1}\,\Tr\bigl((\alpha^{(a)})^s|\Ban_{\hat z}\bigr)=(-1)^n\sum_s\Ups_s\frac{t^s}s .
\end{align*}
The second formula of the theorem follows from $\Ups_s=q^sN_\Delta(s)-\sum_j(-1)^{n-j}\binom njq^{js}$. As $\zeta(Z,t)\in1+t\Z[[t]]$, the coefficients are integers.
\end{proof}

\subsection{The interior module}\label{ss:interior-module}
By Theorem~\ref{thm:T1}(d), $m_0-\psi(m)_0$ is the gauge of $\Delta$ at $(m_1,\dots,m_n)$ for $m\in M$. A point $m\ne0$ of $M$ is in the interior of $C$ if and only if $(m_1,\dots,m_n)/m_0$ is in the interior of $\Delta$, that is, if the gauge is less than $m_0$, or $\psi(m)_0\ge1$; and $\psi(0)_0=0$. If $\psi(m)_0\ge1$, then $m=m'+\vh_0$ with $m':=\rho(\psi(m)-\eps_0)\in M$. Conversely $\psi(m'+\vh_0)=\psi(m')+\eps_0$ by Lemma~\ref{lem:psi}, since $\vh_0$ lies in every $\sigma_s$. As $e_0e_{m'}=e_{m'+\vh_0}$, the ideal $e_0S$ is spanned by the $e_m$ with $m$ in the interior of $C$. For a point $y=y_i$ as in Section~\ref{ss:banach} let
\[
  H'_y:=e_0S_{\Kq}\Big/\sum_jD_j(e_0S_{\Kq}),\qquad H^+_y:=\text{image of }e_0S_{\Kq}\text{ in }H_y,
\]
and let $c\colon H'_y\to H_y$ be the natural map. Its image is $H^+_y$. That $H^+_y$ is the fibre at $y$ of the module $H^+$ of Section~\ref{sec:interior}, continued to $B_h$, and has dimension $r^+$, is proved in Theorem~\ref{thm:points}(a). The operator $\alpha$ does not act on $e_0S_{\Kq}$, because its values are infinite series. Its action on $H'_y$ is defined through $\Ban'_y$:

\begin{proposition}\label{prop:interior-module}
Let $\bar z\in\mathcal U(\Fq)$, where zero coordinates are allowed.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The Koszul complexes of $(D_j)$ on $e_0S_{\Kq}$ and on $\Ban'_y$ are acyclic in positive degrees, and $H'_y\to\Ban'_y/\sum_jD_j\Ban'_y$ is an isomorphism of spaces of dimension $V$.
\item Through this isomorphism $\alpha$ induces $\alpha'_i\colon H'_{y_i}\to H'_{y_{i+1}}$, and $c\circ\alpha'_i=\alpha_i\circ c$. In particular $\alpha_i(H^+_{y_i})\subset H^+_{y_{i+1}}$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Multiplication by $e_0$ is an isomorphism $S_{\Kq}\to e_0S_{\Kq}$ and a topological isomorphism $\Ban_y\to\Ban'_y$, since it maps $\tilde e_m$ to $\pi^{-1}\tilde e_{m+\vh_0}$. From $\delta_j(e_0)=\delta_{j0}e_0$ we get $D_j(e_0\xi)=e_0(D_j+\delta_{j0})\xi$. So the claim is Lemma~\ref{lem:banach} for $c=(1,0,\dots,0)$.
(b) follows from Lemma~\ref{lem:alpha-banach}(b),(c) and the commutative square formed by $\Ban'_y\subset\Ban_y$ and $\alpha$.
\end{proof}

Let $\alpha'^{(a)}:=\alpha'_{a-1}\circ\dots\circ\alpha'_0$ on $H'_{\hat z}$. We compute its characteristic polynomial for $\bar z$ with non-zero coordinates. For a face $G$ put
\[
  \Ups^G_s:=q^sN_G(s)-(q^s-1)^{d_G},\qquad\Ups^\emptyset_s:=1 ;
\]
so $\Ups_s^G=-1$ if $G$ is a vertex, and $\Ups^\Delta_s=\Ups_s$.

\begin{lemma}\label{lem:face-traces}
Let $\bar z\in\mathcal U(\Fq)$ have non-zero coordinates, and let $\bar a$ and $f$ be as above. With $g_u$ as in Lemma~\ref{lem:monomial-model} and $Q=q^s$, for every face $G$ of $\Delta$, $\emptyset$ included,
\[
  \sum_{m\in M\cap C_G}g_{(Q-1)m}=(Q-1)^{-(d_G+1)}\,\Ups^G_s .
\]
\end{lemma}
\begin{proof}
For $G=\emptyset$ the sum is $g_0=1$. Let $G\neq\emptyset$. As $C_G$ is a face of $C$, a product of terms of the factors of $\mathcal G_s$ has its exponent in $C_G$ only if all factors with $v_j\notin G$ contribute the term $1$. So for $u\in C_G$, $g_u$ is the coefficient of $x^u$ in $\mathcal G^G_s:=\prod_l\prod_{v_j\in G}\theta(\hat a_j^{p^l}x^{p^l\vh_j})$, a series with exponents in $M\cap C_G\subset\widehat\Lambda_G=\Z^{n+1}\cap\operatorname{span}C_G$. Let $\widehat T_G$ be the torus of dimension $d_G+1$ with character group $\widehat\Lambda_G$. As
in the proof of Proposition~\ref{prop:trace}, with $M\cap C_G\cap(Q-1)\widehat\Lambda_G=(Q-1)(M\cap C_G)$, the left side multiplied by $(Q-1)^{d_G+1}$ is
\[
  \sum_{\eta\in\widehat T_G(\mathbb F_Q)}\chp\Bigl(\Tr\bigl(\textstyle\sum_{v_j\in G}\bar a_j\eta^{\vh_j}\bigr)\Bigr).
\]
For a vertex $v$ of $G$ we have $\widehat\Lambda_G=\Z(1;v)\oplus(0;\Lambda_G)$, so $\widehat T_G=\Gm\times T_G$ with $x_0:=\eta^{(1;v)}$, and the sum in the argument is $x_0\,g_G(y)$ with $y\in T_G$. By \eqref{eq:char-sum} the result is $(Q-1)N_G(s)-\bigl((Q-1)^{d_G}-N_G(s)\bigr)=\Ups^G_s$. If $G$ is a vertex, $g_G$ is a non-zero constant and the result is $-1$.
\end{proof}

\begin{theorem}\label{thm:trace-interior}
Let $\bar z\in\mathcal U(\Fq)$ have non-zero coordinates. Then
\[
  \det\bigl(1-t\,\alpha'^{(a)}\,|\,H'_{\hat z}\bigr)=\exp\Bigl(\sum_{s\ge1}\Ups'_s\frac{t^s}s\Bigr)^{(-1)^n},\qquad\Ups'_s:=\sum_{G}(1-q^s)^{n-d_G}\,\Ups^G_s ,
\]
where the sum is over all faces of $\Delta$, including $\Delta$ and $\emptyset$. Moreover
\begin{equation}\label{eq:Ups-closed}
  \Ups'_s=q^s\Bigl[\sum_{d_G\ge1}(1-q^s)^{n-d_G}\,N_G(s)-(1-q^s)^n\Bigr].
\end{equation}
\end{theorem}
\begin{proof}
Let $Q=q^s$. The cone $C_G$ is the disjoint union of the relative interiors of the $C_{G'}$, where $G'$ runs over the faces of $G$, $\emptyset$ included. The face lattice of a polytope is Eulerian, that is, its M\"obius function is $\mu(G',G)=(-1)^{d_G-d_{G'}}$ \cite[Ch.~3]{StanleyEC1}. The space $\Ban'_{\hat z}$ is a closed $\alpha^{(a)}$-stable subspace of $\Ban_{\hat z}$ with the orthonormal basis $(\tilde e_m)$, $m\in M\cap\operatorname{int}C$. The matrix of the restriction of $(\alpha^{(a)})^s$ is the corresponding submatrix. So the restriction is completely continuous, and its trace is the sum of the $g_{(Q-1)m}$ over these $m$; the sum may be rearranged because $g_u\to0$. By Lemma~\ref{lem:face-traces}
\[
  \Tr\bigl((\alpha'^{(a)})^s|\Ban'_{\hat z}\bigr)=\sum_{m\in M\cap\operatorname{int}C}g_{(Q-1)m}=\sum_G(-1)^{n-d_G}(Q-1)^{-(d_G+1)}\,\Ups^G_s,
\]
and $(Q-1)^{n+1}$ times this is $\Ups'_s$. Now the proof of Theorem~\ref{thm:trace} applies to $\Ban'_{\hat z}$, by Proposition~\ref{prop:interior-module}.

For the second formula, Euler's relation $\sum_{G\neq\emptyset}(-1)^{d_G}=1$ gives $\sum_{G\ne\emptyset}(1-Q)^{n-d_G}(Q-1)^{d_G}=(1-Q)^n$. Hence $\Ups'_s=Q\sum_{G\ne\emptyset}(1-Q)^{n-d_G}N_G(s)-(1-Q)^n+(1-Q)^{n+1}$, and vertices have $N_G=0$.
\end{proof}

%% file: sec9-continuation.tex
\section{The interior part away from \texorpdfstring{$z=0$}{z=0}}\label{sec:continuation}

By Theorem~\ref{thm:main}, $\alpha$ on $H^+$ is known over $K[[z]]$ in terms of the solutions at $z=0$. These series do not converge at the Teichm\"uller points of $(\Fq^\times)^r$ in general. We now show that $H^+$ and the matrix of $\alpha$ on it extend to the rings $B_h$ of Proposition~\ref{prop:Bh}, which have homomorphisms to $\cO[[z]]$ and to the points.

For $h\in\Z[z]$ with $h\notin p\Z[z]$ put $A_h:=B_h\otimes_\cO K$. If $p\nmid h(0)$, then $A_h\subset\cA\subset K[[z]]$ by Proposition~\ref{prop:Bh}(c), and $f(0)$ denotes the constant term of $f\in A_h$. If moreover $h\in\dd$, let $H_h:=H_{B_h}$, let $H_h^+\subset H_h$ be the image of $e_0S_{A_h}$, and $\omega:=[\pi e_0]\in H^+_h$ as in \eqref{eq:Hplus}. The modules $H_h$ and $H$ are projective, so
\[
  H_h\subset H_h\otimes_{A_h}\cA=H\subset\Hhat ,
\]
and these inclusions are compatible with $\alpha$. Indeed Theorem~\ref{thm:T6}(d) for the homomorphism $B_h\to\cO[[z]]$ gives the base change of $H_h$ and of the target of $\alpha$, and by \eqref{eq:phi-pull} the targets are $\phi^*H_h$ and $\phi^*H$; the identifications in \eqref{eq:phi-pull} are compatible with the base change because $B_h\to\cO[[z]]$ commutes with $\phi$. So $\phi^*H_h\otimes_{A_h}\cA=\phi^*H$, and $\phi^*H_h\subset\phi^*H$ because $\phi^*H_h$ is projective. The inclusions are also compatible with the $\nabla_k$: the map $B_h\to\cO[[z]]$ commutes with the $\vth_k$ (Proposition~\ref{prop:Bh}(c)), so the coefficientwise map $S_{A_h}\to S_\cA$ commutes with the operators $\DD_i$ of \eqref{eq:DD}, and with the $\nabla_k$ and $(\phi^*\nabla)_k$.

\subsection{The rings \texorpdfstring{$A_h$}{A\_h}}
In this subsection the number $r$ of the variables is arbitrary. $r=0$ is allowed; then $h$ is an integer prime to $p$ and $B_h=\cO$. Proposition~\ref{prop:Bh}(a),(c), apart from the last sentence of (a), does not involve the polytope and holds for every $r$ with the same proof.

\begin{quoted}\label{q:affinoid}
Let $K'$ be a finite extension of $K$; it is complete for a non-trivial valuation. The ring $K'\langle X_1,\dots,X_m\rangle$ of power series with coefficients tending to $0$ is noetherian, and the residue fields of its maximal ideals are finite extensions of $K'$ \cite[\S\S5.2, 6.1]{BGR}. We have $K\langle X\rangle\otimes_KK'=K'\langle X\rangle$, for $x\in K'^m$ with $|x_j|\le1$ the substitution $X\mapsto X+x$ is an automorphism of $K'\langle X\rangle$, and every $G\in K'\langle X\rangle$ is $G(0)$ plus an element of the ideal $(X_1,\dots,X_m)$. If $\mathfrak a$ is an ideal of a noetherian ring $P$ and $\hat P$ is the $p$-adic completion of $P$, then the $p$-adic completion of $P/\mathfrak a$ is $\hat P/\mathfrak a\hat P$ \cite[Ch.~10]{AtiyahMacdonald}. If $\fm$ is a proper ideal of a noetherian domain, then $\bigcap_m\fm^m=0$ \cite[\S8]{Matsumura}.
\end{quoted}

\begin{lemma}\label{lem:Ah}
Let $h\in\Z[z]$, $h\notin p\Z[z]$, and let $K'$ be a finite extension of $K$ with ring of integers $\cO'$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $A_h\otimes_KK'=K'\langle z,u\rangle/(uh-1)$ is a noetherian domain. The residue fields of the maximal ideals of $A_h$ are finite over $K$.
\item The derivations $\partial_j=\partial/\partial z_j$ of $\cO[z,1/h]$ extend to commuting $K'$-linear derivations of $A_h\otimes_KK'$ with $\partial_jz_i=\delta_{ij}$ and $\vth_j=z_j\partial_j$, and $z_j^b\,\partial_j^b=(\vth_j)_b$ for $b\ge0$.
\item Let $p\nmid h(0)$. For $I\subset\{1,\dots,r\}$ let $h_I$ be the polynomial obtained from $h$ by putting $z_i=0$ for $i\in I$. Then $h_I(0)=h(0)$, $B_h/(z_i:i\in I)=B_{h_I}$, the ring for $h_I$ in the variables $z_j$, $j\notin I$, and the maps from $B_h$ to $B_{h_I}$, to $\cO[[z]]$ and to $\cO[[z_j:j\notin I]]$ are compatible.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By Quoted result~\ref{q:affinoid} applied to $\cO[z,u]\to\cO[z,1/h]$ we have $B_h=\cO\langle z,u\rangle/(uh-1)$, which gives the first formula and the noetherian property; it also gives the statement on residue fields. $B':=B_h\otimes_\cO\cO'$ is a finite free $B_h$-module, so it is $\pi'$-torsion-free, $\pi'$-adically separated and complete for a uniformizer $\pi'$ of $\cO'$ (Proposition~\ref{prop:Bh}(a)). With the residue field $k'$ of $\cO'$ we have
$B'/\pi'B'=k'[z,1/\bar h]$, a domain because $\bar h\ne0$. As in the proof of Proposition~\ref{prop:Bh}(a), $B'$ is a domain.
(b) $\partial_j$ preserves $p^m\cO[z,1/h]$ and extends by continuity. The last formula follows from $[\partial_j,z_j]=1$ by induction on $b$. (c) Apply Quoted result~\ref{q:affinoid} to $\cO[z,1/h]\to\cO[z_j\,(j\notin I),1/h_I]$; all maps are continuous and agree on the $z_j$.
\end{proof}

\begin{lemma}\label{lem:off-hyperplanes}
Let $h\in\Z[z]$ with $h\notin p\Z[z]$. Let $\fm$ be a maximal ideal of $A_h$ that contains none of the $z_j$, and $J\subset\fm$ an ideal of $A_h$ with $\vth_jJ\subset J$ for all $j$. Then $J=0$.
\end{lemma}
\begin{proof}
\emph{Step 0.} Let $K':=A_h/\fm$, a finite extension of $K$, let $x_j\in K'^\times$ be the class of $z_j$, and $A':=A_h\otimes_KK'$. The map $\ev'\colon A'\to K'$, $a\otimes\lambda\mapsto\lambda\,(a\bmod\fm)$, is a surjective homomorphism of $K'$-algebras. Its kernel $\fm'$ contains $z_j-x_j$ and $J':=J\otimes_KK'$, and $K'\cap\fm'=0$. The ideal $J'$ is stable under the $\vth_j$. Let $B'=B_h\otimes_\cO\cO'$ and $\pi'$ be as in the proof of Lemma~\ref{lem:Ah}.

\emph{Step 1: $|x_j|\le1$ and $|h(x)|=1$.} If $|x_j|>1$, then $z_j-x_j=-x_j(1-x_j^{-1}z_j)$ with $x_j^{-1}z_j\in\pi'B'$. As $B'$ is $\pi'$-adically complete, this is a unit of $A'$ that lies in $\fm'$, a contradiction. The same argument for $u=1/h$ and $u_0:=\ev'(u)=1/h(x)$ gives $|u_0|\le1$; and $|h(x)|\le1$ because $h$ has integral coefficients.

\emph{Step 2: $\fm'=\sum_j(z_j-x_j)A'$.} By Step 1, $(z,u)\mapsto(z+x,u+u_0)$ defines an automorphism of $K'\langle z,u\rangle$. Since every element $G$ of this ring is $G(0)$ plus an element of the ideal generated by the variables, every element of $A'$ is a constant plus an element of $\sum_j(z_j-x_j)A'+(u-u_0)A'$. In $A'$ we have $u-u_0=u\,\bigl(h(x)-h(z)\bigr)/h(x)$, which lies in $\mathfrak n:=\sum_j(z_j-x_j)A'$. So $A'=K'+\mathfrak n$ with $\mathfrak n\subset\fm'$, and
$K'\cap\fm'=0$ gives $\fm'=\mathfrak n$. By induction $A'=P_{<m}+\fm'^m$, where $P_{<m}$ is the $K'$-span of the $(z-x)^\beta$ with $|\beta|<m$.

\emph{Step 3.} Let $f\in J'$. For $\beta\in\N^r$ we have $z^\beta\partial^\beta f=\prod_j(\vth_j)_{\beta_j}f\in J'\subset\fm'$ by Lemma~\ref{lem:Ah}(b). As $z^\beta\equiv x^\beta$ modulo $\fm'$ and $x^\beta\neq0$, also $\partial^\beta f\in\fm'$.

\emph{Step 4.} Write $f=\sum_{|\gamma|<m}c_\gamma(z-x)^\gamma+g$ with $c_\gamma\in K'$ and $g\in\fm'^m$. By the Leibniz rule $\partial_j\fm'^b\subset\fm'^{b-1}$, so $\partial^\beta g\in\fm'$ for $|\beta|<m$. Modulo $\fm'$ we get $0\equiv\partial^\beta f\equiv\beta!\,c_\beta$, so $c_\beta=0$. Hence $f\in\bigcap_m\fm'^m=0$.
\end{proof}

\begin{proposition}\label{prop:key}
Let $h\in\Z[z]$ with $p\nmid h(0)$, and let $J\subset A_h$ be an ideal that is stable under $\vth_1,\dots,\vth_r$ and contains an element $f$ with $f(0)\ne0$. Then $J=A_h$.
\end{proposition}
\begin{proof}
Suppose $J\ne A_h$, let $\fm\supset J$ be a maximal ideal and $I:=\{i:z_i\in\fm\}$. By Lemma~\ref{lem:Ah}(c), $A_h/(z_i:i\in I)=A_{h_I}$ and $h_I\notin p\Z[z]$. For $j\notin I$ the derivation $\vth_j$ preserves the ideal $(z_i:i\in I)$, since $\vth_j(z_ia)=z_i\vth_ja$ for $i\in I$, and it induces $\vth_j$ on $A_{h_I}$. Let $\fm_I$ and $J_I\subset\fm_I$ be the images of $\fm$ and $J$ in $A_{h_I}$. Then $\fm_I$ is a maximal ideal that contains none of the $z_j$, $j\notin I$,
$J_I$ is stable under the $\vth_j$, and $J_I\ne0$ because the image of $f$ has the constant term $f(0)\ne0$. This contradicts Lemma~\ref{lem:off-hyperplanes} for $h_I$. (If $I=\{1,\dots,r\}$, then $A_{h_I}=K$, and $f(0)\in\fm_I=0$ is a contradiction.)
\end{proof}

\begin{corollary}\label{cor:key}
Let $p\nmid h(0)$, and let $P$ be a finitely generated $A_h$-module with additive maps $\nabla_k$ such that $\nabla_k(cx)=(\vth_kc)x+c\nabla_kx$. If $P\otimes_{A_h}K[[z]]$ is free of rank $s$, then $P$ is projective of rank $s$, and $P\to P\otimes_{A_h}K[[z]]$ is injective. In particular $P=0$ if $P\otimes_{A_h}K[[z]]=0$.
\end{corollary}
\begin{proof}
This is the argument of Theorem~\ref{thm:summand}: $\Fitt_j(P)=0$ for $j<s$ since $A_h\subset K[[z]]$, and $\Fitt_s(P)$ is stable under the $\vth_k$ (Lemma~\ref{lem:fitting-diff}) and contains an element with non-zero constant term. So $\Fitt_s(P)=A_h$ by Proposition~\ref{prop:key}, and Quoted result~\ref{q:fitting} applies.
\end{proof}

\subsection{The interior part over \texorpdfstring{$A_h$}{A\_h} and at the points}

\begin{theorem}\label{thm:Hh}
Let $h\in\dd$ with $p\nmid h(0)$, where $p$ is odd.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $H_h^+=\sum_{\beta\in\N^r}A_h\nabla^\beta\omega$. It is a direct summand of $H_h$ and projective of rank $r^+$; the module $H_h/H_h^+$ is projective of rank $V-r^+$.
\item $H_h^+\otimes_{A_h}\cA=H^+$, and $H_h^+=H_h\cap\Hhp$ in $\Hhat$.
\item $\alpha(H_h^+)\subset\phi^*H_h^+:=H_h^+\otimes_{A_h,\phi}A_h$.
\item $\alpha\colon H_h\to\phi^*H_h$ and its restriction $H_h^+\to\phi^*H_h^+$ are isomorphisms.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) The proof of Proposition~\ref{prop:Hplus-gen} works over every differential base. So $H_h^+$ is stable under the $\nabla_k$ and equal to $\sum A_h\nabla^\beta\omega$. The module $P:=H_h/H_h^+$ is finitely generated and inherits the $\nabla_k$. By right exactness and Proposition~\ref{prop:Hhp}(a), $P\otimes K[[z]]=\Hhat/\Hhp$, which is free of rank $V-r^+$. By Corollary~\ref{cor:key}, $P$ is projective of this rank and embeds into $\Hhat/\Hhp$. So $H_h=H_h^+\oplus P'$ with $P'\cong P$.
(b) The first statement holds because $H_h^+\otimes\cA\to H$ is injective with image the image of $e_0S_\cA$. The second is the injectivity of $P\to\Hhat/\Hhp$.
(c) $\phi^*H_h=\phi^*H_h^+\oplus\phi^*P'$. The map $H^+_h\to\phi^*H_h/\phi^*H_h^+\cong\phi^*P'$ induced by $\alpha$ becomes zero over $\cA$ by Theorem~\ref{thm:summand}; here $\phi^*H_h^+\otimes_{A_h}\cA=(H_h^+\otimes_{A_h}\cA)\otimes_{\cA,\phi}\cA=\phi^*H^+$ by (b), because $A_h\subset\cA$ commutes with $\phi$. And $\phi^*P'$ embeds into $\phi^*P'\otimes_{A_h}\cA$.
(d) By Theorem~\ref{thm:T6}(f), $\alpha$ is horizontal, so its cokernel $P_1$ inherits the $(\phi^*\nabla)_k$. Over $\cA$ the map $\alpha$ is an isomorphism (Theorem~\ref{thm:det}). So $P_1\otimes K[[z]]=0$, and $P_1=0$ by Corollary~\ref{cor:key}. A surjective map between projective modules of the same finite rank is bijective. For $H_h^+$ the same argument applies. The module $\phi^*H_h^+$ is stable under $(\phi^*\nabla)_k=p\nabla_k\otimes1+1\otimes\vth_k$, and $\alpha(H_h^+)$ is stable because $\alpha$ is horizontal. So $P_1^+:=\phi^*H_h^+/\alpha(H_h^+)$ inherits these maps. By (b), $H_h^+\otimes K[[z]]=\Hhp$, and $\phi^*H_h^+\otimes_{A_h}K[[z]]$ is the span of the $\nabla^\beta\omega\otimes1$ in $\phi^*\Hhat$, that is $\phi^*\Hhp$ (Proposition~\ref{prop:Hhp}(b)). By \eqref{eq:main}, $\alpha$ maps $\Hhp$ onto
$\phi^*\Hhp$, because $\Lambda\circ\Gam$ is invertible on $\Rbar\otimes K$. Hence $P_1^+\otimes K[[z]]=0$, and $P_1^+=0$ by Corollary~\ref{cor:key}.
\end{proof}

\begin{theorem}\label{thm:points}
Let $p$ be odd, $\bar z\in\mathcal U(\Fq)$, and $y_i=\hat z^{p^i}$. Coordinates $\bar z_k=0$ are allowed.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\dim H_{y_i}=V$ and $\dim H^+_{y_i}=r^+$. If $h\in\dd$ with $p\nmid h(0)$ and $h(\bar z)\ne0$, then $H^+_{y_i}=H^+_h\otimes_{\ev_i}\Kq$.
\item The maps $\alpha_i\colon H_{y_i}\to H_{y_{i+1}}$ are bijective, and $\alpha_i(H^+_{y_i})=H^+_{y_{i+1}}$. In particular $\alpha^{(a)}$ is an automorphism of $H_{\hat z}$ and of $H^+_{\hat z}$.
\item $P^+_{\bar z}(t):=\det\bigl(1-t\,q^{-1}\alpha^{(a)}\,|\,H^+_{\hat z}\bigr)$ is a polynomial of degree $r^+$ with coefficients in $K$. For $\bar z=0$ it is $\prod_{d=0}^{n-1}(1-q^dt)^{\rank\Rbar_d}$.
\end{enumerate}
\end{theorem}
\begin{proof}
Choose $h$ as in Proposition~\ref{prop:Bh}(d). Then $H_{y_i}=H_h\otimes_{\ev_i}\Kq$, $\alpha_i=\alpha\otimes_{\ev_i}\Kq$ and $\phi^*H_h\otimes_{\ev_i}\Kq=H_h\otimes_{\ev_{i+1}}\Kq$ by Proposition~\ref{prop:Bh}(b). Since $H_h^+$ is a direct summand, $H_h^+\otimes_{\ev_i}\Kq\to H_{y_i}$ is injective, and its image is the image of $e_0S_{\Kq}$, that is, $H^+_{y_i}$. This gives (a), and (b) by Theorem~\ref{thm:Hh}(c),(d).

(c) The automorphism $\sigma$ of $\Kq$ induces $\sigma$-linear bijections $H_{y_i}\to H_{y_{i+1}}$, because $\ev_{i+1}=\sigma\circ\ev_i$, and they carry $\alpha_i$ to $\alpha_{i+1}$ and $H^+_{y_i}$ to $H^+_{y_{i+1}}$. So, as $\sigma(q)=q$, we have $\sigma(P^+_{\bar z}(t))=\det\bigl(1-t\,q^{-1}\alpha_a\circ\alpha_{a-1}\circ\dots\circ\alpha_1\,|\,H^+_{y_1}\bigr)$, where $\alpha_a=\alpha_0$. The composite $\alpha_a\circ\dots\circ\alpha_1$ is conjugate to $\alpha^{(a)}$ by the bijection $\alpha_0$. So the coefficients are fixed by $\sigma$.
Let $\bar z=0$. Then all $y_i$ are $0$, and $\ev_i$ is the composite $B_h\to\cO[[z]]\to\cO\to\Oq$, since these continuous maps agree on the $z_k$. So every $\alpha_i$ is $\alpha_{\mathrm{red}}\otimes_K\Kq$, where $\alpha_{\mathrm{red}}$ is the reduction of $\alpha$ modulo $(z)$ (the operator called $\alpha_0$ in Theorem~\ref{thm:T6}(g)), and $H^+_{0}=n_0R_K\otimes_K\Kq$ by (a), Theorem~\ref{thm:Hh}(b) and Theorem~\ref{thm:summand}. By \eqref{eq:main} modulo $(z)$, $p^{-1}\alpha_{\mathrm{red}}$ on $n_0R_K\cong\Rbar\otimes K$ is $\Lambda\circ\Gam$, so $q^{-1}\alpha^{(a)}$ is $(\Lambda\circ\Gam)^a$. As $\Gam$ is $1$ plus terms of positive degree, $\Lambda\circ\Gam$ is triangular for the grading with diagonal blocks $p^d$ on $\Rbar_d$; $\Rbar_d=0$ for $d\ge n$ by Lemma~\ref{lem:Rn}(b), and $p^{ad}=q^d$.
\end{proof}

By (b), the polynomial of Theorem~\ref{thm:trace} has degree exactly $V$.

\subsection{The matrix of Dwork's operator on the interior part}
Let $(b_i)$ be a basis of $\Rbar\otimes K$ consisting of homogeneous elements, and let $\Lambda^+$ be the matrix of $\Lambda\circ\Gam$ on $\Rbar\otimes K$ in this basis. Columns are images. For a matrix $X$ over $K[[z]]$, $X(z^p):=\phi(X)$.

\begin{lemma}\label{lem:frames}
Let $h$ be as in Theorem~\ref{thm:Hh}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $s_1,\dots,s_{r^+}\in H_h^+$ be linearly independent over $A_h$. Then there is $0\ne g\in A_h$ such that the $s_j$ are a basis of $H_h^+[1/g]$. Moreover $\phi(g)\neq0$, and the elements $\phi^*s_j:=s_j\otimes1$ are a basis of $\phi^*H_h^+[1/\phi(g)]$.
\item Let $\bar z\in\Fq^r$ with $h(\bar z)\ne0$ and $s_1,\dots,s_{r^+}\in H_h^+$. There is $0\neq g\in A_h$ with $\ev_0(g)\ne0$ such that the $s_j$ are a basis of $H_h^+[1/g]$ if and only if the images $s_j(\hat z)$ in $H^+_{\hat z}=H_h^+\otimes_{\ev_0}\Kq$ are a basis. In this case the $s_j$ are linearly independent over $A_h$. For every such $\bar z$ this holds for suitable $s_j=\nabla^{\beta_j}\omega$.
\item If $\ev_0(g)\ne0$, then $\ev_i(g)\neq0$ and $\ev_i(\phi(g))\ne0$ for all $i$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $H_h^+$ is projective of rank $r^+$ over the domain $A_h$, so the $s_j$ are a basis over the field of fractions, and $H_h^+/\sum A_hs_j$ is a finitely generated torsion module, annihilated by some $g\ne0$. As $A_h\subset K[[z]]$, $\phi$ is injective on $A_h$. (b) If $\ev_0(g)\ne0$, then $\ev_0$ extends to $A_h[1/g]$, and the $s_j(\hat z)$ are a basis. Conversely let the $s_j(\hat z)$ be a basis, and $\fm:=\ker(\ev_0\colon A_h\to\Kq)$. The ideal $\fm$ is maximal, since $A_h/\fm$ is a ring between $K$ and its finite extension $\Kq$.
The $s_j$ are linearly independent in $H_h^+/\fm H_h^+$, which has dimension $r^+$. By Nakayama's lemma they generate the free module $(H_h^+)_\fm$ of rank $r^+$, so they are a basis of it. So $H_h^+/\sum A_hs_j$ is annihilated by some $g\notin\fm$, and the $s_j$ are independent over $A_h$. The last statement holds because the $\nabla^\beta\omega$ generate $H_h^+$, so their images span $H^+_{\hat z}$. (c) $\ev_i=\sigma^i\circ\ev_0$ on $A_h$, and $\ev_i\circ\phi=\ev_{i+1}$.
\end{proof}

\begin{theorem}\label{thm:Uplus}
Let $h\in\dd$ with $p\nmid h(0)$, and let $s_1,\dots,s_{r^+}$ and $g$ be as in Lemma~\ref{lem:frames}\textup{(a)}. Define matrices $U^+=(U^+_{ij})$ over $A_h[1/\phi(g)]$ and $\Eo=(\Eo_{ij})$ over $K[[z]]$ by
\[
  \alpha(s_j)=p\sum_iU^+_{ij}\,\phi^*s_i,\qquad(T^+)^{-1}(s_j)=\sum_i\Eo_{ij}\,b_i .
\]
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Eo\in\GL_{r^+}(K[[z]][1/g])$ and $U^+\in\GL_{r^+}\bigl(A_h[1/(g\,\phi(g))]\bigr)$.
\item In $K[[z]][1/\phi(g)]$, which contains $A_h[1/\phi(g)]$,
\begin{equation}\label{eq:Uplus}
  U^+(z)=\Eo(z^p)^{-1}\,\Lambda^+\,\Eo(z).
\end{equation}
\item Let $\bar z\in\Fq^r$ with $h(\bar z)\ne0$ and $\ev_0(g)\ne0$; then $\bar z\in\mathcal U(\Fq)$, because $h\in\dd$. Put $U^+(\hat z^{p^i}):=\ev_i(U^+)=\sigma^i\bigl(U^+(\hat z)\bigr)$. Then
\begin{equation}\label{eq:product}
  P^+_{\bar z}(t)=\det\Bigl(1-t\;U^+(\hat z^{p^{a-1}})\cdots U^+(\hat z^p)\,U^+(\hat z)\Bigr).
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
$U^+$ is defined because $\alpha(s_j)\in\phi^*H_h^+$. (a) By Theorem~\ref{thm:Hh}(b) the $s_j$ are a basis of $\Hhp[1/g]$ over $K[[z]][1/g]$, and $T^+$ is an isomorphism onto $\Hhp$. By Theorem~\ref{thm:Hh}(d), $\alpha$ is an isomorphism, and over $A_h[1/(g\phi(g))]$ both $(s_j)$ and $(\phi^*s_j)$ are bases. (b) $\phi^*s_l=\sum_k\Eo_{kl}(z^p)\,(\phi^*T^+)(b_k)$. By \eqref{eq:main}
\[
  \alpha(s_j)=\sum_i\Eo_{ij}\,\alpha(T^+b_i)=p\sum_{i,k}\Lambda^+_{ki}\Eo_{ij}\,(\phi^*T^+)(b_k),
\]
and by definition $\alpha(s_j)=p\sum_{l,k}\Eo_{kl}(z^p)\,U^+_{lj}\,(\phi^*T^+)(b_k)$. So $\Eo(z^p)U^+=\Lambda^+\Eo(z)$, and $\Eo(z^p)=\phi(\Eo)$ is invertible over $K[[z]][1/\phi(g)]$. (c) By Lemma~\ref{lem:frames}(c), $\ev_i$ extends to $A_h[1/g]$ and $A_h[1/\phi(g)]$. The elements $s_j(y_i):=s_j\otimes_{\ev_i}1$ are a basis of $H^+_{y_i}$, and $\phi^*s_l\otimes_{\ev_i}1=s_l(y_{i+1})$. So $\alpha_i(s_j(y_i))=p\sum_lU^+_{lj}(y_i)\,s_l(y_{i+1})$, and the matrix of
$\alpha^{(a)}$ in the basis $s_j(\hat z)$ is $p^a\,U^+(y_{a-1})\cdots U^+(y_0)$.
\end{proof}

The right side of \eqref{eq:Uplus} is made from the solutions at $z=0$ and the constant matrix $\Lambda^+$. It is a matrix over the field of fractions of $K[[z]]$, and over $K[[z]]$ itself if $g(0)\ne0$, as in Remark~\ref{rem:wronskian}. The series in $\Eo$ converge on the open unit polydisc: $s_j\in H$ has coordinates in $\cA$ in the basis $\nabla^\beta[1]$, the entries of $T^{-1}$ converge there by Proposition~\ref{prop:convergence}, and $(T^+)^{-1}s_j$ is obtained from $T^{-1}s_j\in(n_0R_K)[[z]]$ by the inverse of the isomorphism $\Rbar\otimes K\to n_0R_K$, $Q\mapsto n_0Q$. This polydisc does not contain the Teichm\"uller points with non-zero coordinates. The theorem says that this matrix has entries in the subring $A_h[1/\phi(g)]$. As
$A_h[1/\phi(g)]\to K[[z]][1/\phi(g)]$ is injective, $U^+$ is determined by \eqref{eq:Uplus}. The symbol $U^+(\hat z^{p^i})$ denotes the image of $U^+$ under the ring homomorphism $\ev_i$, not a value of a power series.

\begin{remark}\label{rem:wronskian}
Let $\cB'$ be such that the $N^\beta$ $(\beta\in\cB')$ are a basis of $\Rbar\otimes K$, and take $s_\beta:=\nabla^\beta\omega$ and $b_\beta:=N^\beta$. By Proposition~\ref{prop:Hhp}(a) the $s_\beta$ are a $K[[z]]$-basis of $\Hhp$, so $\Fitt_0(H_h^+/\sum_\beta A_hs_\beta)$ contains an element $g$ with $g(0)\ne0$. The $s_\beta$ are linearly independent over $A_h\subset K[[z]]$, and $g$ annihilates $H_h^+/\sum_\beta A_hs_\beta$; so $(s_\beta)$ and $g$ are as in Lemma~\ref{lem:frames}(a). The column $\beta$ of $\Eo$ is the vector of coordinates of $(\vth+N)^\beta I^+(z)$, and $\Eo(0)=1$. Let $\lambda_\gamma$ be the coordinates of $\Rbar\otimes K$ in the basis
$(N^\gamma)$, and $\varpi^{(\gamma)}:=\lambda_\gamma(z^NI^+(z))=y^+_{\lambda_\gamma}(\omega)$ the solutions given by the Frobenius method. As $\vth_k\circ z^N=z^N\circ(\vth_k+N_k)$, we have
\[
  z^N\,\Eo(z)=\bigl(\vth^\beta\varpi^{(\gamma)}\bigr)_{\gamma,\beta\in\cB'},
\]
where $z^N$ also denotes the matrix of multiplication by $z^N$. So $\Eo$ is the Wronskian matrix of the solutions with the logarithms removed. Since $\Lambda^+z^N=z^{pN}\Lambda^+$, formula \eqref{eq:Uplus} also holds with $\Eo(z)$ replaced by the matrix $E(z)=z^N\Eo(z)$ of \eqref{eq:Uz}, where $E(z^p):=\phi(E)$ with $\phi(\log z_k)=p\log z_k$.
\end{remark}

\begin{remark}\label{rem:apparent}
The elements $s_\beta$ need not be a basis of $H_h^+$, since their span need not be stable under the $\nabla_k$ (see the end of Section~\ref{ss:g-examples} for an example); so $g$ depends on the chosen elements. The factor $g$ is an apparent singularity of the frame. We do not claim that $U^+$ has entries in $B_h[1/\phi(g)]$, and we have no general bound for the denominators or for $g$.
\end{remark}

\subsection{Examples}\label{ss:g-examples}
In the following three families one can take $g=1$.

(i) \emph{Cubic curves} (Example (iii) of Section~\ref{ss:ring-examples}). Here $A_B=B[\mathsf H]/((1+27z)\mathsf H^3)$, so $\dd=(1+27z)$, and we take $h=1+27z$. For $u=(0;1,1,1)$ the equation \eqref{eq:box} is $\nabla^3[1]=-3z\,(3\nabla+1)(3\nabla+2)\nabla[1]$. As $\omega=-3\nabla[1]$ and $3\ne0$ in $K$,
\[
  (1+27z)\nabla^2\omega=-z\,(27\nabla+6)\,\omega .
\]
So $\omega,\nabla\omega$ generate $H_h^+$, which has rank $r^+=2$. Hence they are a basis, for every odd $p$ including $p=3$.

(ii) \emph{Quintic.} $A_B=B[\mathsf H]/((1+5^5z)\mathsf H^5)$, $\dd=(1+5^5z)$ and $h=1+5^5z$. In the same way
\[
  (1+5^5z)\nabla^4\omega=-z\,(6250\nabla^3+4375\nabla^2+1250\nabla+120)\,\omega ,
\]
so $\omega,\nabla\omega,\nabla^2\omega,\nabla^3\omega$ are a basis of $H_h^+$ for every odd $p$. For $p=5$ every $\bar z\in\Fq$ lies in $\mathcal U$.

(iii) \emph{Octic.} Modulo the linear forms $W_j$ we have $e_0=-4N_1$, $e_1=e_2=N_2$, $e_3=e_4=e_5=N_1$ and $e_6=N_1-2N_2$, so $A_B=B[N_1,N_2]/(Q_1,Q_2)$ with
\[
  Q_1=N_2^2-z_2(N_1-2N_2)^2,\qquad Q_2=N_1^3\bigl((1-256z_1)N_1-2N_2\bigr).
\]
The determinant of the map $(F_1,F_2)\mapsto F_1Q_1+F_2Q_2$ from pairs of forms of degrees $3$ and $1$ to forms of degree $5$ is the resultant of $Q_1,Q_2$, so this resultant generates the ideal $\Fitt_0$ of the part of degree $5$ of $A_{\Z[z]}$, and it lies in $\dd$. Up to sign it is
\begin{equation}\label{eq:octic-h}
  h:=(1-4z_2)^3\,D,\qquad D:=(1-256z_1)^2-512^2z_1^2z_2 .
\end{equation}

\begin{lemma}\label{lem:octic-frame}
For the octic family and $h$ as in \eqref{eq:octic-h} the six elements $\nabla^\beta\omega$ with
\[
  \beta\in\{(0,0),\,(1,0),\,(0,1),\,(2,0),\,(1,1),\,(3,0)\}
\]
are a basis of $H_h^+$ over $A_h$, for every odd $p$. So $g=1$ is allowed in Theorem~\ref{thm:Uplus}.
\end{lemma}
\begin{proof}
The equations \eqref{eq:box} for $u=\eps_3+\eps_4+\eps_5+\eps_6$ and $u=\eps_1+\eps_2$ are
\begin{align*}
  \nabla_1^3(\nabla_1-2\nabla_2)[1]&=z_1\cdot4\nabla_1(4\nabla_1+1)(4\nabla_1+2)(4\nabla_1+3)[1],\\
  \nabla_2^2[1]&=z_2(\nabla_1-2\nabla_2)(\nabla_1-2\nabla_2-1)[1].
\end{align*}
We have $\omega=-4\nabla_1[1]$. In the first equation a factor $\nabla_1$ can be moved to $[1]$ on both sides, and $\nabla_1$ can be applied to the second one, since $\vth_1z_2=0$. This gives
\begin{align}
  (1-256z_1)\nabla_1^3\omega&=2\nabla_1^2\nabla_2\omega+z_1(384\nabla_1^2+176\nabla_1+24)\omega,\label{eq:oct1}\\
  (1-4z_2)\nabla_2^2\omega&=z_2(\nabla_1^2-4\nabla_1\nabla_2-\nabla_1+2\nabla_2)\omega.\label{eq:oct2}
\end{align}
Let $L\subset H_h^+$ be the $A_h$-span of the six elements. By \eqref{eq:oct2}, $\nabla_2^2\omega\in L$, because $1-4z_2$ is a unit of $A_h$. By \eqref{eq:oct1}, $\nabla_1^2\nabla_2\omega\in L$. Applying $\nabla_1$ and $\nabla_2$ to \eqref{eq:oct2} we get $\nabla_1\nabla_2^2\omega\in L$ and then $\nabla_2^3\omega\in L$. So $L$ contains all $\nabla^\beta\omega$ with $|\beta|\le3$. Now put $w:=1-256z_1$ and
\[
  x_{40}:=\nabla_1^4\omega,\qquad x_{31}:=\nabla_1^3\nabla_2\omega,\qquad x_{22}:=\nabla_1^2\nabla_2^2\omega .
\]
Applying $\nabla_1$ and $\nabla_2$ to \eqref{eq:oct1}, and $\nabla_1^2$ to \eqref{eq:oct2}, we get, modulo $L$,
\[
  w\,x_{40}\equiv2x_{31},\qquad w\,x_{31}\equiv2x_{22},\qquad(1-4z_2)\,x_{22}\equiv z_2(x_{40}-4x_{31}).
\]
Hence $\bigl((1-4z_2)w^2-4z_2(1-2w)\bigr)x_{40}\equiv0$. The coefficient is $w^2-4z_2(1-w)^2=D$, a unit of $A_h$. So $x_{40}\in L$ and $x_{31}\in L$, and $L$ is stable under $\nabla_1$ and $\nabla_2$. As $\omega\in L$, Theorem~\ref{thm:Hh}(a) gives $L=H_h^+$, a projective module of rank $r^+=6$. A generating set of $6$ elements of such a module over a domain is a basis.
\end{proof}

With $\nabla_1^2\nabla_2\omega$ in place of $\nabla_1^3\omega$ the six elements are a basis of $H_h^+[1/g]$ for $g=1-256z_1$, because by \eqref{eq:oct1} the matrix that expresses them in the basis of Lemma~\ref{lem:octic-frame} has the determinant $(1-256z_1)/2$. They are not a basis of $H_h^+$: $1-256z_1$ is not a unit of $A_h$, since it vanishes at the points $(1/256,z_2)$, where $h=-4z_2(1-4z_2)^3$ is a unit for suitable $z_2$. This frame can be used at all Teichm\"uller points with $h(\bar z)\ne0$, because $256$ is not a root of unity, so that
$\ev_i(g)\ne0$ and $\ev_i(\phi(g))\neq0$. If $256\bar z_1=1$, the numbers $1-256\hat z_1^{p^i}$ are not units of $\Oq$, and the matrices $U^+(\hat z^{p^i})$ in this frame may have larger denominators than in the frame of the lemma. The polynomial $P^+_{\bar z}$ is the same.

%% file: sec10-zeta.tex
\section{Weights and zeta functions}\label{sec:zeta}

In this section $p$ is odd, $q=p^a$, and, except where stated, $\bar z\in\mathcal U(\Fq)\cap(\Fq^\times)^r$, that is, all coordinates of $\bar z$ are non-zero. We fix $\bar a\in(\Fq^\times)^{N+1}$ with $\bar a^{\ell^{(k)}}=\bar z_k$ and put $f=f_{\bar a}$ and $Z=\{f=0\}\subset\Gm^n$, as in Theorem~\ref{thm:trace}. By Proposition~\ref{prop:nondeg}, $f$ is non-degenerate. By Lemma~\ref{lem:abar}(a) for $k=\Fq$, another choice of $\bar a$ replaces $f(x)$ by $c\,f(tx)$ with $c\in\Fq^\times$ and $t\in(\Fq^\times)^n$. So $Z$ and the $Z_G$ are determined by $\bar z$ up to isomorphism over $\Fq$, and the numbers $N_G(s)$ and the cohomology of $Z$ with its Frobenius depend only on $\bar z$. Let $\ell$ be a prime number different from $p$; it has nothing to do with the relations $\ell^{(k)}$, and it occurs only in the coefficients $\Ql$. Cohomology means \'etale
cohomology of the base change to $\overline{\mathbb F}_q$ with coefficients in $\Ql$ or $\Qlb$, and $\Fr$ is the geometric Frobenius over $\Fq$. An algebraic number has \emph{weight} $w$ if all its complex conjugates have absolute value $q^{w/2}$. If $M$ is a finite-dimensional space with an action of $\Fr$ whose eigenvalues all have weights, $\gr^W_wM$ denotes the sum of the generalized eigenspaces for the eigenvalues of weight $w$, and $\Sp(M)$ is the multiset of eigenvalues.

We compare eigenvalues of $\alpha^{(a)}$, which lie in an algebraic closure of $\Kq$, with eigenvalues of $\Fr$, which lie in $\Qlb$. Let $\overline\Q$ be the algebraic closure of $\Q$ in the former, and fix an embedding $\overline\Q\to\Qlb$. The characteristic polynomials of $\alpha^{(a)}$ on $H_{\hat z}$, of $\alpha'^{(a)}$ on $H'_{\hat z}$ and of $\Fr$ on the cohomology groups that occur in Theorem~\ref{thm:cohom} have coefficients in $\Q$, by Theorems~\ref{thm:trace}, \ref{thm:trace-interior} and~\ref{thm:cohom}. So their roots are elements of $\overline\Q$. The multiset of the roots of a polynomial in
$\Q[t]$, and its part of a given weight, are stable under $\operatorname{Gal}(\overline\Q/\Q)$. Hence the equalities of multisets below are equalities of polynomials in $\Q[t]$ and do not depend on the embeddings. Only characteristic polynomials are compared. We do not claim an isomorphism between $H_{\hat z}$ and an $\ell$-adic cohomology group.

\subsection{The results that are quoted}\label{ss:quoted-ext}
\begin{quoted}\label{q:ladic}
Let $X$ be a separated scheme of finite type over $\Fq$.
\begin{enumerate}[label=\textup{(W\arabic*)},leftmargin=3.2em]
\item \textup{Trace formula, duality, vanishing \cite{Grothendieck,SGA4h}, \cite[XVIII 3.2.5, XIV 3.2]{SGA4}.} For a bounded complex $\cK$ on $X$ with constructible cohomology sheaves, and with $\Tr(\Fr_x|\cK_{\bar x}):=\sum_j(-1)^j\Tr(\Fr_x|H^j(\cK)_{\bar x})$, one has $\sum_{x\in X(\mathbb F_{q^s})}\Tr(\Fr_x|\cK_{\bar x})=\sum_i(-1)^i\Tr(\Fr^s|H^i_c(X,\cK))$. If $X$ is smooth of pure dimension $d$, the pairing $H^i(X)\times H^{2d-i}_c(X)\to\Ql(-d)$ is perfect and equivariant for $\Fr$. For $U\subset X$ open with closed complement $Y$ the restriction $H^i(X)\to H^i(U)$ is then the transpose of $H^{2d-i}_c(U)\to H^{2d-i}_c(X)$. For every $X$ one has $H^i_c(X)=0$ for $i>2\dim X$, and there is a long exact sequence $\cdots\to H^i_c(U)\to H^i_c(X)\to H^i_c(Y)\to\cdots$, equivariant for $\Fr$. If $X$ is affine of dimension $d$, then $H^i(X)=0$ for $i>d$. Moreover we use proper base change, and $H^i_c(\Gm^d)=\Ql(d-i)^{\binom d{i-d}}$.
\item \textup{Artin--Schreier sheaf \cite{SGA4h}.} There is a lisse $\Qlb$-sheaf $\cL_\psi$ of rank one on $\Af^1_{\Fp}$ with $\Tr(\Fr_x|\cL_\psi)=\chp(\Tr_{\mathbb F_{q^s}/\Fp}x)$ for $x\in\mathbb F_{q^s}$, where $\Q(\theta(1))\subset\overline\Q$ is embedded into $\Qlb$. For a morphism $g\colon X\to\Af^1$ put $\cL_\psi(g):=g^*\cL_\psi$. If $c\ne0$ is an element of a field that contains $\Fp$, then $H^*_c(\Af^1,\cL_\psi(cx))=0$ over its algebraic closure. The index $\psi$ stands for the character $\chp$; it has nothing to do with the map $\psi$ of Lemma~\ref{lem:psi}.
\item \textup{Weights \cite[Thm.\ 3.3.1]{WeilII}, \cite[Thm.\ 1.6]{WeilI}.} The eigenvalues of $\Fr$ on $H^i_c(X)$ are algebraic numbers, each of some integral weight $\le i$. If $X$ is smooth and projective, $H^i(X)$ has weight $i$, and $\det(1-t\Fr|H^i(X))\in\Z[t]$ does not depend on $\ell$.
\item \textup{Denef--Loeser \cite[Thm.\ 1.3(a),(b)]{DenefLoeser}.} Let $g$ be a Laurent polynomial in $m$ variables over $\Fq$ and $\Delta_\infty(g)$ the convex hull of $0$ and the exponents of $g$. Suppose $\dim\Delta_\infty(g)=m$ and that for every face $\tau$ of $\Delta_\infty(g)$ with $0\notin\tau$ the partial derivatives of $g_\tau$ have no common zero in $(\bar{\mathbb F}_q^\times)^m$. Then $H^i_c(\Gm^m,\cL_\psi(g))=0$ for $i\ne m$, and
$\dim H^m_c(\Gm^m,\cL_\psi(g))=m!\,\vol\Delta_\infty(g)$. There is no restriction on $p$.
\item \textup{Purity \cite[XVI 3.7]{SGA4}, constructibility \cite[Th.\ finitude]{SGA4h}.} Let $X$ be smooth, $i\colon D\to X$ a smooth divisor over $\Fq$, possibly empty or disconnected, and $j\colon X\smallsetminus D\to X$. Then $j_*\Ql=\Ql$, $R^1j_*\Ql=i_*\Ql(-1)$ and $R^mj_*\Ql=0$ for $m\ge2$, equivariantly for $\Fr$. For every morphism $g$ of schemes of finite type over $\Fq$ the complex $Rg_*\Ql$ is bounded with constructible cohomology sheaves.
\item \textup{Gysin maps \cite[Cycle]{SGA4h}.} For a smooth divisor $i\colon D\to X$ in a smooth projective variety there is $i_*\colon H^j(D)(-1)\to H^{j+2}(X)$, and $i^*i_*$ is the cup product with the first Chern class of $\cO(D)|_D$. Gysin maps are functorial and equivariant for $\Fr$. If $D$, $D'$ are smooth divisors that meet transversally in $\Gamma$, then $(i_*x)|_{D'}$ is the image of $x|_\Gamma$ under the Gysin map of $\Gamma\subset D'$. For a smooth divisor $\Gamma\subset X$, $x\cup[\Gamma]$ is the Gysin image of $x|_\Gamma$.
\end{enumerate}
\end{quoted}

We need (W5) for several divisors in the following form. Let $X$ be smooth, let $D_1,\dots,D_k$ be smooth divisors on $X$ over $\Fq$ that cross normally, that is, at every point the local equations of the $D_i$ through it are part of a system of local parameters, and let $j_k\colon X\smallsetminus(D_1\cup\dots\cup D_k)\to X$. \emph{If $x\in X(\mathbb F_Q)$ lies on all $D_i$, the stalk $(R^mj_{k*}\Ql)_{\bar x}$ has dimension $\binom km$, and $Q^m$ is the only eigenvalue of $\Fr_x$ on it.} The proof is by induction on $k$, and the case $k=0$ is clear. Let $D':=D_k$, and let $j'$ be the inclusion of $D'\smallsetminus(D_1\cup\dots\cup D_{k-1})$ into $D'$. By (W5) for the divisor $D'\smallsetminus(D_1\cup\dots\cup D_{k-1})$ of $X\smallsetminus(D_1\cup\dots\cup D_{k-1})$, and by applying $Rj_{k-1,*}$, we get an exact sequence, equivariant for $\Fr_x$,
\[
  (R^{m-2}j'_*\Ql)_{\bar x}(-1)\to(R^mj_{k-1,*}\Ql)_{\bar x}\to(R^mj_{k*}\Ql)_{\bar x}\to(R^{m-1}j'_*\Ql)_{\bar x}(-1)\to(R^{m+1}j_{k-1,*}\Ql)_{\bar x}.
\]
Near $x$ the $D_i\cap D'$ with $i<k$ are smooth divisors on $D'$ that cross normally. So by induction the only eigenvalues of $\Fr_x$ on the five terms, apart from the third, are $Q^{m-1},Q^m,Q^m,Q^{m+1}$. Hence the first and the last map are zero, and the claim follows from $\binom{k-1}m+\binom{k-1}{m-1}=\binom km$.

Part (c) of the theorem of Denef and Loeser, on purity, requires that $0$ is an interior point of $\Delta_\infty(g)$. It does not apply here and is not used.

\begin{quoted}\label{q:char0}
\begin{enumerate}[label=\textup{(C\arabic*)},leftmargin=3.2em]
\item \textup{\cite{SGA4}} Let $\mathcal X$ be smooth and proper over $W(\Fq)$. Then $\dim H^i$ of the special fibre over $\overline{\mathbb F}_q$ with coefficients in $\Ql$ is the $i$-th Betti number of the complex manifold obtained from the generic fibre by an embedding of $W(\Fq)[1/p]$, or of a field of definition, into $\C$.
\item \textup{Batyrev \cite[Thm.\ 4.3.7]{Batyrev}.} Let $\Delta$ be a reflexive polytope of dimension $4$, $f$ non-degenerate over $\C$, and $\hat X$ the closure of $Z$ in the toric variety of the fan over a regular triangulation of $\partial\Delta^*$ that uses all lattice points. Then
\[
  h^{2,1}(\hat X)=l(\Delta)-5-\sum_{\Theta\text{ facet of }\Delta}l^*(\Theta)+\sum_{\Theta\text{ $2$-face of }\Delta}l^*(\Theta)\,l^*(\Theta^*) .
\]
\item \textup{Hodge index theorem (Hodge--Riemann relations) \cite{GriffithsHarris}.} Let $X$ be a smooth connected projective complex variety of dimension $d\ge2$, $\mathsf h$ an ample class and $x\in H^{1,1}(X)\cap H^2(X,\Q)$ with $\int_X x\,\mathsf h^{d-1}=0$ and $\int_Xx^2\,\mathsf h^{d-2}=0$. Then $x=0$.
\item \textup{Danilov--Khovanskii \cite[Remark 3.10]{DanilovKhovanskii}.} Let $f$ be non-degenerate over $\C$ with a Newton polytope of dimension $d\ge3$. Then $H^i(\Gm^d,\Q)\to H^i(Z_f,\Q)$ is an isomorphism for $i<d-1$.
\item \textup{\cite{Khovanskii}} Over $\C$ a general Laurent polynomial with given Newton polytope is non-degenerate.
\end{enumerate}
\end{quoted}

Here $l(\cdot)$ is the number of lattice points of a polytope and $l^*(\cdot)$ that of its relative interior. $\Delta^*\subset\Hom(\Z^n,\R)$ is the polar polytope $\{u:\langle u,m\rangle\ge-1\text{ for }m\in\Delta\}$, and $\Theta^*$ is the face of $\Delta^*$ dual to the face $\Theta$ of $\Delta$, so $\dim\Theta+\dim\Theta^*=n-1$. The results (C1) and (C2) are used only for $n=4$, and (C3)--(C5) only in Lemma~\ref{lem:Rbar1}(c), which is applied only for $n=4$. Only two integers are taken from them: the Betti number $b_3$ of a threefold and the rank of $\Rbar_1$. In Section~\ref{ss:alln} we use Hodge theory at a complex point of the parameter space, and again only an integer is taken from there. No Hodge filtration, no period and no comparison of Frobenius structures is transported to characteristic $p$.

\subsection{Toric compactifications}
Let $k$ be a field, and let $P\subset\R^d$ and $f$ be as in Definition~\ref{def:nondeg}, with $f$ non-degenerate. For a face $G$ of $P$ let $\mathcal N(G)\subset\Hom(\Z^d,\R)$ be the closed cone of all $u$ whose minimum on $P$ is attained on $G$; it has dimension $d-d_G$. These cones form the normal fan of $P$. For a cone $\tau$ of a fan $\Sigma'$ that refines the normal fan let $G(\tau)$ be the face with $\relint\tau\subset\relint\mathcal N(G(\tau))$. We write $U_\tau=\Spec k[\tau^\vee\cap\Z^d]$, $O_\tau=\Spec k[\tau^\perp\cap\Z^d]$ and $V(\tau)$ for the
affine chart, the orbit and the orbit closure in $\PP_{\Sigma',k}$. A cone is unimodular if it is generated by a part of a basis of the lattice.

\begin{proposition}\label{prop:closure}
Let $\Sigma'$ be a complete fan that refines the normal fan of $P$, such that every cone $\tau$ with $d_{G(\tau)}\ge1$ is unimodular. Let $\tilde X$ be the closure of $Z=\{f=0\}\subset\Gm^d$ in $\PP_{\Sigma',k}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item On $U_\tau$ the closure $\tilde X$ is the zero scheme of $x^{-m_\tau}f$, where $m_\tau$ is any vertex of $G(\tau)$. If $G:=G(\tau)$ is not a vertex, then $\tilde X\cap O_\tau\cong Z_G\times\Gm^{d-\dim\tau-d_G}$ over $k$. If $G(\tau)$ is a vertex, $\tilde X\cap O_\tau=\emptyset$.
\item $\tilde X$ is smooth of pure dimension $d-1$ and proper over $k$, and projective if $\Sigma'$ is projective. It lies in the smooth locus of $\PP_{\Sigma'}$.
\item For primitive generators $u$ of the rays of $\Sigma'$ put $D_u:=\tilde X\cap V(\R_{\ge0}u)$. The $D_u$ are smooth divisors of $\tilde X$ over $k$, possibly empty or disconnected, and they cross normally. If distinct $u_1,\dots,u_m$ span a cone $\tau$ of $\Sigma'$, then $D_{u_1}\cap\dots\cap D_{u_m}=\tilde X\cap V(\tau)$, which is empty or of pure codimension $m$; otherwise the intersection is empty. The complement of $Z$ in $\tilde X$ is $\bigcup_uD_u$.
\end{enumerate}
\end{proposition}
\begin{proof}
For $u\in\relint\tau$ the minimum of $u$ on $P$ is attained exactly on $G(\tau)$. By continuity $\langle u,m-m_\tau\rangle\ge0$ for all $u\in\tau$ and $m\in P$, so $g_\tau:=x^{-m_\tau}f$ is a regular function on $U_\tau$. If $\tau'$ is a face of $\tau$, then $m_\tau\in G(\tau')$, so $m_{\tau'}-m_\tau\in\tau'^\perp$, and $g_\tau$ and $g_{\tau'}$ differ by a unit on $U_{\tau'}$. So the zero schemes of the $g_\tau$ glue to a closed subscheme $X'$ with $X'\cap\Gm^d=Z$.

The ideal of $O_\tau$ in $U_\tau$ is spanned by the $x^m$ with $m\in\tau^\vee\smallsetminus\tau^\perp$, and for $m\in P$ we have $m-m_\tau\in\tau^\perp$ if and only if $m\in G:=G(\tau)$. So $g_\tau$ restricts to $g_G$ on $O_\tau$. If $G$ is a vertex, this is a non-zero constant. In general $\Lambda_G\subset\tau^\perp\cap\Z^d$ is a direct summand, and $O_\tau\cong T_G\times\Gm^{d-\dim\tau-d_G}$. This gives the description of $X'\cap O_\tau$.

Let $x$ be a point of $X'\cap O_\tau$ over $\bar k$. Then $G=G(\tau)$ is not a vertex, so $\tau$ is unimodular, of dimension $c$ say, and $U_\tau=\Spec k[y_1,\dots,y_c,y_{c+1}^{\pm1},\dots,y_d^{\pm1}]$ with $O_\tau=\{y_1=\dots=y_c=0\}$. Modulo $(y_1,\dots,y_c)$, $g_\tau$ is the function $g_G$ of the variables $y_{c+1},\dots,y_d$. By Lemma~\ref{lem:faces-smooth}(b), $g_G$ and its differential have no common zero on $T_G$, hence none on $O_\tau$. So the differentials of
$g_\tau,y_1,\dots,y_c$ are linearly independent at $x$. By the Jacobian criterion $X'$ is smooth of dimension $d-1$ at $x$, and $y_1,\dots,y_c$ are part of a system of local parameters of $X'$ at $x$. This proves smoothness and the normal crossings, with $X'$ in place of $\tilde X$. The strata $X'\cap O_\tau$ with $\tau\ne0$ have dimension $d-1-\dim\tau<d-1$, so $Z$ is dense in $X'$ and $X'=\tilde X$. Properness and projectivity are inherited from $\PP_{\Sigma'}$. Every point of $\tilde X$ lies in a chart $U_\tau$ with $\tau$ unimodular, so $\tilde X$ is contained in the smooth locus of $\PP_{\Sigma'}$. Finally, a point of $D_{u_1}\cap\dots\cap D_{u_m}$ lies in $O_\tau$ for a cone
$\tau$ that contains $u_1,\dots,u_m$, and by (a) $G(\tau)$ is not a vertex; so $\tau$ is unimodular, the $u_i$ generate rays of $\tau$, and they span a face of $\tau$.
\end{proof}

Every fan has a unimodular refinement that is obtained by star subdivisions, and it is projective if the given fan is \cite[Ch.~I]{KKMS}, \cite[\S11.1]{CLS}. The normal fan is projective. So projective unimodular $\Sigma'$ exist.

\subsection{The cohomology of the affine hypersurface}
\begin{proposition}\label{prop:exact}
Let $P\subset\R^d$ be a lattice polytope of dimension $d\ge2$, $f$ non-degenerate with respect to $P$ over $\Fq$, $Z=\{f=0\}\subset\Gm^d$, and $\cL:=\cL_\psi(x_0f(x))$ on $\Gm^{d+1}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $H^i_c(\Gm^{d+1},\cL)=0$ for $i\neq d+1$, and $\dim H^{d+1}_c(\Gm^{d+1},\cL)=d!\,\vol(P)$.
\item $H^j_c(Z)=0$ for $j<d-1$, and $H^j_c(Z)\cong H^{j+2}_c(\Gm^d)(1)=\Ql(d-1-j)^{\binom d{j+2-d}}$ for $j\ge d$.
\item There is an exact sequence
\begin{equation}\label{eq:exact-seq}
  0\to\Qlb\to H^{d+1}_c(\Gm^{d+1},\cL)\to H^{d-1}_c(Z)(-1)\to\Qlb(-1)^d\to0 .
\end{equation}
So $\dim H^{d-1}_c(Z)=d!\,\vol(P)+d-1$.
\item $Z$ is geometrically irreducible.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) $\Delta_\infty(x_0f)$ is the pyramid with apex $0$ over $1\times P$. It has dimension $d+1$ and volume $\vol(P)/(d+1)$. Its faces that do not contain $0$ are the $1\times G$ for the faces $G\neq\emptyset$ of $P$, and the common zeros on the torus of the partial derivatives of $x_0f_G$ are the common zeros of $f_G$ and the $x_j\partial f_G/\partial x_j$. There are none, so (W4) applies.

(b), (c) Let $Y:=\Af^1\times\Gm^d$ and let $\mathcal G$ be the sheaf $\cL_\psi(x_0f)$ on $Y$. Its restriction to $x_0=0$ is constant with trivial Frobenius. This gives the exact sequence
\[
  \dots\to H^{i-1}_c(\Gm^d)\to H^i_c(\Gm^{d+1},\cL)\to H^i_c(Y,\mathcal G)\to H^i_c(\Gm^d)\to\cdots.
\]
By (W2) and proper base change, the cohomology with compact supports of $\mathcal G$ along the fibre $\Af^1$ over $x$ vanishes if $f(x)\ne0$. So $H^i_c(Y,\mathcal G)=H^i_c(\Af^1\times Z,\mathcal G)$. On $\Af^1\times Z$ the sheaf is constant, so this is $H^{i-2}_c(Z)(-1)$. By Lemma~\ref{lem:faces-smooth}(b), $Z$ is smooth and affine of dimension $d-1$. By (W1), $H^j_c(Z)$ is dual to $H^{2d-2-j}(Z)(d-1)$, which vanishes for $j<d-1$. With (a) we get $H^{i-2}_c(Z)(-1)\cong H^i_c(\Gm^d)$ for $i\ne d,d+1$ and an
exact sequence
\[
  0\to H^d_c(\Gm^d)\to H^{d+1}_c(\Gm^{d+1},\cL)\to H^{d-1}_c(Z)(-1)\to H^{d+1}_c(\Gm^d)\to0,
\]
where $H^i_c(\Gm^d)=\Ql(d-i)^{\binom d{i-d}}$.
(d) $Z$ is smooth of pure dimension $d-1$, so the number of its geometric components is $\dim H^{2d-2}_c(Z)=\dim H^{2d}_c(\Gm^d)=1$ by (b), as $2d-2\ge d$.
\end{proof}

By Lemma~\ref{lem:faces-smooth}(a) the proposition applies to $Z_G$ for every face $G$ of $\Delta$ with $d_G\ge2$. For $d_G=1$, $g_G$ is a polynomial in one variable with non-zero constant and leading coefficients and without multiple roots, and $Z_G$ consists of $l(G)-1$ geometric points.

\begin{theorem}\label{thm:cohom}
Let $n\ge2$, let $p$ be odd, $\bar z\in\mathcal U(\Fq)\cap(\Fq^\times)^r$, and let $f$ and $Z$ be as above.
\begin{enumerate}[label=\textup{(\alph*)}]
\item With $\cL=\cL_\psi(x_0f)$ we have
\[
  \det(1-t\alpha^{(a)}|H_{\hat z})=\det\bigl(1-t\Fr\,|\,H^{n+1}_c(\Gm^{n+1},\cL)\bigr)=(1-t)\,(1-qt)^{-n}\det\bigl(1-qt\Fr\,|\,H^{n-1}_c(Z)\bigr).
\]
\item Let $\beta_1,\dots,\beta_V$ be the eigenvalues of $\alpha^{(a)}$ on $H_{\hat z}$ with multiplicities. They are algebraic integers, with weights in $\{0\}\cup[2,n+1]$, and the $\beta_i$ of weight $n+1$ are the numbers $q\gamma$ with $\gamma\in\Sp\bigl(\gr^W_{n-1}H^{n-1}_c(Z)\bigr)$.
\item $\zeta(Z,t)^{(-1)^n}=\det\bigl(1-t\Fr|H^{n-1}_c(Z)\bigr)\cdot\prod_{k=2}^n(1-q^{k-1}t)^{(-1)^{k+1}\binom nk}$. In particular $\det(1-t\Fr|H^{n-1}_c(Z))$ has rational coefficients that do not depend on $\ell$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) By (W1), (W2) and Proposition~\ref{prop:exact}(a), $\Ups_s=(-1)^{n+1}\Tr\bigl(\Fr^s|H^{n+1}_c(\Gm^{n+1},\cL)\bigr)$, and the first equality is Theorem~\ref{thm:trace}. The second one is \eqref{eq:exact-seq}. (b) By (a) one of the $\beta_i$ is $1$, and the others are $q\gamma$, where $\gamma$ runs over the eigenvalues of $\Fr$ on the kernel of $H^{n-1}_c(Z)\to\Ql^n$. By (W3) and Lemma~\ref{lem:weight-ss} below, the weights of $\gamma$ are integers in $[0,n-1]$. As $n\ge2$, the eigenvalues that are removed have weight $0\neq n-1$. The $\beta_i$ are algebraic integers
because $\det(1-t\alpha^{(a)}|H_{\hat z})\in\Z[t]$ has constant term $1$. (c) follows from (W1) and Proposition~\ref{prop:exact}(b).
\end{proof}

\begin{lemma}\label{lem:weight-ss}
Let $\Sigma'$, $\tilde X\supset Z$ and $D_u$ be as in Proposition~\ref{prop:closure}, for $k=\Fq$ and projective $\Sigma'$, and let $D^{(m)}$ be the disjoint union of the $m$-fold intersections of the $D_u$, $D^{(0)}=\tilde X$. There is a spectral sequence $E_1^{m,j}=H^j(D^{(m)})\Rightarrow H^{m+j}_c(Z)$ that is equivariant for $\Fr$ and degenerates at $E_2$. The weights of $H^i_c(Z)$ lie in $[0,i]$, and
\[
  \gr^W_iH^i_c(Z)=\ker\Bigl(H^i(\tilde X)\to\bigoplus_uH^i(D_u)\Bigr),
\]
where the identification is induced by the natural map $H^i_c(Z)\to H^i(\tilde X)$.
\end{lemma}
\begin{proof}
Order the $u$. For $j\colon Z\to\tilde X$ the sequence $0\to j_!\Ql\to\Q_{\ell,\tilde X}\to\bigoplus_u\Q_{\ell,D_u}\to\bigoplus_{u<u'}\Q_{\ell,D_u\cap D_{u'}}\to\cdots$ is exact, since at each point it is the augmented cochain complex of a simplex. This gives the spectral sequence. The $D^{(m)}$ are smooth and projective, so $E_1^{m,j}$ has weight $j$ by (W3), and all $d_r$ with $r\ge2$ are zero. The part of weight $i$ of $H^i_c(Z)$ is $E_2^{0,i}$.
\end{proof}

\subsection{Duality between \texorpdfstring{$H$ and $H'$}{H and H'}}
\begin{lemma}\label{lem:euler-cones}
Let $\Sigma'$ be a complete fan that refines the normal fan of $\Delta$. For every face $G\ne\emptyset$ of $\Delta$, $\sum(-1)^{\dim\tau}=(-1)^{n-d_G}$, where the sum is over the $\tau\in\Sigma'$ with $G(\tau)=G$.
\end{lemma}
\begin{proof}
Let $C'$ be a strongly convex polyhedral cone of dimension $\ge1$, and $\Phi$ a fan with support $C'$. A section of $C'$ by a hyperplane is a polytope, and the cones $0\ne\tau\in\Phi$ give a polyhedral subdivision of it with Euler characteristic $1$. So $\sum_{0\ne\tau\in\Phi}(-1)^{\dim\tau-1}=1$ and $\sum_{\tau\in\Phi}(-1)^{\dim\tau}=0$. For $C'=0$ the last sum is $1$. We apply this to $\mathcal N(G)$ with the cones of $\Sigma'$ in it and also with its faces $\mathcal N(G')$, $G'\supseteq G$. Denoting the sum in the lemma by $e(G)$, we get
$\sum_{G'\supseteq G}e(G')=\sum_{G'\supseteq G}(-1)^{n-d_{G'}}$ for all $G$, and the claim follows by induction on $n-d_G$.
\end{proof}

\begin{proposition}\label{prop:open-trace}
For all $s\ge1$,
\[
  \sum_{d_G\ge1}(1-q^s)^{n-d_G}\,N_G(s)=\sum_i(-1)^i\,\Tr\bigl(\Fr^s\,|\,H^i(Z)\bigr).
\]
\end{proposition}
\begin{proof}
Let $\Sigma'$ be unimodular and projective, $j\colon Z\to\tilde X$ as in Proposition~\ref{prop:closure}, and $Q=q^s$. By (W1) for $Rj_*\Ql$ on the proper scheme $\tilde X$, the right side is
\[
  \sum_{x\in\tilde X(\mathbb F_Q)}\ \sum_m(-1)^m\,\Tr\bigl(\Fr_x\,|\,(R^mj_*\Ql)_{\bar x}\bigr).
\]
A point $x\in\tilde X\cap O_\tau$ lies on exactly $\dim\tau$ of the divisors $D_u$, each of which is defined over $\Fq$ and smooth at $x$. By (W5), in the form for several divisors given after Quoted result~\ref{q:ladic}, the inner sum is $\sum_m(-1)^m\binom{\dim\tau}mQ^m=(1-Q)^{\dim\tau}$. By Proposition~\ref{prop:closure}(a), $\tilde X\cap O_\tau$ has
$N_{G(\tau)}(s)(Q-1)^{n-\dim\tau-d_{G(\tau)}}$ points over $\mathbb F_Q$. So the total is
\[
  \sum_GN_G(s)\,(Q-1)^{n-d_G}\sum_{G(\tau)=G}(-1)^{\dim\tau}=\sum_G(1-Q)^{n-d_G}N_G(s)
\]
by Lemma~\ref{lem:euler-cones}, and vertices contribute $0$.
\end{proof}

\begin{theorem}\label{thm:duality}
The eigenvalues of $\alpha'^{(a)}$ on $H'_{\hat z}$, with multiplicities, are the numbers $q^{n+1}/\beta_i$, $i=1,\dots,V$.
\end{theorem}
\begin{proof}
Let $Q=q^s$. The $\beta_i$ are not zero, by Theorem~\ref{thm:points}(b). By Theorem~\ref{thm:trace}, $\Ups_s=(-1)^{n+1}\sum_i\beta_i^s$, so
\begin{align*}
  \sum_j(-1)^j\Tr(\Fr^s|H^j_c(Z))=N_\Delta(s)&=Q^{-1}\bigl(\Ups_s+(Q-1)^n\bigr)\\
  &=(-1)^{n+1}\sum_i(\beta_i/q)^s+\sum_{k=0}^n(-1)^{n-k}\binom nkq^{(k-1)s}.
\end{align*}
This is an identity between finite linear combinations of characters $s\mapsto\lambda^s$, $\lambda\ne0$, valid for all $s\ge1$, so it is an identity between multisets with integral multiplicities. By duality (W1), $H^i(Z)$ is obtained from $H^{2n-2-i}_c(Z)$ by replacing each eigenvalue $\lambda$ by $q^{n-1}/\lambda$. Hence
\begin{align*}
  \sum_i(-1)^i\Tr(\Fr^s|H^i(Z))&=(-1)^{n+1}\sum_i(q^n/\beta_i)^s+\sum_k(-1)^{n-k}\binom nkQ^{n-k}\\
  &=(-1)^{n+1}\sum_i(q^n/\beta_i)^s+(1-Q)^n .
\end{align*}
By Proposition~\ref{prop:open-trace} and \eqref{eq:Ups-closed}, $\Ups'_s=(-1)^{n+1}\sum_i(q^{n+1}/\beta_i)^s$. Now use Theorem~\ref{thm:trace-interior}.
\end{proof}

\subsection{The weights of the interior part}
Put
\[
  P^W_{\bar z}(t):=\det\bigl(1-t\Fr\,|\,\gr^W_{n-1}H^{n-1}_c(Z)\bigr).
\]

\begin{theorem}\label{thm:purity}
Let $p$ be odd and $\bar z\in\mathcal U(\Fq)\cap(\Fq^\times)^r$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every eigenvalue of $\alpha^{(a)}$ on $H^+_{\hat z}$ has weight $n+1$. So $P^+_{\bar z}(t)$, which has degree $r^+$, is pure of weight $n-1$: its reciprocal roots have weight $n-1$.
\item $P_{\bar z}^W\in\Z[t]$ does not depend on $\ell$, and $P^+_{\bar z}$ divides $P^W_{\bar z}$ in $K[t]$.
\item If $X$ is a proper variety over $\Fq$ that contains $Z$ as a dense open subscheme, then $P^W_{\bar z}(t)$ divides $\det(1-t\Fr|H^{n-1}(X))$ in $\Ql[t]$.
\item We have $P^+_{\bar z}=P^W_{\bar z}$ if and only if $\deg P^W_{\bar z}=r^+$, and in this case $P^+_{\bar z}\in\Z[t]$. This is the case for $n=2$ (and for every $n$ by Theorem~\ref{thm:alln}, whose proof uses (a), (b) and the first sentence of (d)).
\end{enumerate}
\end{theorem}
\begin{proof}
(a) The degree is $r^+$ by Theorem~\ref{thm:points}(a),(b). By Proposition~\ref{prop:interior-module}, $H^+_{\hat z}$ is an $\alpha^{(a)}$-stable subspace of $H_{\hat z}$ and a quotient of $H'_{\hat z}$ on which $\alpha'^{(a)}$ induces $\alpha^{(a)}$. An eigenvalue on $H^+_{\hat z}$ is one of the $\beta_i$, so its weight is at most $n+1$. It is also some $q^{n+1}/\beta_j$ by Theorem~\ref{thm:duality}, so its weight is at least $n+1$.

(b) By Theorem~\ref{thm:cohom}(c), $\det(1-t\Fr|H_c^{n-1}(Z))$ is in $\Q[t]$ and independent of $\ell$. The set of its reciprocal roots of weight $n-1$ is stable under conjugation, so $P^W_{\bar z}\in\Q[t]$. By Lemma~\ref{lem:weight-ss}, $P^W_{\bar z}$ divides $\det(1-t\Fr|H^{n-1}(\tilde X))\in\Z[t]$, so its reciprocal roots are algebraic integers. By Theorem~\ref{thm:cohom}(b), $P^W_{\bar z}(t)=\prod(1-\beta_it/q)$ over the $\beta_i$ of weight $n+1$, and by (a) the eigenvalues on $H^+_{\hat z}$ are among these. Both polynomials have coefficients in $K$, by Theorem~\ref{thm:points}(c).

(c) $X\smallsetminus Z$ is proper of dimension at most $n-2$. In the exact sequence $H^{n-2}(X\smallsetminus Z)\to H^{n-1}_c(Z)\to H^{n-1}(X)$ the first group has weights at most $n-2$ by (W3). So the generalized eigenspaces of weight $n-1$ of $H^{n-1}_c(Z)$ inject into $H^{n-1}(X)$.

(d) The first statement is clear, since both polynomials have constant term $1$. Let $n=2$. By Lemma~\ref{lem:Rn}(b), $\Rbar_1\otimes\Q$ is one-dimensional and $\Rbar_d=0$ for $d\ge2$, so $r^+=2$. We may take the normal fan of $\Delta$ for $\Sigma'$ in Lemma~\ref{lem:weight-ss}, because its cones with $d_{G(\tau)}\ge1$ are $0$ and the rays. $\gr^W_1H^1_c(Z)=H^1(\bar C)$ for the smooth projective curve $\bar C=\tilde X$, because $H^1$ of the finite schemes $D_u$ is zero. Its genus is $l^*(\Delta)=1$, by Lemma~\ref{lem:genus} below.
\end{proof}

\begin{lemma}\label{lem:genus}
Let $P$ be a lattice polygon, $f$ non-degenerate with respect to $P$ over $\Fq$, and $\bar C$ the smooth projective curve that contains $Z$ as a dense open subscheme. Then $\bar C$ is geometrically irreducible of genus $l^*(P)$.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:exact}(d), $Z$ is geometrically irreducible, hence so is $\bar C$. We apply Proposition~\ref{prop:closure} to the normal fan of $P$, whose cones with $d_{G(\tau)}\ge1$ are $0$ and the rays. The closure of $Z$ is a smooth projective curve, so it is $\bar C$, and $\bar C\smallsetminus Z$ is the disjoint union of the $Z_e$ for the edges $e$ of $P$. It has $b:=\sum_e(l(e)-1)$ geometric points, and $b$ is the number of lattice points on the boundary of $P$. As $H^0_c(Z)=0$ and $\dim H^2_c(Z)=1$, we get $\dim H^1_c(Z)=1-(2-2g-b)=2g+b-1$, where
$g$ is the genus. By Proposition~\ref{prop:exact}(c) this is $2\vol(P)+1$, and Pick's formula $2\vol(P)=2l^*(P)+b-2$ gives $g=l^*(P)$.
\end{proof}

For $n\ge3$ the theorem gives $r^+\le\deg P^W_{\bar z}$. We prove equality for $n=4$ in Theorem~\ref{thm:fourfold}, together with the relation to $H^3$ of the smooth compact threefold, and for all $n$ by another method in Theorem~\ref{thm:alln}. For odd $n\ge3$ the polynomial $P^W_{\bar z}$ must not be confused with the part of weight $n-1$ of $\zeta(Z,t)^{(-1)^n}$: by Theorem~\ref{thm:cohom}(c) the latter also contains the factor for $k=\frac{n+1}2$.

\subsection{Calabi--Yau threefolds}\label{ss:cy3}
Let $n=4$.

\begin{proposition}\label{prop:mpcp}
Let $\Delta$ be a reflexive polytope of dimension $4$. The polar polytope $\Delta^*$ has a regular triangulation such that every lattice point of $\Delta^*$ is a vertex and every maximal simplex contains $0$. For every such triangulation let $\Sigma''$ be the fan of the cones over the simplices in $\partial\Delta^*$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Sigma''$ is a complete simplicial projective fan that refines the normal fan of $\Delta$. The primitive generators of its rays are the lattice points of $\partial\Delta^*$.
\item Every cone of $\Sigma''$ of dimension at most $3$ is unimodular. (Cones of dimension $4$ need not be; for them $G(\tau)$ is a vertex of $\Delta$.)
\end{enumerate}
\end{proposition}
\begin{proof}
The proposition is due to Batyrev \cite[\S2.2]{Batyrev}. \emph{Existence.} Let $\gamma$ be the gauge function of $\Delta^*$, which is $1$ on $\partial\Delta^*$ and linear on the cones over the faces. On the cone over a facet it is $-\langle\cdot,v\rangle$ for a vertex $v$ of $\Delta$, so it has integral values at lattice points, and the lattice points of the pyramid $\conv(0,\Theta')$ over a facet $\Theta'$ are $0$ and those of $\Theta'$. The function $\gamma+\epsilon|u|^2$ with $\epsilon>0$ is strictly convex. So in the regular subdivision of $\Delta^*$ that it defines, every lattice point is a
vertex, and the lattice points in a cell are vertices of this cell. For small $\epsilon$ this subdivision refines the one defined by $\gamma$, whose maximal cells are the pyramids over the facets \cite[\S2.3]{DLRS}. A small generic perturbation of the heights triangulates each cell; since the lattice points in a cell are its vertices, all of them occur as vertices. A maximal simplex lies in a pyramid $\conv(0,\Theta')$, and its vertices cannot all lie in the hyperplane of $\Theta'$; so it contains $0$.

(a) Subtract from the convex function that defines the triangulation its value at $0$ and extend it from the star of $0$ by homogeneity. This gives a strictly convex support function for $\Sigma''$. The normal fan of $\Delta$ is the fan over the faces of $\Delta^*$. The remaining statements are clear, since a lattice point of $\partial\Delta^*$ is primitive.

(b) Let $u_1,\dots,u_c$ $(c\le3)$ generate the cone. They lie in a facet of $\Delta^*$, so $\langle u_i,v\rangle=-1$ for some vertex $v$ of $\Delta$. Let $u=\sum c_iu_i$ be a lattice point with $0\le c_i<1$. Then $\sum c_i=-\langle u,v\rangle\in\{0,1,2\}$. If $\sum c_i=1$, then $u$ is a lattice point of $\conv(u_i)$, hence one of the $u_i$, because all lattice points are vertices of the triangulation; this contradicts $c_i<1$. If $\sum c_i=2$, then $c=3$ and $u_1+u_2+u_3-u$ is a lattice point of $\conv(u_i)$ all of whose coordinates $1-c_i$ are positive, which is again impossible. So $u=0$, and the $u_i$ are part of a basis of the
lattice.
\end{proof}

Fix $\Sigma''$ as in the proposition, and let $\hat X=\hat X_{\bar z}$ be the closure of $Z=\{f_{\bar a}=0\}$ in $\PP_{\Sigma'',\Fq}$. It depends on $\Sigma''$, and by Lemma~\ref{lem:abar}(a) on $\bar a$ only up to a translation by an element of the torus over $\Fq$.

\begin{proposition}\label{prop:Xhat}
Let $n=4$, let $\Delta$, $\cT$ satisfy \hyp{U}, and let $\bar z\in\mathcal U(\Fq)\cap(\Fq^\times)^r$, $\bar a$ and $\Sigma''$ be as above.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\hat X$ is a smooth projective geometrically irreducible threefold. It does not meet the torus-fixed points of $\PP_{\Sigma''}$, and Proposition~\ref{prop:closure} and Lemma~\ref{lem:weight-ss} apply to it.
\item $\hat X$ is a Calabi--Yau threefold: $\omega_{\hat X}\cong\cO_{\hat X}$ and $H^1(\hat X,\cO)=H^2(\hat X,\cO)=0$. Moreover $H^1(\hat X,\Ql)=0$.
\item $\dim H^3(\hat X)=2+2\bigl(l(\Delta)-5-\sum_{\Theta\text{ facet}}l^*(\Theta)+\sum_{\Theta\text{ $2$-face}}l^*(\Theta)l^*(\Theta^*)\bigr)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) If $G(\tau)$ is not a vertex, then $\dim\tau\le\dim\mathcal N(G(\tau))\le3$, so $\tau$ is unimodular. Now use Propositions~\ref{prop:closure} and~\ref{prop:exact}(d).

(b) Every ray generator $u$ satisfies $\min_\Delta u=-1$. So by Proposition~\ref{prop:closure}(a), $\hat X$ is the zero scheme of a section of $\cO(\sum_uV(\R_{\ge0}u))$, that is, an anticanonical divisor. It lies in the smooth locus of $\PP:=\PP_{\Sigma''}$, and by adjunction $\omega_{\hat X}\cong\cO_{\hat X}$. On the cone over a simplex in the facet of $\Delta^*$ dual to $v$ all generators satisfy $\langle u,-v\rangle=1$; so $D_\PP:=\sum_uV(\R_{\ge0}u)$ is a Cartier divisor, and there is an exact sequence $0\to\cO(-D_\PP)\to\cO_\PP\to\cO_{\hat X}\to0$. The groups $H^i(\PP,\cO)$ and $H^i(\PP,\cO(-D_\PP))$ commute with extension of the base field, so for the following we assume that it is algebraically closed; its characteristic is arbitrary. First, $H^i(\PP,\cO)=0$ for $i>0$, since $\PP$ is a complete toric variety \cite[Cor.~7.4]{Danilov}; the proof computes the graded pieces of the \v{C}ech complex of the cover by the $U_\tau$ and depends only on the fan. Secondly, $\PP$ is projective of pure dimension $4$ and Cohen--Macaulay \cite{Hochster}, so it has a dualising sheaf $\omega^\circ_\PP$, and $H^i(\PP,\omega_\PP^\circ)$ is dual to $H^{4-i}(\PP,\cO)$ \cite[Ch.~III, Cor.~7.7]{Hartshorne}. Thirdly, $\omega^\circ_\PP\cong\cO(-D_\PP)$. To see this choose a closed embedding $\PP\subset\PP^M$. Then $\omega^\circ_\PP=\mathcal Ext^{M-4}(\cO_\PP,\omega_{\PP^M})$ \cite[Ch.~III, Prop.~7.5]{Hartshorne}, and the formation of this sheaf commutes with restriction to open subsets. The smooth locus of $\PP$ is a local complete intersection in an open subset of $\PP^M$, and the local computation in the proof of \cite[Ch.~III, Thm.~7.11]{Hartshorne} shows that $\omega^\circ_\PP$ is there the sheaf of $4$-forms. This sheaf is generated by $d\log x_1\wedge\dots\wedge d\log x_4$ over $\cO(-D_\PP)$. As $\PP$ is Cohen--Macaulay, the stalks of $\omega^\circ_\PP$ are maximal Cohen--Macaulay modules \cite[\S3.3]{BrunsHerzog}. So $\omega^\circ_\PP$ is torsion free and satisfies Serre's condition $S_2$, and on a normal variety such a sheaf is reflexive \cite[\S1]{HartshorneReflexive}. The complement of the smooth locus has codimension at least $2$, and two reflexive sheaves that are isomorphic outside a closed set of codimension at least $2$ are isomorphic. Hence $H^i(\PP,\cO(-D_\PP))=0$ for $i<4$, and $H^1(\hat X,\cO)=H^2(\hat X,\cO)=0$. Finally, let $Y$ be smooth of pure dimension $d$ and $Y'\subset Y$ open and dense. Then
\begin{equation}\label{eq:H1-inj}
  H^1(Y)\to H^1(Y')\ \text{ is injective.}
\end{equation}
By (W1) this map is dual to $H_c^{2d-1}(Y')\to H^{2d-1}_c(Y)$, and the cokernel of the latter is contained in $H_c^{2d-1}(Y\smallsetminus Y')=0$, since $\dim(Y\smallsetminus Y')\le d-1$. So $H^1(\hat X,\Ql)$, which has weight $1$, injects into $H^1(Z,\Ql)$. By (W1) and Proposition~\ref{prop:exact}(b), $H^1(Z,\Ql)$ is dual to $H^5_c(Z)(3)=\Ql(1)^4$, so it is $\Ql(-1)^4$, of weight $2$. Hence
$H^1(\hat X,\Ql)=0$.

(c) Let $W=W(\Fq)$, let $\hat a$ be the Teichm\"uller lift of $\bar a$, and $\hat f:=f_{\hat a}$. As $\bar z\in\mathcal U(\Fq)$, there is $h\in\dd$ with $h(\bar z)\neq0$. Then $h(\hat z)\in W^\times$, so $\hat z\in\mathcal U(W[1/p])$, and $\hat f$ is non-degenerate over $W[1/p]$ by Proposition~\ref{prop:nondeg}. The equations $x^{-m_\tau}\hat f$ on the charts $U_\tau$ over $W$ define a closed subscheme $\mathcal X\subset\PP_{\Sigma'',W}$. It lies in the union of the $U_\tau$ with $\dim\tau\le3$: for $\dim\tau=4$ the equation is a unit on $O_\tau$, because the coefficients of
$\hat f$ at the vertices are units. On a chart ring $B$ the reduction of $x^{-m_\tau}\hat f$ is not a zero divisor in the domain $B/pB$, so $\mathcal X$ is flat over $W$. Both fibres are smooth by Proposition~\ref{prop:closure}. So $\mathcal X$ is smooth and proper over $W$. The coefficients of $\hat f$ are roots of unity. So the generic fibre is obtained by base change from a scheme over $\Q(\hat a)$, and we embed $\Q(\hat a)$ into $\C$. By (C1), $\dim H^3(\hat X)$ is the third Betti number of the closure of the complex hypersurface $\{\hat f=0\}$ in $\PP_{\Sigma''}(\C)$. By (b) over $\C$ it has $h^{3,0}=1$, so by Hodge symmetry its third Betti number is
$2(h^{3,0}+h^{2,1})=2+2h^{2,1}$, and (C2) gives the claim.
\end{proof}

For a lattice point $u$ of $\partial\Delta^*$ let $G(u)$ be the face of $\Delta$ on which $u$ is minimal; $u$ lies in the relative interior of $G(u)^*$. For a $2$-face $\Theta$ of $\Delta$ let $\bar C_\Theta$ be the smooth projective curve that contains $Z_\Theta$ as a dense open subscheme; it has genus $l^*(\Theta)$ by Lemma~\ref{lem:genus}.

\begin{lemma}\label{lem:surfaces}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $G(u)$ is not a $2$-face, then $H^1(D_u)=H^3(D_u)=0$.
\item Let $G(u)=\Theta$ be a $2$-face with $l^*(\Theta)\ge1$. Then $D_u$ is a geometrically irreducible surface. Let $O_u$ be the torus orbit of the ray $\R_{\ge0}u$. The projection $D_u\cap O_u\cong Z_\Theta\times\Gm\to Z_\Theta\subset\bar C_\Theta$ extends to a morphism $\pi_u\colon D_u\to\bar C_\Theta$ over $\Fq$, and $\pi_u^*\colon H^1(\bar C_\Theta)\to H^1(D_u)$ is an isomorphism.
\item In the situation of \textup{(b)}, let $u_0,u_1,\dots,u_{k+1}$ be the consecutive lattice points of the edge $\Theta^*$, $k=l^*(\Theta^*)$, and $\tau_j$ the cone spanned by $u_j,u_{j+1}$. Then $C_j:=\hat X\cap V(\tau_j)$ is isomorphic to $\bar C_\Theta$, in such a way that $\pi_{u_j}|_{C_j}$ for $j\ge1$ and $\pi_{u_{j+1}}|_{C_j}$ for $j\le k-1$ are this isomorphism.
\end{enumerate}
\end{lemma}
\begin{proof}
If $Y$ is smooth and projective, then $H^1(Y)$ has weight $1$, and we use \eqref{eq:H1-inj}. $D_u$ is smooth of pure dimension $2$, or empty, and $Z_{G}\times\Gm^{3-d_{G}}$ with $G=G(u)$ is open and dense in it, since the other strata have dimension at most $1$.

(a) If $G$ is a vertex, $D_u=\emptyset$. If $G$ is an edge, $Z_G$ is finite and $H^1(Z_G\times\Gm^2)$ has weight $2$. If $G$ is a facet, $H^1(Z_G)$ is dual to $H^3_c(Z_G)(2)=\Ql(1)^3$ by Proposition~\ref{prop:exact}(b), so it has weight $2$. In all cases $H^1(D_u)=0$, and $H^3(D_u)=0$ by duality.

(b) $D_u$ is geometrically irreducible because $Z_\Theta$ is (Proposition~\ref{prop:exact}(d)). The projection $Z_\Theta\times\Gm\to Z_\Theta$ is a rational map from the smooth surface $D_u$ to $\bar C_\Theta$. Over $\overline{\mathbb F}_q$ choose a point of $\bar C_\Theta$, and let $\bar C_\Theta\to J$ be the corresponding map to the Jacobian; it is a closed immersion because the genus is at least $1$. A rational map from a smooth variety to an abelian variety is defined everywhere \cite[\S3]{MilneAV}. So we get a morphism $D_u\to J$. It maps a dense open subset into the closed subset $\bar C_\Theta$, hence it maps $D_u$ into $\bar C_\Theta$, and as $D_u$ is reduced it factors through $\bar C_\Theta$. The extension is unique, because $\bar C_\Theta$ is separated and $D_u$ is reduced. So it commutes with the Galois group and is defined over $\Fq$; this is $\pi_u$. The space $H^1(D_u)$ is contained in the part of weight $1$ of $H^1(Z_\Theta\times\Gm)=H^1(Z_\Theta)\oplus\Ql(-1)$,
which is $H^1(\bar C_\Theta)$. Indeed, by (W1) $\gr^W_1H^1(Z_\Theta)$ is dual to $\gr^W_1H^1_c(Z_\Theta)(1)$, and by Lemma~\ref{lem:weight-ss} for the curve the latter is $H^1(\bar C_\Theta)(1)$, of dimension $2l^*(\Theta)$. The restriction $H^1(\bar C_\Theta)\to H^1(Z_\Theta)$ is injective by \eqref{eq:H1-inj}, so its image is the whole part of weight $1$. On the other hand the composite $H^1(\bar C_\Theta)\to H^1(D_u)\to H^1(Z_\Theta\times\Gm)$, whose first map is $\pi_u^*$, is the restriction $H^1(\bar C_\Theta)\to H^1(Z_\Theta)$ followed by the pull-back under the projection. Both are injective. So $\pi_u^*$ is injective, and it is bijective by the inclusion just shown.

(c) $C_j$ is smooth and projective of pure dimension $1$, and $\hat X\cap O_{\tau_j}=Z_\Theta$ is dense in it; so $C_j\cong\bar C_\Theta$. Let $u$ be $u_j$ or $u_{j+1}$, with $G(u)=\Theta$. The characters in $\Lambda_\Theta=\tau_j^\perp\cap\Z^4$ are invertible functions on $O_u\cup O_{\tau_j}$. They define a morphism $O_u\cup O_{\tau_j}\to T_\Theta$ that is the projection on $O_u\cong T_\Theta\times\Gm$ and the identity on $O_{\tau_j}=T_\Theta$. Its restriction to $\hat X$ is $\pi_u$, on an open set that contains
$Z_\Theta\subset C_j$.
\end{proof}

\begin{lemma}\label{lem:Rbar1}
Let $n\ge3$, and let $\nu:=\sum_{\Theta\text{ facet of }\Delta}l^*(\Theta)$ be the number of $i\ge1$ for which $v_i$ lies in the relative interior of a facet.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\rank\Rbar_d=\rank\Rbar_{n-1-d}$ for all $d$. For $n=4$, $r^+=2+2\rank\Rbar_1$.
\item If $v_i$ lies in the relative interior of a facet, then $n_0n_i=0$ in $R$.
\item $\rank\Rbar_1=N-n-\nu=l(\Delta)-n-1-\sum_{\Theta\text{ facet}}l^*(\Theta)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $\cT$ is the cone with apex $0$ over the simplicial sphere $\partial\cT$ of the simplices in $\partial\Delta$. So $\Q[\cT]=\Q[\partial\cT][X_0]$, and modulo $\Theta_0$ the variable $X_0$ is eliminated. Hence $R\otimes\Q$ is the quotient of $\Q[\partial\cT]$ by the linear forms $\Theta_1,\dots,\Theta_n$ of \eqref{eq:R} (not to be confused with the faces $\Theta$ of $\Delta$). Since $\Q[\partial\cT]$ has Krull dimension $n$ and $R\otimes\Q$ has finite dimension (Theorem~\ref{thm:T2a}), these forms are a system of parameters, and a regular sequence by Quoted result~\ref{q:hsop}. The face ring of a sphere is Gorenstein \cite[Ch.~II, \S5]{StanleyCCA}. So $R\otimes\Q$ is a Gorenstein ring of finite dimension, and its socle is one-dimensional. The socle contains the part of top degree $R_n\otimes\Q\cong\Q$ (Lemma~\ref{lem:Rn}(a)), so it is equal to it. Every non-zero homogeneous ideal meets the socle; so for $0\ne x\in R_d\otimes\Q$ there is $y\in R_{n-d}\otimes\Q$ with $xy\neq0$, and the product $R_d\times R_{n-d}\to R_n\otimes\Q$ is a perfect pairing. Let $\int$ be the isomorphism $R_n\cong\Z$. The pairing $(x,y)\mapsto\int n_0xy$ on $\Rbar\otimes\Q$ is perfect: if it vanishes for a homogeneous $x$ and all $y$, then $n_0x=0$. And $\Rbar_0$ has rank $1$ since $n_0\neq0$.

(b) Let $\Theta\ni v_i$ be the facet and $w\in\Hom(\Z^n,\Z)$ with $\langle w,\cdot\rangle=-1$ on $\Theta$ and $>-1$ on $\Delta\smallsetminus\Theta$. From $\sum_{j\ge1}\langle w,v_j\rangle n_j=0$ we get $n_0=-\sum_{j\ge1}n_j=-\sum_{v_j\notin\Theta}(1+\langle w,v_j\rangle)n_j$. If $v_j\notin\Theta$, $j\ge1$, then $\{i,j\}$ is not a face: a simplex of $\cT$ in $\partial\Delta$ lies in a facet, and $\Theta$ is the only facet that contains $v_i$. So $n_in_j=0$, and $n_0n_i=0$.

(c) $R_1\otimes\Q$ is the space of all $\sum_{i\ge1}c_in_i$ modulo the relations with $c_i=\langle w,v_i\rangle$, $w\in\Hom(\Z^n,\Q)$; it has dimension $N-n$. The $\nu$ classes $n_i$ of (b) are linearly independent in it, since a form $w$ that vanishes at all vertices of $\Delta$ is $0$. So we have to show that they span the kernel of $n_0$ on $R_1\otimes\Q$. Here we use complex geometry. By reflexivity and \hyp{U}, $\Sigma$ is a unimodular projective refinement of the normal fan of $\Delta^*$. By (C5) there is a non-degenerate Laurent polynomial $f^*$ over $\C$ with
Newton polytope $\Delta^*$. Let $X\subset\PP_\Sigma(\C)$ be the closure of $\{f^*=0\}$. By Proposition~\ref{prop:closure} it is smooth, projective and of class $-n_0$, and the $D_i:=X\cap D^{\PP}_i$, where $D_i^\PP$ is the divisor of class $n_i$, cross normally; $D_i=\emptyset$ if and only if $v_i$ is in the relative interior of a facet, because then and only then the polynomial $f^*_{G(v_i)}$ is a monomial. If it is not a monomial, it has a zero on the complex torus, and $D_i$ is not empty by Proposition~\ref{prop:closure}(a); since $D_i$ has pure dimension $n-2$, it is not contained in the union of the pairwise intersections. By (C4), $X$ is connected. Quoted result~\ref{q:toric}(c),(d) is stated for a general member of $|{-K}|$; parts (c) and (d) hold for every smooth member, since only the class of $X$ is used.

Let $x=\sum_{i\ge1}c_in_i$ with $n_0x=0$, and let $\mathsf h$ be an ample class on $\PP_\Sigma$. The class $x|_X$ is a rational combination of classes of divisors, so it is in $H^{1,1}(X)\cap H^2(X,\Q)$, and $\mathsf h|_X$ is ample. Then $\int_Xx|_X\mathsf h^{n-2}=-\int n_0x\,\mathsf h^{n-2}=0$ and $\int_X(x|_X)^2\mathsf h^{n-3}=0$, so $x|_X=0$ by (C3). Let $X^\circ\subset X$ be the complement of the pairwise intersections of the $D_i$. We have the exact Gysin sequence
\[
  H^1(X\cap(\C^\times)^n,\Q)\to\bigoplus_{C'}\Q\,[C']\to H^2(X^\circ,\Q),
\]
where $C'$ runs over the connected components of the $D_i\cap X^\circ$, and the first map is given by residues. Since $n\ge3$, by (C4) the group on the left is $H^1((\C^\times)^n,\Q)=\Hom(\Z^n,\Q)^*=\Q^n$, spanned by the classes of $d\log x^m$, and the residue of $d\log x^m$ along a component of $D_i$ is $\langle m,v_i\rangle$. So $x|_X=0$ implies that there is $w$ with $c_i=\langle w,v_i\rangle$ for all $i$ with $D_i\ne\emptyset$. Subtracting the relation of $w$, we see that $x$ is a combination of the $n_i$ with $v_i$ interior to a facet.
\end{proof}

\begin{theorem}\label{thm:fourfold}
Let $n=4$, let $\Delta$ and $\cT$ satisfy \hyp{U}, let $p$ be odd and $\bar z\in\mathcal U(\Fq)\cap(\Fq^\times)^r$. Put $P_3(\hat X,t):=\det(1-t\Fr|H^3(\hat X))$ and $P_1(\bar C_\Theta,t):=\det(1-t\Fr|H^1(\bar C_\Theta))$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $P_3(\hat X_{\bar z},t)=P^W_{\bar z}(t)\cdot\prod_\Theta P_1(\bar C_\Theta,qt)^{l^*(\Theta^*)}$, where $\Theta$ runs over the $2$-faces of $\Delta$.
\item $P^+_{\bar z}=P^W_{\bar z}\in\Z[t]$, and $\dim H^3(\hat X_{\bar z})=r^++2\sum_\Theta l^*(\Theta)\,l^*(\Theta^*)$.
\item $P^+_{\bar z}(t)=P_3(\hat X_{\bar z},t)$ if and only if $\sum_\Theta l^*(\Theta)\,l^*(\Theta^*)=0$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Let $\mathcal I$ be the set of the lattice points $u$ in the relative interiors of the edges $\Theta^*$ for the $2$-faces $\Theta$ with $l^*(\Theta)\ge1$. For $u\in\mathcal I$ let $a_u\colon H^1(D_u)(-1)\to H^3(\hat X)$ be the Gysin map and $b_u\colon H^3(\hat X)\to H^3(D_u)$ the restriction. If $G(u)=\Theta$ is a $2$-face with $l^*(\Theta)=0$, then $H^1(D_u)$ is contained in the part of weight $1$ of $H^1(Z_\Theta\times\Gm)$, which is $H^1(\bar C_\Theta)=0$, and $H^3(D_u)=0$ by duality. With Lemma~\ref{lem:surfaces}(a) and Lemma~\ref{lem:weight-ss} we get $\gr^W_3H^3_c(Z)=\ker(b)$ with $b=(b_u)_{u\in\mathcal I}$. Let $a:=\sum_{u\in\mathcal I}a_u$. We show that $b\circ a$ is an isomorphism. Then $H^3(\hat X)=\ker(b)\oplus\im(a)$, $a$ is injective, and by Lemma~\ref{lem:surfaces}(b) the eigenvalues of $\Fr$ on $\im(a)$ are $q$ times those on $\bigoplus_\Theta H^1(\bar C_\Theta)^{l^*(\Theta^*)}$; this is (a).

\emph{Curves on $D_u$.} Let $u=u_j\in\mathcal I$ be interior to $\Theta^*$, with the notation of Lemma~\ref{lem:surfaces}(c), $1\le j\le k$. For $u'\ne u$ the curve $D_u\cap D_{u'}$ is empty unless $u,u'$ span a cone $\tau$ of $\Sigma''$. Then $G(\tau)\subset\Theta$. If $G(\tau)=\Theta$, then $\tau=\tau_{j-1}$ or $\tau_j$, and the curve is $C_{j-1}$ or $C_j$. Otherwise $G(\tau)$ is a vertex or an edge, and the curve is empty or the closure of a finite union of copies of $\Gm$; so it is a union of smooth rational curves, with $H^1=0$. In particular $D_{u_j}\cap D_{u_{j'}}=\emptyset$ for $|j-j'|\ge2$, because the
triangulation uses all lattice points.

\emph{Self-intersections.} Choose $m\in\Z^4$ with $\langle u_j,m\rangle=1$. The divisor of the function $x^m$ on $\hat X$ is $\sum_{u'}\langle u',m\rangle D_{u'}$. So the class of $\cO(D_{u_j})|_{D_{u_j}}$ is $-\sum_{u'\neq u_j}\langle u',m\rangle[D_{u'}\cap D_{u_j}]$. By (W6), and since the cup product of $\xi\in H^1(D_{u_j})$ with the class of a curve $\Gamma$ depends only on $\xi|_\Gamma$, we get
\[
  b_{u_j}a_{u_j}(\xi)=-\langle u_{j-1},m\rangle\,\xi\cup[C_{j-1}]-\langle u_{j+1},m\rangle\,\xi\cup[C_j].
\]
Since $\tau_j$ is unimodular there is $m'\in\Z^4$ with $\langle u_j,m'\rangle=0$ and $\langle u_{j+1},m'\rangle=1$, and then $\langle u_{j-1},m'\rangle=-1$ because $u_{j-1}+u_{j+1}=2u_j$. The divisor of $x^{m'}|_{D_{u_j}}$ is $C_j-C_{j-1}$ plus a combination of rational curves. So $\xi\cup[C_j]=\xi\cup[C_{j-1}]$, and since $\langle u_{j-1}+u_{j+1},m\rangle=2$,
\[
  b_{u_j}a_{u_j}(\xi)=-2\,\xi\cup[C_j].
\]

\emph{The matrix.} Put $a'_j:=a_{u_j}\circ\pi_{u_j}^*$ and $b'_j:=(\pi_{u_j})_*\circ b_{u_j}\colon H^3(\hat X)\to H^1(\bar C_\Theta)(-1)$. By Lemma~\ref{lem:surfaces}(b) and duality, $\pi_{u_j}^*$ and $(\pi_{u_j})_*$ are isomorphisms. By Lemma~\ref{lem:surfaces}(c) and (W6), $b'_ja'_j=-2$, $b'_{j\pm1}a'_j=1$, and $b'_{j'}a'_j=0$ for $|j-j'|\ge2$. For $u,u'\in\mathcal I$ that belong to different $2$-faces, $D_u\cap D_{u'}$ is a union of rational curves or empty, so the corresponding block is $0$. Hence $b\circ a$ is, up to the isomorphisms above, the direct sum over $\Theta$ of $-A_{k}\otimes\id$ on
$\Ql^{k}\otimes H^1(\bar C_\Theta)$, $k=l^*(\Theta^*)$, where $A_{k}$ is the Cartan matrix of type $A_{k}$. Since $\det A_k=k+1\ne0$ in $\Ql$, every block is invertible.

(b) By (a) and Lemma~\ref{lem:genus}, $\deg P^W_{\bar z}=\dim H^3(\hat X)-2\sum_\Theta l^*(\Theta)l^*(\Theta^*)$. By Proposition~\ref{prop:Xhat}(c) and Lemma~\ref{lem:Rbar1} this is $2+2\rank\Rbar_1=r^+$. Now use Theorem~\ref{thm:purity}(d). (c) follows from (a) and (b).
\end{proof}

Part (a) does not use (C1)--(C5).

\input{sec10b-alln}

\subsection{The theorem on zeta functions}
\begin{theorem}\label{thm:zeta}
Let $\Delta$ and $\cT$ satisfy \hyp{U}, with $n\ge2$, fix an admissible basis of $\LL$, and let $p$ be an odd prime, $q=p^a$ and $\bar z\in\mathcal U(\Fq)$.
\begin{enumerate}[label=\textup{(\arabic*)},start=0]
\item $\alpha^{(a)}$ is an automorphism of $H_{\hat z}$, which has dimension $V$, and of its subspace $H^+_{\hat z}$, which has dimension $r^+$. The polynomial $P^+_{\bar z}(t)=\det(1-tq^{-1}\alpha^{(a)}|H^+_{\hat z})$ has degree $r^+$.
\end{enumerate}
Suppose that all coordinates of $\bar z$ are non-zero, and let $Z=\{f_{\bar a}=0\}\subset\Gm^n$ with $\bar a^{\ell^{(k)}}=\bar z_k$. (By Proposition~\textup{\ref{prop:nondeg}} these are exactly the $\bar z\in(\Fq^\times)^r$ for which $f_{\bar a}$ is non-degenerate.) Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\det(1-t\alpha^{(a)}|H_{\hat z})=(1-t)(1-qt)^{-n}\det(1-qt\Fr|H^{n-1}_c(Z))$.
\item $P^+_{\bar z}(t)=P^W_{\bar z}(t)=\det(1-t\Fr|\gr^W_{n-1}H^{n-1}_c(Z))\in\Z[t]$. This polynomial is pure of weight $n-1$.

\item For $h$, $s_j$, $g$ as in Theorem~\ref{thm:Uplus} with $h(\bar z)\ne0$ and $\ev_0(g)\neq0$, which exist for every $\bar z$ and may depend on $\bar z$,
\[
  P^+_{\bar z}(t)=\det\Bigl(1-t\,U^+(\hat z^{p^{a-1}})\cdots U^+(\hat z)\Bigr),\qquad U^+(z)=\Eo(z^p)^{-1}\,(\Lambda\circ\Gam)\,\Eo(z).
\]
\item If $n=4$, let $\hat X_{\bar z}$ be the Calabi--Yau threefold of Section~\textup{\ref{ss:cy3}}. Then
\[
  P_3(\hat X_{\bar z},t)=\det\Bigl(1-t\,U^+(\hat z^{p^{a-1}})\cdots U^+(\hat z)\Bigr)\cdot\prod_{\Theta}P_1(\bar C_\Theta,qt)^{l^*(\Theta^*)},
\]
with $U^+(z)=\Eo(z^p)^{-1}\,\Lambda\bigl(1+\chi\,\zeta_p(3)\,\pt\bigr)\,\Eo(z)$ and $\chi=\int_Xc_3$ as in Section~\textup{\ref{sec:threefolds}}. The product over the $2$-faces $\Theta$ of $\Delta$ is $1$ if and only if $\dim H^3(\hat X_{\bar z})=r^+$.
\end{enumerate}
Statement \textup{(iii)} also holds if some coordinates of $\bar z$ are zero.
\end{theorem}
\begin{proof}
(0) and (iii) are Theorems~\ref{thm:points} and~\ref{thm:Uplus} with Lemma~\ref{lem:frames}, (i) is Theorem~\ref{thm:cohom}(a), (ii) is Theorems~\ref{thm:purity} and~\ref{thm:alln}, and (iv) is Theorem~\ref{thm:fourfold} and Corollary~\ref{cor:threefold}.
\end{proof}

In (iii) and (iv), $\Lambda\circ\Gam$ stands for its matrix $\Lambda^+$ in the homogeneous basis $(b_i)$ of $\Rbar\otimes K$, the formula for $U^+(z)$ is an identity in $K[[z]][1/\phi(g)]$, and $U^+(\hat z^{p^i})$ has the meaning explained after Theorem~\ref{thm:Uplus}. The threefold $\hat X_{\bar z}$ depends on $\bar a$ and on $\Sigma''$, but by (iv) the polynomial $P_3(\hat X_{\bar z},t)$ does not. In particular (iv) computes $P_3(\hat X_{\bar z},t)$ completely when $\sum_\Theta l^*(\Theta)l^*(\Theta^*)=0$. In general it computes the factor of degree $r^+$, and the other factors come from the curves $\bar C_\Theta$, not from $U^+$.

\subsection{Examples}\label{ss:zeta-examples}
(i) \emph{Cubic curves.} $\hat X$ is replaced by the elliptic curve $\bar C$ of Theorem~\ref{thm:purity}(d), and $r^+=2$, $V=3$. By Section~\ref{ss:g-examples}(i) we can take $h=1+27z$ and $g=1$, and $\Lambda\circ\Gam=\operatorname{diag}(1,p)$. For $\bar z\in\Fq^\times$ with $1+27\bar z\neq0$ we get
$\det(1-tU^+(\hat z^{p^{a-1}})\cdots U^+(\hat z))=P_1(\bar C,t)$ and $\det(1-t\alpha^{(a)}|H_{\hat z})=(1-t)P_1(\bar C,qt)$. For $\bar z=0$, $P^+_0(t)=(1-t)(1-qt)$ by Theorem~\ref{thm:points}(c).

(ii) \emph{Quintic and octic.} For the quintic, $h=1+5^5z$, $g=1$, and all $2$-faces of $\Delta$ are unimodular triangles. So for every odd $p$ and every $\bar z\in\Fq^\times$ with $1+5^5\bar z\ne0$, $P_3(\hat X_{\bar z},t)$ is the polynomial of degree $4$ given by Theorem~\ref{thm:zeta}(iv) with $\chi=-200$.

For the octic, $r^+=6$. The lattice points of $\Delta$ other than the vertices are $v_0=0$, in the interior, and $v_6$, in the relative interior of an edge. So $l^*(\Theta)=0$ for all $2$-faces, and with $h=(1-4z_2)^3D$ from \eqref{eq:octic-h}, $g=1$ and the frame of Lemma~\ref{lem:octic-frame} we get
\[
  P_3(\hat X_{\bar z},t)=\det\Bigl(1-t\,U^+(\hat z^{p^{a-1}})\cdots U^+(\hat z)\Bigr),\qquad\dim H^3(\hat X_{\bar z})=6,\quad\chi=-168,
\]
for every odd $p$ and all $\bar z\in(\Fq^\times)^2$ with $h(\bar z)\ne0$.

For the octic the two eigenvalues on $H_{\hat z}/H^+_{\hat z}$ can be found from the faces. Let $\varepsilon$ be the value of the quadratic character of $\Fq$ at $1-4\bar z_2$. The edge $e$ with the vertices $v_1,v_2$ and the midpoint $v_6$ has $N_e(s)=1+\varepsilon^s$, because $g_e$ is a quadratic polynomial with discriminant $\bar a_6^2(1-4\bar z_2)$. So $\Ups^e_s=1+\varepsilon^sq^s$. For a proper face $G$ with $k$ vertices one finds as in Lemma~\ref{lem:face-traces} that $\Ups_s^G=(-1)^k$ if $e\not\subset G$ and $\Ups_s^G=(-1)^k\Ups_s^e$ if
$e\subset G$; in the second case the torus $\widehat T_G$ is a product, because $v_1,v_6$ and the other vertices of $G$ are part of a maximal simplex. The sum in Theorem~\ref{thm:trace-interior} includes the empty face, with $d_\emptyset=-1$ and $\Ups_s^\emptyset=1$. With $u=1-q^s$ this gives
\[
  \Ups'_s-\Ups_s=\bigl((u-1)^5+1\bigr)+\varepsilon^sq^s\bigl((u-1)^3+1\bigr)=1+(\varepsilon q)^s-(\varepsilon q^4)^s-q^{5s} .
\]
By Theorem~\ref{thm:duality} this is $\sum_i\beta_i^s-\sum_i(q^5/\beta_i)^s$. The six $\beta_i$ of weight $5$ cancel in this difference: by Theorem~\ref{thm:cohom}(b) they are the numbers $q\gamma$ for the eigenvalues $\gamma$ on $\gr^W_3H^3_c(Z)$, this space is $H^3(\hat X_{\bar z})$ by Theorem~\ref{thm:fourfold}(a), and $\gamma\mapsto q^3/\gamma$ permutes these by Poincar\'e duality. The other two have weight at most $4$. So they are $1$ and $\varepsilon q$, and with $\Ups_1=qN_\Delta(1)-(q-1)^4$ we get
\begin{equation}\label{eq:octic-count}
  \#Z(\Fq)=q^3-4q^2+6q-4-\varepsilon-\Tr\bigl(q^{-1}\alpha^{(a)}\,|\,H^+_{\hat z}\bigr).
\end{equation}

The resolution of $\PP(1,1,1,1,4)$ in Example (iv) of Section~\ref{ss:examples} also has $P^+_{\bar z}(t)=P_3(\hat X_{\bar z},t)$, of degree $4$. There the only lattice point of $\Delta$ besides $0$ and the vertices is in the relative interior of a facet, so $\rank\Rbar_1=7-5-1=1$ and $l^*(\Theta)=0$ for all $2$-faces.

(iii) \emph{Quartic surfaces.} Let $\Delta=\conv(\eps_1,\eps_2,\eps_3,-\eps_1-\eps_2-\eps_3)$, so $n=3$ and $\ell=(-4;1,1,1,1)$. Then $R=\Z[\mathsf H]/(\mathsf H^4)$, $n_0=-4\mathsf H$, $V=4$ and $r^+=3$. As in Section~\ref{ss:g-examples}, $\dd=(1-256z)$ and
\begin{equation}\label{eq:K3}
  (1-256z)\nabla^3\omega=z\,(384\nabla^2+176\nabla+24)\,\omega ,
\end{equation}
so $h=1-256z$, $g=1$ and $U^+(0)=\operatorname{diag}(1,p,p^2)$. All proper faces of $\Delta$ are unimodular simplices. For a unimodular simplex $G$ the exponential sum of Lemma~\ref{lem:face-traces} is $\Ups^G_s=(-1)^{d_G+1}$, also for $G=\emptyset$ with $d_\emptyset=-1$. So, with the empty face included in the sum,
\[
  \Ups'_s-\Ups_s=\sum_{G\neq\Delta}(1-q^s)^{3-d_G}(-1)^{d_G+1}=(-q^s)^4-1=q^{4s}-1 .
\]
Let $1,q\gamma_1,q\gamma_2,q\gamma_3$ be the eigenvalues of $\alpha^{(a)}$ on $H_{\hat z}$, with $\gamma_i$ of weight at most $2$. By Theorem~\ref{thm:duality} the multisets $\{q^3/\gamma_i\}$ and $\{q\gamma_i\}$ are equal. The weights of the first are at least $4$, those of the second at most $4$. So all $\gamma_i$ have weight $2$, $\deg P^W_{\bar z}=3=r^+$ and $P^+_{\bar z}=P^W_{\bar z}\in\Z[t]$. This is a direct proof of Theorem~\ref{thm:alln} in this case.

The polynomial can be described further. Let $C$ be the matrix of $\nabla$ in the basis $\omega,\nabla\omega,\nabla^2\omega$. Then $\vth\Eo=\Eo C-N\Eo$ with $N$ nilpotent, and by \eqref{eq:K3} $\vth\log\det\Eo=\Tr C=384z/(1-256z)$. So $\det\Eo=(1-256z)^{-3/2}$ and $\det U^+=p^3\bigl(h(z^p)/h(z)\bigr)^{3/2}$. Here the square root is an element of $B_h$: we have $h(z^p)/h(z)^p\in1+pB_h$ and $p$ is odd, so the binomial series gives $w_0:=(h(z^p)/h(z)^p)^{1/2}\in1+pB_h$, and we put $w:=w_0\,h^{(p-1)/2}$. Then $w^2=h(z^p)/h(z)$, and the image of $w$ in $K[[z]]$ has the constant term $1$. So $\det U^+=p^3w^3$ in $A_h$. The product of the $\ev_i(w)$, $i=0,\dots,a-1$, has the square $\prod_ih(y_{i+1})/h(y_i)=1$, and it is congruent to $h(\bar z)^{(q-1)/2}$ modulo the maximal ideal. So it is $\varepsilon$, the value of the quadratic character of $\Fq$ at $1-256\bar z$, and $\gamma_1\gamma_2\gamma_3=\varepsilon q^3$. The multiset of the $\gamma_i$ is stable under $\gamma\mapsto q^2/\gamma$. If it contains a pair $\gamma,q^2/\gamma$ of different numbers, the third element is $\varepsilon q$. Otherwise all $\gamma_i$ are $\pm q$, and since their product is $\varepsilon q^3$ they are $\varepsilon q,\delta q,\delta q$ with $\delta=\pm1$. In both cases
\[
  P^+_{\bar z}(t)=(1-\varepsilon qt)(1-ct+q^2t^2)\qquad\text{with }c\in\Z .
\]

(iv) \emph{A threefold with a further factor.} Let $\Delta$ be the convex hull of $v_i:=\eps_i$ for $i\le4$ and $v_5:=(-1,-1,-3,-3)$, and let $v_6:=(0,0,-1,-1)=\frac13(v_1+v_2+v_5)$. The toric variety of the fan over the faces of $\Delta$ is $\PP(1,1,1,3,3)$. The three maximal cones that omit one of $v_1,v_2,v_5$ are unimodular. The two that omit $v_3$ or $v_4$ have index $3$, and subdividing them at $v_6$ gives six unimodular cones. So we have a projective fan with nine unimodular maximal cones. As $v_6$ and the vertices lie in $\partial\Delta$, a unimodular
cone of this fan contains no lattice points in $\partial\Delta$ other than its generators, and $0,v_1,\dots,v_6$ are all lattice points of $\Delta$. So \hyp{U} holds, $r=2$ and $V=9$. The equations $v_1+v_2+v_5=3v_6$ and $v_3+v_4+v_6=0$ give the relations $\ell^{(1)}=(0;1,1,0,0,1,-3)$ and $\ell^{(2)}=(-3;0,0,1,1,0,1)$. They are the two primitive relations of the fan, they generate the Mori cone, and they are a $\Z$-basis of $\LL$; so this basis is admissible. We get $n_1=n_2=n_5=N_1$, $n_3=n_4=N_2$, $n_6=N_2-3N_1$ and $n_0=-3N_2$, with $R=\Z[N_1,N_2]/(N_1^3,\,N_2^2(N_2-3N_1))$. Hence $c_3=-8N_2^3-3N_1N_2^2+9N_1^2N_2$, and with $\int_{\PP_\Sigma}N_1^2N_2^2=1$, $\int_{\PP_\Sigma}N_1N_2^3=3$, $\int_{\PP_\Sigma}N_2^4=9$ we find $\chi=3(-72-9+9)=-216$.

The point $v_6$ is in the relative interior of the $2$-face $\Theta=\conv(v_1,v_2,v_5)$, so $l^*(\Theta)=1$. The lattice points of the dual edge $\Theta^*$ correspond to the monomials $x_3^dx_4^{3-d}$, $0\le d\le3$, in the homogeneous coordinates $x_1,\dots,x_5$ of $\PP(1,1,1,3,3)$ that belong to $v_1,\dots,v_5$, in which $x_3$, $x_4$ have weight $3$. So $l^*(\Theta^*)=2$. No other $2$-face has an interior lattice point. By Lemma~\ref{lem:Rbar1}, $\rank\Rbar_1=7-5=2$ and $r^+=6$, and Theorem~\ref{thm:fourfold} gives $\dim H^3(\hat X_{\bar z})=6+2\cdot1\cdot2=10$ and
\[
  P_3(\hat X_{\bar z},t)=P^+_{\bar z}(t)\cdot P_1(\bar C_\Theta,qt)^2 ,
\]
where $\bar C_\Theta$ is the cubic curve with the equation $f_\Theta=0$. In this example $U^+$ gives a factor of degree $6$ of a polynomial of degree $10$.

\subsection{External results}
Table~\ref{tab:external} lists the theorems from the literature on which Theorems~\ref{thm:main} and~\ref{thm:zeta} depend, with what is taken from them. Standard facts of commutative algebra (Nakayama's lemma, Koszul complexes, the Nullstellensatz, the Jacobian criterion, completions) are not listed.

\begin{table}[!t]
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}p{.36\textwidth}p{.60\textwidth}@{}}
\hline
Result & What is used, and where\\\hline
Dwork's function $\theta$ (Lemma~\ref{lem:dwork-bound}, Quoted result~\ref{q:splitting}) & Bound for the coefficients; values at Teichm\"uller points. Sections~\ref{sec:dwork}, \ref{sec:points}\\
$p$-adic gamma function (Quoted result~\ref{q:gamma}) & Functional equations, analyticity on $p\Zp$. Section~\ref{sec:constant}\\
Reisner, Munkres (Quoted result~\ref{q:CM}); initial ideals (Quoted result~\ref{q:initial}) & Cohen--Macaulay property of face rings of balls and spheres, and of $S$ over fields. Sections~\ref{sec:ring}, \ref{sec:points}\\
Danilov, Jurkiewicz (Quoted result~\ref{q:toric}) & $R=H^{2*}(\PP_\Sigma)$, the class of $X$. Section~\ref{sec:threefolds} (meaning of $\chi$), Lemma~\ref{lem:Rbar1}(c)\\ Stanley: face rings of spheres are Gorenstein \cite{StanleyCCA} & Poincar\'e duality for $R\otimes\Q$. Lemma~\ref{lem:Rbar1}(a)\\
Serre (Quoted result~\ref{q:serre}) & Traces and determinants of completely continuous operators. Section~\ref{sec:points}\\
Tate algebras (Quoted result~\ref{q:affinoid}) & Noetherian; finite residue fields. Section~\ref{sec:continuation}\\
Toric geometry over any field: resolution of singularities \cite{KKMS}, $H^i(\PP,\cO)=0$ \cite{Danilov}, Cohen--Macaulay property \cite{Hochster}, dualising sheaf \cite{Hartshorne,BrunsHerzog,HartshorneReflexive}; adjunction, and Serre duality over an algebraically closed field \cite{Hartshorne} & Existence of projective unimodular refinements; $\hat X$ is a Calabi--Yau threefold. Proposition~\ref{prop:Xhat}\\
Regular subdivisions \cite{DLRS}; Eulerian posets \cite{StanleyEC1}; Pick's formula & Proposition~\ref{prop:mpcp}, Theorem~\ref{thm:trace-interior}, Lemma~\ref{lem:genus}\\
K\"unneth formula; a curve of genus at least $1$ embeds into its Jacobian; rational maps to abelian varieties \cite{MilneAV}; Galois descent of morphisms & Proposition~\ref{prop:exact}, Lemma~\ref{lem:surfaces}\\
Flatness criterion on fibres \cite{Matsumura} & Proposition~\ref{prop:Xhat}(c), Lemma~\ref{lem:specialise}\\
Systems of parameters (Quoted result~\ref{q:hsop}); Fitting ideals (Quoted result~\ref{q:fitting}); Weierstrass preparation & Sections~\ref{sec:ring}, \ref{sec:interior}, \ref{sec:continuation}\\
Residue sequence of a divisor over $\C$; divisor classes have type $(1,1)$ & Lemma~\ref{lem:Rbar1}(c)\\
(W1)--(W6): Grothendieck, Artin, Deligne, Denef--Loeser & As stated in Quoted result~\ref{q:ladic}. Theorem~\ref{thm:zeta}(i), (ii), (iv)\\
(C1), (C2): comparison theorems, Batyrev; Hodge symmetry & The number $\dim H^3(\hat X)$, for $n=4$. Theorem~\ref{thm:fourfold}(b), (c)\\
(C3)--(C5): Hodge index theorem, Danilov--Khovanskii, Khovanskii & The rank of $\Rbar_1$, for $n=4$. Theorem~\ref{thm:fourfold}(b), (c)\\
(H1)--(H4): base change, Deligne's Hodge theory, Hodge--Riemann relations, vanishing on toric varieties; Serre duality on $\tilde X$ over $\C$ & $\deg P^W_{\bar z}=r^+$ for all $n$. Theorem~\ref{thm:alln}\\\hline
\end{tabular}
\medskip
\caption{External results}\label{tab:external}
\end{table}

Theorem~\ref{thm:main} and parts (0) and (iii) of Theorem~\ref{thm:zeta} use neither \'etale cohomology nor complex algebraic geometry, comparison theorems or Hodge theory.

%% file: sec10b-alln.tex
\subsection{Equality for all \texorpdfstring{$n$}{n}}\label{ss:alln}
We now show that $P^+_{\bar z}=P^W_{\bar z}$ in every dimension. For $n=4$ this is a second proof, which does not use (C1)--(C5). The idea is to compute $\deg P^W_{\bar z}$ at a complex point of the parameter space, where Hodge theory gives a bound by the interior monomials in the Jacobian ring, and to compare this bound with the rank of the interior part. Over $\C$, the fact that the image of the interior ideal gives the lowest weight part of $H^{n-1}(Z)$ goes back to Batyrev, see \cite{Batyrev93}. We do not use his result; we prove the inequality that we need directly, and only a dimension is transported to characteristic $p$.

\begin{quoted}\label{q:hodge}
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=3.2em]
\item \textup{\cite{SGA4,SGA4h}} Let $\pi\colon\mathcal X\to S'$ be smooth and proper and $\ell$ invertible on $S'$. Then the sheaves $R^j\pi_*\Ql$ are lisse and compatible with base change, functorially in $\mathcal X$. For a variety over $\C$, \'etale cohomology with coefficients $\Ql$ is $H^j(\,\cdot\,,\Q)\otimes\Ql$, functorially.
\item \textup{Deligne \cite[3.2.5, 3.2.13, 3.2.17]{HodgeII}.} Let $\tilde X$ be smooth and proper over $\C$ of pure dimension $m$, $D=\bigcup_uD_u$ a divisor with normal crossings and smooth $D_u$, possibly empty or disconnected, and $\iota\colon Z=\tilde X\smallsetminus D\to\tilde X$. The spectral sequences $H^j(\Omega^i_{\tilde X})\Rightarrow H^{i+j}(\tilde X,\C)$ and $H^j(\Omega^i_{\tilde X}(\log D))\Rightarrow H^{i+j}(Z,\C)$ degenerate at $E_1$, $\iota^*$ is strictly compatible with the Hodge filtrations, and on the graded pieces it is induced by $\Omega^i_{\tilde X}\subset\Omega^i_{\tilde X}(\log D)$. The image of $\iota^*\colon H^m(\tilde X)\to H^m(Z)$ is $W_mH^m(Z)$, and the kernel of this map is the sum of the images of the Gysin maps $H^{m-2}(D_u)(-1)\to H^m(\tilde X)$. (For the kernel: the spectral sequence of the weight filtration degenerates at $E_2$, its term $E_1^{0,m}$ is $H^m(\tilde X)$, no differential $\ne0$ leaves it, and $d_1\colon E_1^{-1,m}=\bigoplus_uH^{m-2}(D_u)(-1)\to E_1^{0,m}$ is, up to signs, the sum of the Gysin maps.)
\item \textup{Hard Lefschetz theorem and Hodge--Riemann relations \cite{GriffithsHarris}.} Let $\tilde X$ be smooth and projective over $\C$ of pure dimension $m\ge1$, and $\mathsf h\in H^2(\tilde X,\Q)$ the class of an ample divisor. Then $\mathsf h^2\colon H^{m-2}(\tilde X,\Q)\to H^{m+2}(\tilde X,\Q)$ is an isomorphism, where $H^{-1}:=0$, and for $0\ne x\in H^{i,j}(\tilde X)$ with $i+j=m$ and $\mathsf hx=0$ in $H^{m+2}(\tilde X,\C)$ we have $\int_{\tilde X}x\,\bar x\ne0$.
\item \textup{Vanishing \cite[Ch.~9]{CLS}.} Let $\mathcal E$ be a nef line bundle on a smooth complete toric variety $\PP$ of dimension $n$ whose polytope has dimension $n$. Then $H^i(\PP,\omega_\PP\otimes\mathcal E)=0$ for $i>0$. Moreover $H^i(\PP,\omega_\PP)=0$ for $i\ne n$.
\end{enumerate}
\end{quoted}

\begin{theorem}\label{thm:alln}
Let $n\ge2$, let $\Delta$, $\cT$ satisfy \hyp{U}, let $p$ be odd and $\bar z\in\mathcal U(\Fq)\cap(\Fq^\times)^r$. Then $\deg P^W_{\bar z}=r^+$. Hence $P^+_{\bar z}=P^W_{\bar z}\in\Z[t]$, and $\alpha^{(a)}$ has no eigenvalue of weight $n+1$ on $H_{\hat z}/H^+_{\hat z}$.
\end{theorem}

By Theorem~\ref{thm:purity} we have to show that $\deg P^W_{\bar z}\le r^+$; the last statement will follow from this. The proof takes up the rest of this subsection. Put $m:=n-1$. We fix a projective unimodular fan $\Sigma'$ that refines the normal fan of $\Delta$; it exists by the remark after Proposition~\ref{prop:closure}. Since $a$ is the exponent in $q=p^a$, we write $\mathbf a=(\mathbf a_0,\dots,\mathbf a_N)$ for the vector of the coefficients of $f$, and $z(\mathbf a):=(\mathbf a^{\ell^{(1)}},\dots,\mathbf a^{\ell^{(r)}})$. For a field $k$ and $\mathbf a\in(k^\times)^{N+1}$ with $z(\mathbf a)\in\mathcal U(k)$ the polynomial $f_{\mathbf a}$ is non-degenerate by Proposition~\ref{prop:nondeg}, and we let $\tilde X_{\mathbf a}\supset Z_{\mathbf a}$ and $D_u$ be as in Proposition~\ref{prop:closure} for $f_{\mathbf a}$, and
\[
  \res_{\mathbf a}\colon H^m(\tilde X_{\mathbf a})\to\bigoplus_uH^m(D_u)
\]
the restriction map, for $\ell$-adic cohomology over $\bar k$, or for rational cohomology if $k=\C$.

\begin{lemma}\label{lem:specialise}
$\deg P^W_{\bar z}=\dim_\Q\ker(\res_{\mathbf a})$ for every $\mathbf a\in(\C^\times)^{N+1}$ with $z(\mathbf a)\in\mathcal U(\C)$.
\end{lemma}
\begin{proof}
Let $S'$ be the scheme over $\Z[1/\ell]$ of all $\mathbf a\in\Gm^{N+1}$ with $z(\mathbf a)\in\mathcal U$. It is open in a torus over $\Z[1/\ell]$, and it is not empty because $\dd\ne0$; so it is integral and noetherian. Let $f$ be the polynomial with the universal coefficients $\mathbf a_i\in\cO(S')^\times$. Definition~\ref{def:nondeg} and Propositions~\ref{prop:dd}, \ref{prop:nondeg} and~\ref{prop:closure} are stated for arbitrary fields, so they apply to the residue fields of $S'$, whose characteristic can be any number except $\ell$. In particular $f$ is non-degenerate at every point of $S'$.

Let $g_\tau:=x^{-m_\tau}f$ on $U_\tau\times S'$. For a face $\tau'$ of $\tau$ we have $g_\tau=x^{m_{\tau'}-m_\tau}g_{\tau'}$ with $m_{\tau'}-m_\tau\in\tau'^\perp$, as in the proof of Proposition~\ref{prop:closure}. So the zero schemes of the $g_\tau$ glue to a closed subscheme $\mathcal X\subset\PP_{\Sigma'}\times S'$, whose fibre over a point $s$ is the closure $\tilde X$ of that proposition for $f$ over the residue field of $s$. For $\sigma\in\Sigma'$ put $\mathcal X_\sigma:=\mathcal X\cap(V(\sigma)\times S')$. We claim that $\mathcal X_\sigma\to S'$ is smooth and projective. For $\tau\supset\sigma$ the chart $Y:=(V(\sigma)\cap U_\tau)\times S'$ is smooth over $S'$ with integral fibres. On the fibre $Y_s$ the function $g_\tau$ is not zero, because on the open orbit $O_\sigma$ it is a unit times $f_{G(\sigma)}$, whose coefficients are not zero. So $g_\tau$ is not a zero divisor on any fibre, and its zero scheme in $Y$ is flat over $S'$ \cite[\S22]{Matsumura}. The fibres of $\mathcal X_\sigma$ are cut out in the smooth scheme $\tilde X$ by the local equations of the $D_u$ for the rays of $\sigma$, which are part of a system of local parameters by Proposition~\ref{prop:closure}(c); so they are smooth. This proves the claim.

Let $\pi\colon\mathcal X\to S'$ and $\pi_u\colon\mathcal X_{\R_{\ge0}u}\to S'$ be the projections. By (H1) the sheaves $R^m\pi_*\Ql$ and $R^m\pi_{u*}\Ql$ are lisse, and the restriction map $R^m\pi_*\Ql\to\bigoplus_uR^m\pi_{u*}\Ql$ is compatible with base change. The lisse $\Ql$-sheaves on the connected noetherian scheme $S'$ are equivalent to the continuous representations of its fundamental group on finite-dimensional $\Ql$-vector spaces, with the stalk at a geometric point as fibre functor. So the kernel is lisse, its stalk at a geometric point over $\mathbf a$ is $\ker(\res_{\mathbf a})$, and $\dim\ker(\res_{\mathbf a})$ is the same for all points. The vector $\bar a$ is an $\Fq$-point of $S'$ since $\ell\ne p$, and there the dimension is $\deg P^W_{\bar z}$ by Lemma~\ref{lem:weight-ss}. At a complex point it may be computed with rational cohomology.
\end{proof}

From now on $k=\C$; we fix $\mathbf a$ as in the lemma and omit it from the notation. Let $D=\bigcup_uD_u$.

\begin{lemma}\label{lem:hodge-split}
Let $\mathcal W\subset H^m(\tilde X,\Q)$ be the sum of the images of the Gysin maps from the $H^{m-2}(D_u)(-1)$. Then $H^m(\tilde X,\Q)=\mathcal W\oplus\ker(\res)$, and
\[
  \dim\ker(\res)=\sum_{i+j=m}\rank\Bigl(H^j\bigl(\tilde X,\Omega^i(\log D)(-D)\bigr)\to H^j\bigl(\tilde X,\Omega^i(\log D)\bigr)\Bigr).
\]
The term with $(i,j)=(0,m)$ is equal to the term with $(i,j)=(m,0)$.
\end{lemma}
\begin{proof}
Let $\langle x,y\rangle=\int_{\tilde X}xy$ on $H^m(\tilde X)$. As the Gysin map is adjoint to the restriction, $\ker(\res)=\mathcal W^\perp$. We show that the form is non-degenerate on $\mathcal W$. For $m=1$ this space is $0$. Let $m\ge2$. The restriction to $\tilde X$ of a torus-invariant ample divisor of $\PP_{\Sigma'}$ gives an ample class $\mathsf h=\sum_uc_u[D_u]$ with $c_u\in\Q$, because $\tilde X$ is transversal to the $V(\R_{\ge0}u)$. By (H3), $H^m(\tilde X)=\mathcal H\oplus\mathsf hH^{m-2}(\tilde X)$ with $\mathcal H:=\ker(\mathsf h|H^m(\tilde X))$; the two summands are orthogonal, so the form is non-degenerate on $\mathsf hH^{m-2}(\tilde X)$. Since $[D_u]x$ is the Gysin image of $x|_{D_u}$, we have $\mathsf hH^{m-2}(\tilde X)\subset\mathcal W$, and so $\mathcal W=(\mathcal H\cap\mathcal W)\oplus\mathsf hH^{m-2}(\tilde X)$. The space $\mathcal H\cap\mathcal W$ is a sub-Hodge structure over $\Q$. If $x=\sum x^{i,j}$ in its complexification is orthogonal to it, then for all $(i,j)$ the conjugate of $x^{i,j}$ is in it as well, and $0=\langle x,\overline{x^{i,j}}\rangle=\langle x^{i,j},\overline{x^{i,j}}\rangle$. So $x=0$ by (H3). This proves the first statement.

For $i+j=m$ let
\[
  H^j\bigl(\Omega^i(\log D)(-D)\bigr)\xrightarrow{\ \mathsf c_i\ }H^j(\Omega^i_{\tilde X})\xrightarrow{\ \mathsf o_i\ }H^j\bigl(\Omega^i(\log D)\bigr)
\]
be the maps given by the inclusions. By (H2), $\ker(\mathsf o_i)$ is the part $\mathcal W^{i,j}$ of type $(i,j)$. The wedge product is a perfect pairing $\Omega^i(\log D)(-D)\otimes\Omega^j(\log D)\to\omega_{\tilde X}$ that is compatible with $\Omega^i\otimes\Omega^j\to\omega_{\tilde X}$. So $\mathsf c_i$ is the transpose of $\mathsf o_j$ under Serre duality, which on $H^{i,j}\times H^{j,i}$ is $\langle\cdot,\cdot\rangle$ up to a non-zero constant. Hence the image of $\mathsf c_i$ is the set of the $x\in H^{i,j}$ that are orthogonal to $\ker(\mathsf o_j)=\mathcal W^{j,i}$, that is, $\ker(\res)^{i,j}$. By the first statement $\mathsf o_i$ is injective on it. So $\rank(\mathsf o_i\mathsf c_i)=\dim\ker(\res)^{i,j}$, and we sum over $i$. The last statement is Hodge symmetry for $\ker(\res)$.
\end{proof}

For $d\ge0$ let $S^d$ be the span of the $x^\mu$ with $\mu\in d\Delta\cap\Z^n$ and $I^d\subset S^d$ the span of those with $\mu$ in the interior of $d\Delta$. So $I^0=0$, and $I^1=\C\cdot1$ because $\Delta$ is reflexive. Put $f_\nu:=x_\nu\partial f/\partial x_\nu$ for $1\le\nu\le n$ and
\[
  J^d:=fS^{d-1}+\sum_{\nu=1}^nf_\nu S^{d-1},\qquad\varrho_d:=\dim\,(I^d+J^d)/J^d .
\]
These spaces have the following meaning. Let $z=z(\mathbf a)$. The isomorphism $S_{(\C,z)}\cong\C[x^M]$ of Theorem~\ref{thm:SB}(f) maps the part of degree $d$ onto $x_0^dS^d$. By Theorem~\ref{thm:T1}(d), $e_m\in e_0S_{(\C,z)}$ if and only if $\psi(m)_0\ge1$, that is, if and only if $(m_1,\dots,m_n)\in(m_0-1)\Delta$. Since $\Delta$ is reflexive, $d\Delta$ is defined by the inequalities $\langle u,\mu\rangle\ge-d$ for the primitive inner normals $u$ of the facets, so the lattice points of $(d-1)\Delta$ are those in the interior of $d\Delta$. Hence $(e_0S_{(\C,z)})_d$ is mapped onto $x_0^dI^d$. By Lemma~\ref{lem:abar}(b) the part of degree $d$ of the ideal $(W_0,\dots,W_n)$ is mapped onto $x_0^dJ^d$. So $\varrho_d$ is the dimension of the image of $(e_0S_{(\C,z)})_d$ in $S_{(\C,z)}/(W_0,\dots,W_n)$.

\begin{lemma}\label{lem:rho-bound}
$\dim\ker(\res)\le1+\sum_{d=1}^{n-1}\varrho_d$.
\end{lemma}
\begin{proof}
Put $\PP:=\PP_{\Sigma'}(\C)$, let $D_\PP$ be the sum of all toric prime divisors, so $\omega_\PP=\cO(-D_\PP)$, and let $\mathcal E$ be the line bundle of the divisor $\sum_ut_uV(\R_{\ge0}u)$ with $t_u:=-\min_\Delta u$. Since $\Sigma'$ refines the normal fan of $\Delta$, $\mathcal E$ is nef with the polytope $\Delta$. Moreover $H^0(\PP,\mathcal E^d)=S^d$, $\tilde X$ is the zero scheme of the section $f$ of $\mathcal E$, and $H^0(\PP,\omega_\PP\otimes\mathcal E^d)=I^d$, because the condition $\langle u,\mu\rangle\ge-dt_u+1$ for all $u$ describes the lattice points in the interior of $d\Delta$. Write $\mathcal E^d(-D)$ for
the restriction of $\omega_\PP\otimes\mathcal E^d$ to $\tilde X$; this is the twist of $\mathcal E^d|_{\tilde X}$ by $-D$. From
\[
  0\to\omega_\PP\otimes\mathcal E^{d-1}\xrightarrow{\ f\ }\omega_\PP\otimes\mathcal E^d\to\mathcal E^d(-D)\to0,
\]
(H4), where $n\ge2$ is used for $H^1(\PP,\omega_\PP)=0$, we get
\begin{equation}\label{eq:van}
\begin{aligned}
  H^i(\tilde X,\mathcal E^d(-D))&=0&&\text{for }d\ge2,\ i>0,\ \text{and for }d=1,\ 0<i<n-1,\\
  H^0(\tilde X,\mathcal E^d(-D))&=I^d/fI^{d-1}&&\text{for }d\ge1.
\end{aligned}
\end{equation}

\emph{A resolution.} The sheaf $\Omega^1_\PP(\log D_\PP)$ is $\Z^n\otimes\cO_\PP$, with $\mu\in\Z^n$ corresponding to $d\log x^\mu$. As $\tilde X$ is transversal to all strata (Proposition~\ref{prop:closure}), there is an exact sequence
\[
  0\to\mathcal E^{-1}|_{\tilde X}\to\Z^n\otimes\cO_{\tilde X}\to\Omega^1_{\tilde X}(\log D)\to0 .
\]
On $\tilde X\cap U_\tau$ the first map sends the generator $g_\tau$ to $dg_\tau|_{\tilde X}=x^{-m_\tau}\sum_\nu f_\nu\,d\log x_\nu$; so it is multiplication by the section $\mathsf s:=\sum_\nu f_\nu\otimes\epsilon_\nu$ of $\Z^n\otimes\mathcal E|_{\tilde X}$, where $\epsilon_1,\dots,\epsilon_n$ is the standard basis of $\Z^n$. This section has no zeros. Hence the Koszul complex of $\mathsf s$ is exact, and for $0\le i\le m$ it gives the exact sequence
\[
  0\to\Omega^i_{\tilde X}(\log D)\to\mathcal M^0\to\dots\to\mathcal M^{m-i}\to0,\qquad\mathcal M^c:=\textstyle\bigwedge^{i+1+c}\Z^n\otimes\mathcal E^{c+1}|_{\tilde X},
\]
with the maps $\mathsf s\wedge$. Tensoring with $\cO(-D)$ we get such a resolution $\mathcal M^\bullet(-D)$ of $\Omega^i_{\tilde X}(\log D)(-D)$, with a map to the first one.

\emph{The bound for $1\le i\le n-2$.} (For $n=2$ there is no such $i$.) Let $j=m-i$, so $1\le j\le n-2$. In the spectral sequence $H^b(\tilde X,\mathcal M^c(-D))\Rightarrow H^{b+c}(\Omega^i(\log D)(-D))$ the terms with $b+c=j$ and $b\ge1$ are sums of copies of $H^b(\tilde X,\mathcal E^{j-b+1}(-D))$ with $1\le b\le j\le n-2$, and they vanish by \eqref{eq:van}. As $\mathcal M^j$ is the last term, the map from $H^0(\mathcal M^j(-D))$ to $H^j(\Omega^i(\log D)(-D))$ is surjective. Its source is the quotient $I^{n-i}/fI^{n-i-1}$ of $I^{n-i}$. The composite with $H^j(\Omega^i(\log D)(-D))\to H^j(\Omega^i(\log D))$ is the map
\[
  I^{n-i}\to H^0(\tilde X,\mathcal M^j)\big/\bigl(\mathsf s\wedge H^0(\tilde X,\mathcal M^{j-1})\bigr)\to H^j(\Omega^i(\log D)).
\]
Here we use that the edge maps $H^0(\mathcal M^j(-D))\to H^j(\Omega^i(\log D)(-D))$ and $H^0(\mathcal M^j)\to H^j(\Omega^i(\log D))$ are compatible with the map of the resolutions, and that the second one is zero on $\mathsf s\wedge H^0(\tilde X,\mathcal M^{j-1})$. The composite is zero on $I^{n-i}\cap J^{n-i}$: let $y=fy_0+\sum_\nu f_\nu y_\nu$ with $y_0,\dots,y_n\in S^{n-i-1}$. As $f$ vanishes on $\tilde X$, the restriction of $y\,\epsilon_1\wedge\dots\wedge\epsilon_n$ to $\tilde X$ is
\[
  \mathsf s\wedge\sum_{\nu=1}^n(-1)^{\nu-1}\,y_\nu|_{\tilde X}\;\epsilon_1\wedge\dots\wedge\widehat{\epsilon_\nu}\wedge\dots\wedge\epsilon_n .
\]
So the rank in Lemma~\ref{lem:hodge-split} is at most $\varrho_{n-i}$.

\emph{The terms $i=m$ and $i=0$.} For $i=m$, $\Omega^m(\log D)(-D)=\omega_{\tilde X}=\mathcal E(-D)$ has $H^0=I^1$ by \eqref{eq:van}, of dimension $1$. So the terms for $i=m$ and $i=0$ are at most $1$. (The argument above does not apply to $i=0$, since $H^m(\tilde X,\mathcal E(-D))=H^m(\omega_{\tilde X})\neq0$.) Finally $\varrho_1=1$: if $c_0f+\sum_\nu c_\nu f_\nu$ is a constant, then $c\cdot\vh_l=0$ for all $l\ge1$, and $c=0$ because these $\vh_l$ span $\R^{n+1}$. The sum over $i$ is at most $2+\sum_{d=2}^{n-1}\varrho_d=1+\sum_{d=1}^{n-1}\varrho_d$.
\end{proof}

\begin{lemma}\label{lem:graded-filtered}
Let $k$ be a field of characteristic $0$ and $z\in\mathcal U(k)$. Let $\Hn_z:=\Hn_{(k,z)}$, let $H_z^{\natural,+}$ be the image of $e_0S_{(k,z)}$ in it, and $\varrho_d(z)$ the dimension of the image of $(e_0S_{(k,z)})_d$ in $S_{(k,z)}/(W_0,\dots,W_n)$. Then $\sum_{d\ge1}\varrho_d(z)\le\dim H_z^{\natural,+}\le r^+$. There is $0\neq g_0\in\Z[z]$ such that $z\in\mathcal U(k)$ and $\varrho_n(z)=1$ for all $z\in k^r$ with $g_0(z)\ne0$.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:dd}, (iii)$\Rightarrow$(ii), Theorem~\ref{thm:T3} applies to $(k,z)$. So $\Hn_z$ has dimension $V$ and $\gr_d\Hn_z=(S_{(k,z)}/(W))_d$. The class of an element of $(e_0S_{(k,z)})_d$ lies in $H_z^{\natural,+}\cap F_d\Hn_z$, and its image in $\gr_d\Hn_z$ is its class modulo $(W)$. So $\varrho_d(z)$ is at most the dimension of the $d$-th graded piece of $H_z^{\natural,+}$ for the induced filtration. This is the first inequality.

For $h\in\dd$ put $\Z_h:=\Z[z,1/h]$. By Proposition~\ref{prop:dd} and Theorem~\ref{thm:T3}, $\Hn_{\Z_h}$ is projective of rank $V$ and commutes with base change. The $\Z_h$-module $\mathcal Q_h:=S_{\Z_h}/(e_0S_{\Z_h}+\sum_jD_j^\natural S_{\Z_h})$ is finitely generated and also commutes with base change. Its fibre at the generic point does not depend on $h$. Let $h(0)=1$, which is possible because $\dd+(z)=\Z[z]$. Take any odd prime $p$ and the ring $\cA=\cO[[z]]\otimes K$ for this $p$. Then $\Z_h\subset\Z[[z]]\subset\cA$, and $\varsigma$ identifies $\mathcal Q_h\otimes_{\Z_h}\cA$ with $H/H^+$, because $\varsigma(e_0S_{\cA})=e_0S_{\cA}$. By Theorem~\ref{thm:summand} this is projective of rank $V-r^+$. So the generic fibre of $\mathcal Q_h$ has dimension $V-r^+$ for every non-zero $h\in\dd$. For a given $z\in\mathcal U(k)$ choose $h\in\dd$ with $h(z)\neq0$. The dimension of the fibres of a finitely generated module over a domain is at least the generic one, so $\dim\Hn_z/H_z^{\natural,+}\ge V-r^+$.

For the last statement take $h$ with $h(0)=1$ again. By Lemma~\ref{lem:Rn}, $R_n\cong\Z$ and $n_0R_{n-1}\ne0$. So there is a form $y\in\Z[X_0,\dots,X_N]$ of degree $n-1$ such that $n_0\,y(n_0,\dots,n_N)$ spans $R_n\otimes\Q$. Choose homogeneous $\xi_1,\dots,\xi_V\in\Q[e_0,\dots,e_N]$ whose images under $e_i\mapsto n_i$ are a basis of $R\otimes\Q$, with $\xi_V=e_0\,y(e_0,\dots,e_N)$. By Theorem~\ref{thm:T2b} for the local ring $\Q[z]_{(z)}$ their classes are a basis of $A_{\Q[z]_{(z)}}$, whose part of degree $n$ is free of rank $h_n=1$. So the class of $\xi_V$ is a basis of this part. The cokernel of $(e_0S_{\Z_h})_n\to(A_{\Z_h})_n$ is a finitely generated $\Z_h$-module that vanishes after base change to $\Q[z]_{(z)}$. So it is killed by some non-zero $g_1\in\Z[z]$. For $g_0:=hg_1$ and $g_0(z)\ne0$ we have $z\in\mathcal U(k)$ and $\varrho_n(z)=\dim(A_{(k,z)})_n=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:alln}]
Let $g_0$ be as in Lemma~\ref{lem:graded-filtered}. The polynomial $g_0\,z_1\cdots z_r$ is not zero, so there is $z\in(\C^\times)^r$ with $g_0(z)\ne0$. Then $z\in\mathcal U(\C)$, and $z=z(\mathbf a)$ for some $\mathbf a\in(\C^\times)^{N+1}$ by Lemma~\ref{lem:abar}(a). The numbers $\varrho_d$ of Lemma~\ref{lem:rho-bound} for this $\mathbf a$ are the $\varrho_d(z)$. By Lemmas~\ref{lem:specialise}, \ref{lem:rho-bound} and~\ref{lem:graded-filtered}
\[
  \deg P^W_{\bar z}=\dim\ker(\res_{\mathbf a})\le1+\sum_{d=1}^{n-1}\varrho_d(z)=\sum_{d=1}^n\varrho_d(z)\le\dim H_z^{\natural,+}\le r^+ .
\]
With $r^+\le\deg P^W_{\bar z}$ (Theorem~\ref{thm:purity}(b)) this proves $\deg P^W_{\bar z}=r^+$, and Theorem~\ref{thm:purity}(d) gives $P^+_{\bar z}=P^W_{\bar z}\in\Z[t]$.

By Theorem~\ref{thm:cohom}(b) exactly $\deg P^W_{\bar z}=r^+$ of the eigenvalues of $\alpha^{(a)}$ on $H_{\hat z}$, counted with multiplicities, have weight $n+1$. The subspace $H^+_{\hat z}$ of dimension $r^+$ is stable under $\alpha^{(a)}$, and all eigenvalues on it have weight $n+1$ (Theorem~\ref{thm:purity}(a)). So there is no eigenvalue of weight $n+1$ on the quotient.
\end{proof}

\begin{corollary}\label{cor:complex-weight}
For every $\mathbf a\in(\C^\times)^{N+1}$ with $z(\mathbf a)\in\mathcal U(\C)$ we have $\dim W_{n-1}H^{n-1}(Z_{\mathbf a},\Q)=r^+$.
\end{corollary}
\begin{proof}
By (H2) and Lemma~\ref{lem:hodge-split}, $W_{n-1}H^{n-1}(Z_{\mathbf a},\Q)\cong H^m(\tilde X_{\mathbf a},\Q)/\mathcal W$ has the same dimension as $\ker(\res_{\mathbf a})$. Choose an odd prime $p\ne\ell$. By Proposition~\ref{prop:dd}, $0\in\mathcal U(\Fp)$, so $\mathcal U$ meets $\Af^r_{\Fp}$ in a non-empty open subscheme, and for some $q=p^a$ there is a point $\bar z\in\mathcal U(\Fq)$ with non-zero coordinates. By Lemma~\ref{lem:specialise} and Theorem~\ref{thm:alln} the dimension is $\deg P^W_{\bar z}=r^+$.
\end{proof}

Theorem~\ref{thm:alln} compares only dimensions. We do not claim that $H^+$ is the lowest weight part of the cohomology of the fibres as a bundle with connection.

%% file: sec11-computed.tex
\section{Computed checks}\label{sec:computed}
The following was computed with exact integer arithmetic modulo powers of $p$. It is evidence for the statements and for the conventions, in particular for the sign of $\zeta_p(3)$. It is not used in any proof.

\emph{Zeta functions of the octic family.} Take the octic family with the frame of Lemma~\ref{lem:octic-frame} and $h=(1-4z_2)D$ as in \eqref{eq:octic-h}. The coefficients of the power series $U^+=\Eo(z^p)^{-1}\Lambda(1-168\,\zeta_p(3)\,\pt)\Eo(z)$ at the monomials $z_1^iz_2^j$ with $0\le i,j<\mathsf N$ were computed modulo $p^{\mathsf m}$. The working precision was $p^{\mathsf m+s}$, where $p^s$ is the product of common denominators of the coefficients of $\Eo(z)$ and of $\Eo(z^p)^{-1}$ in this range, so that no precision is lost. In this range all coefficients of $h^\mu U^+$ with $i>\delta_1$ or $j>\delta_2$ vanish modulo $p^{\mathsf m}$, for the following values.
\begin{center}
\small
\begin{tabular}{@{}c|cccccc@{}}
$p$ & $3$ & $3$ & $5$ & $5$ & $7$ & $11$\\\hline
$\mathsf m$ & $10$ & $13$ & $8$ & $12$ & $8$ & $8$\\
$\mu$ & $33$ & $45$ & $35$ & $55$ & $56$ & $88$\\
$(\delta_1,\delta_2)$ & $(71,68)$ & $(95,92)$ & $(78,74)$ & $(118,114)$ & $(124,118)$ & $(195,185)$\\
$\mathsf N$ & $110$ & $130$ & $120$ & $180$ & $160$ & $220$
\end{tabular}
\end{center}
So in this range $h^\mu U^+$ is given modulo $p^{\mathsf m}$ by a polynomial of much smaller degree. Theorem~\ref{thm:Uplus} predicts this for $p^cU^+$ with some $c\ge0$ and some $\mu$. That $c=0$ and these values of $\mu$, $\delta_1$, $\delta_2$ work is an observation, and it is not proved that the coefficients outside the range vanish as well. The polynomial was then evaluated at the Teichm\"uller points of all $\bar z\in(\Fp^\times)^2$ with $h(\bar z)\ne0$; there are $2$, $10$, $26$ and $82$ of these for $p=3,5,7,11$, in total $120$. At every one of them the trace of $U^+(\hat z)$ and the trace of $U^+(\hat z)^2$ agree with the values that follow from \eqref{eq:octic-count} and a direct count of the points of $Z$ over $\Fp$ and $\mathbb F_{p^2}$. The polynomial $\det(1-tU^+(\hat z))$ also agrees with the one obtained from the
numbers of points over $\Fp$, $\mathbb F_{p^2}$ and $\mathbb F_{p^3}$ and the functional equation. For points of $(\mathbb F_{p^2}^\times)^2$ with a coordinate outside $\Fp$ the trace of $U^+(\hat z^p)U^+(\hat z)$ agrees with the count at all points tested, which are all $48$, $520$ and $2184$ such points for $p=3,5,7$ and $60$ points for $p=11$.

\emph{Controls.} The same computation was done with the constant $-168$ replaced by $c=-167$, $-169$, $0$ and $+168$, for $(p,\mathsf m)=(3,10)$, $(5,8)$, $(7,8)$ and $(11,8)$ and with the values of $\mu$, $\delta_1$, $\delta_2$, $\mathsf N$ above. The coefficients of $h^\mu U^+$ in the range computed that have $i>\delta_1$ or $j>\delta_2$ then vanish modulo $p^e$, but not all of them modulo $p^{e+1}$, where
\[
  e=3+\ord(c+168)+\ord\zeta_p(3),
\]
and $\ord\zeta_p(3)$ is $-1$ for $p=3$ and $0$ for $p=5,7,11$. This is an observation in the range computed. It is not a proof that the series is not a polynomial modulo $p^{\mathsf m}$. The number $e$ is what one expects, since the constant enters $U^+$ only through $p^3c\,\zeta_p(3)$. As $3$ and $7$ divide $168$, we have $e=2$ for $p=3$ and $c=-167,-169$, $e=4$ for $p=7$ and $c=0,168$, and $e=3$ in the other cases. Evaluating the truncated series gives the correct trace at none of the $120$ points. For all these $c$ and all these points the wrong trace is congruent to the correct one modulo $p^3$, and for $c=0,168$ and $p=3,7$ also modulo $p^4$. So a comparison of traces modulo $p^3$ would not have detected a wrong constant.

\emph{A direct computation for $p=3$.} For $p=3$ the matrices $U^+(\hat z)$ at the two points $\bar z=(1,2)$ and $(2,2)$ were also computed by GPT-6.3 Astra (Section~\ref{ss:ai}). According to its report they were obtained modulo $3^{13}$ directly from the coefficients of $\theta$ and the reduction of classes on the two fibres, without the constant, the formula \eqref{eq:Uplus} or \eqref{eq:octic-count}. Their characteristic polynomials $\det(1-tU^+(\hat z))$ are
\[
  1-4t-3t^2-81t^4-2916t^5+19683t^6\quad\text{and}\quad1+2t+3t^2-144t^3+81t^4+1458t^5+19683t^6
\]
modulo $3^{13}$, and they agree with the polynomials that the same model found from its own counts of points over $\mathbb F_{3^s}$ for $s\le6$. This supports the comparison at these two points. As the report says, it does not show that the constant is determined by the characteristic polynomials. We compared the two matrices themselves with the values of $U^+$ found above from the series with the constant $-168$, for $p=3$ and $\mathsf m=13$: all entries agree modulo $3^{13}$. If $-168$ is replaced by $-167$ or by $0$ in the series, some entries at both points differ modulo $3^3$ or $3^4$, respectively.

\emph{Other families.} For some other families the constant was computed without the use of Theorem~\ref{thm:main}. Let a horizontal map $H\to\phi^*H$ or $H^+\to\phi^*H^+$ over $K[[z]]$ be given, and let $A$ be its constant term in the frame of the Frobenius method. Then $AN_k=pN_kA$ for all $k$, and since the $N_k$ generate the rings $R\otimes K$ and $\Rbar\otimes K$, we get $A(Q)=\Lambda(uQ)$ with an element $u$ of $R\otimes K$ or $\Rbar\otimes K$; compare the second question of Section~\ref{sec:open}. Theorem~\ref{thm:main} says that $u=\Gam$ for $\alpha$ on $H$ and for $p^{-1}\alpha$ on $H^+$. In the computation $u$ has the term $1$ in degree $0$, and its other coordinates are unknowns. They were determined from the condition that the coordinates of the image of $\omega$ (for $H$, of the class of $1$) become, modulo $p^{\mathsf m}$, polynomials of bounded degree after multiplication by a power of the discriminant. Here the coordinates are taken in a basis of elements $\nabla^\beta\omega$ (for $H$, $\nabla^\beta[1]$), combined with polynomial coefficients where this is needed to avoid apparent singularities. The series were computed for all exponents less than $\mathsf N$, the power of the discriminant was $\mu=p(\mathsf m-2)$, and the condition was that modulo $p^{\mathsf m}$ the coefficients vanish at all monomials in which the exponent of some $z_k$ is greater than $\delta_k:=\mu d_k+2p+20$. Here $d_k$ is the degree of the discriminant in $z_k$, and $\mathsf N$ is $\max_k\delta_k+30$ for two parameters and $\delta_1+80$ for one. The highest precision was $\mathsf m=9$ for $p=5,7$, $8$ for $p=11,13$ and $7$ for $p=17,19$ in (i) and (iii), and $\mathsf m=12$ or $13$ in (ii), except $\mathsf m=19$ for $n=6$, $p=7$. In every case below this system of linear equations has a solution, and the solution agrees with $\Gam$; in the run of highest precision for each family and prime, the non-zero coefficients agree to between $4$ and $12$ $p$-adic digits, and the coefficients that should be zero vanish to at least $5$ digits. In some cases the elimination claims one or two digits more than agree; the number of digits that agree grows with~$\mathsf m$. In every case the elimination determines all coordinates of $u$, so that, to this precision, only one $u$ satisfies the condition.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The mirror family of the hypersurfaces of bidegree $(3,3)$ in $\PP^2\times\PP^2$, with two parameters, on $H^+$: $u=1-162\,\zeta_p(3)\,\pt$ for $p=5,7,11,13,17,19$. For $p=5$ and $p=7$ the traces of $U^+(\hat z)$ and $U^+(\hat z)^2$ and the polynomial $\det(1-tU^+(\hat z))$ were compared with counts of points, as for the octic, at all $\bar z\in(\Fp^\times)^2$ at which the discriminant is not zero; there are $12$ and $32$ of them. They agree at all these points. With $-162$ replaced by $-161$, $-163$, $0$ or $+162$ the traces agree at none.
\item The mirror families of the hypersurfaces of degree $n+1$ in $\PP^n$. Here $\sum_in_i^k=\bigl(n+1-(n+1)^k\bigr)\mathsf H^k$ for odd $k$. For $n=5$, on $H$, and $p=7,11,13$: $u=1-70\,\zeta_p(3)\mathsf H^3-1554\,\zeta_p(5)\mathsf H^5$. For $n=5$, on $H^+$, and $p=5,7,11,13$: $u=1-70\,\zeta_p(3)\mathsf H^3$. For $n=6$, on $H^+$, and $p=5,7,11,13$: $u=1-112\,\zeta_p(3)\mathsf H^3-3360\,\zeta_p(5)\mathsf H^5$. For $n=7$, on $H^+$, and $p=7,11,13$: $u=1-168\,\zeta_p(3)\mathsf H^3-6552\,\zeta_p(5)\mathsf H^5+\tfrac12\cdot168^2\,\zeta_p(3)^2\mathsf H^6$. So these cases test the term with $\zeta_p(5)$ and the quadratic term of the exponential in \eqref{eq:intro-gamma}. For $p>n+1$ the constants found in \cite{BV4} for the Frobenius structure of the corresponding differential equation are given by the same formula (see `Comparison with the known one-parameter cases' in Section~\ref{ss:examples}); this is a comparison of formulas.
\item A case outside Theorem~\ref{thm:main}: the usual model with two parameters of the mirror family of the hypersurfaces of degree $18$ in $\PP(1,1,1,6,9)$. The same computation gives $u=1-540\,\zeta_p(3)\,\pt$ for $p=5,7,11,13,17,19$, and $-540$ is the Euler number. This model is not covered by our results. The polytope has three lattice points in the relative interior of facets, the model omits them, and its fan has cones of index $2$ and $3$. With all lattice points the family has $r=5$ parameters; this family was not computed.
\end{enumerate}
Rational reconstruction from the values at several primes, made without the predicted values, returns the integers $-162$, $-70$, $-1554$, $-112$, $-3360$, $-168$, $-6552$ and $-540$. For $p=7$ in (i) and (iii), for the coefficient of $\mathsf H^3$ with $n=5$ and $p=7$ on $H^+$, and for the coefficient of $\mathsf H^5$ with $n=6$ and $p=11,13$, it was also tested that the system has no solution if the integer is changed by $\pm1$. For the families in (i) and (ii) that were computed on $H^+$, this is numerical evidence that, among the maps whose matrix has poles of the order tested, the horizontal maps form a space of dimension one; this is consistent with a positive answer to the second question of Section~\ref{sec:open}.

\emph{The constant term.} For the octic and the quintic the class of $\alpha_0(1)$ in $H_0$ was computed directly from the definition, by reducing the chain $\Psi\bigl(\prod_i\theta(e_i)\bigr)$ in the Stanley--Reisner ring modulo $\sum_jD_j$, without the use of Theorem~\ref{thm:T7}. For $p=3,5,7$ all coordinates agree with $\Lambda\Gam$. The class is a sum over exponent vectors $k\in\Z_{\ge0}^{N+1}$, whose terms are $\prod_i\lambda_{pk_i}$ times the class of $\prod_ie_i^{k_i}$, and only the terms with $|k|\le J$ were summed, with $J=60,40,30$ for $p=3,5,7$. The computation was done modulo $p^{36}$, $p^{26}$ and $p^{22}$. By Lemma~\ref{lem:dwork-bound}, and the exact orders of the coefficients $\lambda_{pj}$ for $j\le3J$, the omitted terms are $0$ modulo $p^{12}$, $p^{25}$ and $p^{23}$. So the agreement is guaranteed to $12$, $25$ and $22$ $p$-adic digits. It was observed to the full working precision of $36$, $26$ and $22$ digits.

%% file: sec12-open.tex
\section{Open questions}\label{sec:open}
\begin{enumerate}
\item \emph{Comparison with rigid cohomology.} Is $(H_h^+,\nabla,p^{-1}\alpha)$, restricted to $\{h\ne0,\ z_1\cdots z_r\neq0\}$, isomorphic to the part $W_{n-1}$ of the relative rigid cohomology $H^{n-1}$ of the family $Z$ (equivalently, to the quotient $\gr^W_{n-1}$ of $H^{n-1}_c$), with the Gauss--Manin connection and the inverse Frobenius in the sense of the Introduction? By Theorem~\ref{thm:alln} and Corollary~\ref{cor:complex-weight} the ranks agree. Is the logarithmic extension of this $F$-isocrystal to $z=0$ the one given by $H^+$? For $n=4$ and $\sum_\Theta l^*(\Theta)l^*(\Theta^*)=0$, is it the relative $H^3$ of the family $\hat X_{\bar z}$? Theorem~\ref{thm:zeta} compares characteristic polynomials at the points $\bar z$, one at a time.
\item \emph{Uniqueness.} Over $K[[z]]$ the horizontal maps $\Hhp\to\phi^*\Hhp$ are the maps $(\phi^*T^+)\circ A\circ(T^+)^{-1}$, where $A$ is a $K$-linear endomorphism of $\Rbar\otimes K$ with $AN_k=pN_kA$ for all $k$. This follows from the proof of Proposition~\ref{prop:rigid}(a),(b), which applies to $T^+$ because the $N_k$ are nilpotent on $\Rbar\otimes K$. The horizontal maps over $\cA=\cO[[z]]\otimes K$ and over $A_h$ correspond to subspaces of the space of these $A$, and the one for $A_h$ is contained in the one for $\cA$. We do not determine them. The subspace for $\cA$ can be everything, and then the Frobenius structure over $\cA$ is not unique up to a scalar. Here is an example.

For the cubic curves of Section~\ref{ss:g-examples}(i) we have $\Rbar\otimes K=K\oplus K\mathsf H$. For $x\in H^+$ let $y(x)$ be the component of degree $0$ of $(T^+)^{-1}x$; this is $y^+_\lambda(x)$ in the notation of Theorem~\ref{thm:main}, for the coordinate $\lambda$ of $1$. So $y(\nabla x)=\vth y(x)$, and $y(\omega)=\varpi_0\in\Z[[z]]$ is the fundamental period. Hence $y(\nabla^\beta\omega)=\vth^\beta\varpi_0$, and $y$ maps $H^+=\sum_\beta\cA\nabla^\beta\omega$ to $\cA$. The section $s:=T^+(\mathsf H)$ is horizontal. For the frame $(\omega,\nabla\omega)$ we have $\vth\det\Eo=-27z(1+27z)^{-1}\det\Eo$, so $\det\Eo=(1+27z)^{-1}$ and
\[
  s=(1+27z)\,\bigl(\varpi_0\nabla\omega-(\vth\varpi_0)\,\omega\bigr)\in H^+ .
\]
So $e_c(x):=x+c\,y(x)\,s$ is, for every $c\in K$, a horizontal automorphism of $H^+$ over $\cA$. It is $T^+\circ(1+c\,\mathsf H)\circ(T^+)^{-1}$, and
\[
  p^{-1}\alpha\circ e_c=(\phi^*T^+)\circ\Lambda(1+c\,\mathsf H)\circ(T^+)^{-1} .
\]
The $A$ with $A\mathsf H=p\mathsf HA$ are the maps $\Lambda(b+c\,\mathsf H)$ with $b,c\in K$, so all of them occur over $\cA$ in this example.

The question is whether every horizontal endomorphism of $H_h^+$ over the field of fractions of $A_h$ is a scalar in $K$, for every $\Delta$ with \hyp{U}. If this is so, then every horizontal $A_h$-linear map $F\colon H_h^+\to\phi^*H_h^+$ (for the lift $\phi(z_k)=z_k^p$) is $c\,p^{-1}\alpha$ with $c\in K$, because $(p^{-1}\alpha)^{-1}\circ F$ is a horizontal endomorphism by Theorem~\ref{thm:Hh}(d). Together with a positive answer to the first question and a normalisation of the scalar this would identify the constant for Frobenius structures defined in another way.
\item \emph{Compactifications.} For $n=4$ Theorem~\ref{thm:fourfold} describes $H^3$ of the smooth compact fibre. For $n=3$ and $n\ge5$ and a projective unimodular refinement $\Sigma'$ of the normal fan, describe $\det(1-t\Fr|H^{n-1}(\tilde X))$ as $P^+_{\bar z}$ times factors that come from the proper faces of $\Delta$; compare Lemma~\ref{lem:hodge-split}. The answer depends on $\Sigma'$ for every $n\ge3$. For $n=3$ the maximal projective crepant subdivision gives a canonical smooth choice. For $n\ge5$ there is none in general, and one may ask the same question for the intersection cohomology of the closure of $Z$ in the toric variety of a maximal projective crepant subdivision.
\item \emph{Integrality and denominators.} Give bounds for the denominators of $U^+$, for the power of $h$ that is needed modulo a given power of $p$, and for the degree of the numerator. Is there for every $\Delta$ a frame with $g=1$ in Theorem~\ref{thm:Uplus}? Such bounds would justify the truncation procedure in the computations of \cite{CdOK,CdOvS}. In the computations of Section~\ref{sec:computed} the coefficients of $U^+$ are $p$-integral where this was tested.
\item \emph{Degenerate fibres and boundary points.} What do the eigenvalues of $\alpha^{(a)}$ mean for $\bar z\in\mathcal U(\Fq)$ with some coordinates $0$, and what can be said for $\bar z\notin\mathcal U(\Fq)$, for instance at conifold points?
\item \emph{The prime $2$.} The estimates of Section~\ref{sec:dwork} fail for $p=2$, since $\kappa<0$.
\item \emph{Polytopes without a unimodular triangulation.} For a simplicial triangulation the module at $z=0$ should be an orbifold cohomology ring with twisted sectors, and values of $\Gamma_p$ at rational arguments should appear.
\item \emph{Complete intersections} in toric varieties, and families that do not come from a polytope.
\item \emph{The $A$-side.} Bai, Lee and Pomerleano construct a Frobenius structure on the quantum connection of every Calabi--Yau threefold $X$ \cite{BLP}. For $X\subset\PP_\Sigma$ the constant found there agrees, after the change of conventions of Section~\ref{ss:dictionary}, with the one here on the image of $H^*(\PP_\Sigma)$. Is there a direct identification, by means of the mirror map, of the two Frobenius structures on the part of the cohomology that comes from $\PP_\Sigma$? In dimension $n-1>3$ the constant $\Lambda\circ\Gam$ of Theorem~\ref{thm:main} on $H^+$ can contain $\zeta_p(k)$ for all odd $k$ with $3\le k\le n-1$; the
corresponding statement for the quantum connection of Calabi--Yau manifolds of higher dimension would involve $\Gamma_p(T_X)$ in the same way.
\end{enumerate}